\documentclass[11pt,reqno]{amsart}

\ifdefined\pdftexversion\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta,calc}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{27,63,101}
\definecolor{linkred}{RGB}{1,83,86}
\definecolor{urlgreen}{RGB}{0,88,94}
\allowdisplaybreaks[3]
\definecolor{closedgreen}{RGB}{202,232,226}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksdepth=2,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true]{hyperref}
\tikzset{articlemap/.style={x=1mm,y=1mm,every node/.style={font=\footnotesize,align=center},
box/.style={draw=black!65,line width=.45pt,inner sep=1.0mm,minimum height=14mm,text width=41mm,fill=white},
inputwide/.style={box,text width=141mm,fill=blue!4},
result/.style={box,fill=closedgreen!66},cond/.style={box,fill=yellow!12},
condwide/.style={cond,text width=137mm},arr/.style={-{Stealth[length=1.6mm,width=1.2mm]},line width=.45pt,black!78}}}

\tikzset{proofdetail/.style={x=1mm,y=1mm,
 every node/.style={font=\footnotesize,align=center},
 half/.style={draw=black!60,rounded corners=1pt,line width=.45pt,inner sep=1.45mm,
 minimum height=16mm,text width=65mm,fill=white},
 band/.style={half,text width=137mm,fill=blue!4},
 flow/.style={-{Stealth[length=1.7mm,width=1.3mm]},line width=.5pt,black!75}}}
\newtheorem{central}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ord}{\operatorname{ord}}
\title[Frey--Mazur and integral torsion maps]{Torsion maps, congruence levels and the Frey--Mazur problem for abelian varieties}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 15, 2026. Research draft}
\hypersetup{pdftitle={Torsion maps, congruence levels and the Frey--Mazur problem for abelian varieties}}
\newcommand{\divisionhead}[2]{\clearpage\phantomsection
\addcontentsline{toc}{section}{\protect\tocsection{}{}{\protect\textbf{#1. #2}}}%
\begingroup\centering\normalfont\large\bfseries\color{cleanblue} #1. #2\par\endgroup\nobreak}
\definecolor{cleanblue}{RGB}{15,65,80}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\setlist[enumerate]{itemsep=2.5pt}
\begin{document}

\begin{abstract}
For abelian varieties $X,Y$ over a finitely generated field $K$
of characteristic zero, we determine exactly when a Galois-equivariant
map $f:X[n]\to Y[n]$ lifts to a $K$-homomorphism after restriction
to $m$-torsion. For $m\mid n$ this happens precisely when $m\mid n/t$,
where $t$ is the order of the extension class of the graph quotient
$Z_f$. We prove that $t^2$ divides the ratio of the trace discriminants
of $Z_f$ and $X\times Y$. For a fixed pair, one modulus determines
the maximal image size at every level.

A point bound on one Siegel moduli space gives a common multiple
of all such orders for products of arbitrarily many factors of
bounded dimension over number fields of bounded degree. Weak
Bombieri--Lang over $\Q$ supplies this bound. We characterize
projective congruences at large primes by a residue condition,
unconditionally for a fixed list of factors and uniformly under
the same hypothesis.

For the Frey--Mazur problem over $\Q$, we show unconditionally
that every linear congruence level of nonisogenous elliptic curves
$E,F$ divides
$\exp\Ext^1_{\Q}(E,F)$. We construct an infinite family with full
lifting at every level. For fixed $0<\delta\le1$, local arguments give
the cutoff $17$ for almost all $j(E)$ of height at most $H$
when $j(F)$ has height at most $H^{133/45-\delta}$.

Under weak Bombieri--Lang, uniform lifting implies the classical
Frey--Mazur conjecture. For every prime $p$ above an absolute
bound, each equivariant isomorphism $E[p]\simeq F[p]$ comes
from a $\Q$-isogeny. The universal cutoff $17$ remains open.
\end{abstract}
\maketitle

\section{Introduction}\label{intro:main}
How much of a map on torsion can a homomorphism of abelian
varieties realize? Our two main results are Theorems~\ref{main:b}
and~\ref{main:global}. The first determines the exact loss of level
for a given equivariant map. The second bounds the loss as the
varieties vary, assuming a point bound on one Siegel moduli space.
Theorems~\ref{intro:proj} and~\ref{main:spectrum} treat projective
congruences, where a scalar character may intervene.

Consider $E:y^2=x^3-x$. Its two-torsion is rational, while
$\End_\Q(E)=\Z$. For odd $m$, interchange two nonzero points
of $E[2]$ and fix $E[m]$. This automorphism of $E[2m]$ preserves
the Weil pairing and lifts at level $m$ but fails to lift at
level $2$ (Example~\ref{ex:full}).

The Frey--Mazur conjecture \cite{Frey} asks whether isomorphic
$p$-torsion forces two elliptic curves over $\Q$ to be $\Q$-isogenous
for all primes above an absolute bound. Corollary~\ref{cor:fmapplication}
applies our two lifting theorems to this question. A nonisogenous
pair at seventeen \cite[pp.~1--2]{tabFisher} makes seventeen the
smallest possible cutoff.

\subsection{The base field and the three comparison problems}
Let $K$ be a finitely generated extension of $\Q$,
$G_K=\Gal(\overline K/K)$ and $X,Y$ abelian varieties over $K$
of positive dimensions. When we bound the degree by $d$ we mean
\[
 [K:\Q(t_1,\ldots,t_b)]\le d
\]
for a transcendence basis, with no bound on $b$. For a number field
this is the ordinary degree. Statements about Frobenius densities and
stable heights below specify number fields explicitly. Write
$X\sim_K Y$ for $K$-isogeny and $X\simeq_K Y$ for $K$-isomorphism.
For $n>1$ the notation $X[n]$ refers to geometric torsion with its
Galois action $\rho_{X,n}$. Define
\[
 \mathcal M_K(n)=\Hom_{G_K}(X[n],Y[n]),\qquad
 \mathcal L_K(n)=\operatorname{im}\big(\Hom_K(X,Y)\to\mathcal M_K(n)\big).
\]
The maps are $\Z/n\Z$-linear. A linear congruence means an invertible
member of $\mathcal M_K(n)$, without a condition on polarizations.
A \emph{projective marking} is an invertible linear map $f$ such that
\begin{equation}\label{intro:projective}
 f\rho_{X,n}(\sigma)=\chi(\sigma)\rho_{Y,n}(\sigma)f
 \quad(\sigma\in G_K)
\end{equation}
for some character $\chi:G_K\to(\Z/n\Z)^\times$. Write
$\mathcal P_K(n)$ for the set of these maps, retaining each actual
matrix in chosen bases. The characters on distinct primary components
can differ. For elliptic curves at an odd prime power each character
is quadratic or trivial by the Weil pairing.

The three problems concern, respectively, the quotient
$\mathcal M_K(n)/\mathcal L_K(n)$, the existence of an isogeny
once $\mathcal M_K(n)$ contains an invertible map, and the levels
at which $\mathcal P_K(n)$ is nonempty. At a composite level all
three distinctions matter. We state the results before comparing
their hypotheses in Tables~\ref{tab:unconditional} and
\ref{tab:conditional}.

\subsection{Exact integral lifting and the maximal image}
For an abelian variety $V$ let $\Delta_K(V)$ denote the absolute
determinant of the trace pairing $(a,b)\mapsto\Tr(ab)$ on an
integral basis of $\End_K(V)$. The trace is that on first homology
after a complex embedding. Equivalently one can use a Tate module.
For $X,Y$ put
\[
 D=\Delta_K(X\times Y),\quad
 d_\times=\sqrt{\frac{D}{\Delta_K(X)\Delta_K(Y)}},\quad
 e=\exp\Ext^1_K(X,Y).
\]
The extension group consists of extensions of $X$ by $Y$ in
commutative group schemes. It is finite in the setting above.
The zero group has exponent one. The number $d_\times$ is an
integer, the determinant in absolute value of the pairing between
the two integral Hom groups in opposite directions.

For $f\in\mathcal M_K(n)$ put
\[
 Z_f=(X\times Y)/\{(x,-f(x)):x\in X[n]\},\qquad
 t(f)=\min\{t\ge1:tf\in\mathcal L_K(n)\}.
\]
The projection of $Z_f$ to $X$ sends $[(x,y)]$ to $nx$.
Let $I(n)$ be the largest cardinality of the image of an element
of $\mathcal M_K(n)$, with $I(1)=1$. If the multiplicities of a
$K$-simple isogeny class $S_i$ in $X,Y$ are $a_i,b_i$, put
\[
 q=2\min(\dim X,\dim Y),\qquad
 r=2\sum_i\min(a_i,b_i)\dim S_i.
\]
We choose one representative for each class.

\begin{central}[Exact loss and all image sizes]\label{main:b}
Let $\xi_f$ be the extension class of $Z_f$. Then
$t=t(f)=\ord(\xi_f)$ divides $n$. For every $m\mid n$,
\[
 f|_{X[m]}\in\mathcal L_K(m)\quad\Longleftrightarrow\quad m\mid n/t,
 \qquad
 \frac{\Delta_K(Z_f)}{D}=a_f^2\quad\text{with }t\mid a_f .
\]
At the trivial level the lifting condition is automatic. If $f$ is
invertible and $n>t$, a $K$-isogeny induces $f$ at level $n/t$ and
has degree prime to $n/t$.

Define
\[
 L_\times=\begin{cases}
 e & r=0,\\
 d_\times^r e^{q-r+1}& r>0 .
 \end{cases}
\]
For every $n\ge1$ and $m=\gcd(n,L_\times)$ one has
\[
 \boxed{\ I(n)=(n/m)^r I(m)\ },\qquad
 d_\times^{-r}\le I(n)/n^r\le e^{q-r}.
\]
For maps between different levels $n_1,n_2$ the largest image
has order $I(\gcd(n_1,n_2))$.
\end{central}

The Kummer sequence for the obstruction is classical
\cite{PRext}. The determinant formulas in
Theorems~\ref{thm:extdisc} and \ref{thm:filtration} compute the
relative index attached to the given extension. The square root
need not be the exact loss. Its divisor $t$ is the exact loss.
Theorem~\ref{thm:prmax} deals with the different question of
maximizing the image, and Corollary~\ref{cor:prspec} passes to
finitely generated fields. When $r=0$ there is no nonzero rational
map, yet a torsion map can have nontrivial image. At the other extreme
the formula gives $I(n)=n^q$ for $r=q$ and $(n,d_\times e)=1$.

\subsection{Unbounded multiplicities and an obstruction in growing dimension}
For an unconditional family we separate simple factors on residual
torsion. Suppose a finite Galois extension $L/K$ makes $X,Y$
isogenous to products of powers of a common list of pairwise
geometrically nonisogenous absolutely simple varieties $S_i/K$
with $\End_{\overline K}(S_i)=\Z$. Zero multiplicities are allowed.
If the $S_i[p]$ are absolutely irreducible and pairwise
nonisomorphic over $G_L$, Theorem~\ref{uni:theorem} identifies
\[
 \mathcal M_K(p^a)/\mathcal L_K(p^a)
 \simeq H^1\big(\Gal(L/K),\Hom_L(X,Y)\big)[p^a].
\]
There is no restriction on the degrees of the isogenies to the
products. The following two results describe what can happen as
the dimension grows.

\begin{central}[An infinite family with full lifting]\label{front:B}
There is an explicit infinite sequence of mutually geometrically
nonisogenous elliptic curves over $\Q$ such that if $X,Y$ are
$\Q$-isogenous to finite products from this sequence, every
$G_\Q$-equivariant map $X[n]\to Y[n]$ of modules lifts to a
rational homomorphism for every $n>1$. An isomorphism lifts to
an isogeny of degree prime to $n$.
\end{central}

The curves in \eqref{uni:curves} have equations $y^2+xy=x^3+t_i$.
Choosing two new primes at each stage allows separation even if
one of them is the residual characteristic. For the general splitting
problem just described, at an odd prime an isomorphism gives an
isogeny if every geometric multiplicity is strictly below
$(p-1)(p^2-1)/2$, or if $p^2$ does not divide the exponent of
$\Gal(L/K)$. The sharpness of the first test is proved under those
separation hypotheses in Theorem~\ref{uni:rank}.

\begin{central}[A dimension obstruction]\label{front:C}
At each odd prime $p$ one can find principally polarized abelian
varieties over $\Q$ of dimension $p(p+(-1)^{(p-1)/2})/2$ with
symplectically isomorphic $p$-torsion which remain nonisogenous
over every extension of degree less than $p$, even up to a
quadratic twist.
\end{central}

The construction is Theorem~\ref{uni:normalizer}. It gives a lower
bound for a prospective dimension-dependent cutoff. It does not
preclude one for fixed dimension.

\subsection{Projective congruences at every level}
For equal positive dimensions, write $a_p$ for the supremum of
the integers $a\ge0$ at which there is a projective marking at $p^a$,
counting the trivial level. An \emph{isogeny with coefficients} is an
element of $\Hom_{\overline K}(X,Y)\otimes_{\Z}\overline\Q$
invertible on rational homology after extension of scalars. A
weight $\psi$ means that $\sigma u=\psi(\sigma)u$, with trivial
action on the coefficients. Write $\tau=\tau(X,Y)$ for the least
power of two, including one, which is the order of such a weight
containing an isogeny with coefficients. Set $\tau=\infty$ when
there is no such weight.

\begin{central}[Two specializations and all multiplicities]\label{intro:proj}
Fix $K$ as above of degree at most $d$ and a finite list
$A_1,\ldots,A_m$ over $K$. There are two number-field
specializations $s,t$ of degree at most $d$, and positive integers
$P_0,R$ depending on the list and $K$, with the following properties
simultaneously for all products $X,Y$ of the $A_i$ with arbitrary
multiplicities. Using fixed paths to identify torsion, at every
$n>1$ one has
\[
 \mathcal M_K(n)=\mathcal M_s(n)\cap\mathcal M_t(n).
\]
If the total dimensions are equal and positive, one also has
\[
 \mathcal P_K(n)=\mathcal P_s(n)\cap\mathcal P_t(n),\qquad
 a_p=\min(a_{p,s},a_{p,t}),\qquad
 a_p<\infty\ \Longrightarrow\ a_p\le v_p(R).
\]
At arbitrary levels projective congruence is equivalent to
$v_p(n)\le a_p$ for every $p\mid n$. When all primes dividing
$n$ exceed $P_0$, it is equivalent to
\[
          \tau<\infty\quad\text{and}\quad p\equiv1\bmod\tau
                         \quad\text{for each }p\mid n .
\]
\end{central}

The intersection formula tests a \emph{specified} projective marking.
The minimum formula allows two independently chosen markings. The
second assertion does not follow formally from the first, since two
nonempty sets can be disjoint. Theorem~\ref{uam:two} proves both.
Corollary~\ref{cor:boundedheight} explains why one pair of
specializations serves every multiplicity. If $K$ is itself a number
field, the two specializations can be the identity.

For products of factors of dimension at most $g$, let $b_g$ be the
largest power of two at most $g$. When $\tau$ is finite,
Theorem~\ref{thm:optimal} gives $\tau\le4b_g$. A cyclic extension of
degree at most $4b_g$ suffices for an isogeny, or one of degree at
most $2b_g$ for an isogeny up to a quadratic twist. Both bounds
are attained. The natural density of primes of projective congruence
for a fixed pair is $1/\varphi(\tau)$ if $\tau$ is finite, and zero
otherwise.

\subsection{Elliptic curves with complex multiplication}
Here $K$ is a number field and both elliptic curves have complex
multiplication (CM) over $\overline K$. In the same-field formula
$(D_F/p)$ denotes the Kronecker symbol.
\begin{central}[CM degrees]\label{main:a}
For two CM elliptic curves over a number field $K$ of degree $d$ with a congruence at level $n\ge2$,
either they are isogenous or
\[
                           \varphi(n)\le 6d.
\]
The coefficient is attained for every $n=7^a$, $a\ge1$. Fixing
the same imaginary quadratic field $F$ on both sides, write $D_F$
for its discriminant, $h$ for its class number and $w$ for its
number of roots of unity. For $(n,w)=1$ the least degree permitting
a nonisogenous congruent pair is
\[
 \frac{h}{w}\prod_{p^k\Vert n}p^{k-1}\big(p-(D_F/p)\big)
\]
if $(n,D_F)=1$. There is no such pair if $(n,D_F)>1$.
The fixed-field statement also holds for congruence of all traces.
\end{central}
Theorems~\ref{thm:CMdegree} and \ref{thm:fixed} allow arbitrary
orders. Proposition~\ref{prop:signs} proves that projectively
congruent CM curves which are not $K$-isogenous up to a quadratic
twist satisfy $n\le2160d^2$, improved to $270d^2$ for distinct CM
fields. With only one CM curve the arguments and the bounds change.
We keep the mixed case separate in Section~\ref{sec:mixed}.

\subsection{One conductor and two elliptic invariants}
Let $E,F$ now be elliptic curves over $\Q$. Write $N_E$ for the
conductor, $\Delta_E$ for the signed minimal discriminant and $D_E$
for the positive denominator of $j(E)$. These invariants are distinct
from the trace determinants used above. Put
\[
 M_E=\min_{\xi}N(E^\xi),\qquad S_E=\operatorname{rad}(6M_E),
 \qquad j(F)/1728=a/b,\quad B_F=\max(|a|,b,|a-b|),
\]
where $\xi$ ranges over quadratic characters including the trivial
one, $b>0$ and $\gcd(a,b)=1$. The radical is the product of the
distinct prime divisors. Use $B_E$ for the corresponding height
of the first curve. In this subsection and the fixed-curve results
below, call $n>1$ admissible if each prime divisor is at least $19$.

\begin{central}[One-sided radical estimate]\label{intro:rad}
Assume that $E[n]$ and $F[n]$ are linearly or projectively
congruent at an admissible level $n$. For every prime $\ell$,
\[
 \gcd(n,v_\ell(D_E))=\gcd(n,v_\ell(D_F)).
\]
If $j(F)\ne0,1728$, then
\[
 R_F:=\operatorname{rad}(|ab(a-b)|)
 \le S_E\,|a|^{1/3}b^{1/n}|a-b|^{1/2}
 \le S_E B_F^{5/6+1/n}.
\]
For two nonspecial invariants one also has
$R_F\le6B_E^{13/6-1/n}B_F^{5/6+1/n}$.
\end{central}

Theorem~\ref{sharp:main} supplies the local comparison.
Theorem~\ref{genabc:theorem} and Corollary~\ref{genabc:ratio}
give the two estimates. For a projective congruence the twist that
removes the scalar can depend on the prime power dividing $n$.
The valuations of the invariants are unchanged, so the primary
divisibilities combine. This observation is important for the
finite lists below.

\subsection{An unconditional estimate after projection to the first curve}
For a rational number $X/D$ in lowest terms with $D>0$, set
$\mathcal H(X/D)=\max(|X|,D)$. This is the height of $j$ itself,
whereas the preceding radical estimate used $j/1728$.

\begin{central}[A long second height range]\label{front:long}
Fix an integer $P\ge5$ and real numbers $0<\delta\le1$, $\varepsilon>0$. Put
$\alpha_P=3-2/(2P+7)$. Among the $\asymp H^2$ rational numbers
of height at most $H$, remove at most $O_{P,\delta,\varepsilon}(H^{2-\delta/7+\varepsilon})$.
For every remaining $j$, every pair of rational elliptic curves
$E,F$ with $j(E)=j$, $\mathcal H(j(F))\le H^{\alpha_P-\delta}$
and every prime $p\ge P$, one has
\[
 E[p]\simeq F[p]\text{ as }G_\Q\text{-modules}
 \quad\Longrightarrow\quad E\simeq_\Q F .
\]
A projective congruence in the same range implies $j(E)=j(F)$.
\end{central}
At $P=19$ the second height exponent is $133/45-\delta$.
The exceptional set is common to all twists and all primes in
the range. It may depend on $H$ and it can contain a prescribed
first invariant for every $H$. Theorem~\ref{bal:main} first gives
a weaker saving, and Corollary~\ref{bal:stronger} obtains the
stated estimate by counting the three repeated parts together.

\begin{central}[A larger saving at shorter heights]\label{front:D}
Fix $0<\delta\le1$. With at most
$O_{\delta,\varepsilon}(H^{2-2\delta/3+\varepsilon})$ exceptional
first invariants $j$ among the $\asymp H^2$ of height at most $H$,
the following holds simultaneously for all rational elliptic curves
$E,F$ with $j(E)=j$ and $\mathcal H(j(F))\le H^{2-\delta}$,
and all primes $p\ge5$:
\[
           E[p]\simeq F[p]\text{ over }G_\Q
                 \quad\Longrightarrow\quad E\simeq_\Q F .
\]
A projective congruence in the same range forces equal invariants.
\end{central}

The short range has the stronger saving. For a different conclusion
let $\mathcal C$ consist of curves admitting a rational $2$-isogeny
whose two ends have odd cube-free absolute minimal discriminant.
In Theorem~\ref{lv:main} the second height is unrestricted provided
both curves belong to $\mathcal C$. Outside $O_\varepsilon(X^{1/3+\varepsilon})$
of the $\asymp X^{1/2}$ first classes of $j$-height at most $X$,
a projective congruence at any prime $p\ge5$ forces $\Q$-isogeny.
When ordered by conductor at most $X$ the respective counts are
$O_\varepsilon(X^{2/3+\varepsilon})$ and $\asymp X^{3/4}$.

\subsection{Pointwise and finite exclusions above seventeen}
For a prime $p$ put
$\mathcal I(E,F,p)=[E[p]\simeq F[p]\Rightarrow E\sim_\Q F]$.
We will distinguish the three assertions
\begin{align*}
 \mathrm{Fixed}(E)&:\quad \exists C(E)\ \forall F/\Q\ \forall p>C(E)
                  \quad\mathcal I(E,F,p),\\
 \mathrm{Uniform}&:\quad \exists C\ \forall E,F/\Q\ \forall p>C
                  \quad\mathcal I(E,F,p),\\
 \mathrm{Sharp}(E)&:\quad \forall F/\Q\ \forall p>17
                  \quad\mathcal I(E,F,p).
\end{align*}

Let $S=\{2,3,5,7,11\}$ and let $e_S(D)$ be the gcd of the
exponents of the primes of $D$ outside $S$, with value one for
an empty set. A positive integer is $17$-smooth if every prime
divisor is at most $17$. Let $\mathcal J_9^*$ be the precise union
of input tables in Section~\ref{nine:sec}.
\begin{central}[Pointwise criteria]\label{front:A}
Each of the following conditions implies $\mathcal I(E,F,p)$
for every prime $p>17$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some quadratic twist of $E$ has good reduction outside $S$,
and $e_S(D_F)$ is $17$-smooth.
\item The two invariants are integers with nonzero difference
supported on $S$.
\item Both invariants lie in $\mathcal J_9^*$, of cardinality
$1\,338\,043$. All twists are allowed.
\end{enumerate}
The cutoff is optimal in \textup{(i)} and \textup{(iii)}.
\end{central}
The first two conditions allow unbounded heights. The third is a
statement about the listed entries and uses a finite calculation.
The larger input table is explicitly incomplete. For the conductor
comparison we also use the published finite verification by
Cremona and Freitas \cite[Theorem~1.3]{sharpCF}.

Our first prescribed curve is the member of Cremona's pair
\begin{equation}\label{eq:E0}
              E_0:\quad y^2+xy=x^3-8x+27 .
\end{equation}
\begin{central}[The curve of conductor 3675, with a finite computation]\label{A}
Let $p>17$ be prime and $F/\Q$ an elliptic curve such that
$E_0[p]\simeq F[p]$ and $E_0\not\sim_\Q F$. Then
\begin{align*}
 N_F&=3675\operatorname{rad}(T),&
 D_F&=3^u T^p,\\
 \Delta_F&=\epsilon 3^u5^a7^b T^p,&
 \epsilon&\in\{-1,1\},\qquad a\in\{2,10\},\ b=2,
\end{align*}
where $u\ge1$, $p\nmid u$, $\gcd(T,30030)=1$ and $T>10^{10}$.
In particular
\[
 D_F>3\cdot10^{190},\qquad
 \frac{|\Delta_F|}{N_F^{14}}>4483 .
\]
\end{central}

The parameter $T$ retains multiplicities. The proof excludes all
$2\le T\le10^{10}$ and treats $T=1$ separately. Corollary~\ref{or:composite}
gives $D_F>3\cdot10^{10n}$ at every admissible level $n$
for a nonisogenous partner. The prime threshold in the denominator
range of Theorem~\ref{A} is optimal by Corollary~\ref{cor:opt}.

For $C:y^2=x^3-24x+48$ of conductor $864$, a nonisogenous partner
at a prime $p>17$ satisfies $D_F=T^p$, $N_F=864\operatorname{rad}(T)$,
$T>10^8$ and $|\Delta_F|>66N_F^{14}$ by Theorem~\ref{li:864}.
In particular $D_F>10^{152}$. Corollary~\ref{li:fermat} applies
this to primitive solutions of $x^2+y^3=z^p$ with $xyz\ne0$,
$|z|>1$, in the projective class of $C$. It gives
$|z|>10^8$ and $\gcd(z,30030)=1$. We make no claim of optimality
at seventeen for this second curve.

\subsection{Uniformity from a point bound in a single genus}
We now let the varieties vary without imposing a height bound or a
fixed list of factors. For $N\ge3$ choose a primitive $N$-th root
$\zeta_N$. Write $\mathcal A_h(N)$ for the moduli variety of
principally polarized abelian varieties of dimension $h$ with
a symplectic level-$N$ basis for the chosen pairing. We write
$\mathrm U(h,N,D_0)$ for a common finite upper bound on
$\#\mathcal A_h(N)(L)$ over the separate number fields
$L\supseteq\Q(\zeta_N)$ of degree at most $D_0$ over $\Q$.
The bound is required over each field. Their union need not be
finite.

Throughout this article \emph{weak Bombieri--Lang over $\Q$}
means that rational points are Zariski non-dense on every smooth
projective geometrically integral variety over $\Q$ of general type
and positive dimension. There is no dimension cap in this hypothesis.
Corollary~\ref{cor:bridgeQ} gives the count above for $N>12h$.
Theorem~\ref{thm:algorithm} gives a distinct, quantitative route
from equations under the second conjunct of
\texttt{BombieriLangBound} in \cite{brAAC}. The first conjunct
suffices for the qualitative implications in this paper. We use
neither conjunct in Theorems~\ref{main:b}--\ref{A}.

\begin{central}[A common multiplier from one Siegel count]\label{main:global}
Fix $s,d\ge1$, write $h=8s$, choose a prime $L>12h$, and assume
a finite bound $U=\mathrm U(h,L,d|\mathrm{GL}_{2s}(\F_L)|)$.
Define
\[
 \begin{aligned}
 M&=\max\{1,\lfloor24U/(L^3-L)\rfloor\},&
 r_0&=4s^2,\\
 B_0&=(16s)^{2r_0}(4M^2-1)^{16r_0^2-r_0},&
 c&=\lfloor\sqrt{B_0}\rfloor,\qquad J=\operatorname{lcm}(1,\ldots,c).
 \end{aligned}
\]
For a variety $V$ of dimension $s$ over a number field $K$ of
degree at most $d$, any algebraic extension $K'/K$ and
$e'=\operatorname{rank}_{\Z}\End_{K'}(V)$, one has
\[
       \Delta_{K'}(V)\le (16s)^{2e'}(4M^2-1)^{16(e')^2-e'} .
\]
For the following lifting conclusions $K$ can be any field of degree
at most $d$ in the sense of the introduction.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $\dim X+\dim Y\le s$, each $f\in\mathcal M_K(n)$ satisfies
\[
 t(f)\mid\gcd(n,J),\qquad
 t(f)\le\left\lfloor\sqrt{B_0/\Delta_K(X\times Y)}\right\rfloor .
\]
A linear congruence at $n>c$ implies a $K$-isogeny.
\item For $X=\prod_i X_i$ and $Y=\prod_jY_j$, it suffices that
$\dim X_i+\dim Y_j\le s$ for every $i,j$ to have
$t(f)=\operatorname{lcm}_{i,j}t(f_{ji})\mid\gcd(n,J)$.
An isomorphism at $n\nmid J$ implies a $K$-isogeny. In both
cases $(n,J)=1$ gives full lifting of every prescribed map.
\end{enumerate}
\end{central}

See Theorems~\ref{thm:global} and \ref{thm:allmaps}. In (ii)
the block entries are assembled over the ground field. Replacing
$n\nmid J$ by $n>c$ there would require controlling the least
common multiple of the losses, beyond controlling each loss
separately. The smaller genus $4s$ in Corollary~\ref{cor:four}
requires a principal polarization on the variety whose discriminant
is to be bounded. For the lifting argument that variety can be
the middle term $Z_f$.

Goel \cite[Theorems~1.2 and 1.3]{geomGoel} gives a route from
weak Bombieri--Lang to Coleman's endomorphism conjecture via a
cube. Together with \cite{OSZext,GRext} this already gives a
qualitative route to a common multiplier. Our direct calculation
uses the relative covolume idea of \cite{geomGoel} to bound
the integral determinant and track the loss of a specified map.
We do not claim priority for the qualitative implication.

\subsection{Two forms of uniform comparison}
For a number field $K$ write $D_K^{\rm deg}=[K:\Q]$. For a variety
$W/K$ of dimension $s$ define
\[
 \Xi(W)=\Big((7s)^{8s^2}D_K^{\rm deg}
 \max\{1,\log D_K^{\rm deg},h_F(W)\}\Big)^{2s^2},
\]
where $h_F$ is the stable Faltings height in the normalization of
\cite{GRext}. The next statement separates the height estimate
from the uniform replacement.
\begin{central}[Trace and level bounds]\label{main:c}
Let $A,B$ be nonisogenous abelian varieties of dimension $g$ over a number field $K$ of degree at most $d$. A congruence
at level $n$ implies $n\le\Xi(A\times B)$, with $\Xi$ the explicit
height function of Corollary~\ref{cor:extheight}. If their Frobenius
traces agree modulo $n$ on a set of upper Dirichlet density greater
than $1-1/(8g^2)$, then $n\le 2g\,\Xi(A\times B)$.
Under weak Bombieri--Lang over $\Q$, the respective upper
bounds may be replaced by
\[
             B_*(2g,d),\qquad 2g\, B_*(2g,d)^{4g-1},
\]
where $B_*$ is defined by the Siegel count in \eqref{rot:Bstar}.
\end{central}
The height bound uses \cite[Theorem~1.9(4)]{GRext}. The density
test works with integral Galois spans before reduction modulo $n$.
Theorem~\ref{thm:trace} gives the sharper version in terms of the
excess multiplicities. The uniform quantity $B_*$ in
\eqref{rot:Bstar} comes from a different marking argument.

\begin{central}[Uniform projective levels]\label{main:spectrum}
Fix $g,d\ge1$. Suppose $X,Y$ are products of arbitrarily many
abelian varieties over $K$ of individual dimensions at most $g$,
with equal positive total dimension. Let the degree of $K$ be at
most $d$ in the sense of the introduction. Under weak
Bombieri--Lang over $\Q$ there are $P_0,R$ depending only on $g,d$
such that
\[
 \begin{aligned}
 a_p<\infty&\ \Longrightarrow\ a_p\le v_p(R),\\
 p>P_0&\ \Longrightarrow\
 \big(a_p=\infty\ \Longleftrightarrow\
      \tau<\infty\text{ and }p\equiv1\bmod\tau\big).
 \end{aligned}
\]
One can take $P_0$ at least as large as each prime divisor of $R$.
For number fields and a bound on the stable Faltings height of
each factor, the same conclusions hold unconditionally with
the additional dependence on the height bound.
\end{central}

Theorems~\ref{thm:spectrum} and \ref{thm:stopping} give the
uniform assertions, and Corollary~\ref{cor:boundedheight} gives the
height variant. Uniformity here concerns the constants. The
invariant $\tau$ still depends on the actual pair.

\subsection{Applications to Frey--Mazur}
\smallskip\noindent
\textit{Unconditional consequences.}
For nonisogenous elliptic curves $E,F$ over $\Q$,
Theorems~\ref{main:b} and~\ref{main:c} give a divisibility condition and a
height bound depending on both curves
(Corollary~\ref{cor:fmapplication}). Theorem~\ref{front:B}
gives full lifting at every level in an explicit infinite family.
For two CM curves, Theorem~\ref{main:a} gives $p-1\le6$ for
a nonisogenous pair congruent at a prime $p$. The estimates in Theorems~\ref{front:long}--\ref{A}
use additional local information.

\smallskip\noindent
\textit{Conditional consequence.}
Under weak Bombieri--Lang, Theorem~\ref{main:global} with
$s=2$ and $d=1$ makes the prime bound independent of both curves.
Every prescribed isomorphism above that bound lifts to an
isogeny, which implies $\mathrm{Uniform}$. The next theorem gives
two other sufficient hypotheses for the isogeny conclusion.

\begin{central}[Two sufficient uniformity hypotheses]\label{C}
Each of the following separately implies $\mathrm{Uniform}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are only finitely many isomorphism classes of the rings
$\End_\Q(A)$ as $A$ runs over abelian surfaces over $\Q$.
\item On the Siegel moduli variety of genus four with fixed pairing
and full level $49$, the number of points over each number field
containing $\Q(\zeta_{49})$ of absolute degree at most
$|\mathrm{GL}_2(\Z/49\Z)|^2$ is bounded by a common integer $U$.
\end{enumerate}
In \textup{(ii)}, $C=\max(17,1+\lfloor U/2\rfloor)$ suffices.
\end{central}
The first alternative is a case of Coleman's conjecture. The second
uses a fourfold construction also present in Zhang and Yang
\cite[Lemma~5.2]{ZY}. For the refined count let
\[
 D_4=|\mathrm{GL}_2(\Z/49\Z)|^2/84,\quad
 R_4=7^4\prod_{i=1}^4(7^{2i}-1),\qquad U_4=\mathrm U(4,49,D_4).
\]
Proposition~\ref{prop:wblmany} gives the stronger sufficient cutoff
$\max\{17,1+\lfloor U_4/(2R_4)\rfloor\}$ using the reduced degree.
Remark~\ref{rem:wblsharp} proves a limitation of this particular
bound. Even the smallest possible total count in this formula
cannot give seventeen.

\subsection{Finite decisions for each prescribed curve}
The argument of Kraus recorded in \cite[Appendix~B]{Bill} uses a weak
Szpiro inequality to give $\mathrm{Fixed}(E)$ with an unspecified
constant. To decide $\mathrm{Sharp}(E)$ by a finite search we need
effective information on the second invariant even at the first prime
above seventeen. The following inputs are alternatives.

\smallskip\noindent
\textbf{Rational radical input.}
For coprime positive integers $A_1+A_2=C$ use
\begin{equation}\label{intro:abc}
 C\le K_7\operatorname{rad}(A_1A_2C)^{9/8},
 \qquad K_7=2^{2^{2^{174}}}.
\end{equation}
It suffices to use the sums obtained from the reduced coordinates in
Theorem~\ref{intro:rad}. This is the index-seven instance of the
rational statement in \cite{exabcAAC}. Section~\ref{genabc:sec}
compares its definitions with the verification report
\cite{exabcChecks}. We give the deduction from the displayed
inequality explicitly so that its status can be assessed separately.

\smallskip\noindent
\textbf{Restricted Jacobian input.}
Alternatively use the hypothesis $(\mathrm{IJ}_8)$ in
Section~\ref{sec:zy}. Its precise inequality is \eqref{eq:zyIJ}.
It is needed for six rational maps of eight variables for each
of forty exponent choices, with degrees at most $205$. The
threshold $H_*$ is specified there. This specialization uses the
arithmetic framework of \cite{ZY}. Only this option involves that
Jacobian inequality.

\newpage
\begin{central}[Effective exceptional lists]\label{intro:decision}
Fix $E/\Q$ and let $n$ run over all admissible levels. Each bound below holds for both linear and projective
congruences under its indicated hypothesis.
\begin{align*}
 \text{\upshape under \eqref{intro:abc}}\qquad&
 B_F\le K_7^{304}S_E^{342},\\
 \text{\upshape under $(\mathrm{IJ}_8)$}\qquad&
 \log B_F<\max\{H_*,20000\log S_E\}.
\end{align*}
Under \eqref{intro:abc}, if $j(E)\ne0,1728$, then also
$B_F\le6^{342}K_7^{304}B_E^{723}$.
Either input separately gives two finite, effectively computable lists.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
 \item The pairs $(F,n)$ up to $\Q$-isomorphism of $F$ with
 $E[n]\simeq F[n]$ and $F\not\sim_\Q E$.
 \item The pairs $(F,n)$ up to quadratic twist of $F$ with
 a projective congruence and no twist of $F$ isogenous to $E$ over $\Q$.
\end{enumerate}
In particular there is a finite decision procedure for
$\mathrm{Sharp}(E)$.
\end{central}

See Theorems~\ref{genabc:theorem} and
\ref{thm:zyfixed} and Corollaries~\ref{genabc:ratio},
\ref{genabc:decide} and \ref{cor:zyfinite}. The five steps of the
last proof include the special invariants $0,1728$, and a second
Frobenius witness to control the primary part at the first witness.
The size of the search is a separate matter. We do not evaluate
these full lists.

For instance, for $E_0$ the unconditional exclusion and the
conditional radical estimate concern opposite ends of the search.
A nonisogenous prime-level partner would have to satisfy, under
\eqref{intro:abc},
\[
         3\cdot10^{190}<D_F\le B_F
            \le K_7^{304}\,210^{342}.
\]
The middle inequality uses $j(F)=1728a/b$. This leaves a finite
range of coordinate pairs whose size prevents a direct search.
The next criterion specifies how small an upper estimate would
have to be for an immediate contradiction.

\subsection{A numerical input that would suffice at seventeen}
\begin{central}[A sufficient input for the exact cutoff]\label{B}
Suppose for some $1\le\kappa<19$ that every rational elliptic curve satisfying the three
factorizations and parameter conditions of Theorem~\ref{A}
for some prime $p>17$ and $T>10^{10}$ satisfies
\[
 |\Delta_F|\le K N_F^\kappa,\qquad
 K\le\frac{10^{10(19-\kappa)}}{3675^{\kappa-1}}.
\]
Then $\mathrm{Sharp}(E_0)$ holds. It suffices to take
$(\kappa,K)=(14,4483)$ or $(7,4\cdot10^{98})$.
\end{central}
There is a second sufficient criterion in Section~\ref{exabc:sec}.
For the primitive sums $A_1+A_2=C$ obtained from the remaining
$E_0$ shapes, the bound $C\le1427\operatorname{rad}(A_1A_2C)^{11/10}$
would suffice. Neither this upper estimate nor the quantitative
Szpiro bound of Theorem~\ref{B} is proved here. In particular
$\mathrm{Sharp}(E_0)$ without a restriction on the second curve
is unresolved.

\clearpage
\subsection{Comparison of the results}\label{intro:tables}
Each row specifies what may vary. References in the last column
lead to the proof or to the main intermediate step. A finite computation
means an exhaustive test for the stated input, with the mathematical
reduction proved separately.

\medskip
\refstepcounter{table}\label{tab:unconditional}
\noindent{\color{cleanblue}\bfseries Table \thetable. Unconditional results}\par
\smallskip
\begingroup
\setlength{\tabcolsep}{3.7pt}\footnotesize
\renewcommand{\arraystretch}{1.08}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}L{.182\linewidth}L{.257\linewidth}L{.320\linewidth}L{.158\linewidth}@{}}
\toprule
\textbf{Question} & \textbf{Objects and range} & \textbf{Conclusion} & \textbf{Proof}\\
\midrule
\textbf{\ref{main:b}. A given map} &
Fixed $X,Y/K$. All $n$ and every $m\mid n$. &
The restriction lifts exactly for $m\mid n/t$. The discriminant ratio
is a square divisible by $t^2$. &
\ref{lem:extkummer}, \ref{thm:extdisc}, \ref{thm:filtration}\\
\addlinespace[6pt]
\textbf{\ref{main:b}. Largest image} &
Common simple factors with arbitrary multiplicity, including $r=0$. &
$I(n)/n^r$ is determined by $\gcd(n,L_\times)$. Unequal levels reduce to their gcd. &
\ref{thm:prmax}, \ref{cor:prspec}\\
\addlinespace[6pt]
\textbf{\ref{front:B}. Full lifting} &
Products from the explicit infinite list over $\Q$, up to isogeny. &
Every map lifts for every $n$. An invertible map lifts to an isogeny
of degree prime to $n$. &
\ref{uni:theorem}, \ref{uni:family}, \ref{uni:explicit}\\
\addlinespace[6pt]
\textbf{\ref{front:C}. Dimension} &
All odd primes. Principally polarized pairs over $\Q$. &
Symplectic congruence can persist without isogeny, even up to twist
over extensions of degree $<p$. &
\ref{uni:normalizer}, \ref{uni:sqrt}\\
\addlinespace[6pt]
\textbf{\ref{intro:proj}. Two fibres} &
Fixed finite list over $K$. All powers, products and levels. &
Two specializations recover linear maps by intersection. In equal dimension
they recover projective markings and the exponents $a_p$. &
\ref{uam:two}, \ref{cor:boundedheight}\\
\addlinespace[6pt]
\textbf{\ref{intro:proj}, \ref{main:spectrum}. Projective levels} &
A fixed list, or bounded individual heights and dimensions over
number fields of bounded degree. &
One residue criterion outside a finite set. Finite exponents
are bounded by $v_p(R)$, with the indicated dependence. &
\ref{cor:fixedstopping}, \ref{cor:boundedheight}\\
\addlinespace[6pt]
\textbf{\ref{main:a}. CM pairs} &
Both elliptic curves have CM. Number field of degree $d$. &
$\varphi(n)\le6d$ for nonisogenous linear pairs. The fixed CM field
has an exact minimum-degree formula. &
\ref{thm:CMdegree}, \ref{thm:fixed}, \ref{prop:signs}\\
\addlinespace[6pt]
\textbf{\ref{intro:rad}. Radical} &
Rational elliptic curves. Every prime divisor of $n$ is at least $19$. &
Matching valuation gcds. For a nonspecial second invariant,
$R_F\le S_E B_F^{5/6+1/n}$. &
\ref{sharp:main}, \ref{genabc:theorem}, \ref{genabc:ratio}\\
\addlinespace[6pt]
\textbf{\ref{front:long}, \ref{front:D}. Projection} &
$\mathcal H(j(E))\le H$ and the stated height window for $F$. &
Long range with exceptional saving $\delta/7-\varepsilon$.
Short range with saving $2\delta/3-\varepsilon$. &
\ref{av:pairs}, \ref{bal:main}, \ref{bal:stronger}\\
\addlinespace[6pt]
\textbf{Two-isogenies} &
Both curves in $\mathcal C$. Every $p\ge5$. &
For almost all first curves, any projective partner in the family
is isogenous. No second height cap. &
\ref{lv:main}\\
\addlinespace[6pt]
\textbf{\ref{front:A}, \ref{A}. Explicit exclusions} &
The tabulated union, or one of the two prescribed curves, $p>17$. &
All twists on the union. For the fixed curves, lower bounds
$3\cdot10^{190}$ and $10^{152}$ on $D_F$ for failures. &
\ref{nine:main}, \ref{or:enumerate}, \ref{li:864}\\
\addlinespace[6pt]
\textbf{\ref{main:c}. Frobenius} &
Nonisogenous $g$-folds over a number field. Density $>1-1/(8g^2)$. &
Trace congruence gives $n\le2g\,\Xi(X\times Y)$.
The height of both factors enters. &
\ref{cor:extheight}, \ref{lem:density}, \ref{thm:trace}\\
\bottomrule
\end{tabular*}\par
\endgroup

\medskip
\noindent\textit{Scope.} The two fixed curves need no conjectural
upper bound for the exclusions in this table. Their remaining
partners, if any, have no known upper height bound from these tests.
The computations are documented in Part VII.

\clearpage
\refstepcounter{table}\label{tab:conditional}
\noindent{\color{cleanblue}\bfseries Table \thetable. Conditional results and the input used in each proof}\par
\smallskip
\noindent The rows are separate implications. In particular the rational
radical estimate and the restricted Jacobian inequality are independent
options in the proof of Theorem~\ref{intro:decision}. Neither is used to
deduce a Siegel count in this paper.

\medskip
\begingroup
\setlength{\tabcolsep}{3.7pt}\footnotesize
\renewcommand{\arraystretch}{1.09}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}L{.200\linewidth}L{.265\linewidth}L{.293\linewidth}L{.16\linewidth}@{}}
\toprule
\textbf{Conclusion} & \textbf{Sufficient input} & \textbf{Quantifiers and limitation} & \textbf{Proof}\\
\midrule
\textbf{Siegel count} &
Weak Bombieri--Lang over $\Q$ in all positive dimensions.
The first conjunct of \texttt{BLB} suffices. &
For $N>12h$, a common bound for each field of bounded degree.
Existence only. &
\ref{thm:geomU}, \ref{cor:bridgeQ}\\
\addlinespace[7pt]
\textbf{Computable count} &
Second conjunct of \texttt{BLB}, a field presentation and equations
for an affine cover. &
A terminating procedure when all positive-dimensional subvarieties
have the required general-type property. &
\ref{thm:algorithm}\\
\addlinespace[7pt]
\textbf{\ref{main:global}. Uniform integral lifting} &
One count with $h=8s$, $L>96s$ prime, degree at most
$d|\mathrm{GL}_{2s}(\F_L)|$. &
For $\dim X+\dim Y\le s$, $t(f)\le c$. For $n>c$ an
isomorphism gives an isogeny. &
\ref{thm:global}, \ref{thm:allmaps}\\
\addlinespace[7pt]
\textbf{\ref{main:global}. Arbitrary products} &
The same count with the dimension bound imposed on each cross pair. &
$t(f)\mid J$. Full lifting for $(n,J)=1$. Isogeny for a
linear congruence at $n\nmid J$. &
\ref{thm:allmaps}, \ref{ex:full}\\
\addlinespace[7pt]
\textbf{\ref{main:c}. Height-free trace bound} &
The central-projector count of \eqref{rot:Bstar}, supplied by
weak Bombieri--Lang. &
Same dimension $g$ and degree at most $d$. Bound
$2g B_*(2g,d)^{4g-1}$ in the density test. &
\ref{rot:sharp}, \ref{thm:trace}\\
\addlinespace[7pt]
\textbf{\ref{main:spectrum}. Uniform projective levels} &
Weak Bombieri--Lang, applied also with the field degrees required
to remove the scalar. &
Constants depend only on $g,d$. The list and its length may vary.
The value of $\tau$ is specific to the pair. &
\ref{thm:wide}, \ref{thm:spectrum}, \ref{thm:stopping}\\
\addlinespace[7pt]
\textbf{\ref{C}. Uniform prime cutoff} &
Finiteness of surface endomorphism rings over $\Q$, or the
genus-four count $U_4$. &
The refined count gives $\max(17,1+\lfloor U_4/(2R_4)\rfloor)$.
This formula cannot certify $17$. &
\ref{gr:order}, \ref{prop:wblmany}, \ref{rem:wblsharp}\\
\addlinespace[7pt]
\textbf{Fixed-curve cutoff} &
Weak Szpiro with unspecified constants as in
Section~\ref{sec:szpiro}. &
An eventual bound for each first curve. The exceptional primes
are not evaluated by this implication. &
\S\ref{sec:szpiro}\\
\addlinespace[7pt]
\textbf{\ref{intro:decision}. Finite lists via $abc$} &
Only \eqref{intro:abc}, with exponent $9/8$ and the specified $K_7$,
on the primitive sums used. &
$B_F\le K_7^{304} S_E^{342}$. Both exceptional lists can be computed
for each $E$. &
\ref{genabc:theorem}, \ref{genabc:decide}, \ref{cor:zyfinite}\\
\addlinespace[7pt]
\textbf{\ref{intro:decision}. Finite lists via Jacobians} &
$(\mathrm{IJ}_8)$ on the six specified maps for each exponent choice. &
A separate effective bound for $\log B_F$. The same finite
algorithm applies afterwards. &
\ref{thm:zyfixed}, \ref{cor:zyfinite}\\
\addlinespace[7pt]
\textbf{\ref{B}. Seventeen for $E_0$} &
Restricted Szpiro with the displayed constant, or the restricted
primitive bound with constant $1427$. &
Either would rule out all remaining partners. These upper
estimates remain unproved here. &
\S\ref{sec:szpiro}, \ref{exabc:quality}\\
\bottomrule
\end{tabular*}\par
\endgroup

\medskip
\noindent\textit{Reading the inputs.} Here \texttt{BLB} denotes
\texttt{BombieriLangBound}. Its two conjuncts and the separate
affine counting statement are distinguished in
Sections~\ref{sec:bridge} and \ref{sec:algorithm}. A finite decision
procedure answers the numerical question only after the resulting
list is computed or otherwise proved empty.

\clearpage
\subsection{Proof strategy and dependencies}
The first reduction replaces a matrix modulo $n$ by an extension of
abelian varieties of fixed dimension. The second replaces uniformity
for those extensions by a point count. Only the second reduction
requires an arithmetic hypothesis. For the elliptic estimates we use
an independent local argument.

\begin{center}
\begin{tikzpicture}[proofdetail]
\node[half,fill=blue!4] (x) at (-36,0)
 {A map $f:X[n]\to Y[n]$\\Graph extension $Z_f$};
\node[half,fill=yellow!12] (bl) at (36,0)
 {Weak Bombieri--Lang over $\Q$\\or a direct point bound};
\node[half,fill=closedgreen!50] (y) at (-36,-23)
 {Two indices in the trace lattice\\$t(f)^2\mid\Delta_K(Z_f)/D$};
\node[half,fill=yellow!12] (u) at (36,-23)
 {Markings and short endomorphisms\\$\Delta_K(Z_f)\le B_0$};
\node[half,fill=closedgreen!50] (z) at (-36,-46)
 {Fixed pair, every level\\Theorems~\ref{main:b} and \ref{intro:proj}};
\node[half,fill=yellow!12] (j) at (36,-46)
 {Uniform linear lifting\\Theorem~\ref{main:global}};
\node[half,fill=closedgreen!50] (w) at (-36,-69)
 {Individual factors of bounded height\\Unconditional projective criterion};
\node[half,fill=yellow!12] (p) at (36,-69)
 {Scalar characters on products\\Theorem~\ref{main:spectrum}};
\draw[flow] (x)--(y);\draw[flow](y)--(z);
\draw[flow] (bl)--(u);\draw[flow](u)--(j);\draw[flow](j)--(p);
\draw[flow] (y.south east)--(j.north west);
\draw[flow] (z)--(w);
\end{tikzpicture}
\end{center}
\noindent Green boxes indicate unconditional conclusions under the
stated restrictions. Yellow boxes use the point bound. The bounded
height case also uses the explicit isogeny estimates of
\cite{GRext}. The diagrams in Sections~\ref{linear:intro} and
\ref{front:title} give the detailed steps.

\smallskip
\noindent\textbf{Integral maps.}
The exact sequence \eqref{eq:extkummer} identifies the obstruction.
Pulling back or pushing out the extension measures the index of
the maps that extend. Placing both Hom lattices in a trace matrix
computes the change in determinant. A second filtration on the
endomorphism ring explains its square root. At one prime, the
Smith valuations of maps of maximal rank control how quickly the
largest image stabilizes. The two directions of the mixed pairing
are needed to obtain the modulus $L_\times$.

\smallskip
\noindent\textbf{Uniformity.}
Given a bound on marked points, a proper algebra generated by
short operators would produce more polarization classes than the
bound allows. A symmetric element outside the algebra gives graphs
at odd levels. Relative covolumes separate the graphs. Once the
short operators generate, a basis of words and Hadamard's inequality
bound the discriminant. This is where the number of factors and
the dimension of a single factor must be distinguished.

\smallskip
\noindent\textbf{Projective markings.}
Removing the scalar by a field extension is useful only when its
order is controlled. We compare determinants on constituents,
lift over the field cut out by the character and average back to
a weight space. At the primes of perfect integral trace pairing,
an idempotent calculation constructs the converse marking.
A first specialization preserves the geometric Hom lattices.
A second one preserves a single residual image large enough to
recover the errors left by lifting. This order of choices allows
the same two fibres to work at all levels.

\smallskip
\newpage
\noindent\textbf{Elliptic applications.}
At a prime new to one denominator the level divides a valuation.
Away from the denominators, inertia constrains square and cube
classes. The resulting local data have three uses. We count possible
first invariants by normalizing the two triples of coordinates. We
intersect residue conditions for two specified curves and certify
the last rejections at primes depending on the candidate. Finally
we bound the radical of a primitive sum. Only this last use requires
an additional height inequality to make the unrestricted search finite.

\subsection{Relation to the literature and scope of the proofs}
Faltings' isogeny and finiteness theorems \cite{Faltings} concern
a prescribed field and given varieties. They also enter our
specialization arguments. The comparison with uniform integral
Tate results and with the constructions of Goel and Zhang--Yang
is made in Sections~\ref{linear:intro}, \ref{sec:mark} and
\ref{sec:discussion}. In the CM problem, Li's moving family
\cite{Li} and the separate work at level $31$ \cite{extCM31}
impose conditions on one reference curve. Theorem~\ref{main:a}
instead permits both CM orders and the field degree to vary.
In the full-image setting our rank argument,
Theorem~\ref{li:jump}, identifies a specific obstruction to a
direct use of rank stability.

We use the word \emph{unconditional} for deductions from the
mathematical results cited as theorems and the finite calculations
identified in the text. Numerical inputs from recent formal
projects are displayed as hypotheses in the deductions that use
them. The statements of those projects, reports of checks on
them and our deductions are three distinct matters. We claim
no formal verification of this article.

\subsection{Three ways to use the results}
\noindent\textit{Given one equivariant map.}
Compute the order of its class, or bound it from the discriminant
of the graph quotient. If the resulting divisor $n/t$ is greater
than one and the map is invertible, the conclusion includes a
specific isogeny on that divisor. The transposition on the first
page illustrates why this divisor matters.

\smallskip\noindent\textit{Given two varieties with no chosen map.}
For equal dimensions $g$, a linear congruence at $n$ exists exactly
when $I(n)=n^{2g}$. Theorem~\ref{main:b} reduces the task to the
divisors of one integer once the extension exponent and the mixed
determinant are known. For projective congruence use
Theorem~\ref{intro:proj}. At large primes it asks only for a weight
and a residue class. At a small prime one must still test the
specified finite range of powers.

\smallskip\noindent\textit{Given only the first elliptic curve.}
A result for a prescribed pair can depend on the unknown second
curve. A density theorem can discard the prescribed first curve.
The key feature of Theorem~\ref{intro:decision} is that its initial
search bound uses only the first conductor and the stated arithmetic
input. The primitivity conditions and the tests on twists enter
after that bound is available.

\subsection{How to read the proofs}
Parts I and II prove the general linear and projective results.
Part III gives the unconditional families and the dimension
obstructions. Readers interested only in rational elliptic curves
can start with Part IV and continue to Part V for height bounds
or Part VI for counting. The elliptic point-count argument is in
Sections~\ref{sec:order}--\ref{sec:bridge} of Part I. Part VII
specifies the algorithms, their inputs and what remains open.

\clearpage
\begingroup\small\setlength{\baselineskip}{13pt}\tableofcontents\endgroup

\divisionhead{I}{Integral lifting and geometric uniformity}

\section{Torsion maps and questions of uniformity}\label{linear:intro}
The main arithmetic quantity in this part is the determinant of an
integral trace pairing. We use it first for a single graph quotient
and then to control a family of quotients at all torsion levels.
\subsection{Where each hypothesis enters}
For this part $K$ is first a number field of degree at most $d$.
We use the specialization in Section~\ref{sec:specialization} when
passing to finitely generated fields. The calculations for a single
pair do not require uniformity.

\smallskip
\noindent\emph{First route, individual maps.}
The homological trace records the change of two integral lattices
when passing from $X\times Y$ to an extension $Z$. The principal
identities for this route are \eqref{eq:extdiscid},
\eqref{eq:filtration} and \eqref{eq:prmax}. The last one controls
an optimum over maps. The two examples in Remark~\ref{rem:prboth}
show why the optimum divided by $n^r$ can be above or below one.

\smallskip
\noindent\emph{Second route, uniformity.}
A uniform discriminant bound in a single dimension gives
Corollary~\ref{cor:extuniform}. For the rational elliptic problem,
Sections~\ref{sec:order} and \ref{sec:mark} give two shorter
routes. In general, Section~\ref{sec:global} deduces the
discriminant bound from a point count in genus $8s$.
This step is conditional only on that count. The geometric and
arithmetic justifications of the count are isolated in
Sections~\ref{sec:geom}--\ref{sec:algorithm}.

\smallskip
\noindent\emph{Third route, projective equivalence.}
An integral lift of a scalar twist requires control over the field
on which the scalar disappears. That is why uniformity for linear
maps at the original degree alone is insufficient for the proof
of Theorem~\ref{main:spectrum}. We first derive trace and
endomorphism estimates, then return to the extended degrees in
Part II.

\subsection{Prior work and the range of the statements}
The paper \cite{extCM31} treats level $31$ over $\Q$ with just one CM
curve. Li \cite[Theorem~1.1]{Li} reports a classification for moving
sextic twists $y^2=x^3+b$ at $p^a$, for primes $p\ge19$ in two
classes modulo nine and prescribed cube classes of $b$. Each permits
an arbitrary second curve. Theorem~\ref{main:a} varies the
ground field, order and composite level with two CM curves. The
new issue in that setting is a minimum degree for the pair.
Leyland \cite{cmLeyland} considers CM representations over $\Q$.
For congruences of quadratic twists see Frengley \cite{Frengley}.
The mixed case in Section~\ref{sec:mixed} has an unconditional
height bound depending only on the non-CM member and the field degree.

Faltings \cite{Faltings} supplies the fixed-field isogeny and
finiteness theorems. The Kummer description of the lifting obstruction
is classical \cite{PRext}. The discriminants of maximal orders,
integral Tate bounds and uniformity via endomorphism rings occur in
\cite{GRext,filRemond,OSZext}. We keep the actual extension, compute
its relative discriminant, and study the largest image as a function
of every integer level. A second approach starts from the gluing
exponent of Howe and Lauter \cite{HL} and allows arbitrary powers.

For the conditional comparison, \c{T}urca\c{s} \cite{geomTurcas}
treats uniformity of residual images using a moduli count.
Goel \cite{geomGoel} states a deduction of Coleman's conjecture
from weak Bombieri--Lang in every dimension. Combining that result
with known uniform Tate results already gives a qualitative route
to uniformity. The direct proof below counts a specified family of
marked quotients and bypasses that implication. Zhang and Yang
\cite{ZY} give an explicit conditional prime bound over $\Q$ under
an integer Jacobian inequality. Their introduction also mentions
a manuscript on uniform Frey--Mazur bounds and adelic images.
We have not verified that manuscript and make no priority claim
over it. Hamada \cite{Ham} studies the related image question under
an $abc$ hypothesis. We use none of these recent preprints as a
premise of our unconditional degree or discriminant formulas.

\subsection{The projective comparison}
Write \textup{(BLB)} for the conjunction \texttt{BombieriLangBound}
in \cite{brAAC}. Where (BLB) is invoked only for qualitative
uniformity, weak Bombieri--Lang over $\Q$ suffices by
Corollary~\ref{cor:bridgeQ}. Theorems~\ref{thm:spectrum}
and \ref{thm:stopping} separately address large primes and all
prime powers. The proofs for one fixed pair in
Corollary~\ref{cor:fixedstopping} and Theorem~\ref{uam:two} use
neither hypothesis. Corollaries~\ref{cor:twtuple} and
\ref{cor:joint} refine the extension degrees, and
Theorem~\ref{thm:potential} treats decompositions that exist only
up to isogeny over a bounded extension.

Fité \cite{projFite}, Fité and Perucca \cite{projFP}, and Patankar
and Rajan \cite{projPR} study local conditions at places of good
reduction and the passage to global twists or potential equivalence.
Here the input is a single conjugating matrix for a global finite
Galois representation, and the variable primes divide the torsion
level. We allow independent scalar characters on different primary
parts. Section~\ref{sec:twcond} treats a different issue, the
conductor of a rational elliptic curve in a mixed CM congruence.

\subsection{Proof strategy and dependencies for the lifting results}

For the linear lifting problem we first compute the effect of an
extension on the integral trace lattice. To make the discriminant
uniform, we put many principal polarizations on a single variety.
A hypothetical proper algebra containing the short operators
determines a symmetric element outside it. Its graphs at odd levels
give distinct covolumes, while an identification would yield a short
operator in the algebra. The count therefore forces short generation.

The projective problem requires a uniform bound on the order of
each primary scalar even when the total dimension is large. We
compare the determinant characters of bounded-dimensional constituents.
Averaging recovers an invertible map with coefficients. In the other
direction a perfect trace pairing allows us to solve an equivalence
problem for integral idempotents.

\begin{center}
\begin{tikzpicture}[proofdetail]
\node[band,fill=yellow!12] (a) at (0,0)
 {Arithmetic option 1. Weak Bombieri--Lang over $\Q$ or the first conjunct of (BLB)\\
 Arithmetic option 2. The second conjunct of (BLB) and affine chart data};
\node[band] (b) at (0,-22) {A fixed Siegel variety, with a point bound over each field\\
 Corollary~\ref{cor:bridgeQ} or Theorem~\ref{thm:algorithm}};
\node[half] (c) at (-36,-45) {One genus, all odd levels\\
 Propositions~\ref{prop:indgenus} and \ref{prop:volumelocal}};
\node[half] (d) at (36,-45) {Integral discriminant bound\\
 Theorem~\ref{thm:global}};
\node[half] (e) at (-36,-68) {Kummer class and exact loss\\
 Theorem~\ref{thm:extdisc}};
\node[half,fill=yellow!12] (f) at (36,-68) {Uniform integral lifting\\
 Theorem~\ref{thm:allmaps}};
\node[half] (g) at (-36,-91) {Constituent determinants\\
 Lemma~\ref{lem:widetype}};
\node[half,fill=yellow!12] (h) at (36,-91) {Scalar exponent on products\\
 Theorem~\ref{thm:wide}};
\node[band,fill=yellow!12] (j) at (0,-114) {Integral weight spaces, residues and prime powers\\
 Theorems~\ref{thm:spectrum} and \ref{thm:stopping}};
\draw[flow] (a)--(b);
\draw[flow] (b.south -| d.north)--(d);
\foreach \x/\y in {c/d,e/f,g/h,d/f,f/h} \draw[flow] (\x)--(\y);
\draw[flow] (h)--(h.south |- j.north);
\end{tikzpicture}
\end{center}
Yellow boxes mark the assumed arithmetic input or conclusions
depending on it. The unshaded point count is an intermediate
hypothesis for the applications. The CM degree theorem and
the mixed conductor identity are independent of (BLB).
The finite conductor comparison uses the external catalogue specified
in Corollary~\ref{cor:twcond}.

\section{An unconditional degree bound for CM congruences}\label{sec:CMdegree}

Let $K$ be a number field of degree $d$ and $G_K$ its absolute Galois
group. In this section both elliptic curves are assumed to have complex
multiplication over $\overline K$. Their orders, CM fields and fields of
definition of endomorphisms may differ. The argument treats composite
levels simultaneously. This matters because a bound for each prime power
separately can give a much weaker dependence on $d$.

\begin{theorem}\label{thm:CMdegree}
Let $E_1,E_2/K$ be CM elliptic curves and $n\geq 2$. If
$E_1[n]\simeq E_2[n]$ as $G_K$-modules and the curves are not
$K$-isogenous, then
\[
             \varphi(n)\leq 6d,\qquad n\leq 72 d^2 .
\]
Here $\varphi$ denotes Euler's totient. If the geometric CM fields coincide,
the same bounds hold assuming only congruence modulo $n$ of the traces
of all elements of $G_K$ and failure of $K$-isogeny.
\end{theorem}

For comparison, Leyland \cite{cmLeyland} studies the classification over
$\Q$, and Orr and Skorobogatov \cite{cmOS} establish geometric finiteness
for CM abelian varieties over number fields of bounded degree. Our proof
uses the two CM characters together and gives a numerical obstruction
without estimating class numbers.

\subsection{The size of a quotient of local units}
For an imaginary quadratic field $F$ let $D_F$ be its fundamental
discriminant, $\OO_F=\Z+\Z\omega$ with
$\omega-\bar\omega=\sqrt{D_F}$, and put
$U_F=(\OO_F\otimes\widehat{\Z})^\times$. For $0\ne z\in\OO_F$,
let $c(z)$ be the greatest positive integer $c$ such that $z\in c\OO_F$.
For an ideal $J$ of $\OO_F$ we understand congruences on $U_F$ componentwise
modulo $J(\OO_F\otimes\widehat{\Z})$.

\begin{lemma}\label{lem:CMcontent}
For $0\ne z\in\OO_F$ put $J=(n\OO_F:z)$,
$g=c(z\sqrt{D_F})$, and $s=n/\gcd(n,g)$. The image of
$u\mapsto u/\bar u$ on $U_F$ modulo $J$ has cardinality
\[
 C_F(s)=s\prod_{q\mid s}\left(1-\frac{(D_F/q)}{q}\right)
 \ \geq\ \varphi(s).
\]
Here the symbol at $2$ is Kronecker's and $C_F(1)=1$.
If no prime factor of $g$ splits in $F$, then
\[
               \varphi(n)\leq \varphi(g)C_F(s).
\]
\end{lemma}
\begin{proof}
Write $u=a+b\omega$ with $a,b\in\widehat{\Z}$. The condition for
membership in the kernel is
$zb\sqrt{D_F}\in n(\OO_F\otimes\widehat{\Z})$, equivalently
$s\mid b$. Thus the kernel is the preimage of the scalar units modulo
$s$. Reduction of $U_F$ onto $(\OO_F/s\OO_F)^\times$ is surjective
by lifting at each prime. At $q^e\Vert s$ the ratio of the number of
units to the number of scalar units is $q^{e-1}(q-1)$,
$q^{e-1}(q+1)$ or $q^e$ in the split, inert or ramified case, respectively.
Indeed the residual quadratic algebra is a product of two fields, a
quadratic field or the dual numbers, and each unit lifts in $q^{2(e-1)}$
ways. Multiplication proves the formula. To see the final bound, consider a
prime $q^b\Vert g$ and put $e=v_q(n)$. If $e\leq b$ then
$\varphi(q^e)\leq\varphi(q^b)$. If $e>b$, then
$C_F(q^{e-b})\geq q^{e-b}$ since $q$ does not split, and therefore
$\varphi(q^e)\leq\varphi(q^b)C_F(q^{e-b})$. At the other primes
the inequality $C_F(q^e)\geq\varphi(q^e)$ suffices.
\end{proof}

\subsection{Simultaneous reciprocity}
Identify $F_i=\End_{\overline K}^0(E_i)$ with a subfield of
$\overline K$ via the tangent space. Write $M=F_1F_2$ and $L=KM$,
so $[L:M]\leq d$. The differential embedding is Galois equivariant,
hence both endomorphism algebras are defined over $L$. On
$V_q(E_i)=T_q(E_i)\otimes\Q_q$, a free rank-one module over
$F_i\otimes\Q_q$, the action of $G_L$ is by multiplication. Denote
its adelic character by $\gamma_i$. Every multiplier preserving a
$\Z_q$-lattice is integral over $\Z_q$ by its characteristic
polynomial. Applying this also to the inverse shows
$\gamma_i(G_L)\subset U_{F_i}$. This observation uses the maximal
order only for recording multipliers. The given Tate lattices need
not be stable under that order.

\begin{lemma}\label{lem:CMsim}
Embed $U_{F_1}$ into the ideles of $M$ by extension of scalars at
finite places and by taking the component one at infinity. There is a subgroup $H\subset U_{F_1}$
of index at most $[L:M]$ such that, for each $u\in H$, some
$\sigma\in G_L$ satisfies
\[
  \gamma_i(\sigma)=\xi_i N_{M/F_i}(u)^{-1},\qquad
  \xi_i\in\mu(F_i)\quad(i=1,2).
\]
In particular each $\xi_i$ is a single global root of unity at all
finite places.
\end{lemma}
\begin{proof}
Write $I_T$ for the idele group of a number field $T$. Take $H$ to be
the preimage of $M^\times N_{L/M}I_L$ in $U_{F_1}$.
By global class field theory \cite[Ch.~VI]{cmNeukirch}, the index
of this norm subgroup in $I_M$ equals $[L\cap M^{\mathrm{ab}}:M]$.
Indeed the norm image in the idele class group is open by the local norm
theorem and surjectivity on units at unramified places. Its image under
reciprocity is the image of $G_L$ in $G_M^{\mathrm{ab}}$ by functoriality,
and the connected component of the identity belongs to the open norm
subgroup. This also proves the asserted index bound for nonnormal $L/M$.

Choose $x\in I_L$ and $a\in M^\times$ with $N_{L/M}(x)=au$.
Apply the main theorem of complex multiplication in its idelic form
\cite[Theorem~5.1]{cmLombardo}. With the tangent space convention the
reflex norm for each elliptic curve is the identity on its CM field.
At every $q$ the action of the Artin symbol of $x$ on $V_q(E_i)$ is
multiplication by
\[
             \alpha_i(x) N_{L/F_i}(x)_q^{-1},
             \qquad \alpha_i(x)\in F_i^\times .
\]
Here $\alpha_i(x)$ is independent of $q$. This formula on rational
Tate modules is unaffected by an isogeny to a model with maximal order.
Such a model over $L$ can also be obtained by taking the quotient
corresponding to enlargement of the period lattice $\Lambda$ to
$\OO_{F_i}\Lambda$. Its kernel is Galois stable since, for a conductor
$f$, it is the sum of images of $E_i[f]$ under elements of
$f\OO_{F_i}\subset\End_L(E_i)$. Taking a common lift $\sigma$ of the
Artin symbol gives the desired formula with
$\xi_i=\alpha_i(x)/N_{M/F_i}(a)$. It is a unit at every finite place
by the lattice observation and the fact that $u$ is a unit. The units
of an imaginary quadratic field are roots of unity.
\end{proof}

\subsection{Distinct CM fields}
Suppose $F_1\ne F_2$ and let $H$ be as above.
Put $w_i=|\mu(F_i)|$. For $u\in H$ the two multipliers from
Lemma~\ref{lem:CMsim} are
\[
               \xi_1 u^{-2},\qquad \xi_2(u\bar u)^{-1}.
\]
Consider all triples $(u,\xi_1,\xi_2)$ realized in this way. They
form a group projecting onto $H$. The subgroup on which
$\xi_1=\xi_2$ has index at most $\operatorname{lcm}(w_1,w_2)$, by
taking the ratio in $M^\times$. On this subgroup the common root is
$1$ or $-1$. The second action is scalar. Conjugacy on $n$-torsion
therefore gives
\[
               u^{-2}-(u\bar u)^{-1}
                 \in n(\OO_{F_1}\otimes\widehat{\Z}).
\]
In fact, at each $q\mid n$ multiplication by the difference divided
by $n$ preserves the first Tate lattice, so it is integral even for
nonmaximal orders. It follows that $u/\bar u\equiv 1\pmod n$.
Lemma~\ref{lem:CMcontent} with $z=1$ yields
\[
 \varphi(n)\leq \operatorname{lcm}(w_1,w_2)[L:M]\leq 12[L:M].
\]
Indeed the content of $\sqrt{D_{F_1}}$ is one or two, and in the
second case $2$ ramifies, so the totient of the content is one.
If $[L:K]\leq 2$, then $[L:M]=d[L:K]/4\leq d/2$ as required.

It remains to consider $[L:K]=4$. Choose $\sigma\in G_K$ fixing
$F_1$ and inducing conjugation on $F_2$. For each $\tau\in G_L$
the two actions commute on every $T_q(E_1)$ since both are
$F_1$-linear. They commute on $E_2[n]$ by the given isomorphism.
On $V_q(E_2)$ the conjugate $\sigma\tau\sigma^{-1}$ acts by
$\overline{\gamma_2(\tau)}$, using the semilinearity of $\sigma$.
The lattice argument just used gives
$\gamma_2(\tau)/\overline{\gamma_2(\tau)}\equiv 1\pmod n$.
Apply the proof of Lemma~\ref{lem:CMsim} to the single curve $E_2$
over $L$, using $L/F_2$ in the norm step. On a subgroup of $U_{F_2}$
of index at most $[L:F_2]$ one has $u/\bar u\equiv\xi_2^2\pmod n$.
As $|\mu(F_2)^2|=w_2/2$, Lemma~\ref{lem:CMcontent} gives
\[
                \varphi(n)\leq(w_2/2)[L:F_2]=w_2d\leq 6d.
\]
Interchanging the curves also gives the bound $\min(w_1,w_2)d$.

\subsection{A common CM field}
Suppose $F_1=F_2=F$. The curves are geometrically isogenous, as their
complex period lattices are homothetic to commensurable lattices in
$F$. The one-dimensional $F$-space
$W=\Hom_{\overline K}(E_1,E_2)\otimes\Q$ carries a character
$\epsilon:G_L\to\mu(F)$, since the action is $F$-linear and a
geometric isogeny is defined over a finite extension. Conjugation by
such an isogeny preserves the tangent space identifications. Hence
$\gamma_2=\epsilon\gamma_1$. If $\epsilon$ is trivial then $W$ has
a nonzero $G_K$-fixed vector. Indeed, if $L/K$ is quadratic, an
involution acting semilinearly fixes either $v+\sigma v$ or, when
this sum vanishes, $\sqrt{D_F}v$ for $v\ne0$. Clearing denominators
then yields a $K$-isogeny.

Assume that the curves are not $K$-isogenous. Choose a generator
$\zeta\ne1$ of the image of $\epsilon$ and set
$J=(n\OO_F:1-\zeta)$. For $\sigma$ with $\epsilon(\sigma)=\zeta$,
equality of traces modulo $n$, with $v=\gamma_1(\sigma)$, gives
\[
    (1-\zeta)(v-\zeta^{-1}\bar v)\equiv0\pmod{n},
    \qquad v/\bar v\equiv\zeta^{-1}\pmod J .
\]
The set of these $\sigma$ generates $G_L$, since it is a coset of
$\ker\epsilon$ mapping to a generator of the quotient. Multiplicativity
thus gives $\gamma_1/\bar\gamma_1\equiv\epsilon^{-1}\pmod J$
on $G_L$. For $u\in H$, Lemma~\ref{lem:CMsim} now implies
\[
             u/\bar u\equiv \xi_1^2\epsilon(\sigma)\pmod J .
\]
The right side ranges over a group of order at most
$r=\operatorname{lcm}(w/2,\operatorname{ord}(\zeta))$, where
$w=|\mu(F)|$. By Lemma~\ref{lem:CMcontent},
\[
 C_F(n/\gcd(n,g))\leq r[L:F],\qquad
                 g=c((1-\zeta)\sqrt{D_F}).
\]
Thus $\varphi(n)\leq \varphi(g)r[L:F]$ whenever no prime dividing
$g$ splits. The table shows the relevant constants.
\[
\begin{array}{c|c|c|c|c}
 w & \operatorname{ord}(\zeta) &g&r&r\varphi(g)\\ \hline
 2&2&2\text{ or }4&2&2\text{ or }4\\
 4&2&4&2&4\\
 4&4&2&4&4\\
 6&2&2&6&6\\
 6&3&3&3&6\\
 6&6&1&6&6
\end{array}
\]
For $w=2$ use $c(\sqrt{D_F})=1$ or $2$ according to parity.
For $w=4$ use $\sqrt{D_F}=2i$. For $w=6$ use
$\sqrt{D_F}=\sqrt{-3}$ and the fact that $1-\zeta$ is associated
to $\sqrt{-3}$ for order three and is a unit for order six.
In the first row, if $D_F$ is odd and $2$ splits, the nonsplitting
condition needs a minor modification. For $g=2$ the general estimate
$\varphi(n)\leq2\varphi(s)$ gives $\varphi(n)\leq 4[L:F]$ instead.
In the remaining rows the primes dividing $g$ ramify or are inert.
Finally $\varphi(n)^2/n\geq 1/2$ by multiplication of the factors
$q^{e-2}(q-1)^2$ at $q^e\Vert n$. This proves
Theorem~\ref{thm:CMdegree}.

\subsection{The minimum degree for a prescribed CM field}
\label{sec:minimum}
There is a sharper question in which the imaginary quadratic field
$F$ is specified. Let $h_F^{\rm cl}$ be its class number,
$w=|\mu(F)|$ and $H_F$ its Hilbert class field. In this subsection
$h_F^{\rm cl}$ always denotes a class number, distinct from the
height $h_F(A)$. Define $d_F(n)$ to be the smallest $[K:\Q]$
for which a pair of elliptic curves with geometric CM field $F$
is nonisogenous over $K$ and has isomorphic $n$-torsion over $K$.
The value is infinity if no such pair exists. We allow any two orders.

\begin{theorem}[Exact degree]\label{thm:fixed}
For $n>1$ coprime to $w$ one has
\begin{equation}\label{eq:min}
 d_F(n)=
 \begin{cases}
 \displaystyle\frac{h_F^{\rm cl}}{w}
    \prod_{p^k\Vert n}p^{k-1}\bigl(p-(D_F/p)\bigr),
                      &\gcd(n,D_F)=1,\\[4pt]
 \infty,              &\gcd(n,D_F)>1.
 \end{cases}
\end{equation}
The same answer holds with congruence of all traces in place of
isomorphism. In the finite case the minimum is attained by two
geometrically isomorphic curves with maximal order.
\end{theorem}
\begin{proof}
Write $L=KF$. The ring class field theorem of complex multiplication
\cite[Theorem~11.1 and \S9]{Cox} shows that $F(j(E_1))$ contains $H_F$, since
the subgroup defining the ring class field is contained in the
one defining the Hilbert class field. Hence $H_F\subset L$.
In the proof of Lemma~\ref{lem:CMsim} with $M=F$, the image of
$U_F$ in $I_F/F^\times N_{L/F}I_L$ has order at most
$[L:F]/h_F^{\rm cl}$. Indeed this finite quotient surjects onto the
Hilbert class group of order $h_F^{\rm cl}$, where all finite units
map to the identity by unramifiedness. Thus the subgroup $H$ in
that lemma can be taken of index at most $[L:F]/h_F^{\rm cl}$.

For any nontrivial $\zeta\in\mu(F)$ the norm of $1-\zeta$ is
supported on primes dividing $w$, by the cyclotomic norm formula
(or by checking the roots of orders $2,3,4,6$). Hence $J=n\OO_F$ in the common-field argument.
It gives $\gamma_1/\bar\gamma_1=\epsilon^{-1}$ modulo $n$ on $G_L$.
If $p\mid(n,D_F)$, reduction at the ramified prime over $p$ makes
conjugation trivial on the residue field. It would follow that
$\epsilon=1$, since reduction on $\mu(F)$ is injective for $p\nmid w$.
This contradicts nonisogeny. Otherwise $c(\sqrt{D_F})$ is prime to $n$,
and the improved index in the same argument gives
\[
 C_F(n)\le w[L:F]/h_F^{\rm cl}\le w[K:\Q]/h_F^{\rm cl}.
\]
Only congruence of traces has been used.

For the reverse inequality let $j_0=j(\mathbb C/\OO_F)$ and
$k_0=\Q(j_0)\subset\mathbb R$. The lattice is stable under complex
conjugation, and the same class field theorem gives $k_0F=H_F$ and
$[k_0:\Q]=h_F^{\rm cl}$. Choose $E/k_0$ with this invariant.
Let $R=\OO_F/n\OO_F$ and $T$ be the image of $u\mapsto u/\bar u$
on $R^\times$. Thus $|T|=C_F(n)$. The group $\mu(F)$ injects
into $T$. Indeed its squares are in $T$, and there is an element
of $\mu(F)$ outside the squares obtained as $u/\bar u$. For
$w=2,6$ use $u=\sqrt{D_F}$, giving $-1$, and for $w=4$ use
$u=1+i$, giving $i$. These are units modulo $n$ under the stated
hypotheses.

Let $\gamma:G_{H_F}\to R^\times$ be the character on $E[n]$
and set $\delta=\bar\gamma/\gamma$. The improved index just proved
is one for $L=H_F$. Thus for every $u\in R^\times$ some
$\sigma\in G_{H_F}$ satisfies
$\delta(\sigma)=\xi^{-2}u/\bar u$ with $\xi\in\mu(F)$.
Consequently $\delta$ surjects onto $T/\mu(F)$ after projection,
and its restriction to $H'=\delta^{-1}(\mu(F))$ is nontrivial
by the nonsquare choices above.

Choose complex conjugation $c\in G_{k_0}$. The semilinear action
gives $\delta(c\sigma c^{-1})=\overline{\delta(\sigma)}$.
Thus $c$ normalizes $H'$, and the fixed field $K$ of
$H'\rtimes\langle c\rangle$ has degree
$h_F^{\rm cl}[G_{H_F}:H']=h_F^{\rm cl}C_F(n)/w$ over $\Q$.
Here $G_{KF}=H'$. Lift $\delta|_{H'}$ uniquely to $\mu(F)$ and
extend to a cocycle $\epsilon$ on $G_K$ by $\epsilon(c)=1$.
The displayed conjugation identity verifies the cocycle law.

Write $E:y^2=x^3+ax+b$ over $k_0$. Hilbert's theorem~90 gives
$t\in\overline\Q^\times$ with $\sigma(t)/t=\epsilon(\sigma)^{-1}$.
Then $A:y^2=x^3+t^4ax+t^6b$ is defined over $K$. Indeed $t^w\in K$,
and $a=0$ if $w=6$, $b=0$ if $w=4$. Under the isomorphism
$\beta:E\to A$, $(x,y)\mapsto(t^2x,t^3y)$, the tangent multiplier
of $\beta^{-1}{}^\sigma\!\beta$ is $\epsilon(\sigma)$.
The action on $A[n]$ transported to $E[n]$ is therefore
$\epsilon\rho_{E,n}$. It equals $\bar\gamma$ on $H'$ and agrees
with $\rho_{E,n}$ on $c$. Hence $\beta\circ\rho_{E,n}(c)$
intertwines the two actions. On the other hand $H'$ acts on the
geometric homomorphism space through the nontrivial character
$\epsilon|_{H'}$, ruling out even a $KF$-isogeny. This proves
both assertions about the minimum.
\end{proof}

\begin{cor}\label{prop:CMsharp}
For $F=\Q(\sqrt{-3})$ and $n>1$ supported on primes $1$ modulo $3$,
the minimum is $\varphi(n)/6$. Thus the constant six in
Theorem~\ref{thm:CMdegree} is best possible, even on $n=7^a$.
\end{cor}
\begin{proof}
Here $h_F^{\rm cl}=1$, $w=6$ and all prime divisors split.
Apply \eqref{eq:min}.
\end{proof}

\begin{remark}[An explicit equality case]
At $n=7$ take $F=\Q(\sqrt{-3})$ and $E:y^2=x^3+1$. The construction gives $K=\Q$ and one may take
$A:y^2=x^3+756$. Here are details identifying the twist.
Let $\omega$ be a primitive cube root of unity acting on $E$ by
$(x,y)\mapsto(\omega x,y)$, and let $P$ span the line of $E[7]$
on which $\omega$ acts as $4$. Then $Q=cP$ spans the other line,
where $\omega$ acts as $2$. Put $h(P)=x(P)/y(P)$ and likewise
for $Q$. Neither coordinate vanishes since such points on $E$ have
order two or three. For $\xi\in\mu(F)$ the identity
$h([\xi]P)=\xi h(P)$ follows from the actions of $-1$ and $\omega$.
The map from $\mu(F)$ to $\F_7^\times$ defined by $\omega\mapsto4$
is bijective. Thus if $\sigma\in G_F$ acts by $\alpha,\beta$ on
$P,Q$ respectively, the multiplier on $h(P)h(Q)$ is the unique root
mapping to $\alpha/\beta$, since the two reductions of $\mu(F)$
are inverse to each other. This is exactly $\epsilon(\sigma)^{-1}$
in the proof of Theorem~\ref{thm:fixed}, and $c$ fixes the product.
Since $2P=[\omega^2]P$, the doubling formula gives
\[
 \frac{x(P)^3-8}{4(x(P)^3+1)}=\omega^2,\qquad
 x(P)^3=\frac{4(1-\omega)}{5+4\omega},\qquad
 h(P)^6=\frac{16(1-\omega)^2(5+4\omega)}{9^3}.
\]
Taking $t=(9/2)h(P)h(Q)$ now gives
$t^6=(9/2)^6 N_{F/\Q}(h(P)^6)=756$. As a separate check of
nonisogeny, direct point counting at $13$ gives $12$ and $19$
points respectively, hence unequal traces $2$ and $-5$. The
isomorphism on seven-torsion follows from the cocycle calculation.
\end{remark}

\subsection{Lifting the given marking}
\begin{prop}\label{prop:CMlift}
Suppose $n\geq2$, the CM fields are the same and every prime dividing $n$
exceeds $6d+1$. Then the natural map
\[
  \Hom_K(E_1,E_2)/n\longrightarrow
  \Hom_{G_K}(E_1[n],E_2[n])
\]
is an isomorphism. In particular, for any two CM elliptic curves
over $K$, if each prime dividing $n$ exceeds $6d+1$, every
$G_K$-isomorphism on $n$-torsion is the restriction of a $K$-isogeny
of degree coprime to $n$.
\end{prop}
\begin{proof}
Fix $p^a\Vert n$ and write $m=w[L:F]\leq6d$.
For each $u\in(\OO_F\otimes\Z_p)^\times$ extend the idele supported
over $p$ to $L$. Inverting its Artin symbol and raising it to the
$w$th power realizes on both Tate modules multiplication by $u^m$,
by CM reciprocity on units. We can choose $u$ so that $u^m$ generates
$\OO_F\otimes\Z_p$ over $\Z_p$. Indeed the unit group modulo scalars
in $ (\OO_F/p\OO_F)^\times$ has order $p-1,p+1$ or $p$ and is
cyclic in each case. In the ramified case the quotient is the
additive group of $\F_p$. Since $m<p-1$ a generator lifts to a unit
with nonscalar $m$th power modulo $p$. Its coefficient of $\omega$
is therefore a unit.

Both lattices are consequently stable under the maximal local order,
and every equivariant map on $p^a$-torsion is linear over this order.
Such maps are the reductions of geometric homomorphisms. To see this,
embed $\overline K$ in $\mathbb C$ and rescale the two period lattices
to lattices $\Lambda_i$ in $F$. The geometric homomorphisms are the
multipliers $b\in F$ with $b\Lambda_1\subset\Lambda_2$.
The same condition after tensoring with $\Z_p$ describes the local
multiplier lattice, by writing inclusion in integral bases. Each
$\Lambda_i\otimes\Z_p$ is free of rank one over the maximal local
order, a discrete valuation ring or a product of two such rings.
Reduction thus gives every linear map between their quotients, with
kernel $p^a$ times the multiplier lattice. This identification uses
the usual analytic identification of torsion with the period lattice
modulo $p^a$ and is equivariant by functoriality of restriction.

On the geometric homomorphism lattice the Galois action has order
dividing $2w$ by the character description above. Averaging over
this finite image commutes with reduction since $p>6d+1$.
Taking invariants and applying the Chinese remainder theorem proves
the first assertion. For the second, any prime divisor of $n$ already
forces a $K$-isogeny by Theorem~\ref{thm:CMdegree}, hence equal CM
fields. The lifted map has trivial kernel on $E_1[n]$, which makes
its degree coprime to $n$.
\end{proof}

\begin{cor}\label{cor:CMrational}
Let $E/\Q$ have CM by an order in $F$, let $A/\Q$ be any elliptic
curve and let $p\geq 11$ be prime. Suppose one of the following holds.
\begin{enumerate}
\item $p$ splits or ramifies in $F$.
\item $p=13$, or $p=11$ and $j(A)\in\Z$.
\item $p$ is inert in $F$ and the image on $E[p]$ is a proper
subgroup of a nonsplit Cartan normalizer.
\end{enumerate}
Then every $G_{\Q}$-isomorphism $E[p^a]\to A[p^a]$, $a\geq1$,
lifts to a rational isogeny of degree prime to $p$.
\end{cor}
\begin{proof}
Reduce the isomorphism to level $p$. The rational CM list and its
residual images are given in \cite[Table~1 and Propositions~1.14,
1.16]{cmZ}. In the split case the image preserves an unordered
pair of lines. By \cite{cmBPR} and \cite[Theorem~1.2]{cmBDMTV},
$A$ has CM. At $p=13$ the nonsplit case is also settled by
\cite[Corollary~1.3]{cmBDMTV}. If $p\geq 13$ is ramified then
$p\in\{19,43,67,163\}$ and the image preserves a line. The rational
isogeny classification \cite{cmMazur,cmCL} implies that a rational
cyclic isogeny of any of these degrees occurs only on a CM curve.

When $11$ ramifies, the projective image on $E[11]$ has order $22$
by \cite[Proposition~1.14(iii)]{cmZ}. For a non-CM curve,
\cite[\S1.5 and Theorem~1.6]{cmZ} gives projective image
of order $1320$, $24$ or $110$. Indeed the proper triangular cases
have all eleven translations and diagonal ratios generated by $4/6$
or $5/7$ modulo $11$, both of order ten. Thus $A$ has CM also here.

In the inert case the image lies in the normalizer of a nonsplit
Cartan. At $11$ with integral $j(A)$ the claim follows from
\cite[Lemma~2.8(3)]{cmFurio}. For a non-CM elliptic curve over $\Q$
with image contained in such a normalizer and $p>5$, the entire
normalizer occurs, by \cite[Theorem~1.11]{cmFurio}. This settles the
proper subgroup case. In every case
Proposition~\ref{prop:CMlift} applies to the prescribed marking.
\end{proof}

\begin{remark}
For $p\geq17$ the inert case with full normalizer lies outside this particular argument. See also Section~\ref{sec:discussion}.
If every rational point with integral $j$ on $X_{\rm ns}^{+}(p)$
is CM, the conclusion in that case also follows for $j(A)\in\Z$.
For $7<p<101$ this input is stated in \cite{cmBBM}, but
\cite[Claim~2.6 and Remark~2.7]{cmFurio} records a gap in the proof.
We do not use that input unconditionally.
\end{remark}

\section{Trace discriminants and finite-level lifting}\label{sec:ext}

Throughout this section $K$ is a number field. All products, morphisms and
extension classes are over $K$. We first give a calculation for a single
extension. The only uniformity hypothesis enters in
Corollary~\ref{cor:extuniform}. In particular, the calculation allows
common simple factors, arbitrary endomorphism algebras and composite
torsion levels.

\subsection{The obstruction and the largest level that lifts}

For abelian varieties $X,Y$ write $H_K(X,Y)=\Ext^1_K(X,Y)$ for the
group of Yoneda extensions of $X$ by $Y$ in commutative group schemes.
The middle term of such an extension is again an abelian variety. Indeed,
it is a torsor under $Y$ over $X$, so it is proper and smooth by descent,
and geometrically connected by the connectedness of the base and fibres.
The group $H_K(X,Y)$ is finite by the Milne--Ramachandran theorem
\cite[Theorem~2]{PRext}. We use this finiteness only when we pass from
individual extension classes to the entire group. Write
$G_K=\Gal(\overline K/K)$. Since the characteristic is zero, a
$G_K$-equivariant homomorphism of geometric torsion groups is the same
as a morphism of the corresponding finite group schemes over $K$.

\begin{lemma}[Obstruction at every divisor of the level]\label{lem:extkummer}
For $n\geq 1$ there is a natural exact sequence
\begin{equation}\label{eq:extkummer}
 0\longrightarrow \Hom_K(X,Y)/n
 \longrightarrow \Hom_{G_K}(X[n],Y[n])
 \xrightarrow{\partial_n} H_K(X,Y)[n]\longrightarrow 0.
\end{equation}
Let $f$ be a homomorphism in the middle group and let $t$ be the order
of $\partial_n(f)$, with $t=1$ for the zero class. For every $m\mid n$,
the restriction $f|_{X[m]}$ comes from a $K$-homomorphism $X\to Y$
if and only if $m\mid n/t$.
\end{lemma}

\begin{proof}
The exact sequence is the Kummer sequence for extensions
\cite[\S2, (1)]{PRext}, obtained by applying $\Hom_K(-,Y)$ to
$0\to X[n]\to X\xrightarrow{[n]}X\to0$. Indeed a map $X[n]\to Y$
factors through $Y[n]$. With the pushout convention, the extension is
\begin{equation}\label{eq:extgraph}
 Z_f=(X\times Y)/\{(x,-f(x)): x\in X[n]\},\qquad
 i(y)=[(0,y)],\qquad u([(x,y)])=[n]x.
\end{equation}
The kernel of $u$ is $i(Y)$ since $[(x,y)]=[(0,y+f(x))]$ for
$x\in X[n]$. The other sign for the graph negates the extension class
and preserves its order.

By exactness $t\mid n$ and some $h\in\Hom_K(X,Y)$ restricts to
$t f$ on $X[n]$. This $h$ kills $X[t]$, so by the quotient property
it factors over $K$ as $h=h'\circ[t]$. Every $R\in X[n/t]$ is
$[t]P$ for some $P\in X[n]$ over $\overline K$. Hence
$h'(R)=h(P)=t f(P)=f(R)$. Conversely, if $b$ lifts the restriction
at level $m$, then $b\circ[n/m]$ induces $(n/m)f$ on $X[n]$.
Thus $t\mid n/m$, as required.

More precisely, at every divisor $m$ the new obstruction and its order are
\begin{equation}\label{eq:kummerrestriction}
 \partial_m(f|_{X[m]})=(n/m)\partial_n(f),\qquad
 \operatorname{ord}\big(\partial_m(f|_{X[m]})\big)
       =\frac{t}{\gcd(t,n/m)} .
\end{equation}
Indeed, use the map from the multiplication-by-$m$ sequence to the
multiplication-by-$n$ sequence whose three vertical arrows are the
inclusion on torsion, the identity on the middle copy of $X$, and
$[n/m]$ on the right. The right square commutes because
$[n/m]\circ[m]=[n]$. Naturality gives pullback along $[n/m]$ on
the extension group. Additivity identifies this pullback with
multiplication by $n/m$. The order formula follows inside the cyclic
group generated by $\partial_n(f)$.
\end{proof}

\subsection{An exact formula for the middle term}

Choose an embedding of $K$ into $\mathbb C$. For $a\in\End_K(T)$
let $\Tr_T(a)$ denote its integral trace on the first singular homology
of $T(\mathbb C)$. By comparison with a Tate module this is independent
of the embedding. We use the trace of the homology representation
throughout, including on products. For abelian varieties $T,V$ put
\begin{equation}\label{eq:extpairing}
 D_K(T,V)=\left|\det\big(\Tr_T(h_i g_j)\big)_{i,j}\right|,
 \qquad \Delta_K(T)=D_K(T,T),
\end{equation}
where $(h_i)$ and $(g_j)$ are integral bases of $\Hom_K(V,T)$ and
$\Hom_K(T,V)$, respectively. The empty determinant is one. These
groups are free of finite rank, as seen by their faithful realization
on the integral homology lattices.

Here the pairing is nondegenerate over $\Q$. To see this, decompose
$T$ and $V$ up to $K$-isogeny into powers of $K$-simple varieties by
Poincar\'e reducibility. A nonzero map in the isogeny category has a
nonzero matrix entry on some simple factor $S$. Use the inverse of
that entry in the transposed position and zero elsewhere for the
opposite map. The trace of the composite is $2\dim S$. The argument
works in both directions, so the matrix is square and has nonzero
determinant. Unimodular changes of basis preserve its absolute
determinant. The trace identity for rectangular matrices gives
$D_K(T,V)=D_K(V,T)$. Pairing the two summands separately gives
\begin{equation}\label{eq:extproduct}
 D_K(T,X\times Y)=D_K(T,X)D_K(T,Y),\qquad
 \Delta_K(X\times Y)=\Delta_K(X)\Delta_K(Y)D_K(X,Y)^2.
\end{equation}

Fix an extension
\begin{equation}\label{eq:extxi}
 \xi\colon\quad 0\longrightarrow Y\xrightarrow{i}Z
 \xrightarrow{u}X\longrightarrow 0.
\end{equation}
For each $T$, write
\begin{align*}
 I_T(\xi)&=\{a^*\xi:a\in\Hom_K(T,X)\}\subset H_K(T,Y),\\
 J_T(\xi)&=\{b_*\xi:b\in\Hom_K(Y,T)\}\subset H_K(X,T),\\
 c_T(\xi)&=|I_T(\xi)|\,|J_T(\xi)|.
\end{align*}
The maps defining these subgroups are additive. Both images are finite
already by finite generation of their sources and the existence of a
rational splitting in the isogeny category. In fact, clearing a
denominator in a rational section of $u$ annihilates $\xi$.

\begin{prop}[Mixed trace determinant]\label{prop:extcross}
For every $T$ one has
\[
 D_K(T,Z)=D_K(T,X)D_K(T,Y)c_T(\xi).
\]
\end{prop}

\begin{proof}
An $a\colon T\to X$ lifts to $Z$ precisely when the pullback extension
splits. A $b\colon Y\to T$ extends across $i$ precisely when its
pushout splits. Consequently the two sequences
\begin{align*}
0&\longrightarrow\Hom_K(T,Y)\xrightarrow{i_*}\Hom_K(T,Z)
  \xrightarrow{u_*}L_X\longrightarrow 0,\\
0&\longrightarrow\Hom_K(X,T)\xrightarrow{u^*}\Hom_K(Z,T)
  \xrightarrow{i^*}L_Y\longrightarrow 0
\end{align*}
are exact, where $L_X\subset\Hom_K(T,X)$ has index $|I_T(\xi)|$
and $L_Y\subset\Hom_K(Y,T)$ has index $|J_T(\xi)|$. The quotients
$L_X,L_Y$ are free. Choose a basis of $\Hom_K(T,Z)$ by taking lifts
$\widetilde a$ of a basis $a$ of $L_X$ followed by the maps $i g$
for a basis $g$ of $\Hom_K(T,Y)$. On the other side take the maps
$h u$ for a basis $h$ of $\Hom_K(X,T)$ followed by lifts $\widetilde b$
of a basis $b$ of $L_Y$. In these integral bases the matrix is
\[
 \begin{pmatrix}
  (\Tr_T(h a)) & 0\\
  (\Tr_T(\widetilde b\,\widetilde a)) & (\Tr_T(b g))
 \end{pmatrix}.
\]
The zero block follows from $u i=0$. Replacing a lattice by a
sublattice of finite index multiplies the absolute determinant by its
index. The two diagonal blocks thus contribute
$D_K(T,X)|I_T(\xi)|$ and $D_K(T,Y)|J_T(\xi)|$, respectively.
\end{proof}

\begin{theorem}[Endomorphism discriminant of an extension]\label{thm:extdisc}
For \eqref{eq:extxi}, if $t$ is the order of $\xi$, then
\begin{equation}\label{eq:extdiscid}
 \frac{\Delta_K(Z)}{\Delta_K(X\times Y)}
 = c_X(\xi)c_Y(\xi)c_Z(\xi)
 \quad\text{and}\quad
 t^2\ \bigm|\ \frac{\Delta_K(Z)}{\Delta_K(X\times Y)}.
\end{equation}
In particular the two discriminants agree if and only if the
extension splits over $K$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:extcross} with $T=Z$ gives
$\Delta_K(Z)=D_K(Z,X)D_K(Z,Y)c_Z(\xi)$. Interchange the arguments
in each of the two mixed determinants. Apply the proposition with
$T=X$ and $T=Y$ and use \eqref{eq:extproduct}. This gives the equality.
The pullback by $1_X$ and the pushout by $1_Y$ both give $\xi$.
Thus $t$ divides $|I_X(\xi)|$ and $|J_Y(\xi)|$. The two occurrences
are counted separately even if $X$ and $Y$ are isomorphic. A split
extension has all six images trivial, and equality forces $t=1$.
\end{proof}

\begin{cor}[Exact loss of level]\label{cor:extlift}
For every $f$ as in Lemma~\ref{lem:extkummer}, the largest divisor of
$n$ admitting a lift is $n/t$, where
\[
 t^2\mid \Delta_K(Z_f)/\Delta_K(X\times Y).
\]
If $f$ is an isomorphism, $\dim X=\dim Y$ and $n>t$, one can choose
a $K$-isogeny inducing $f$ at level $n/t$ and of degree prime to
$n/t$. If $X,Y$ have no common $K$-simple factor up to isogeny,
$t$ equals the additive order of $f$.
\end{cor}

\begin{proof}
Apply Lemma~\ref{lem:extkummer} and Theorem~\ref{thm:extdisc}. Put
$m=n/t>1$ in the isomorphism case. A lift at level $m$ has finite
kernel because any positive-dimensional connected kernel would have
nonzero $\ell$-torsion for each prime $\ell\mid m$. Equal dimensions
give surjectivity. The same torsion test shows the degree is prime to
$m$. The last assertion follows from $\Hom_K(X,Y)=0$ in
\eqref{eq:extkummer}.
\end{proof}

\subsection{All extension classes in a single determinant}

\begin{prop}[A generating tuple]\label{prop:extall}
Suppose $H=H_K(X,Y)$ is nonzero and let $r$ be the least number of
generators of $H$ as an abelian group. If $g=\dim X$ and $h=\dim Y$,
then
\[
 r\leq 4gh-\operatorname{rank}_{\Z}\Hom_K(X,Y).
\]
There exists an extension of $X^r$ by $Y$ with middle term $W$ such
that
\begin{equation}\label{eq:extfull}
 |H|^r\exp(H)\ \bigm| \frac{\Delta_K(W)}{\Delta_K(X^r\times Y)}.
\end{equation}
In particular $|H|^2$ divides this ratio. Here $\exp(H)$ denotes
the exponent of $H$. Corollary~\ref{cor:filgen} sharpens the bound
by accounting for more of the endomorphisms of $W$.
\end{prop}

\begin{proof}
For every prime $\ell$, \eqref{eq:extkummer} bounds
$\dim_{\F_\ell}H[\ell]$ by $4gh-\operatorname{rank}_{\Z}\Hom_K(X,Y)$.
Take the maximum over primes and use the elementary divisor theorem.
Choose generators $\xi_1,\dots,\xi_r$ and take the extension $\eta$
corresponding to $(\xi_1,\dots,\xi_r)$ under the isomorphism
$H_K(X^r,Y)\simeq H^r$ given by pullback to each summand. Its inverse
is the sum of the pullbacks along the projections. In particular,
$\eta$ has order $\exp(H)$. Pulling back by an integer matrix
$(m_{ij})\in\End_K(X^r)$ gives the tuple whose $j$th component is
$\sum_i m_{ij}\xi_i$. Since the columns vary independently, these
pullbacks exhaust $H^r$. Hence $|I_{X^r}(\eta)|=|H|^r$, while
$J_Y(\eta)$ contains an element of order $\exp(H)$. The claim follows
from \eqref{eq:extdiscid}. For $r=1$ the group is cyclic, and for
$r\geq 2$ the first factor alone is divisible by $|H|^2$.
\end{proof}

\subsection{Height bounds and uniformity}

Gaudron and R\'emond already give a discriminant bound for the
finite-level obstruction \cite[Notation~1.1 and Theorem~1.5(1)]{GRext}.
In their notation the square of the exponent of the cokernel at any
level divides $d$. They define $d$ by maximizing the intrinsic
endomorphism discriminant over a specified subset of the isogeny class
of $\prod_i S_i^{2\dim S_i/\operatorname{rank}_{\Z}\End_K(S_i)}$,
where the $S_i$ represent the distinct simple factors of $X\times Y$.
Their proof \cite[Proposition~13.5]{GRext} also uses a graph quotient
and then a maximal order in its rational endomorphism algebra.
Formula~\eqref{eq:extdiscid} computes a discriminant ratio
for each particular extension in dimension $\dim X+\dim Y$.
The two bounds use different inputs.

\begin{cor}[Unconditional height bound]\label{cor:extheight}
Put $A=X\times Y$, $s=\dim A\geq 1$, $D=[K:\Q]$ and use the stable
Faltings height with the normalization of \cite[\S1.5]{GRext}. Then
\[
 \exp H_K(X,Y)\leq
 \Xi(A)=\big((7s)^{8s^2}D\max\{1,\log D,h_F(A)\}\big)^{2s^2}.
\]
In particular, if $n>\Xi(A)$, every equivariant isomorphism at level
$n$ lifts to a $K$-isogeny after restriction to a divisor of $n$
of size at least $n/\Xi(A)$.
\end{cor}

\begin{proof}
For every $n$ the map on endomorphisms of $A$ to equivariant
endomorphisms of $A[n]$ decomposes into four blocks. Its cokernel
therefore contains $H_K(X,Y)[n]$ as a direct summand by
\eqref{eq:extkummer}. Apply \cite[Theorem~1.9(4)]{GRext} and choose
$n$ equal to the exponent of $H_K(X,Y)$. The last assertion uses
Corollary~\ref{cor:extlift} for the given level and the equality of
dimensions forced by an isomorphism at any level greater than one.
\end{proof}

\begin{cor}[Uniformity from Coleman in a single prescribed dimension]\label{cor:extuniform}
Fix $g,h,d\geq1$. Suppose that $\Delta_K(V)\leq B$ for every
$(g+h)$-dimensional abelian variety $V/K$ with $[K:\Q]\leq d$.
Set $C=\lfloor\sqrt B\rfloor$ and $M=\operatorname{lcm}(1,\dots,C)$.
Then for every pair $X,Y$ of dimensions $g,h$ over such a $K$,
\[
 \exp H_K(X,Y)\leq
 \left\lfloor\sqrt{B/\Delta_K(X\times Y)}\right\rfloor,
 \qquad
 |H_K(X,Y)|\leq C^{4gh-\operatorname{rank}_{\Z}\Hom_K(X,Y)}.
\]
For every $n$, multiplication by $M$ carries every equivariant
homomorphism of $n$-torsion into the image of $\Hom_K(X,Y)$.
When $(n,M)=1$ the restriction map in \eqref{eq:extkummer} is an
isomorphism onto the middle group. For $n>C$, an equivariant
isomorphism of $n$-torsion implies a $K$-isogeny.
\end{cor}

\begin{proof}
A finite abelian group has an element whose order equals its exponent.
Apply Theorem~\ref{thm:extdisc} to the middle term of an extension
representing this element. Its dimension is $g+h$, independent of the
number of generators. The cardinality bound follows by the generator
estimate in Proposition~\ref{prop:extall}, with the zero group handled
directly. Each individual exponent is an integer at most $C$, whence
it divides $M$. The assertions follow from \eqref{eq:extkummer} and
Corollary~\ref{cor:extlift}.
\end{proof}

\begin{remark}\label{rem:extcoleman}
Finiteness up to isomorphism of the rings $\End_K(V)$ in the specified
dimension and degree range suffices for the hypothesis of
Corollary~\ref{cor:extuniform}. For each fixed ring the rational
endomorphism algebra is semisimple and has only finitely many simple
rational modules. A homology representation of dimension $2(g+h)$
has only finitely many possible multiplicity vectors. Thus only
finitely many trace forms arise on that ring. This also explains why
one can formulate the result directly with homology traces, even
when Coleman uniformity is stated with a reduced trace as in
\cite[\S1]{OSZext}. The discriminant identities above require no
choice of a polarization, and their six indices record both pullback
and pushout obstructions.
\end{remark}

\section{The square root of the discriminant ratio}\label{sec:filtration}

The product of six orders in \eqref{eq:extdiscid} admits a second description that
identifies an integral square root and improves the estimate for a
generating tuple. Keep the notation of \eqref{eq:extxi}. Define
\begin{align*}
 S_\xi&=\{b_*\xi-a^*\xi:
       b\in\End_K(Y),\ a\in\End_K(X)\}\subset H_K(X,Y),\\
 U_\xi&=\{u v i:v\in\End_K(Z)\}\subset\Hom_K(Y,X).
\end{align*}
The first group measures the obstruction to prescribing the two
diagonal maps on the extension. The second records the maps from
the subvariety to the quotient that occur inside an endomorphism.

\begin{theorem}[Two indices]\label{thm:filtration}
If $\xi$ has order $t$, then $t^2\Hom_K(Y,X)\subset U_\xi$ and
\begin{equation}\label{eq:filtration}
 \frac{\Delta_K(Z)}{\Delta_K(X\times Y)}
   =\bigl(|S_\xi|\,[\Hom_K(Y,X):U_\xi]\bigr)^2 .
\end{equation}
In particular $t$ divides the positive square root. If
$\Hom_K(Y,X)=0$ and $\End_K(X)=\End_K(Y)=\Z$, the ratio is $t^2$.
\end{theorem}

\begin{proof}
Since $t\xi=0$, there are maps $s:X\to Z$ and $p:Z\to Y$ with
$us=[t]_X$ and $pi=[t]_Y$. For $w:Y\to X$ take $v=swp$ to get
$uvi=t^2w$. This proves the inclusion.

Put $E=\End_K(Z)$, $L=\ker(v\mapsto uvi)$ and
$M=i\Hom_K(X,Y)u$. An element of $L$ preserves $i(Y)$ and hence
induces a pair $(b,a)$ on $Y$ and $X$. Both maps vanish precisely
when the element factors through $u$ on the source and $i$ on the
target, giving the kernel $M$. The image is
\[
 R=\{(b,a)\in\End_K(Y)\oplus\End_K(X):b_*\xi=a^*\xi\}.
\]
Indeed an endomorphism of the extension induces a map from its
pushout along $b$ to its pullback along $a$, identical on both
ends and therefore an isomorphism. Conversely, such an isomorphism
composed with the pushout and pullback maps gives the required
endomorphism. Thus the index of $R$ in the full diagonal lattice
is $|S_\xi|$.

Choose a basis of $M$, extend by lifts of a basis of $L/M=R$, and
then by lifts of a basis of $E/L=U_\xi$. Each quotient is free.
For $h:X\to Y$ the identity
$\Tr_Z(ihu\,v)=\Tr_Y(h\,uvi)$ shows that $M$ pairs trivially
with $L$. On $L$ the trace pairing factors through $R$ as the sum
of the two diagonal pairings, by triangularity on rational homology.
The Gram matrix is therefore
\[
 \begin{pmatrix}
  0 & 0 & C\\
  0 & D & *\\
  C^{\mathsf t} & * & *
 \end{pmatrix},
 \qquad
 \begin{aligned}
 |\det C|&=D_K(X,Y)[\Hom_K(Y,X):U_\xi],\\
 |\det D|&=\Delta_K(X)\Delta_K(Y)|S_\xi|^2 .
 \end{aligned}
\]
The first determinant uses a sublattice in one argument, the second
in both. The absolute determinant of the whole matrix is
$|\det C|^2|\det D|$. Equation~\eqref{eq:extproduct} gives
\eqref{eq:filtration}. Finally $S_\xi$ contains $\xi$ and equals
$\langle\xi\rangle$ when both endomorphism rings are $\Z$.
\end{proof}

\begin{cor}[Generators over the endomorphism ring]\label{cor:filgen}
Let $H=H_K(X,Y)\ne 0$ be generated by $\xi_1,\ldots,\xi_r$
as a right $\End_K(X)$-module under pullback. For the extension
$\eta$ of $X^r$ by $Y$ with these components and middle term $W$,
\[
 \frac{\Delta_K(W)}{\Delta_K(X^r\times Y)}
  =|H|^{2r}[\Hom_K(Y,X^r):U_\eta]^2 .
\]
In particular $|H|^{2r}$ divides the ratio in \eqref{eq:extfull},
and equality holds when $\Hom_K(Y,X)=0$. With generators over
$\End_K(Y)$ acting by pushout the analogous formula holds for an
extension of $X$ by $Y^r$.
\end{cor}

\begin{proof}
The column calculation in Proposition~\ref{prop:extall} with entries
in $\End_K(X)$ shows that pullbacks of $\eta$ exhaust $H^r$.
Thus $S_\eta=H^r$. Apply Theorem~\ref{thm:filtration}. For pushouts,
use rows of matrices over $\End_K(Y)$.
\end{proof}

\subsection{A calculation for a self-extension}

Take $X=Y=A$ with $\End_K(A)=\Z$. Suppose $t>1$ and represent
$\xi$ by a map on $A[t]$ as in \eqref{eq:extgraph}. In a basis
of $\Lambda=H_1(A(\mathbb C),\Z)$ let $F$ be any integral matrix
representing this map modulo $t$, using $A[t]\simeq\Lambda/t\Lambda$.
Write $d=2\dim A$ and define $b$ as the additive order of $F^2$ in
\[
 M_d(\Z/t\Z)\big/\big((\Z/t\Z)I+(\Z/t\Z)F\big).
\]
The order is independent of the basis and the representative, since
adding a scalar to $F$ preserves the span and changes its square
by an element of that span.

\begin{prop}\label{prop:filself}
In this case $U_\xi=tb\Z$ and
$\Delta_K(Z)/\Delta_K(A^2)=t^4 b^2$.
\end{prop}

\begin{proof}
Use the rational coordinates $(x,y)\mapsto(tx,y)$ on the covering
product in \eqref{eq:extgraph}. Then $u$ is first projection,
$i$ is second inclusion and the homology lattice of $Z$ is
\[
 T(\Lambda\oplus\Lambda),\qquad
 T=\begin{pmatrix}I&0\\-F/t&I\end{pmatrix}.
\]
Indeed the graph adds the vectors $(a/t,-Fa/t)$ before this
coordinate change. Every rational $K$-endomorphism acts in the
new coordinates by a scalar block matrix
$V=\left(\begin{smallmatrix}p&q\\r&s\end{smallmatrix}\right)$
with rational entries, since $\End_K^0(A)=\Q$. It is integral
exactly when it preserves the lattice. For the converse, clearing
a denominator $m$ gives an endomorphism $mV$ killing $Z[m]$,
which factors through $[m]$ over $K$. We compute
\[
 T^{-1}VT=
 \begin{pmatrix}
 pI-qF/t&qI\\
 rI+(p-s)F/t-qF^2/t^2&sI+qF/t
 \end{pmatrix}.
\]
Thus $q\in\Z$ and $qF$ is scalar modulo $t$. The class of $F$
modulo scalars has order $t$ by \eqref{eq:extkummer}, so
$q=tk$ with $k\in\Z$ and $p,s\in\Z$. The remaining block can
be made integral for some $p,s\in\Z$ and $r\in\Q$ precisely when
$kF^2$ lies in the indicated span modulo $t$. This means $b\mid k$.
Since $uVi=q$, the claimed lattice follows. Now $|S_\xi|=t$,
so \eqref{eq:filtration} gives the formula.
\end{proof}

Here $\Delta_K(A^2)=d^4$, since the trace on the matrix algebra
is $d$ times the ordinary matrix trace. A bound $\Delta_K(Z)\le B$
therefore gives $t\sqrt b\le B^{1/4}/d$. For elliptic curves $b=1$
by Cayley--Hamilton. In dimension at least
two, suppose $\End_{\overline K}(A)=\Z$ and pass to a field over
which $A[t]$ is rational. Set $F=I+N$ with $N$ zero outside a single
nilpotent Jordan block of size three. This map is invertible. The
$(1,2)$ entry gives order $t$ modulo scalars, and the $(1,3)$ entry
of $N^2$ gives $b=t$. A block of size two instead gives $b=1$.
Thus isomorphisms on torsion realize both extremes $t^4$ and
$t^6$ for the ratio. The field in this construction may vary with $t$.

\begin{remark}[Comparison with maximal orders]\label{rem:filremond}
For a maximal order $\mathcal O\supset E=\End_K(Z)$, set
$N=\exp(\mathcal O/E)$ for the additive quotient. By R\'emond's
complement theorem \cite[Corollary~1.3]{filRemond}, $i(Y)$ has
a complement up to isogeny whose intersection with $i(Y)$ is killed
by $N$. Multiplication by $N$ on this complement descends through
its isogeny to $X$, so $t\mid N$. This already implies
$t^2\mid\Delta_K(Z)$ by the change of lattice from $\mathcal O$
to $E$, since the homology trace of every element of $\mathcal O$
is a rational algebraic integer. Formula~\eqref{eq:filtration}
computes the relative discriminant using the specified subvariety
and quotient and requires no maximal order.
\end{remark}

\section{The largest image at every level}\label{sec:priority}

Let $X,Y$ have dimensions $g,h$ over a number field $K$. Choose pairwise
nonisogenous $K$-simple varieties $S_i$ and write
$X\sim_K\prod_i S_i^{a_i}$, $Y\sim_K\prod_i S_i^{b_i}$, allowing zero
multiplicities. Put
\[
 r=2\sum_i\min(a_i,b_i)\dim S_i,\quad q=2\min(g,h),\quad
 D=\Delta_K(X\times Y),\quad e=\exp H_K(X,Y).
\]
For $n\ge1$ set
\[
 I(n)=\max\{|\operatorname{im} f|:
             f\in\Hom_{G_K}(X[n],Y[n])\}.
\]
The integer $r$ records the entire common part with multiplicities.
In particular $I(1)=1$ even when $r=0$.
By \eqref{eq:extproduct} the mixed trace determinant is
\[
 d_\times=D_K(X,Y)
       =\sqrt{\frac{D}{\Delta_K(X)\Delta_K(Y)}}.
\]
Thus it records the two off-diagonal lattices of homomorphisms.
The determinant is one for disjoint simple supports. There are two
reasons for the size of a torsion image to differ from $n^r$. The
homomorphisms over $K$ can lose rank on reduction, and there can be
additional maps on torsion. We bound the first effect from below by
using the two lattices separately and the second from above by using
the exponent of the obstruction.

\begin{theorem}[Exact dependence on the level]\label{thm:prmax}
Put
\[
 L_\times=\begin{cases}
 e &\text{if }r=0,\\
 d_\times^r e^{q-r+1} &\text{if }r>0.
 \end{cases}
\]
For every $n\ge1$, writing $m=\gcd(n,L_\times)$, one has
\begin{equation}\label{eq:prmax}
 I(n)=(n/m)^r I(m),\qquad
 d_\times^{-r}\le \frac{I(n)}{n^r}\le e^{q-r}.
\end{equation}
Any multiple of $L_\times$ works as well. Under the hypothesis of
Corollary~\ref{cor:extuniform}, put
$J_B=\operatorname{lcm}(1,\ldots,\lfloor\sqrt B\rfloor)$.
Then $J_B^q$ is a common modulus for all the indicated pairs.
In particular $I(n)=n^r$ when $(n,J_B)=1$.
For maps $X[n_1]\to Y[n_2]$ the maximum equals $I(\gcd(n_1,n_2))$.
\end{theorem}

\subsection{A maximal minor of a geometric map}
Fix a prime $\ell$ and bases of the two Tate modules. Write
$\mathcal P=\Hom_K(X,Y)\otimes\Z_\ell$ in these bases.
The maximum rank over $\Q_\ell$ of a member of $\mathcal P$ is $r$.
Indeed, on every simple block the map factors rationally through the
smaller power, and the projection and inclusion on that power attain
the bound after clearing denominators. Let $\delta$ be the minimum
valuation of an $r$-rowed minor of any member of $\mathcal P$, with
$\delta=0$ for $r=0$.

\begin{lemma}\label{lem:prminor}
One has $\delta\le r v_\ell(d_\times)$. In fact there is a map
$U\in\mathcal P$ of rank $r$ whose nonzero Smith factors all divide
$\ell^{v_\ell(d_\times)}$.
\end{lemma}

\begin{proof}
For $r=0$ take the zero map, so suppose $r>0$.
Take $R=\End_K(X\times Y)\otimes\Z_\ell$ inside a maximal order
$\mathcal O$ in its rational algebra. Let $p_X,p_Y$ denote the
complementary projections and put
\[
 \mathcal P'=p_Y\mathcal O p_X,\quad
 \mathcal Q'=p_X\mathcal O p_Y,\quad
 \mathcal P=p_Y R p_X,\quad \mathcal Q=p_X R p_Y .
\]
These are full lattices in their respective rational corners.
Define $a,b\ge0$ by
$[\mathcal P':\mathcal P]=\ell^a$ and
$[\mathcal Q':\mathcal Q]=\ell^b$.

\smallskip
\noindent\emph{The cost of clearing the two denominators.}
For $u\in\mathcal P'$ and $w\in\mathcal Q'$, the trace of $wu$
on the rational Tate module of $X$ is the trace of the same
operator on the product, since it is zero on the second factor.
It belongs to $\Z_\ell$. Indeed $wu\in\mathcal O$ satisfies a monic
polynomial over $\Z_\ell$ by its regular action on the order, so
its eigenvalues are integral and their sum belongs to $\Q_\ell$.
The rational trace pairing on the two corners is nondegenerate by
\eqref{eq:extpairing} and extension of scalars. Let $G'$ be its
matrix in bases of $\mathcal Q',\mathcal P'$. In bases of
$\mathcal Q,\mathcal P$ the matrix becomes $A^{\mathsf t}G'B$,
where $v_\ell(\det A)=b$ and $v_\ell(\det B)=a$. Comparison of
homology and Tate traces now gives
\begin{equation}\label{eq:mixedindices}
 v_\ell(d_\times)=a+b+v_\ell(\det G')\ge a+b .
\end{equation}
No integrality of the action of the entire maximal order on the
original Tate lattice is needed here.

\smallskip
\noindent\emph{Matching the two summands.}
There exist $u\in\mathcal P'$, $w\in\mathcal Q'$ with $uwu=u$ and
$u$ of rank $r$. In fact, by the structure of maximal orders over
local fields \cite[Chs.~3 and 5]{prReiner}, each factor is a matrix
ring over the valuation ring of a local division algebra. The two
complementary idempotents split its column lattice into free right
summands. Choose bases of these summands. In each factor take $u$ to
match the first coordinates of the two summands up to the smaller
rank and to vanish on the remaining coordinates, and let $w$ reverse
this matching. The relation $uwu=u$ holds entry by entry. This
construction maximizes the rank on the simple rational column module
of each factor, hence on their direct sum with any multiplicities.
The rational Tate module is such a sum. Its maximum rank is the same
as for $\mathcal P$ since denominators can be cleared, proving the
claim.

\smallskip
\noindent\emph{Passage to a minor.}
Set $U=\ell^a u$ and $W=\ell^b w$. The two index bounds give
$U\in\mathcal P$, $W\in\mathcal Q$, and
\[
                      U W U=\ell^{a+b}U .
\]
Choose Smith bases in the source and target for $U$, using the
corresponding reverse bases for $W$. If the $i$th nonzero entry
of the Smith diagonal is $\ell^{s_i}$, the $i$th diagonal identity
reads $\ell^{2s_i} W_{ii}=\ell^{a+b+s_i}$. The integrality of
$W_{ii}$ gives $s_i\le a+b$. The ideal of maximal nonzero minors is
unchanged by these basis operations and has valuation
$\sum_{i=1}^r s_i\le r(a+b)$. Use \eqref{eq:mixedindices}.
\end{proof}

\subsection{Stabilization at a prime}
\begin{proof}[Proof of Theorem~\ref{thm:prmax}]
Put $t=v_\ell(e)$. First suppose $r=0$. Then
$\Hom_K(X,Y)=0$ and every equivariant map at level $\ell^k$ is
killed by $e$ by \eqref{eq:extkummer}. For $k\ge t$ it therefore
factors uniquely as
\[
 X[\ell^k]\xrightarrow{[\ell^{k-t}]} X[\ell^t]
       \xrightarrow{\,f_t\,}Y[\ell^t]\lhook\joinrel\longrightarrow Y[\ell^k].
\]
Indeed its image is killed by $\ell^t$ and it kills
$\ell^t X[\ell^k]=X[\ell^{k-t}]$. Both conditions hold also for
$t=0$, when the intermediate groups are trivial. Conversely any
equivariant $f_t$ gives a map of the same image size. Thus
$I(\ell^k)=I(\ell^t)$ for $k\ge t$, and
$1\le I(\ell^k)\le\ell^{qt}$ for every $k$.

Now let $r>0$. For $k\ge t$ all the maps at level $\ell^k$ are
represented exactly by the reductions of
\begin{equation}\label{eq:prforms}
 U+\ell^{k-t}V,\qquad U\in\mathcal P,\qquad
 V\bmod\ell^t\in\Hom_{G_K}(X[\ell^t],Y[\ell^t]).
\end{equation}
Here $V$ is any integral matrix satisfying this condition. In fact,
Corollary~\ref{cor:extlift} lifts the restriction at level $\ell^{k-t}$.
In compatible Tate bases restriction is reduction. Subtract the lift
and divide the remaining matrix by $\ell^{k-t}$ to get $V$. The
converse follows by checking equivariance modulo $\ell^k$.
For $t=0$ the second summand contributes nothing.

For any integral matrix $F$ the logarithm to base $\ell$ of the size
of its image modulo $\ell^k$ is
\begin{equation}\label{eq:prsmith}
 \max_{0\le s\le q}\ \max_{P}\{sk-v_\ell(P(F))\},
\end{equation}
where $P$ ranges over the $s$-rowed minors, the empty minor is one,
and $v_\ell(0)=+\infty$. Indeed the minimum valuation for size $s$
is the sum of the first $s$ Smith valuations in increasing order.
The maximum therefore adds the positive differences between $k$
and those valuations.

After subtracting $rk$, the maximum over all maps is at least
$-\delta$ for every $k$ by a single map in $\mathcal P$. For $k\ge t$
and $s\ge r$, expand
\[
 P(U+zV)=z^{s-r}c_P(U,V)+z^{s-r+1}Q_P(z),\qquad Q_P\in\Z_\ell[z].
\]
Lower powers vanish by the rank bound on $U$. At $z=\ell^{k-t}$ the
normalized expression in \eqref{eq:prsmith} is
\[
 (s-r)t-v_\ell\big(c_P(U,V)+\ell^{k-t}Q_P(\ell^{k-t})\big).
\]
This gives the upper bound $(q-r)t$, also valid for $s<r$ and, by
the elementary bound $qk$ before normalization, for $k<t$.

Suppose $k\ge\delta+(q-r+1)t$. If $v_\ell(c_P)<k-t$, the valuation
in the last display is exactly $v_\ell(c_P)$. Otherwise both the
displayed expression and $(s-r)t-v_\ell(c_P)$ are at most $-\delta$.
The minors with $s<r$ contribute at most $-k\le-\delta$.
Consequently $\log_\ell I(\ell^k)-rk$ equals
\[
 \max\left\{-\delta,\
 \max_{s\ge r,\,P,\,U,\,V}\big((s-r)t-v_\ell(c_P(U,V))\big)\right\},
\]
independent of $k$ since the ranges in \eqref{eq:prforms} are fixed.
By Lemma~\ref{lem:prminor} this applies for
$k\ge v_\ell(L_\times)$, including $k=0$ when $\ell\nmid L_\times$.

The primary summands of the two torsion groups are characteristic.
A map between summands of relatively prime orders vanishes, so the
local choices are independent and the sizes of their images multiply.
If $k=v_\ell(n)$ and $j=\min\{k,v_\ell(L_\times)\}$, the result in
both cases is
\[
 \frac{I(\ell^k)}{\ell^{rk}}=\frac{I(\ell^j)}{\ell^{rj}},
 \qquad
 \ell^{-r v_\ell(d_\times)}
       \le\frac{I(\ell^k)}{\ell^{rk}}\le\ell^{(q-r)t}.
\]
Multiplication proves \eqref{eq:prmax}. Replacing $L_\times$ by a
multiple merely moves the local stopping points farther into the
range where the normalized value is constant.

For the uniform statement, Corollary~\ref{cor:extuniform} gives
$D e^2\le B$. Since $d_\times^2\mid D$, we get
$d_\times e\le\lfloor\sqrt B\rfloor$, hence $d_\times e\mid J_B$.
For $r>0$ both $r$ and $q-r+1$ are at most $q$. Consequently
$L_\times\mid(d_\times e)^q\mid J_B^q$. For $r=0$ simply use
$L_\times=e\mid J_B$. When $(n,J_B)=1$, the formula at $m=1$
uses $I(1)=1$.

Finally put $b=\gcd(n_1,n_2)$. Every map between the two levels has
image in $Y[b]$ and factors through $X[n_1]/bX[n_1]\simeq X[b]$
by multiplication by $n_1/b$. Conversely each map at level $b$
yields such a map of the same image size.
\end{proof}

\smallskip
\noindent\textbf{Corollary (a modulus using only the product
discriminant).}
One can also use $L=D^r e^{q-r+1}$ in the gcd formula and
$D^{-r}$ in the lower bound, or take the common modulus
$\operatorname{lcm}(1,\ldots,\lfloor B\rfloor)^q$ in the uniform
setting. Indeed $d_\times\mid D$ and $L_\times\mid L$ in both
cases, and $J_B$ divides the latter least common multiple before
raising it to the power $q$.

\subsection{A finite test for an image of the largest possible order}
The equality $I(n)=n^q$ means that some equivariant map is injective
if $g\le h$, or surjective if $g\ge h$. In particular it tests for
an isomorphism when $g=h$. There is a shorter test for this equality
than for the whole function in \eqref{eq:prmax}.

Fix $\ell$ and put $t=v_\ell(e)$. Say that the test at $k$ succeeds
when $I(\ell^k)=\ell^{qk}$, with success by convention at $k=0$.
The successful exponents form an initial interval. Indeed a matrix
at positive level has this image size exactly when it has a $q$-rowed
minor that is a unit, by Smith form. The same minor remains a unit
upon restriction to any smaller positive level. Moreover the following
three conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item The test succeeds at $k=t+1$.
\item A homomorphism over $K$ induces a map of rank $q$ on $\ell$-torsion.
\item The test succeeds at every $k$.
\end{enumerate}
In fact, in the first case the restriction to $\ell$-torsion lifts
by \eqref{eq:kummerrestriction}, since $\ell^t$ kills the primary
obstruction. Its rank is still $q$. Conversely a unit minor of an
integral homomorphism modulo $\ell$ stays a unit at all powers.
This proves the equivalence. In particular a failed test at $t+1$
leaves only the exponents $0,\ldots,t$ to check.

If $r<q$, condition \textup{(ii)} is impossible by the rational
rank bound. Thus every successful level divides $e$. If $r=q$,
Lemma~\ref{lem:prminor} gives a unit minor at each $\ell\nmid
d_\times$, and so all exponents there succeed. Here a map in
$\mathcal P$ may be replaced modulo $\ell$ by an actual homomorphism
over $K$ since $\Hom_K(X,Y)$ is a free lattice. Only the finitely
many primes dividing $d_\times$ need the preceding individual tests.
The Chinese remainder theorem combines these conclusions at all
composite levels. This is a finite criterion given the exponent and
the indicated finite Galois actions.

\begin{remark}[Both directions of the correction]\label{rem:prboth}
Over $\Q$ take $E:y^2=x^3-x$, $F:y^2=x^3+x^2+x$ and
$F':y^2=x^3-2x^2-3x$. The first has CM and the second has
nonintegral $j=2048/3$, so they are geometrically nonisogenous.
For $X=E^2$, $Y=E\times F$ one has $r=2$ and $I(2)=8$.
Indeed the source is rational at level two and the fixed subspace of
the target has dimension three, so it is a quotient of the source.
For $X=F$, $Y=F'$ one has $r=2$ and $I(2^k)=2^{2k-1}$ for $k\ge1$.
The degree-two isogeny
$(x,y)\mapsto (x+1+1/x,y(1-1/x^2))$ attains this value.
A larger image would force an isomorphism at level two, impossible
since only $F'$ of this pair has full rational two-torsion.
\end{remark}

\section{Specialization with bounded degree}\label{sec:specialization}

Let $K$ be finitely generated over $\Q$ and suppose
\begin{equation}\label{eq:prdegree}
 [K:\Q(t_1,\ldots,t_b)]\le d
\end{equation}
for some transcendence basis. There is no bound on $b$. The degree
in \eqref{eq:prdegree} concerns the whole function field, including
its field of constants.

\begin{prop}[Prescribing a finite level]\label{prop:prspec}
For any abelian variety $A/K$ and any $N\ge1$ there exists a
specialization $A_s/k$ to a number field of degree at most $d$ such
that specialization is an isomorphism
$\End_K(A)\simeq\End_k(A_s)$ preserving the trace pairing and the
joint Galois image on $A[N]$ is unchanged up to choice of bases.
One can take $A$ to be a product, preserving every indicated factor.
\end{prop}
\begin{proof}
The assertion is immediate for $b=0$. Otherwise spread out to an
abelian scheme on an integral base $S$ finite \'etale over a nonempty
open of $\mathbb A^b_\Q$ of degree $[K:\Q(t_1,\ldots,t_b)]$. After
shrinking the open, extend an integral basis of the endomorphisms
and any indicated product decomposition. Specialization is injective
with saturated image at every closed point. Indeed a map killing
the $m$-torsion on one fibre kills it everywhere by finite \'etaleness
and connectedness of $S$. It is therefore divisible by $m$ on the
generic fibre by descent along $[m]$. This gives saturation by
torsion-freeness, and injectivity by varying $m$. Traces are constant
by comparison on all levels of a Tate module.

To ensure equality of ranks put $a=2\dim A$ and
$c=\operatorname{rank}_{\Z}\End_K(A)$. By Faltings' homomorphism
theorem over finitely generated fields, as recalled in
\cite[\S4.2, (16)]{OSZext}, finitely many $\sigma_i\in G_K$ suffice
for the stacked linear map on $a$-square matrices over $\Q_3$,
\[
 U\longmapsto\big(\rho_3(\sigma_i)U-U\rho_3(\sigma_i)\big)_i ,
\]
to have rank $a^2-c$. Indeed the intersection of kernels stabilizes
after finitely many choices. A minor of this size in a Tate basis
is nonzero modulo $3^j$ for some $j\ge1$.

Take the connected finite \'etale Galois cover of $S$ cutting out
the action on $A[N3^j]$. By Hilbert irreducibility over $\Q$, applied
to the composite cover of the open in affine space, a rational point
can be chosen whose full inverse image is connected. Its inverse
image in $S$ is then a single closed point $s$ of the prescribed
degree. Connectedness of the Galois cover over $s$ means that the
specialized image is the entire generic image at this finite level.
In particular the chosen minor stays nonzero, bounding the specialized
commutant dimension by $c$. Injectivity and saturation now give the
claimed equality, and projection to level $N$ gives the other assertion.
\end{proof}

\begin{cor}\label{cor:prspec}
The fixed-pair formula of Theorem~\ref{thm:prmax} holds over every
finitely generated extension of $\Q$. The number-field hypothesis
on discriminants in Corollary~\ref{cor:extuniform} implies its
conclusions and the uniform modulus in Theorem~\ref{thm:prmax}
over all fields satisfying \eqref{eq:prdegree}, with the same constants.
\end{cor}
\begin{proof}
The Kummer sequence, the individual trace identities and the
lifting argument work unchanged in characteristic zero here, using
an embedding in $\mathbb C$. For a fixed pair every middle term is
$K$-isogenous to $X\times Y$. Its $K$-isogeny class contains only
finitely many $K$-isomorphism classes by Faltings' finiteness theorem
\cite[remark following Theorem~4.6]{OSZext}. Hence the individual
orders in \eqref{eq:extdiscid} are bounded. Their least common
multiple annihilates all extensions and \eqref{eq:extkummer} at
that level proves finiteness. This suffices for the fixed-pair proof.
For the uniform statement apply Proposition~\ref{prop:prspec} to each
variety of dimension $g+h$, transferring the discriminant bound
itself. The proofs of both uniform conclusions now apply verbatim.
\end{proof}

\section{Integral endomorphisms of a graph quotient}\label{sec:order}
We turn to an argument in which the curves can vary simultaneously.
For an abelian variety $A$ write $\End_\Q^0(A)=\End_\Q(A)\otimes_\Z\Q$.
The regular trace of a finite-dimensional rational algebra is the
trace of left multiplication on that algebra. The discriminant of
an order below is the determinant of the regular trace pairing on
an integral basis.

\begin{lemma}\label{gr:order}
Suppose $E,F/\Q$ are not $\Q$-isogenous and let
$\phi:E[n]\to F[n]$ be a $G_\Q$-equivariant isomorphism, $n\ge2$.
Write $\Gamma_\phi$ for its graph and $A=(E\times F)/\Gamma_\phi$.
Then
\begin{equation}\label{eq:ring}
 \End_\Q(A)\simeq
 \mathcal O_n=\{(a,b)\in\Z^2:a\equiv b\bmod n\},\qquad
 \disc_{\rm reg}(\mathcal O_n)=n^2.
\end{equation}
\end{lemma}
\begin{proof}
The graph is a finite subgroup defined over $\Q$ in characteristic
zero and the quotient is an abelian surface over $\Q$. Write
$\pi:E\times F\to A$ for the quotient. Its restriction to each
factor has trivial kernel, so each factor embeds. Since any nonzero
map between elliptic curves is an isogeny, the rational cross
homomorphism groups vanish. Every endomorphism of an elliptic curve
over $\Q$ defined over $\Q$ acts by a rational scalar on its
one-dimensional tangent space. Differentiation is injective in
characteristic zero, and this scalar is an algebraic integer by the
action on integral homology. It therefore belongs to $\Z$, including
when the curve has geometric complex multiplication.

Conjugating by $\pi$ in the isogeny category now identifies
$\End_\Q^0(A)$ with $\Q\times\Q$. An integral endomorphism of $A$
preserves each embedded factor. Indeed a positive multiple of the
map preserves it by clearing the two rational denominators. The
composition on that factor with projection to the quotient by the
factor is then killed by this positive integer, so is zero by
connectedness. The restrictions are consequently integral
multiplications $[a]$ and $[b]$. Their values must agree on the
intersection, or equivalently
\[
             b\phi(P)=\phi(aP)\qquad(P\in E[n]).
\]
This means $n\mid a-b$. Conversely this condition makes the diagonal
map carry the graph into itself and hence descend to $A$. It proves
the ring equality. On the basis $(1,1),(0,n)$ the trace matrix is
$\left(\begin{smallmatrix}2&n\\ n&n^2\end{smallmatrix}\right)$.
Its determinant is $n^2$.
\end{proof}

It follows at once that assumption (i) of Theorem~\ref{C} suffices.
A finite list of integral rings has only finitely many discriminants.
In fact if the absolute regular discriminants of just these graph
orders are bounded by $B$, every nonisogenous congruence has
$n\le\sqrt B$. No equality of Weil pairings, semistability or
geometric nonisogeny was needed.

\begin{remark}
For a fixed $E$ one can weaken the input by considering only graph
quotients containing that curve. If $\mathrm{Fixed}(E)$ holds with
bound $C(E)$, the orders of nonisogenous prime-level quotients in
this restricted collection lie among the finitely many $\mathcal O_p$
with $p\le C(E)$. Conversely finiteness of those orders suffices
by \eqref{eq:ring}. Thus this restricted finiteness is equivalent
to the fixed-curve question. It should not be presented as an
independent resolution of it.
\end{remark}

\section{A direct construction in genus four}\label{sec:mark}
Here we prove the second part of Theorem~\ref{C} without using a
finiteness theorem for endomorphism rings. The point count itself
will remain an explicit arithmetic hypothesis until the next section.
The method of producing several marked quotients over a common
field is related to \cite{geomTurcas}. The same fourfold construction
appears in \cite[Lemma~5.2]{ZY}. We give the descent argument
at a smaller fixed level and keep the exact number of markings. We use two copies of each
elliptic curve to allow an arbitrary Weil multiplier.

\subsection{Making every multiplier admissible}
Let $p>17$ and $\phi:E[p]\to F[p]$ be a congruence with
$E\not\sim_\Q F$. Let $m\in\F_p^\times$ be the unique multiplier,
so $e_{F,p}(\phi x,\phi y)=e_{E,p}(x,y)^m$. Existence follows
because the alternating forms on a two-dimensional vector space
span a line. Use the product polarization $\lambda$ on
$X=E^2\times F^2$. For $B\in\operatorname{Mat}_2(\F_p)$ satisfying
\begin{equation}\label{eq:sim}
                B^{\mathsf t}B=-m^{-1}I_2 ,
\end{equation}
put $\psi_B=B\circ\phi^{\times2}$ and let $K_B$ be its graph on
$E^2[p]$. The matrix acts on the two copies.

\begin{lemma}\label{lem:markedcount}
There are $2(p-\chi_p(-1))$ solutions to \eqref{eq:sim}.
Each $K_B$ is a maximal isotropic subgroup of $X[p]$ defined over
$\Q$. On $Y_B=X/K_B$ there is a principal polarization $\lambda_B$
over $\Q$ with $\pi_B^*\lambda_B=p\lambda$, where $\pi_B$ is the
quotient map.
\end{lemma}
\begin{proof}
Put $c=-m^{-1}$. The first column $(x,y)$ satisfies $x^2+y^2=c$.
The number of pairs is $p+\sum_x\chi_p(c-x^2)=p-\chi_p(-1)$.
Indeed $z^2=x^2-c$ has $p-1$ solutions $(x,z)$ by factoring
$(x-z)(x+z)=c$. Once the first column is chosen its orthogonal
complement is spanned by $(-y,x)$, of norm $c\ne0$. Precisely its
two signs work for the second column.

The product Weil pairing on the first two copies is transformed
through $\psi_B$ by the matrix $mB^{\mathsf t}B=-I_2$ on the
copy indices. Thus the two factors of the pairing on the graph
cancel. The graph has order $p^4$ and $X[p]$ has order $p^8$.
It is Galois stable by construction.

For the polarization statement embed the ground field in $\mathbb C$.
Write $X(\mathbb C)=V/\Lambda$ with unimodular Riemann form $H$
for $\lambda$. The quotient lattice $\Lambda_B$ contains $\Lambda$
with index $p^4$ and lies in $p^{-1}\Lambda$. On that larger lattice
$pH$ is integral precisely because its exponential on the graph
is the trivial pairing. Its determinant on $\Lambda_B$ is
$p^8/(p^4)^2=1$. It is positive in the Riemann form sense since
$p$ is positive. This gives a principal polarization. The rational
homomorphism $(\pi_B^\vee)^{-1}(p\lambda)\pi_B^{-1}$ is defined
over $\Q$. Its integrality over $\mathbb C$ implies integrality over
$\Q$ by divisibility of homomorphisms, since a multiple factors
through multiplication by its denominator exactly when it kills
the corresponding torsion. This proves descent and uniqueness.
\end{proof}

\subsection{One field and distinct marked points}
Set $L=49$ and $k=\Q(E[L],F[L])$. By the Weil pairing this field
contains $\mu_L$. The Galois action on the two modules gives
\[
 [k:\Q]\le D_0:=|\mathrm{GL}_2(\Z/L\Z)|^2.
\]
The field does not depend on $B$. Fix a symplectic marking
$\alpha:(\Z/L\Z)^8\to X[L]$ over $k$ for a fixed primitive root
$\zeta_L$. Thus the matrix of the exponents of the pairing is
$J=\left(\begin{smallmatrix}0&I_4\\-I_4&0\end{smallmatrix}\right)$.
Since $p$ is a unit modulo $L$, the maps
\[
 \alpha_B=\pi_B\alpha
   \begin{pmatrix}p^{-1}I_4&0\\0&I_4\end{pmatrix}
\]
are symplectic markings for $\lambda_B$. Indeed the quotient
multiplies the pairing exponents by $p$ and the last matrix
cancels this factor.

\begin{prop}\label{prop:distinct}
The marked principally polarized varieties $(Y_B,\lambda_B,\alpha_B)$
give $2(p-\chi_p(-1))$ distinct points of $\mathcal A_4(49)(k)$.
\end{prop}
\begin{proof}
Suppose a geometric polarized isomorphism $f:Y_B\to Y_C$
identifies the markings. Then
$f\pi_B=\pi_C$ on $X[L]$. The maps $\pi_B,\pi_C$ are rational,
and $\pi_B$ is an isomorphism on $L$-torsion. Consequently every
Galois conjugate of $f$ agrees with it on $Y_B[L]$, even though
the marking need not be rational over $\Q$.

For clarity, the group of polarized automorphisms is finite:
on integral homology it preserves the lattice and the positive
definite real metric derived from the polarization and the complex
structure. Each basis vector therefore has only finitely many
possible images. An automorphism acting trivially modulo seven
belongs to the torsion-free subgroup $1+7\operatorname{Mat}_8(\Z_7)$
on the Tate module. Indeed if $g=1+7^s A$ with $s\ge1$ and $A$
nonzero modulo seven, then for a positive integer $a$ prime to
seven the first nonzero term of $g^a-1$ has valuation $s$, and
raising to the seventh power increases that valuation by precisely
one, by the binomial theorem. Thus a nonidentity such matrix cannot
have finite order. The action on the Tate module is faithful, as is
also seen on complex homology. Applying this to $f^{-1}{}^\sigma f$
shows that $f$ descends to $\Q$.

The images of $E^2$ and $F^2$ in both quotients are embedded
copies, because both projections of each graph are injective.
Over $\Q$ the cross homomorphisms vanish. Clearing denominators
as in Lemma~\ref{gr:order} shows that $f$ carries the embedded
copies to their counterparts. On each it is an integral
$2$-by-$2$ matrix since $\End_\Q(E)=\End_\Q(F)=\Z$.
The restricted polarizations are $p$ times the product polarizations,
so each matrix $V$ satisfies $V^{\mathsf t}V=I_2$. It is a signed
permutation matrix. The marking identity forces both matrices
to be the identity modulo $49$, hence the identity over $\Z$.
It follows by addition that $f\pi_B=\pi_C$ on all of $X$.
The graphs coincide and $\phi$ is invertible, so $B=C$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{C}]
Part (i) follows from Lemma~\ref{gr:order}. Under (ii),
Proposition~\ref{prop:distinct} gives $2(p-1)\le U$ for a
nonisogenous pair with $p>17$. Thus $p\le1+\lfloor U/2\rfloor$.
Our choice of level $49>12\cdot4$ avoids all the residual primes
under consideration. The field may vary with the pair, so a
uniform bound in the indicated degree range is essential.
\end{proof}

\subsection{A smaller common field and more markings}
The preceding construction used one marking for each matrix $B$.
Two independent changes are available. We can reduce the degree of
the common field by taking account of the determinant and the
simultaneous sign. We can also vary the marking on $X[L]$ before
transport to the quotients. The main issue with this second change
is that the geometric isomorphism comparing two marked quotients need
no longer be defined over $\Q$. We bound all such comparisons at once.

\begin{prop}[The full symplectic action on markings]\label{prop:wblmany}
Put $R=\Z/49\Z$ and define
\[
 D_4=\frac{|\mathrm{GL}_2(R)|^2}{84}=278924131584,\qquad
 R_4=7^4\prod_{i=1}^4(7^{2i}-1).
\]
Under the hypotheses of Proposition~\ref{prop:distinct} there is
one number field $k_*$ containing $\Q(\zeta_{49})$ with
$[k_*:\Q]\le D_4$ for which
\[
 \#\mathcal A_4(49)(k_*)\ \ge\ 2R_4\big(p-\chi_p(-1)\big).
\]
Consequently a common bound $U_4$ on the number of points over
each field in this smaller degree range gives the cutoff
\[
        \max\left\{17,\ 1+\left\lfloor\frac{U_4}{2R_4}\right\rfloor\right\}.
\]
Only the conclusion about the cutoff requires a point bound.
\end{prop}
\begin{proof}
\emph{Step 1. The field of the marked points.}
Let $G$ be the image of the action on $E[L]\oplus F[L]$, with
$L=49$. It lies in
\[
 \mathcal D=\{(a,b)\in\mathrm{GL}_2(R)^2:\det a=\det b\}
\]
because both determinants are the cyclotomic character.
The determinant is surjective onto $R^\times$ on the full linear
group, so $|\mathcal D|=|\mathrm{GL}_2(R)|^2/42$.
The central subgroup $Z=\{(I,I),(-I,-I)\}$ lies in $\mathcal D$.
Take $k_*=k^{G\cap Z}$, with $k$ as in the proof above. Then
\[
 [k_*:\Q]=|G/(G\cap Z)|\le|\mathcal D/Z|=D_4 .
\]
Here $|\mathrm{GL}_2(R)|=7^4(7^2-1)(7^2-7)$ by reduction modulo
seven. This argument also covers $-I$ absent from the joint image.
Both elements of $Z$ have determinant one in each coordinate, hence
$k_*$ contains $\mu_L$.

Write $\mathcal S=\mathrm{Sp}(X[L],e_{\lambda,L})$ and
$T=\operatorname{diag}(p^{-1}I_4,I_4)$ over $R$.
For $g\in\mathcal S$ mark $Y_B$ by
\[
                  \alpha_{B,g}=\pi_B[L]\, g\,\alpha T .
\]
The marking is symplectic because $g$ preserves the original pairing.
It is defined over $k$. An element of $G\cap Z$ acts on $X[L]$ by
a scalar sign, hence carries the marking to itself or its negative.
In the second case multiplication by $-1$ on $Y_B$ identifies
the two marked objects. The geometric point of the fixed-pairing
moduli scheme is therefore fixed by $\Gal(\overline{\Q}/k_*)$.
This proves rationality over $k_*$ of the moduli point, even when
the given basis on the specified model requires $k$.

\emph{Step 2. A group containing all possible changes of marking.}
Let $A=\End_{\overline{\Q}}(X)$, endowed with the Rosati involution
$u^\dagger=\lambda^{-1}u^\vee\lambda$. It preserves $A$ since
$\lambda$ is principal. The reduction $A/49A\to\End(X[49])$
is injective. Indeed an endomorphism killing $X[49]$ factors through
$[49]$ by the universal property of the quotient. Under this map
the involution induces the adjoint for the Weil pairing. Thus
\[
 \mathcal H=\{u\in (A/49A)^\times:u^\dagger u=1\}
                 \ \subseteq\ \mathcal S.
\]
We claim that $|\mathcal H|\le7^{48}$. To see this, set
$r=\operatorname{rank}_{\Z}A$ and
$r_-=\dim_\Q\{u\in A\otimes\Q:u^\dagger=-u\}$.
Integral homology gives a faithful integral matrix representation
of $A$. After extension to $\mathbb R$ it remains injective and its
operators commute with the complex structure. Thus $A\otimes\mathbb R$
embeds in $\operatorname{End}_{\mathbb C}(\mathbb C^4)$, of real
dimension $32$. The Rosati involution is adjunction for the positive
Hermitian form of the polarization. Indeed adjunction for its
alternating part also gives adjunction for the real part by inserting
the complex structure. The space of skew-Hermitian matrices has real
dimension $4+2\binom42=16$. Hence $r\le32$ and $r_-\le16$.

The image of $\mathcal H$ modulo seven has at most $7^r$ elements.
Its kernel consists of $1+7v$, $v\in A/7A$, with $v^\dagger+v=0$.
The projectors $(1\pm\dagger)/2$ on $A\otimes\Z_7$ split this
lattice into direct summands. Reduction thus preserves their ranks,
so the kernel has order $7^{r_-}$. This proves the claim.

\emph{Step 3. Separating the cosets.}
Take one representative $g$ from each coset $\mathcal H g$ in
$\mathcal S$. Suppose that a geometric polarized isomorphism
$f:Y_B\to Y_C$ identifies $\alpha_{B,g}$ and $\alpha_{C,g'}$.
In the isogeny category put $u=\pi_C^{-1}f\pi_B$.
We have $pu\in A$ because $[p]$ on $X$ factors through $\pi_C$.
Also $u^\vee\lambda u=\lambda$, since both quotient maps
pull their polarizations back to $p\lambda$.
As $p$ is invertible in $R$, the reduction of $u$ is defined by
$p^{-1}(pu)\bmod49$ and belongs to $\mathcal H$. Cancelling
$\alpha T$ in the marking identity gives
\[
                 u[L]=g'g^{-1}.
\]
Thus $\mathcal H g'=\mathcal H g$, whence $g'=g$ by our choice.
Now $f\pi_B=\pi_C$ on $X[L]$, and the proof of
Proposition~\ref{prop:distinct} gives $B=C$. In particular no
vanishing of geometric cross homomorphisms has been assumed.
All geometric comparisons, including possible exchanges of
geometrically isogenous factors, were allowed in $\mathcal H$.
Only after cancellation do we use descent and the vanishing of
the cross homomorphisms over $\Q$.

\emph{Step 4. The index.}
The reduction $\mathrm{Sp}_8(R)\to\mathrm{Sp}_8(\F_7)$ is surjective.
For an arbitrary lift $M$ of a symplectic matrix write
$M^{\mathsf t}JM=J+7W$ with $W$ alternating modulo seven.
Right multiplication by $1+7V$ corrects the error when
$V^{\mathsf t}J+JV=-W$ modulo seven, which holds for
$V=-J^{-1}W/2$. The kernel is parametrized by symmetric matrices
$JV$, giving $7^{36}$ choices. Over $\F_7$, after choosing a
nonzero first vector in dimension $2i$, there are $7^{2i-1}$
partners pairing to one with it. Continue in the symplectic
orthogonal complement. This counts the symplectic bases and gives
\[
 |\mathcal S|=7^{36}\prod_{i=1}^4 (7^{2i}-1)7^{2i-1}
             =7^{52}\prod_{i=1}^4(7^{2i}-1).
\]
The index $[\mathcal S:\mathcal H]$ is at least $R_4$.
Multiply by the number of matrices in Lemma~\ref{lem:markedcount}
and use $p-\chi_p(-1)\ge p-1$ to obtain both conclusions.
\end{proof}

\begin{remark}[A limitation of the numerical implication]\label{rem:wblsharp}
Even the least possible bound $U_4$ for this entire moduli space
cannot give seventeen by the formula in Proposition~\ref{prop:wblmany}.
Indeed the reference $E_0$ is non-CM by the proof of
Proposition~\ref{prog:full}. Equip $E_0^4$ with its product
polarization. Its geometric polarized automorphisms are the signed
permutation matrices, of order $2^4 4!=384$. They act freely on
the symplectic markings by level rigidity. All those markings are
available over $\Q(E_0[49])$, of degree at most
$|\mathrm{GL}_2(R)|\le D_4$. Considering this single polarized
variety gives
\[
          U_4\ge \frac{|\mathrm{Sp}_8(R)|}{384},
       \qquad \frac{U_4}{2R_4}\ge\frac{7^{48}}{768}.
\]
This lower bound concerns the use of the total count in this
particular inequality. A count restricted to a more specific
geometric locus would require a separate analysis.
\end{remark}

\section{A uniform count on a fixed Siegel variety}\label{sec:geom}

For integers $h\ge1$ and $N\ge3$, choose a primitive $N$-th root of
unity $\zeta_N$ and put $k_N=\Q(\zeta_N)$. We use the fine moduli
space $\mathcal A_h(N)$ over $k_N$ of principally polarized abelian
varieties $(P,\lambda)$ of dimension $h$ equipped with an isomorphism
$\alpha:(\Z/N\Z)^{2h}\to P[N]$ satisfying
\[
 e_{\lambda,N}(\alpha(v),\alpha(w))
   =\zeta_N^{\,v^{\mathsf t}Jw},
 \qquad J=\begin{pmatrix}0&I_h\\-I_h&0\end{pmatrix}.
\]
This is the smooth quasi-projective Siegel moduli scheme with fixed
symplectic pairing. Over $\mathbb C$ its analytic space is the quotient
of the Siegel upper half-space by the principal congruence subgroup of
$\mathrm{Sp}_{2h}(\Z)$ of level $N$, so it is geometrically integral.
For this moduli interpretation see \cite[Ch.~I]{geomFC}.

We write $\mathrm U(h,N,D)$ for a finite integer bound satisfying
\begin{equation}\label{eq:geomU}
 \#\mathcal A_h(N)(F)\le\mathrm U(h,N,D)
 \quad\text{for all number fields }F\supset k_N,\quad [F:\Q]\le D.
\end{equation}
We may take the least such bound, with value zero when there are no
admissible fields. We refer to the existence of a bound in
\eqref{eq:geomU} as the count hypothesis. In applications many points
must be defined over \emph{one} field $F$ for each input. The union of
the sets in \eqref{eq:geomU} can be infinite.

By weak Bombieri--Lang over a number field $k$ we mean that for every
smooth projective geometrically integral $V/k$ of general type and
positive dimension, $V(k)$ is Zariski non-dense.
The following deduction of the count hypothesis is included to identify
the precise conditional input. For the strategy of using level
structures see Abramovich and V\'arilly-Alvarado \cite{geomAVA}.
\c{T}urca\c{s} \cite[Lemma~2.2]{geomTurcas} uses $(h,N)=(2,29)$ for
Serre's question. Goel \cite[Lemma~5.1 and Corollary~5.2]{geomGoel}
gives the arbitrary-dimensional count with $3\mid N$ for an application
to endomorphism rings. The divisibility condition can be omitted in
the count itself.

\subsection{Dominance after extension of the ground field}
The fibre power theorem is geometric. To make clear why a hypothesis
about points over one field suffices, we record the descent step for
dominant maps. A variety over a field of characteristic zero is said
to be of general type if a smooth projective model has big canonical
bundle. In this argument all subvarieties are taken with their reduced
structure.

\begin{lemma}\label{uam:conjugate}
Let $k$ be a number field satisfying weak Bombieri--Lang over $k$.
If a geometrically integral variety $W/k$ admits over $\overline k$
a dominant rational map onto a positive-dimensional variety of general
type, then $W(k)$ is not Zariski dense.
\end{lemma}
\begin{proof}
We first verify a geometric assertion. Over an algebraically closed
field of characteristic zero let $Z$ be an integral subvariety of
$V_1\times\cdots\times V_l$ which dominates every factor, each of
general type. Then $Z$ is of general type. We can take the factors
smooth and projective, replacing each by a smooth model and taking
the closure of the transformed subvariety. These replacements
preserve the function field of $Z$ by dominance. Induct on $l$,
the case $l=1$ being immediate. The image in the first $l-1$
factors has general type by induction. Resolve the maps and use Stein
factorization and resolution to obtain a smooth projective model $Y$
of $Z$ with maps
\[
             f:Y\longrightarrow B,\qquad h:Y\longrightarrow V_l,
\]
where $B$ is smooth projective and generically finite over that image,
and the general fibre $G$ of $f$ is smooth and connected.
Here and below the Stein base may be replaced by a smooth model
by resolving the graph of the induced rational map. A generically
finite dominant map in characteristic zero pulls a big canonical
bundle into the canonical bundle of the source by its nonzero
Jacobian, so $B$ has general type. If $f$ is generically finite
the same argument gives the claim.

Otherwise put $r=\dim G>0$, $a=\dim V_l$ and $b=\dim B$.
On the open set where $Y$ agrees with $Z$ the joint rational map
to the product is birational onto its image. Hence $h|_G$ is
generically finite onto its image and $r\le a$. The cotangent
sequence at the general fibre is
\[
 0\longrightarrow \mathcal O_G^{\,b}\longrightarrow
       \Omega_Y^1|_G\longrightarrow\Omega_G^1\longrightarrow0 .
\]
In its exterior power of degree $a$ the quotient retaining all $r$
vertical differentials is
$\bigwedge^{a-r}\mathcal O_G^{\,b}\otimes K_G$.
The composite from $(h|_G)^*K_{V_l}$ through this quotient is
nonzero. Indeed the differential of $h$ has rank $a$ at a general
point by dominance and its restriction to the vertical tangent space
has rank $r$. Evaluating on a vertical basis completed by $a-r$
other tangent vectors gives a nonzero determinant.
Projection to some summand therefore gives a nonzero map
$(h|_G)^*K_{V_l}\to K_G$. The source is big. In a decomposition
$mK_{V_l}\sim H+D$ with $H$ very ample and $D$ effective, the
general $G$ maps outside $D$ at its generic point by dominance of $h$,
and the pullback of $H$ is big by generic finiteness onto the image.
Thus $G$ is of general type. Additivity over a base of general type
\cite[Satz~III]{algVie} proves the assertion about $Y$.

Now choose a finite Galois extension $L/k$ defining the target,
a smooth projective model $V$ of it and the map $W_L\dashrightarrow V$.
Take all conjugates of the map over $k$, with their corresponding
conjugate targets. Their product on a common dense open descends
to a rational map over $k$ to the restriction of scalars of $V$.
Equivalently the product over $L$ carries the descent datum permuting
its labelled factors, effective by \cite[Tag~0CCH]{brStacks}.
Its image closure is geometrically integral and dominates every
factor after extending scalars, hence is of general type by the
geometric assertion. It has positive dimension. Apply weak
Bombieri--Lang over $k$ to a smooth projective model of the image.
On a dense open of $W$ the resulting dominant rational map is
defined over $k$ and carries $k$-points into that model's $k$-points.
The inverse image of their proper closure cannot be dense, proving
the lemma.
\end{proof}

\subsection{Uniformity over fields of bounded degree}
\begin{theorem}\label{thm:geomU}
Let $N>12h$. Weak Bombieri--Lang over $k_N$ implies the existence of
$\mathrm U(h,N,D)$ for every $D\ge1$.
\end{theorem}
\begin{proof}
By Brunebarbe \cite[Theorem~1.6 of the preprint]{geomBru}, every positive-dimensional
complex subvariety of $\mathcal A_h(N)_{\mathbb C}$ is of general type.
This means that a smooth projective model has big canonical bundle.
The same conclusion holds over $\overline{k_N}$, since the dimensions
of the spaces of pluricanonical forms on such a model are unchanged
by extending scalars to $\mathbb C$. Thus $\mathcal A_h(N)$ is
geometrically Mordellic in the sense of
\cite[Definition~1.4]{geomAV}.

Apply the uniformity theorem of Abramovich and Voloch
\cite[Theorem~1.7]{geomAV} to the family
$\mathcal A_h(N)\to\operatorname{Spec} k_N$. We detail its two inputs.
The required fibered power statement is Abramovich's theorem
\cite[Theorem~0.1]{geomAbr}. For a fixed geometrically Mordellic
variety the arithmetic argument needs the weak Lang property only
for the base field, as observed by Bresciani
\cite[proof of Theorem~B]{geomBre}. The geometric Lang conjecture
used elsewhere in that proof is unnecessary here, since the geometric
hypothesis has already been verified by Brunebarbe.
In particular, at the step where the high fibre powers admit
dominant maps after extension of scalars, Lemma~\ref{uam:conjugate}
supplies the required non-density over the base field. Geometric
maps first constructed over $\mathbb C$ may be spread out and
specialized over $\overline{\Q}$ as detailed in the geometric
search in Section~\ref{sec:algorithm}. The weak Lang
property for integral varieties follows from our formulation. In the
geometrically integral case, restrict to a common dense open subset
with a smooth projective model. In the other case, the geometric
irreducible components are transitively permuted. A smooth rational
point would lie on a unique component, forcing that component to be
Galois invariant. Thus all rational points lie in the proper singular
locus.

Here is the field-degree step in more detail. It explains why no
exceptional set must be chosen uniformly as the field varies.
Write $X=\mathcal A_h(N)$ and fix $r\ge1$. For an affine chart
$V\subset X$ use the open parameter space of monic degree-$r$
polynomials $P$ with nonzero discriminant over $k_N$. Writing
each coordinate of $V$ as a polynomial of degree $<r$ and imposing
its equations modulo $P$ gives a family whose fibre over a
$k_N$-rational parameter has rational points
$V(k_N[T]/(P))$. Geometrically the fibres are products of $r$
copies of $V$, by the Chinese remainder theorem. Such a product
is geometrically Mordellic. In fact, for any positive-dimensional
irreducible subvariety take the closures of its projections,
discarding the constant ones. It dominates each retained closure,
which is of general type. The geometric assertion in the proof of
Lemma~\ref{uam:conjugate} applies to this product of closures.

We can now use the family version \cite[Theorem~1.5]{geomAV} over
the one base field $k_N$. Its geometric step uses sufficiently high
fibre powers as above. The arithmetic step uses non-density over
$k_N$ on components admitting the indicated geometric dominant
maps, precisely the conclusion of Lemma~\ref{uam:conjugate} for
geometrically integral components. Components permuted nontrivially
by Galois contribute rational points only on their intersections.
The resulting bound for this chart is independent of $P$.
Every degree-$r$ field extension occurs by the primitive element
theorem. Summing over a finite affine cover gives the fixed-variety
instance of \cite[Theorem~1.7]{geomAV}. This is a qualitative argument.
Section~\ref{sec:algorithm} gives a separate effective recursion
under the quantitative hypothesis.

It follows that for each $r\ge1$ a single bound $U_r$ works for all
extensions $F/k_N$ of degree $r$. Taking the maximum of $0$ and the
$U_r$ for $1\le r\le D/[k_N:\Q]$ proves \eqref{eq:geomU}.
The argument is ineffective and uses weak Bombieri--Lang without
a restriction on the dimension of the auxiliary varieties.
\end{proof}

\section{Arithmetic hypotheses for the Siegel count}\label{sec:bridge}

We isolate three sufficient inputs for \eqref{eq:geomU}. The first is an
inequality for rational points, the second is a statement about
pluricanonical forms and the third is an affine counting assertion.
We spell out the hypotheses so that the deductions can be used
independently of the status of the December 2026 announcements.

\subsection{An empty boundary and a fixed ground field}
For a number field $k$, consider the following instance of Vojta's
inequality, written with logarithmic Weil heights. For every smooth
projective geometrically integral $V/k$ of general type and dimension
$n>0$, every very ample $H$ and every $\epsilon>0$, there are
a proper closed subset $Z\subset V$ and a real constant $C$ with
\begin{equation}\label{eq:bridgeV}
 h_{K_V}(P)\le \epsilon h_H(P)+C
 \qquad(P\in V(k)\setminus Z).
\end{equation}
Here $K_V$ denotes the canonical divisor. In the truncated inequality
\cite[Conjecture~24.3(b)]{brVojta} take degree one over $k$ and empty
boundary. The counting term vanishes and the discriminant term is
constant, zero under the relative normalization. Finitely many
exceptions can be absorbed in $C$. The same specialization applies to
the inequality described in \cite{brOAI} in its usual geometric meaning.

\begin{prop}\label{prop:bridgeV}
The assertion \eqref{eq:bridgeV} implies weak Bombieri--Lang over $k$.
In fact, for each $V$ one very ample $H$ and one sufficiently small
positive $\epsilon$ suffice.
\end{prop}
\begin{proof}
By bigness there are an integer $m>0$ and an effective divisor $B$
with $mK_V\sim H+B$ \cite[Proposition~9.12]{brVojta}.
Outside $\operatorname{Supp} B$ the height of $B$ is bounded below.
The height machine therefore gives $m h_{K_V}\ge h_H-O(1)$ there.
Take $\epsilon<1/m$ in \eqref{eq:bridgeV}. Off $Z\cup\operatorname{Supp} B$
we have $(1-m\epsilon)h_H\le m C+O(1)$, so Northcott's theorem
\cite[Theorem~9.10]{brVojta} leaves only finitely many rational points.
Adding them to the excluded set preserves properness since $V$ is
irreducible of positive dimension.
\end{proof}

This implication concerns all positive dimensions. An inequality
restricted to curves or to the three-pointed projective line does
not supply the instances used in this proof. Conversely, finiteness
outside an exceptional locus suffices as soon as its Zariski closure
is proper. Finiteness outside an unspecified union of exceptional
subvarieties alone would leave that issue open.

\begin{cor}[The rational ground field suffices for the count]\label{cor:bridgeQ}
For $N>12h$, weak Bombieri--Lang over $\Q$ alone implies
\eqref{eq:geomU} for every $D$. In particular \eqref{eq:bridgeV}
over $\Q$ suffices.
\end{cor}
\begin{proof}
The fixed-pairing variety $X=\mathcal A_h(N)$ admits a model over
$\Q$. For $\sigma_a(\zeta_N)=\zeta_N^a$, the conjugate variety
uses the pairing with $\zeta_N^a$. The map from $X$ to this conjugate
precomposes the marking with $T_a=\operatorname{diag}(aI_h,I_h)$.
Indeed $T_a^{\mathsf t}JT_a=aJ$ over $\Z/N\Z$.
These isomorphisms satisfy the cocycle condition because the matrices
are constant and $T_a T_b=T_{ab}$. The descent datum is effective by
quasi-projectivity \cite[\S39.25]{brStacks}. The descended variety
$X_0/\Q$ has the same geometric subvariety property as $X$.
Apply the fixed-variety argument of Theorem~\ref{thm:geomU} to
$X_0$ over $\Q$, using \cite[Theorem~1.7]{geomAV},
\cite[Theorem~0.1]{geomAbr} and \cite[proof of Theorem~B]{geomBre}.
Over every $F\supset k_N$, the chosen identification over $k_N$
gives $X_0(F)\simeq X(F)$. This argument descends the moduli variety.
It requires no general transfer of weak Bombieri--Lang from $\Q$
to finite extensions.
\end{proof}

In particular $49>12\cdot4$, so Corollary~\ref{cor:bridgeQ}
supplies hypothesis (ii) of Theorem~\ref{C} from weak
Bombieri--Lang over $\Q$. No bound on the dimension of the
auxiliary varieties in that conjecture has been imposed.

The same deduction supplies the smaller-degree bound $U_4$ of
Proposition~\ref{prop:wblmany} by taking $(h,N,D)=(4,49,D_4)$.
The count must be independent of the field $k_*$ attached to the
pair. Its existence follows here without a uniform discriminant
bound on those fields.

\subsection{The pluricanonical hypothesis}
The target \texttt{BombieriLangBound} in \cite{brAAC} has two
conjuncts. The first is the qualitative assertion
\texttt{BombieriLang}. The second is a quantitative assertion
\texttt{BombieriLangWith} for a specified function. The enclosing
statement file defines a further predicate
\texttt{LangVojtaFiniteness} outside that conjunction. The
qualitative argument uses only the first conjunct. It does not
require the additional predicate or the separate affine counting
assertion discussed below.

The first conjunct is the following implication. Let a homogeneous prime ideal $I$ over
a number field $k$ define a nonempty projective variety $V$. Let $K$
be the field generated over $k$ by ratios of its homogeneous
coordinates with nonzero denominator at the generic point. Suppose
$\operatorname{trdeg}_k K=n>0$ and there are $n+1$ rational
$m$-pluriforms $\omega_0,\ldots,\omega_n$ of top degree with
$\omega_0\ne0$ and algebraically independent ratios $\omega_i/\omega_0$
for $1\le i\le n$. Require regularity of all forms on every proper
valuation subring of $K$ containing $k$ whose residue field contains
$n-1$ algebraically independent elements over $k$. This is the
valuation test in \texttt{IsDivisorial}, since a polynomial in lifts
has unit value exactly when its residue is nonzero.
Then, for each number field $F\supset k$, some homogeneous polynomial
outside $I$ vanishes on all projective $F$-points of $V$.
We denote this implication by $(\mathrm P)$. We only need its case
$F=k$.

\begin{lemma}\label{lem:bridgeForms}
Let $V$ be smooth, projective and integral of general type over a
characteristic-zero field $k$, with $n=\dim V>0$. Such forms exist
over $k$ and satisfy the required regularity at \emph{every} valuation
ring of $K=k(V)$ containing $k$.
\end{lemma}
\begin{proof}
Take $mK_V\sim H+B$ as above. In a projective embedding by $H$ choose
a nonzero coordinate section $s_0$. Ratios to $s_0$ generate $K$,
so we can select $s_1,\dots,s_n$ with $z_i=s_i/s_0$ algebraically
independent. Multiplication by the section cutting out $B$ gives the
forms $\omega_i$, with ratios $z_i$.
For a valuation ring $R\subset K$ containing $k$ with fraction field
$K$, properness gives a centre $x$ on $V$ and
$\mathcal O_{V,x}\subset R$ \cite[Tag~0BX5]{brStacks}.
Smoothness lets us choose $u_j\in\mathcal O_{V,x}$ whose differentials
are a basis at $x$, by choosing a basis among generators modulo the
maximal ideal and using local freeness. Thus
\[
 \omega_i=c_i(du_1\wedge\cdots\wedge du_n)^{\otimes m},
 \qquad c_i\in\mathcal O_{V,x}\subset R .
\]
This single term is an allowed expression in \texttt{IsRegularOn}
of \cite{brAAC}, which permits finite sums of such tensors.
\end{proof}

\begin{cor}\label{cor:bridgeP}
Assumption $(\mathrm P)$ implies weak Bombieri--Lang in every
positive dimension over number fields. Its restriction to $k=F=\Q$
already suffices for \eqref{eq:geomU} when $N>12h$.
\end{cor}
\begin{proof}
Use a projective embedding and its homogeneous prime ideal. The
coordinate-ratio field is $k(V)$ by the affine chart with denominator
$s_0$. Apply Lemma~\ref{lem:bridgeForms} and $(\mathrm P)$. The
polynomial supplied cuts out a proper closed subset, since it lies
outside the defining ideal. Now use Corollary~\ref{cor:bridgeQ}.
\end{proof}

\subsection{An alternative count from affine equations}
We next assume the \texttt{Count} conjunct of
\texttt{UniformBombieriLang.Statement} in \cite{brCount}. Denote by
$A(i,j)$ the Ackermann function with $A(0,j)=j+1$,
$A(i+1,0)=A(i,1)$ and $A(i+1,j+1)=A(i,A(i+1,j))$.
The following bound depends on a presentation of the moduli variety.

\begin{cor}\label{cor:bridgeCount}
Let $N>12h$ and cover $\mathcal A_h(N)$ by $b$ affine opens over
$k_N$, each presented as a closed subvariety of affine space.
Let $\sigma$ bound $D$, the ambient dimensions and the total degrees
of all defining equations. Under the stated \texttt{Count} hypothesis
one may take
\[
                  \mathrm U(h,N,D)=b\,A(23,\sigma+1).
\]
The same bound holds for finitely generated fields $F\supset k_N$
of degree at most $D$ over a purely transcendental extension of $\Q$.
\end{cor}
\begin{proof}
Embed $F$ in $\mathbb C$ and take the image of a transcendence basis
as the independent set in \texttt{Uniformly} of \cite{brCount}.
For number fields take the empty set. In one chart, any tuple over a
field extension of $\mathbb C$ satisfying all polynomial relations of
the chart defines a prime ideal by evaluation. The field generated
by the tuple over $\mathbb C$ is the function field of the corresponding
irreducible subvariety. If positive-dimensional it has a smooth
projective model of general type by Brunebarbe
\cite[Theorem~1.6 in the preprint]{geomBru}.

To check \texttt{GeneralType} of \cite{brCount}, use the $z_i$ of
Lemma~\ref{lem:bridgeForms} on this model. Their dual derivations
$\partial_i$ exist since the function field is finite separable over
$\mathbb C(z_1,\dots,z_n)$. Write
$\omega_0=g(dz_1\wedge\cdots\wedge dz_n)^{\otimes m}$.
For each discrete valuation ring containing $\mathbb C$ the local
description in the lemma gives
\[
 g=c_0\det(\partial_i u_j)^m,\qquad
 g z_l=c_l\det(\partial_i u_j)^m .
\]
These are exactly the determinant conditions in \texttt{Regular}.
For dimension zero the field is $\mathbb C$ and one uses the empty
basis, the empty determinant one and $g=m=1$.
Thus \texttt{Count} bounds the $F$-points of the chart by
$A(23,\sigma+1)$. Sum over the cover.
\end{proof}

\subsection{Scope of the external checks}
As of December 14, 2026, Sutherland's verification reports
\cite{brCheck} list successful comparisons and kernel checks for
the Alp\"oge--Anonymous--Claude target \texttt{BombieriLangBound}.
For \texttt{UniformBombieriLang.Statement} they record limitations
of two bundled checkers, successful newer builds and a successful
comparator run with a reduced set of external kernels.
For the separate OpenAI release \cite{brOAI}, the report \cite{brOCheck}
records successful kernel replays and a strict comparator mismatch
in auxiliary proof terms for each of the three Vojta challenges.
The reports distinguish checking a formal statement from identifying
its mathematical content. We have given the mathematical reductions
above and have not replayed the external proof libraries.
The consequences of weak Bombieri--Lang in
\cite{geomTurcas,geomGoel} are downstream implications.
The count in Corollary~\ref{cor:bridgeCount} uses its own stated
hypothesis and requires the chart data for numerical evaluation.

\section{A computable count from the second conjunct alone}\label{sec:algorithm}

The second conjunct of \texttt{BombieriLangBound} in \cite{brAAC}
is \texttt{BombieriLangWith} for
$G(u)=\operatorname{ack}(17,u+5)$. It bounds a height in terms of
a field discriminant. That discriminant is unbounded even in degree
two. We give a reduction which uses the inequality only over fixed
auxiliary number fields. It does not require the separate affine
counting assertion.

\begin{theorem}[An algorithm from equations]\label{thm:algorithm}
Assume the second conjunct above. Let $X$ be a variety over a number
field $k$ such that every positive-dimensional irreducible locally
closed subvariety of $X_{\mathbb C}$ is of general type, for a fixed
embedding of $k$. Given a presentation of $k$, equations over $k$
for a finite affine cover of $X$, and $d\ge1$, an algorithm returns
an integer $U$ with
\[
                    \#X(F)\le U\qquad([F:k]\le d).
\]
In particular, for $N>12h$ it computes an admissible bound in
\eqref{eq:geomU} from affine charts of $\mathcal A_h(N)$ over $k_N$.
The geometric property is an input hypothesis. The algorithm does
not test it or find equations for a moduli problem.
\end{theorem}

\subsection{A computable proper exceptional set}
We first treat a fixed smooth projective geometrically integral
$V\subset\mathbb P^M_L$ of general type over a number field $L$,
of dimension $n>0$. An embedding, its homogeneous prime ideal and
the following finite data will suffice. Write $x_i$ for the homogeneous
coordinates. Choose a chart $x_b\ne0$ meeting $V$, an integral
primitive element $\theta$ of $L/\Q$ and $n$ coordinate ratios
$t_j=x_{T(j)}/x_b$ forming a transcendence basis of $L(V)/L$.
The tuple $w$ consists of $\theta$ and all $x_i/x_b$. The $t_j$ are
algebraically independent over $\Q$, and each entry of $w$ is
algebraic over $\Q(t_1,\ldots,t_n)$.

Choose $n+1$ global $m$-pluricanonical forms as in
Lemma~\ref{lem:bridgeForms}, with first form nonzero and independent
ratios. Since the extension of $L(t_1,\ldots,t_n)$ is separable, these
forms have expressions
\[
 \omega_i=f_i(dt_1\wedge\cdots\wedge dt_n)^{\otimes m},
 \qquad f_i\in L(V).
\]
Regularity at the valuation rings in \texttt{BigDivisorial} follows
from the local calculation in that lemma, independently of the choice
of the $t_j$. We can take $g\ge M+m$ so large that the following two
conditions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Each $w_i$ satisfies a nonzero polynomial in $(w_i,t)$ over
$\Z$ of total degree at most $g$ and sum of absolute coefficients
at most $2^g$.
\item Each $f_i$ is a quotient of two integer polynomials in $w$
with these bounds and nonvanishing denominator at the generic point.
\end{enumerate}
For (i) clear denominators in the algebraic relations. For (ii)
use $L(V)=\Q(w)$. The certificates can be found by enumeration and
tested by polynomial reduction in the function field. These are
the conditions \texttt{AlgOfSize} and \texttt{QuotOfSize} of
\cite{brAAC}.

Write $a=[L:\Q]$ and let $\delta$ be the absolute discriminant of
the minimal polynomial of $\theta$. On applying the second conjunct
with both number fields equal to $L$, each $P\in V(L)$ in the chart
satisfies at least one of the following conditions.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $H(t(P))=0$ for a nonzero integer polynomial of total degree
at most $G(g)$ and sum of absolute coefficients at most $2^{G(g)}$.
\item Its absolute logarithmic projective height satisfies
\[
 h(P)\le G(g+a)(1+\log|\operatorname{disc}L|)
       \le B:=G(g+a)(1+\delta).
\]
\end{enumerate}
The normalization in (b) is the logarithm of the product of the local
maxima, divided by $a$. Complex places count twice and a finite
place $\mathfrak p$ has absolute value
$(\#\kappa(\mathfrak p))^{-v_{\mathfrak p}(\,\cdot\,)}$
\cite{algHeight}. The order $\Z[\theta]$ has discriminant divisible
by the field discriminant. The integer $B$ avoids rounding logarithms.

The list in (a) is finite and effective. In (b) the height of
$\alpha=t_1(P)$ is at most $B$ by projection to the two coordinates.
If its primitive minimal polynomial has degree $j\le a$, the product
of the absolute leading coefficient and $\prod_\nu\max(1,|\alpha_\nu|)$
over the conjugates is $\exp(j h(\alpha))$ by the product formula.
Thus all coefficients have absolute value at most $2^a3^{aB}$ by
the elementary symmetric function formulas. List all nonzero integer
polynomials of degree at most $a$ within that box and use their
zero sets in $t_1$. Homogenize the two lists with $x_b$, and add
the hyperplane $x_b=0$. This computable finite union contains $V(L)$
and is proper on $V$ by algebraic independence and irreducibility.
We never need to decide whether a real height equals a threshold.

\subsection{Effective operations and the geometric search}
All geometric operations below take place over $\overline{\Q}$ with
algebraic numbers specified by polynomials and isolating data. A finite
collection of coefficients is always contained in a computable number
field. We describe the searches to distinguish an algorithm from a
nonconstructive choice of exceptional loci.

We use elimination and Gr\"obner bases \cite{algCLO}. Constructible
sets are finite Boolean combinations of polynomial equalities.
Quantifiers over the algebraic closure can be eliminated one variable
at a time. For a conjunction of equations and inequations, multiply
the inequations together and compute the gcd of the univariate
equations, branching on vanishing leading coefficients. A constant
nonzero gcd excludes a common root. For a nonconstant gcd, a common
root avoiding the inequation polynomial exists exactly when the
squarefree part of the gcd does not divide that polynomial. If all
equations vanish identically one tests that the inequation polynomial
is nonzero.
Closures are computable by adjoining inverses for inequations and
eliminating. The parameter locus where a constructible fibre has
dimension at least $j$ is also computable. Some projection on $j$
coordinates must be dense, by selecting algebraically independent
coordinates on a component of its closure. Conversely such density
suffices. After elimination, a finite union of basic constructible
sets in affine $j$-space is dense exactly when one piece has all its
equations identically zero and the product of its inequation polynomials
nonzero. The case $j=0$ tests nonemptiness.

For clarity, geometric irreducible components can even be found by
search. Enumerate finite lists of closures of rational images of
irreducible affine hypersurfaces, allowing points, until their union
equals the given closed set. Irreducibility of a single polynomial is
decidable by testing for factorizations of bounded degree over the
algebraic closure. Image ideals are obtained by eliminating from graphs
on the open where denominators are nonzero. Every irreducible variety
is birational to such a hypersurface by a transcendence basis and the
primitive element theorem, so the search terminates. Remove repetitions
and contained members. Projective computations may use affine charts
and projective closure.

Suppose now a geometrically irreducible variety $W$ over
$\overline{\Q}$ dominates by a rational map a positive-dimensional
variety of general type. We can find a proper closed subset containing
all its points whose ambient coordinates belong to $k$. Enumerate
number fields $L$ containing $k$ and the coefficients for $W$, smooth
projective geometrically integral targets $V/L$, dominant rational
maps $W\dashrightarrow V$ over $L$, and the data of the preceding
subsection. One can check geometric integrality as above, smoothness
by the Jacobian criterion, and dominance by eliminating from the graph.
For the forms use a finite cover by principal opens in affine charts
with differential bases given by nonzero Jacobian minors. On each open
give the coefficient of the tensor power of the basis wedge as a
regular fraction. Check coverage, nonvanishing of denominators, equality
at the generic point under change of basis, and independence of the
ratios by elimination. These checks certify global regular forms.
Existence follows by passing to a smooth projective model of the
target in characteristic zero, using Lemma~\ref{lem:bridgeForms}
and taking a finite field of definition of the geometric data. If
working first over $\mathbb C$, spread the target, map, forms and
the source open over a finitely generated $\overline{\Q}$-algebra.
After shrinking, smoothness, geometric integrality and dominance
persist, the last by constructibility of the image and fibre dimension.
Independence of the ratios persists by the same dominance test for
the map given by those ratios. A closed point then gives geometric
data over $\overline{\Q}$. Only after this step are $\theta$ and $g$
chosen.
Pull back the proper exceptional set for $V(L)$ on the domain of
the map, take its closure and include the complement of the domain.
Dominance makes the result proper. In particular the discriminant
used above is that of a fixed auxiliary field, independent of the
points to be counted.

\subsection{A dimension recursion for families}
Let $B$ and $Y\subset B\times\mathbb A^u$ be constructible over
$\overline{\Q}$, with $B$ in affine space. Assume every positive-dimensional
irreducible locally closed subvariety of each complex fibre is of
general type. For a constructible set $T$ write $T[k]$ for the tuples
in $T$ with coordinates in $k$, even when its equations have larger
field of definition. We bound $\#S_b$ for all $b\in B[k]$, where
$S_b=Y_b[k]$. Recurse lexicographically on
\[
           (r,c)=(\max_b\dim Y_b,\dim B),\qquad \dim\varnothing=-1 .
\]
Empty inputs give zero. For $r=0$ search for an integer $U$ for which
no geometric fibre contains $U+1$ distinct points. This is a test
over the algebraic closure. Termination follows, for example, by
eliminating onto each coordinate. In a finite univariate fibre each
nonempty basic piece has a nonzero equation, so the sum of the degrees
in its finite description bounds the number of values. Multiply the
bounds for the coordinate projections.

For $r>0$ search for $m\ge1$ and a constructible $Z\subset Y_B^m$
such that
\begin{equation}\label{eq:algZ}
 \dim Z<c+mr,\qquad S_b^m\subset Z_b\quad(b\in B[k]).
\end{equation}
Here the second property follows from certificates and is never used
as a decision test. For each $m$ take the components of the closure of
$Y_B^m$. Include all of dimension less than $c+mr$ in the exceptional
set. On each component of dimension $c+mr$ seek a dominant map and
the preceding certificates. Run the searches for different $m$ in
parallel by increasing a common bound on the lengths of the data.
Once all top components at one $m$ are treated, intersect the union
of the exceptional sets with $Y_B^m$.

We justify termination also for reducible fibres. A component of
dimension $c+mr$ must dominate a component of the base closure of
dimension $c$. At its geometric generic point it uses only components
of fibre dimension $r$, since each of the $m$ factors has dimension
at most $r$. After shrinking the base, take the reduced union of
the dominating components of the closure of $Y$ of relative dimension
$r$. Their general geometric fibre components meet the given
constructible set in dense opens, so are of general type.
Consequently every dominant component of a sufficiently high fibre
power of that union dominates a positive-dimensional variety of
general type, by \cite[Proposition~2.1]{geomAV} and
\cite[Theorem~0.1]{geomAbr}. To recall the reason, after separating
the geometric generic components by the finite cover of the base
parametrizing a choice of component, a sufficiently long tuple uses
one component sufficiently often. Projection to those entries
dominates the corresponding power over that cover. The component
label is recovered generically from any one of those entries, on
the open where components are disjoint. One can take smooth projective
models over a smaller open before applying the fibre power theorem.
There are finitely many base components, so one $m$ suffices.
This proves the existence of the required certificates.

The bad base locus $\{b:\dim Z_b\ge mr\}$ has dimension $<c$ by
\eqref{eq:algZ}. Recurse there on the restriction of $Y$.
On its complement define constructible sets of prefixes
\[
 D_i(b)=\{v\in Y_b^i:\dim\{w\in Y_b^{m-i}:(v,w)\in Z_b\}
                             \ge (m-i)r\},\quad 0\le i\le m .
\]
Then $D_0(b)$ is empty and $D_m(b)=Z_b$. For each $1\le i\le m$
use the new base of pairs $(b,v)$ with
$v\in Y_b^{i-1}\setminus D_{i-1}(b)$, and the new fibres
\[
                 Y'_{b,v}=\{x\in Y_b:(v,x)\in D_i(b)\}.
\]
They have dimension less than $r$. Otherwise the completion locus
over $v$ would have dimension at least $r+(m-i)r$, a contradiction.
These subfamilies inherit the geometric hypothesis and admit recursion
even when their base dimension increases. For $b\in B[k]$ with
$S_b\ne\varnothing$ choose the least $i$ with $S_b^i\subset D_i(b)$.
There exists $v\in S_b^{i-1}\setminus D_{i-1}(b)$, using the empty
tuple for $i=1$. The entire $S_b$ lies in $Y'_{b,v}[k]$. Thus taking
the maximum of the recursive bounds suffices. No rational tuple
has to be found by the algorithm. Every branch decreases $(r,c)$,
and there are finitely many branches at each step.

\subsection{Putting all fields of a given degree into one family}
\begin{proof}[Proof of Theorem~\ref{thm:algorithm}]
For an affine chart $U\subset\mathbb A^u_k$ and $1\le j\le d$ let
the base parametrize monic polynomials $P$ of degree $j$ with
nonzero discriminant. Substitute for each coordinate of $U$ a
polynomial of degree $<j$ in $T$ with variable coefficients.
Equate to zero all remainder coefficients of the defining equations
modulo $P(T)$. Over each $k$-point $P$ the resulting fibre has
$k$-points in bijection with $U(k[T]/(P))$. Every degree-$j$
field occurs by the primitive element theorem.

Over $\mathbb C$ each fibre is isomorphic to $U_{\mathbb C}^j$.
The geometric property is preserved by products, as used in
\cite[proof of Theorem~1.7]{geomAV}. Indeed project an irreducible
subvariety to one factor and take smooth projective models. The image
and the general fibre components are of general type by induction
when positive-dimensional. Apply additivity over a base of general
type \cite[Satz~III]{algVie} after Stein factorization, using that
a generically finite cover of a variety of general type is of general
type. Constant projections and zero-dimensional fibres give the
immediate cases. Thus the preceding recursion applies. Sum the bounds
over the charts and take the maximum over $j$.
For the Siegel variety use \cite[Theorem~1.6 in the preprint]{geomBru}
and take $d=\lfloor D/[k_N:\Q]\rfloor$, returning zero if $d=0$.
\end{proof}

The conclusion gives a terminating procedure on the promised inputs.
It gives neither a practical running time nor a numerical value in
the absence of chart equations. The use of the second conjunct is
confined to obtaining computable proper exceptional sets over fixed
number fields.

\section{Two applications of arithmetic point bounds}
We record the inputs for two distinct deductions about elliptic
curves. The first uses the discriminant of an order. The second
counts points on the marking space directly.

\subsection{From a geometric hypothesis to the integral orders}
\label{route:goel}

For the argument through endomorphism rings we use the following
form of weak Bombieri--Lang, abbreviated here as $\mathrm{WBL}_{\rm nf}$.
For every number field $k$ and every smooth projective geometrically
integral variety $V/k$ of positive dimension with big canonical bundle,
the Zariski closure of $V(k)$ is proper in $V$. There is no upper
bound on the dimension of $V$ in this assumption.

\begin{prop}[Conditional application of Goel's preprint]\label{route:goelprop}
Assume $\mathrm{WBL}_{\rm nf}$ and use the implication of
\cite[Conjecture~1.1 and Theorem~1.2]{geomGoel}. Then there is a
single upper bound on the primes $p$ at which a pair of elliptic curves
over $\Q$ in different $\Q$-isogeny classes can have isomorphic
$p$-torsion Galois modules.
\end{prop}
\begin{proof}
Use the ground-field conclusion of the cited theorem with dimension
$g=2$ and degree bound $d=1$. It gives a finite list of isomorphism
classes of the \emph{integral} rings $\End_{\Q}(A)$ for arbitrary
abelian surfaces $A/\Q$. In particular it covers the graph quotients
of Lemma~\ref{gr:order}, regardless of the multiplier of the
torsion isomorphism. By that calculation, two different
exceptional primes give
orders of different discriminants. Only finitely many such primes
can therefore occur, even as both elliptic curves vary. Taking the
maximum of this finite set together with $1$ gives the assertion.
\end{proof}

Here the cited implication is an external mathematical input.
We record how the hypotheses enter its proof, since both the
choice of trace and the passage to arbitrary surfaces matter.
For an abelian variety $B/\Q$ write $\delta(B)$ for the absolute
determinant of the pairing $(u,v)\mapsto \operatorname{Tr}(uv)$
on $\End_{\Q}(B)$, using the trace on
$H_1(B(\mathbb C),\Q)$. On a graph quotient from a nonisogenous
pair the operator $(a,b)$ has homology trace $2a+2b$, twice the
regular trace on $\Q\times\Q$. The rank of this order is two, so
the two discriminants are related by
\[
 \delta(A)=4\,\bigl|\operatorname{disc}_{\rm reg}(\End_\Q(A))\bigr|
          =4p^2 .
\]
The rational algebra alone is constant throughout this construction.

For clarity, one may stop the argument of \cite{geomGoel} at
the discriminant bound. Here is its specialization.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Zarhin's trick gives a principal polarization over $\Q$ on
$P=(A\times A^\vee)^4$ of dimension $a=16$. Let $e$ denote projection
onto the first copy of $A$ followed by inclusion. The idempotent
$x\mapsto exe$ on $\End_{\Q}(P)$ is self-adjoint for the trace
pairing by cyclicity. Its image is the copy of $\End_{\Q}(A)$
acting by zero on the complementary factors. The integral lattice
splits orthogonally into image and kernel. The trace on the image
has multiplicity one and both restrictions are nondegenerate.
Consequently $\delta(A)\mid\delta(P)$, as in \cite[\S6]{geomGoel}.
\item Write $r=\operatorname{rank}_{\Z}\End_{\Q}(P)$. The lower
bound for the number $U$ of classes of principal polarizations on
$P^3$ in the product genus, up to ground-field automorphisms,
in \cite[Theorem~1.3]{geomGoel} gives
\[
 \delta(P)\le (2a)^r(4U^2-1)^{r(r-1)}.
\]
Here the relevant classes admit local isometries over the completed
endomorphism orders. No upper bound on the number of polarizations
in terms of $\delta(P)$ is needed. For the graph quotients one even
has $r=128$, since $P$ is $\Q$-isogenous to $E^8\times F^8$
and the rational endomorphism algebra over $\Q$ is the product of
two copies of $\operatorname{Mat}_8(\Q)$.
\item Take $N=3^6=729>12\cdot48$ and $L=\Q(P[N])$. Then
$\Q(\zeta_N)\subset L$ and $[L:\Q]\le
|\operatorname{GL}_{32}(\Z/N\Z)|$. The local isometries at $3$
transport a single level marking to the different polarizations,
giving $U$ distinct points over this \emph{one} field on the fixed
Siegel moduli variety $\mathcal A_{48}(N)$. For injectivity, a
geometric isomorphism preserving these markings acts on level $N$
as the reduction of a ground-field integral endomorphism of
$P^3$. Its Galois conjugates therefore have the same action on
level $3$. A polarized automorphism trivial on level $3$ is the
identity, so this isomorphism descends to $\Q$
\cite[Lemma~5.3 and Proposition~5.4]{geomGoel}.
\item The geometric input at full level and $\mathrm{WBL}_{\rm nf}$
give a bound $C$ for the number of points on that moduli variety
over each field in this degree range
\cite[Lemma~5.1 and Corollary~5.2]{geomGoel}. Finiteness over
one predetermined field is insufficient since $L$ varies.
We obtain $4p^2\le 32^{128}(4C^2-1)^{128\cdot127}$, taking
$C\ge1$. This calculation identifies the missing numerical input.
It provides no reason for a cutoff of $17$.
\end{enumerate}

\subsection{The degree-one case of a decomposition theorem}\label{prog:degreeSection}

There is a different application of Goel's work. We state it
conditionally so that the geometric argument and the arithmetic
input can be evaluated separately. Let $X=\mathcal A_4(49)$ have
the fixed symplectic pairing over $k=\Q(\zeta_{49})$ and let
$\overline X\subset\mathbb P^m_k$ be the projective closure in a
locally closed embedding. Choose an integer $\sigma\ge1$ bounding
the degrees of homogeneous equations cutting out this closure.
For $D\ge1$ set
\[
 b=\max\{m,2,\sigma,D\},\qquad W=(m+1)\operatorname{ack}(23,b+1),
\]
where $\operatorname{ack}(0,j)=j+1$,
$\operatorname{ack}(i+1,0)=\operatorname{ack}(i,1)$ and
$\operatorname{ack}(i+1,j+1)=
\operatorname{ack}(i,\operatorname{ack}(i+1,j))$.

\begin{prop}\label{prog:degreeone}
Assume the degree-one decomposition of
\cite[Theorem~6.4(2)]{exprogR} for this closure over number fields
$L\supset k$ with $[L:\Q]\le D$. Then $\# X(L)\le W$. In particular,
for $D=|\mathrm{GL}_2(\Z/49\Z)|^2$ the marked fourfold argument
gives the common cutoff $\max\{17,1+\lfloor W/2\rfloor\}$.
\end{prop}
\begin{proof}
The closure is geometrically integral of dimension ten. It is of
general type because $49>12\cdot4$ and the function field is
unchanged by taking the closure
\cite[Theorem~1.6 of the preprint]{geomBru}. Apply the decomposition
with symmetric exponent $e=1$ over the field $L$ itself. In the
notation of the cited theorem the Chow ambient dimension is $m$,
the degree parameter is $\max(2,\sigma)$, and there are $m+1$
affine charts. The exact arithmetic assumption used is that
$\overline X(L)$ is covered by at most $W$ irreducible geometric
closed subvarieties, none dominating a positive-dimensional
variety of general type by a rational map. In
\cite[\S2.1 and proof of Theorem~6.4(2)]{exprogR} this covering
uses the uniform Lang decomposition called Input A(a).

Any member $Z$ meeting $X$ has a nonempty dense open $Z\cap X$.
If $\dim Z>0$, the same theorem of Brunebarbe makes its function
field of general type. The birational map to a smooth projective
model then contradicts the stated non-dominance property.
Consequently each member meeting $X$ contributes at most one
point and the rest contribute none. This proves the count.
The marked quotients for a nonisogenous pair and $p>17$ yield
at least $2(p-1)$ points over one admissible field, proving the
last assertion.
\end{proof}

No condition on subvarieties contained entirely in the boundary
of $\overline X$ is required. Nor is there any need to count the
union of points over all fields $L$ simultaneously. The argument
uses a separate uniform bound in each field. The size of $W$
still depends on the chosen projective presentation. This
application of \cite{exprogR} is distinct from the conditional
passage to integral endomorphism rings in \cite{geomGoel}. It
neither verifies Input A(a) nor evaluates the optimal prime.

\section{Central projectors and congruences in arbitrary dimension}\label{sec:rot}
The construction in this section works over the ground field even when
distinct simple factors become isogenous after a finite extension.
It detects congruences at composite levels and imposes no compatibility
with a polarization. Its geometric input is a count on a Siegel variety.
We give the lower bound for that count unconditionally.

Let $K$ be a number field of degree at most $d$, and let $C/K$ have
dimension $s\ge1$. Throughout this section $C$ is an abelian variety.
Write $G_K=\Gal(\overline K/K)$ and
$\End_K^0(C)=\End_K(C)\otimes_\Z\Q$. By complete reducibility over $K$,
a sum $e$ of primitive central idempotents of $\End_K^0(C)$ selects
a union of $K$-isotypic factors. Set
\[
 m_C(e)=\min\{m\ge1:me\in\End_K(C)\}.
\]
The same denominator works for $1-e$.
If $X_0,Y_0$ are the images of integral multiples of $e,1-e$, the addition
map $X_0\times Y_0\to C$ has kernel the antidiagonal copy of
$H_0=X_0\cap Y_0$. The map $(x,y)\mapsto mx$ descends to $C$ exactly
when $mH_0=0$. Thus $m_C(e)=\exp H_0$, with exponent one for the
trivial group. The endomorphisms $0,1$ are allowed. The central
idempotent for a given set of simple classes commutes with transport
by every $K$-isogeny, by the vanishing of homomorphisms between
distinct $K$-simple classes.

\subsection{A quaternion count}
Use the Lipschitz order $\mathcal H=\Z+\Z i+\Z j+\Z ij$, with
$i^2=j^2=-1$ and $ji=-ij$. Its norm $N$ is the sum of four squares.
Write $L_z,R_u$ for the matrices of left and right multiplication on
column vectors in this basis. They commute, and
$R_u^{\mathsf t}R_u=N(u)I_4$, with the same identity on the left.
\begin{lemma}\label{rot:count}
For every $m\ge1$ the number of solutions $u\in\mathcal H/m\mathcal H$
to $N(u)=1$ is
\[
 R(m)=m^3\prod_{\substack{q\mid m\\q\ {\rm odd\ prime}}}
 (1-q^{-2})\ >\ m^3/2.
\]
For an odd prime $L$, require $u\equiv1\pmod L$ if $L\mid m$.
There remain $R(m)/(L^3-L)$ choices in that case and $R(m)$ otherwise.
Each retained class has an integral representative $u$ with
$u\equiv1\pmod L$ and $N(u)\equiv1\pmod {mL}$.
\end{lemma}
\begin{proof}
For odd $q$ choose $x,y\in\F_q$ with $x^2+y^2=-1$, by intersecting
two sets of size $(q+1)/2$. The matrices
\[
 I=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 J=\begin{pmatrix}x&y\\y&-x\end{pmatrix}
\]
satisfy the quaternion relations. The matrices $1,I,J,IJ$ are linearly
independent since $x^2+y^2\ne0$, and determinant is the norm.
There are $q(q^2-1)$ matrices of determinant one, by choosing a nonzero
first column and then the second column. Each solution modulo $q^a$
has $q^3$ lifts modulo $q^{a+1}$, since its gradient has a unit coordinate.

Modulo two, eight vectors have odd norm. Modulo four a solution has
exactly one odd coordinate, giving $4\cdot2^4=2^6$ vectors. For $a\ge3$
there is again one odd coordinate. Its position can be fixed in four
ways. Exactly half of the $2^{3(a-1)}$ triples of even coordinates have
sum of squares zero modulo eight, since an even number of them must
equal two modulo four. For each such triple there are four choices for
the odd coordinate. Indeed the square map on the units modulo $2^a$
has kernel of order four by factoring $t^2-1$ and image the classes
equal to one modulo eight by counting. This gives $2^{3a}$ solutions.
The Chinese remainder theorem proves the formula, and comparison with
$\prod_{j=2}^M(1-j^{-2})=(M+1)/(2M)$ gives the bound.
When $L\mid m$ the lift count at $L$ is independent of the initial
norm-one class. Lift the chosen tuple one additional step at $L$ and
keep it unchanged at the other prime powers. When $L\nmid m$ impose
the identity tuple modulo $L$ by the Chinese remainder theorem.
\end{proof}

\subsection{A lower bound on the number of marked quotients}
For an odd prime $L$ let $h=8s$ and $D=d|\mathrm{GL}_{2h}(\F_L)|$.
\begin{theorem}\label{rot:den}
For $m=m_C(e)$ there is a field $F\supset K(\mu_L)$, with
$[F:\Q]\le D$, such that
\[
 \#\mathcal A_h(L)(F)\ \ge
 \begin{cases}
 R(m)/(L^3-L),&L\mid m,\\
 R(m),&L\nmid m.
 \end{cases}
\]
In particular, if $\mathrm U(h,L,D)$ is available, then
\begin{equation}\label{rot:B}
 m\le B(s,d):=\left\lfloor
 \big(2(L^3-L)\,\mathrm U(h,L,D)\big)^{1/3}\right\rfloor ,
\end{equation}
where for definiteness we take $L$ to be the least prime greater than
$12h$ in the definition of $B$.
\end{theorem}
\begin{proof}
We explain the choice of principal polarization, since it lets us
use all four coordinates of Zarhin's trick for the count
\cite[Theorem~1.1(ii)]{rotZarhin}. Choose a polarization
$\lambda:C\to C^\vee$ over $K$, put $b=\deg\lambda$, and choose
$z\in\mathcal H$ with $t=N(z)\equiv-1\pmod b$ by the four-square
theorem. On $P=C^4\times(C^\vee)^4$ use
\[
 \Lambda=
 \begin{pmatrix}
 \lambda_4& L_z^{\mathsf t}\\
 L_z & (1+t)\lambda_4^{-1}
 \end{pmatrix},\qquad \lambda_4=\lambda^{\times4}.
\]
The off-diagonal matrices act on copies of the same variety.
Since $b$ kills $\ker\lambda$, all blocks are integral. The Schur
complement of $\lambda_4$ is $\lambda_4^{-1}$, so a rational
triangular change of variables identifies the form with
$\lambda_4\oplus\lambda_4^{-1}$. The latter is positive as a rational
polarization. The triangular change has determinant one on rational
homology, and the two diagonal degrees multiply to one. Consequently
$\Lambda$ is principal. Equivalently its inverse has diagonal blocks
$(1+t)\lambda_4^{-1},\lambda_4$ and off-diagonal blocks
$-L_z^{\mathsf t},-L_z$ in their natural positions. Right multiplication
$S_u=\operatorname{diag}(R_u,R_u)$ satisfies
\begin{equation}\label{rot:sim}
 S_u^\vee\Lambda S_u=N(u)\Lambda
\end{equation}
because $R_u$ commutes with $L_z$ and with $L_{\bar z}=L_z^{\mathsf t}$.

On $P$ the projector is $e_P=\operatorname{diag}(e^{\times4},
(e^\vee)^{\times4})$ since duality preserves each $K$-simple isogeny
class. Its denominator is exactly $m$, by restriction to the first
factor and by duality. Write $X,Y$ for the complementary images of
$e_P,1-e_P$. These are products of fourth powers, as is $H=X\cap Y$.
The exponent of $H$ is $m$. The addition isogeny
$\pi:X\times Y\to P$ pulls $\Lambda$ back to
$\lambda_X\oplus\lambda_Y$, since $\Hom_K(X,Y^\vee)=0$.
Its kernel $\Gamma_1$ projects injectively into each of
$\ker\lambda_X,\ker\lambda_Y$. These two orders multiply to
$(\deg\pi)^2$, as $\Lambda$ is principal. Both projections are
therefore bijective. Write $\Gamma_1$ as the graph of
$\eta:\ker\lambda_X\to\ker\lambda_Y$. The two groups are copies of
$H$, and $\eta$ reverses the commutator pairings of the polarizations.

For clarity, these pairing assertions and the descent used below can
be checked after an embedding into $\mathbb C$. For a Riemann form $E$
on a lattice $T$ the polarization kernel is $T^\#/T$, where $T^\#$
is the $E$-dual lattice. Its alternating pairing is $E$ modulo $\Z$.
An intermediate lattice gives a quotient with integral descended form
exactly when its image in $T^\#/T$ is isotropic. The form is unimodular
if the subgroup has order $[T^\#:T]^{1/2}$. Positivity is unchanged.
In our applications the descended homomorphism is defined over $K$,
since its rational expression via the inverse quotient isogeny is
defined over $K$ and integrality can be checked geometrically.
Indeed an integral multiple factoring through multiplication by an
integer does so over $K$ as soon as it kills the corresponding torsion.

Take the representatives of Lemma~\ref{rot:count}. On $Y$, right
multiplication $S_u$ preserves $H$ and acts invertibly on it since
$N(u)\equiv1\pmod m$. It preserves the pairing on $H$ by
\eqref{rot:sim}, as that pairing is killed by $m$. Thus
\[
 \Gamma_u=\operatorname{graph}((S_u|_H)\eta),\qquad
 \pi_u:X\times Y\longrightarrow Q_u=(X\times Y)/\Gamma_u
\]
give principally polarized quotients $(Q_u,\Lambda_u)$ over $K$
with $\pi_u^*\Lambda_u=\lambda_X\oplus\lambda_Y$.
The graphs are distinct. Indeed $H=H_*^4$ for a group $H_*$
of exponent $m$, and applying $R_u$ to a vector supported on the
first coordinate with entry of order $m$ recovers $u$ modulo $m$.
This also handles $m=1$, with a single graph.

We next construct compatible markings even if $L\mid m$. The map
$\operatorname{diag}(1,S_u|_Y)$ sends $\Gamma_1$ onto $\Gamma_u$
and induces an isogeny $\beta_u:P\to Q_u$. Pullback along $\pi$ gives
the identity
\[
 \beta_u^\vee\Lambda_u\beta_u
 =\Lambda\big(1+(N(u)-1)(1-e_P)\big).
\]
The right side differs from $\Lambda$ by $L$ times an integral
homomorphism, since $mL\mid N(u)-1$. Hence $\beta_u$ identifies the
two symplectic $L$-torsion modules. Take $F=K(P[L])$, which contains
$\mu_L$ by the Weil pairing and has the stated degree bound. Transport
one fixed symplectic basis of $P[L]$ by the $\beta_u$.

Suppose a geometric polarized isomorphism $f:Q_u\to Q_v$ respects
these markings. Its restriction to $L$-torsion equals
$\beta_v[L]\beta_u[L]^{-1}$, a $G_K$-equivariant map. It follows
that $f$ is defined over $K$. Indeed every conjugate has the same
restriction, and polarized automorphisms fixing $L$-torsion are
trivial. To see this last fact for any polarization, the automorphism
group is finite by preservation of a positive Hermitian form and a
lattice, and the kernel of reduction modulo $L$ on the Tate module
is torsion-free by the $L$-adic logarithm for odd $L$.

Both factors embed into each $Q_u$, as the graph intersects either
factor trivially. The map $f$ preserves their images by the $K$-isotypic
decomposition. Under the given embeddings the two restrictions are
polarized automorphisms of $X,Y$. They are the identity on $L$-torsion,
because $\beta_u$ acts on the factors by $1,S_u|_Y$ and
$R_u\equiv I_4\pmod L$. Thus both restrictions are identities.
Then $f\pi_u=\pi_v$, so $\Gamma_u=\Gamma_v$.
This proves the lower bound, and Lemma~\ref{rot:count} gives
\eqref{rot:B}.
\end{proof}

\subsection{Counting additional markings}
At the same auxiliary level a trace estimate lets us retain all the
graphs and count several markings on each quotient in the same field.

\begin{prop}\label{rot:sharp}
In Theorem~\ref{rot:den}, for a prime $L\ge5$ and the same field
$F=K(P[L])$ we have
\[
 \#\mathcal A_h(L)(F)\ \ge\
 \begin{cases}
 (L^3-L)R(m)/64,&L\mid m,\\
 (L^3-L)R(m)/8,&L\nmid m.
 \end{cases}
\]
Consequently an alternative bound under the count hypothesis is
\begin{equation}\label{rot:Bstar}
 m\le B_*(s,d):=\left\lfloor
 \left(\frac{128\,\mathrm U(h,L,D)}{L^3-L}\right)^{1/3}
 \right\rfloor ,
\end{equation}
where $L$ in $B_*$ is the least prime exceeding $12h$ and
$D=d|\mathrm{GL}_{2h}(\F_L)|$.
\end{prop}
\begin{proof}
First take $Z=X$ or $Y$ of positive dimension $z$, with its induced
polarization. We claim that a polarized automorphism $a$ of $Z$
acting on $Z[L]$ as $S_w$ for a quaternion $w$ of norm one modulo $L$
must itself be $S_v$ for one of the eight integral quaternions of
norm one.

Indeed let $V=H_1(Z(\mathbb C),\mathbb R)$, with its positive inner
product from the Riemann form and the complex structure. The four
operators $S_b$, $b=1,i,j,ij$, are orthogonal transformations of $V$
by \eqref{rot:sim}. They are pairwise orthogonal vectors of squared
length $2z$ in the real endomorphism space with inner product
$\langle T,U\rangle=\Tr(TU^*)$, where $U^*$ is the adjoint.
This follows from $S_b^*=S_{\bar b}$ and the zero trace of right
multiplication by a pure quaternion on each fourfold block.

Put $g_b=aS_{\bar b}$. Since $g_b$ is orthogonal, $T_b=g_b+g_b^{-1}$
is self-adjoint with spectrum in $[-2,2]$. It preserves the homology
lattice. Reducing that lattice modulo $L$ gives the action on $Z[L]$,
so $T_b\equiv2w_b I\pmod L$, where $w_b$ is the coefficient of $b$.
Indeed a norm-one quaternion plus its inverse is twice its scalar
part. For any integer $j$ lifting $2w_b$, the matrix $(T_b-jI)/L$
is integral. Thus for any two eigenvalues $\lambda,\mu$ of $T_b$,
the number $(\lambda-\mu)/L$ is an algebraic integer. All its
conjugates have absolute value at most $4/L<1$, so it vanishes
by taking norms. It follows that $T_b=t_b I$ for an integer $t_b$
congruent to $2w_b$ modulo $L$.

We have $\langle a,S_b\rangle=\Tr(g_b)=zt_b$ since
$\Tr(g_b^{-1})=\Tr(g_b)$. Orthogonal projection onto the span of
the four operators gives
\[
 \frac{z}{2}\sum_b t_b^2\le \langle a,a\rangle=2z.
\]
But $\sum_b t_b^2\equiv4N(w)=4\pmod L$, so equality holds for
$L\ge5$. We get $a=\sum_b(t_b/2) S_b$ on $V$. Each coefficient
is integral by applying this identity to a primitive lattice vector
in the first coordinate of a nonzero fourfold block of $Z$.
The coefficients have sum of squares one, proving the claim by
faithfulness of the homology action.

Now retain all $R(m)$ classes $u$. Choose integral representatives with
$N(u)\equiv1\pmod{mL}$ by Lemma~\ref{rot:count}.
For $L\nmid m$ keep $u\equiv1\pmod L$. For $L\mid m$ there is no
identity constraint, but we choose lifts coherently as follows.
Let $\mathcal U$ be the group of the eight integral norm-one units.
The group $\mathcal U\times\mathcal U$ acts by
$R_u\mapsto R_bR_uR_a^{-1}$ for $(a,b)\in\mathcal U^2$, using the
opposite multiplication for right multiplication matrices.
This acts on norm-one classes modulo both $m$ and $mL$.
The fibre above $u$ consists of the lifts $u+mw$, with
$w\in\F_L^4$ subject to
\[
  2\langle u,w\rangle=(1-N(u))/m\pmod L .
\]
Here the inner product is the ordinary dot product and $u$ on the
right denotes any initial integral representative. Since $L\mid m$
and $N(u)\equiv1\pmod L$, this is an affine space of dimension
three. Its stabilizer action is affine. The stabilizer of the base
class has order dividing $64$, prime to $L$. Averaging any point
of the fibre over that stabilizer therefore gives a fixed lift.
Transporting this choice on each orbit gives lifts equivariant
modulo $mL$.
The isogenies $\beta_u$ still identify the symplectic $L$-torsion.
For a fixed marking $\alpha$ of $P$ over $F$, use the markings
\[
 \alpha_{u,c}=\beta_u[L]\, S_c[L]\,\alpha
 \quad\text{for }N(c)=1\text{ in }\mathcal H/L\mathcal H .
\]
Here $S_c[L]$ depends only on the residue class, and it is symplectic
by \eqref{rot:sim}. There are $L^3-L$ choices of $c$.

Any marked isomorphism from the pair indexed by $(u,c)$ to that
indexed by $(v,c')$ descends to $K$ as before, since the change on
$L$-torsion is $G_K$-equivariant. It preserves the two embedded factors.
On $X[L]$ its restriction is $S_{c'}S_c^{-1}$ and on $Y[L]$ it is
$S_v S_{c'}(S_u S_c)^{-1}$, with operators taken modulo $L$.
Both are right quaternion multiplications of norm one modulo $L$.
The claim gives at most eight possibilities for each restriction as
an automorphism of the corresponding factor, with one possibility
for a zero factor. For a fixed source, those two automorphisms determine
the target graph as the image of the source graph and hence determine
$v$ modulo $m$. They then determine the isomorphism on the quotient
and its target marking. This in turn determines $c'$ since right
multiplication on the fourfold blocks of $P[L]$ is faithful.
Every fiber thus has size at most $64$. If $L\nmid m$ the restrictions
on nonzero factors are reductions of the same unit, since $u,v$ both
reduce to $1$ and the eight units stay distinct modulo $L$. This gives
the bound $8$, also when only one factor is nonzero.

In fact these fiber sizes are exact. Let $a,b$ be integral norm-one
quaternions, requiring $a=b$ if $L\nmid m$. Define the target by
\[
 R_v=R_b R_u R_a^{-1}\pmod m,\qquad
 R_{c'}=R_a R_c\pmod L.
\]
The restrictions of $S_a,S_b$ to $X,Y$ carry $\Gamma_u$ onto
$\Gamma_v$ since $\eta$ is negation on the common intersection.
The induced polarized isomorphism respects the markings.
To check this on all of $P[L]$, use the identity
$R_vR_a\equiv R_bR_u\pmod {mL}$, which follows from the coherent
choice if $L\mid m$ and from the Chinese remainder theorem otherwise.
For $z\in P[L]$ lift $z$ to $(x,y)\in X\times Y$ by the addition
isogeny. Then $L(x,y)\in\Gamma_1$ and consequently $mL(x,y)=0$.
The matrix identity on $y$ and equality on the first factor show
$f\beta_u(z)=\beta_v S_a(z)$ for the induced isomorphism $f$.
Applying this to $S_c[L]\alpha$ proves the marking identity.
When $L\mid m$, checking only the restrictions to $X[L]$ and $Y[L]$
would not by itself justify this step.
Here $c'$ distinguishes the eight choices for $a$. When $L\mid m$,
the class $v$ distinguishes the eight choices for $b$ at fixed $a$
by reduction modulo $L$. This proves the stated counts for the
constructed family and hence the bounds on the whole moduli space.
\end{proof}

\begin{remark}\label{rot:degree}
In both bounds one can replace $D$ by $d|\mathrm{GL}_{2s}(\F_L)|$.
Indeed the perfect pairing between $C[L]$ and $C^\vee[L]$ gives
$F=K(C[L],\mu_L)$. The action on these two sets is through pairs
$(g,t)\in\mathrm{GL}_{2s}(\F_L)\times\F_L^\times$ with
$\det g=t^s$. To see this relation even when the polarization degree
is divisible by $L$, use the nondegenerate alternating form on the
rational Tate module of $C$. Its $s$-th exterior power transforms
by the $s$-th power of the cyclotomic character, and one then reduces
the determinant identity modulo $L$. For each $t$ there are
$|\mathrm{SL}_{2s}(\F_L)|$ possibilities for $g$.
\end{remark}

\subsection{Finite graphs and trace congruences}
Let $A,B$ now be abelian varieties over $K$, put $W=A\times B$,
$s=\dim W$, and fix $n\ge2$. For a $K$-simple class $i$ write
$A_i,B_i$ for the corresponding isotypic subvarieties, allowing zero.
\begin{cor}\label{rot:graph}
If $A[n]\simeq B[n]$ over $K$ and $A,B$ are not $K$-isogenous,
some central projector on a $K$-isogenous quotient $C$ of $W$ has
denominator divisible by $n$. More generally if $\Hom_K(A,B)=0$,
the order of any $G_K$-equivariant map $A[n]\to B[n]$ divides such
a denominator. Hence the indicated levels or orders are at most
$B(s,d)$ under the count hypothesis of Theorem~\ref{rot:den}.
\end{cor}
\begin{proof}
For an isomorphism $f$, choose $i$ with $\dim A_i\ne\dim B_i$.
Take $C=W/\Gamma_f$ and write $m$ for the denominator of its projector
onto $i$. Both factors embed in $C$. Restricting the integral multiple
of the projector gives integral maps $m e_A,m e_B$ on these factors.
Since the pair of restrictions preserves $\Gamma_f$ we have
$f(m e_A)=(m e_B)f$ on $n$-torsion. If $q^a\mid n$ with $q$ prime and
$v_q(m)<a$, the minimum number of generators of the image of $m e_A$
on $A[q^a]$ is $2\dim A_i$. Indeed on $T_q A$ the image lattice lies
between $m T_q A_i$ and the saturated lattice $T_q A_i$.
Its nonzero Smith factors therefore have valuation at most $v_q(m)$.
The same reasoning on $B$ contradicts conjugacy by $f$. Hence $n\mid m$.
For a general map with disjoint supports, use the projector onto the
support of $A$ on $W/\Gamma_f$. On $W$ its multiple is $(m,0)$.
It preserves the graph, giving $mf=0$.
\end{proof}

\begin{theorem}\label{rot:trace}
Suppose the Frobenius traces on $A,B$ agree modulo $n$ at a set of
common good places of Dirichlet density one. If $A,B$ are not
$K$-isogenous, then for some $i$ with $\dim A_i\ne\dim B_i$ and some
central denominator $m$ on a quotient of $W^{2s+1}$,
\[
 n\mid 2m(\dim A_i-\dim B_i).
\]
In particular $n\le2\max(\dim A,\dim B)B(s(2s+1),d)$
under the corresponding count hypothesis.
\end{theorem}
\begin{proof}
Let $R$ be the image of $(\Z/n\Z)[G_K]$ on $W[n]$. The difference
of the traces of the two restrictions is a linear functional on $R$.
By Chebotarev in $K(W[n])/K$ every conjugacy class occurs at a place
in the given set away from $n$, so this functional vanishes on $R$.
Here traces use arithmetic Frobenius on the covariant Tate modules.

Choose an ordered basis $w=(w_1,\dots,w_{2s})$ of $W[n]$.
The subgroup $H=\{(rw,0):r\in R\}$ of $W^{2s+1}[n]$ is Galois
stable and contains $(w,0)$. Choose $i$ as in the statement and let
$m$ be the denominator for that class on $W^{2s+1}/H$. Its last
direct factor is $W$, so $me_W$ is integral on $W$. Its diagonal
action preserves $H$, by functoriality under the quotient. Applying
it to $(w,0)$ shows $me_W|_{W[n]}\in R$, since agreement on this
tuple is agreement on a basis. Its trace difference is
$2m(\dim A_i-\dim B_i)$ modulo $n$, as the rational projectors have
the indicated ranks on each Tate module. This proves the divisibility.
\end{proof}

\section{A polarization count on the square with quaternion action}\label{sec:goel}

Goel \cite[Theorems~1.2 and 1.3]{geomGoel} deduces Coleman's conjecture
from weak Bombieri--Lang by comparing the trace discriminant of a
principally polarized variety with polarizations on its cube. The
direction needed for that deduction is the lower bound for the number
of classes. In version~1 its ingredients are the ternary construction
in Lemma~3.1 and Proposition~3.2, the relative covolumes in
Lemmas~4.1--4.3, the common field and descent in
Corollary~5.2, Lemma~5.3 and Proposition~5.4, and the direct factor
argument in \S6. The upper bound in \S2 is unnecessary for this
implication. Two details matter. The short span in Lemma~4.1 is
only a vector space. The strict growth in Lemma~4.3 uses the
rank $i+1$ sublattice $\Z\cdot1\times O$ to offset the factor $p^i$
in the denominator of the index formula.

Here we retain the idea of a gap and a relative covolume, and give
a separate binary construction. It uses the quaternion action already
present in \eqref{rot:sim}. It applies to any principally polarized
variety carrying this action, even without a decomposition into
four copies. The polarizations are on its \emph{fixed square}.

Let $(P,\lambda)$ be principally polarized of dimension $a$ over
$F\subset\mathbb C$. Write $E=\End_F(P)$, $D=E\otimes\Q$,
$r=\operatorname{rank}_{\Z} E$, and $*$ for Rosati, extended to
matrices using transpose. Assume a unital embedding of the Lipschitz
order $\mathcal H$ of Lemma~\ref{rot:count} into $E$, with $*$ acting
by quaternion conjugation. Put $\mu=\lambda^{\times2}$. Let $U_2$
count classes modulo $\operatorname{Aut}_F(P^2)$ of principal
polarizations $\mu H$ for which
\[
 H=T^*T=S_\ell^* S_\ell,\qquad T\in\mathrm{GL}_2(D),\qquad
 S_\ell\in\mathrm{GL}_2(E\otimes\Z_\ell)\quad\text{for each prime }\ell .
\]

\begin{theorem}\label{thm:goel2}
If $U_2\le M$ for an integer $M\ge1$, then
\begin{equation}\label{eq:goel2}
 \Delta_F(P)\le (2a)^r(4M^2-1)^{r(r-4)/4}.
\end{equation}
\end{theorem}
\begin{proof}
Give $E$ the norm $\|x\|^2=\Tr_P(x^*x)$, the Hilbert--Schmidt norm
squared for the polarization metric on real homology. The determinant
of this positive lattice is $\Delta_F(P)$ since $*$ preserves $E$
bijectively. For the successive minima $\rho_j$ set
$b_j=\max(\rho_j,\sqrt{2a})$, so $b_1=\sqrt{2a}$. Suppose
$b_{i+1}>(4M^2-1)b_i$ and let $S$ be the rational span of the elements
of norm at most $b_i$. It has dimension $i$ and contains $1$.
It is stable under $*$ and under left and right multiplication by
$\mathcal H$, since the four basis units act isometrically on both
sides. Write $O=E\cap S$ and $Q=E/O$, a free abelian group.

The involution on $Q\otimes\Q$ has a nonzero negative eigenspace.
Otherwise every class $x$ would satisfy $ux=-xu$ for each of
$u=\mathbf i,\mathbf j,\mathbf i\mathbf j$, the
three pure basis units, by taking adjoints of $ux$. Anticommuting
with the first two forces commutation with their product, whence
$x=0$. Choose a primitive negative eigenvector in $Q$, lift it
to $y\in E$, and put $z=y-y^*$. Thus $z^*=-z$ and its class in
$Q$ is twice a primitive vector.

For every odd $m\ge1$ choose $u\in\mathcal H$ with
$u^*u=N(u)\equiv-1\pmod {m^3}$ by the four-square theorem. Choose
$c\in\mathcal H$ with $2uc\equiv1\pmod {m^3}$. Set
\[
 W=\begin{pmatrix}1&0\\u&1\end{pmatrix}
   \begin{pmatrix}1&-c\\0&1\end{pmatrix},
 \quad V=\begin{pmatrix}1&0\\uz&1\end{pmatrix},
 \quad d_m=\operatorname{diag}(m^{-1},m),\quad T_m=WVd_m .
\]
Both triangular factors of $W$ preserve $O^2$ bijectively. Direct
multiplication gives
\[
 W^*W\equiv J_u=\begin{pmatrix}0&u^*\\u&0\end{pmatrix}
 \pmod{m^3},\qquad V^*J_uV=J_u,\qquad d_mJ_ud_m=J_u .
\]
Indeed the first column of $W$ has norm zero modulo $m^3$,
the second has norm $1-uc-c^*u^*$ modulo $m^3$, and the shear
contributes $N(u)(z+z^*)=0$. Consequently $H_m=T_m^*T_m$ is
integral and congruent to $W^*W$ modulo $m$, since scaling costs
at most $m^2$. On rational homology $T_m$ has determinant one.
Thus the pullback form defining $\mu H_m$ is integral, positive
and unimodular, giving a principal polarization over $F$.

For $\ell\nmid m$ take $S_\ell=T_m$. For $\ell\mid m$ the
self-adjoint matrix $C=(W^{-1})^*H_m W^{-1}$ is congruent to $1$
modulo $\ell$. The convergent binomial series for $C^{1/2}$ is an
integral self-adjoint unit since $\ell$ is odd and
$\binom{1/2}{j}\in\Z_\ell$ by continuity from nonnegative integers.
Take $S_\ell=C^{1/2}W$. This places all the forms in the stated genus.

In $S^2$ consider the lattice $\Lambda_m=T_m E^2\cap S^2$.
Removing $W$ preserves its covolume since $W$ preserves $O^2$.
One has
\[
 W^{-1}\Lambda_m=
 \{m^{-1}(x,y):x,y\in O,\quad y-uzx\in m^2E\}.
\]
For each admissible $x$ the possible $y$ form a coset of $m^2O$
by saturation. The index $m^{2i}$ from this condition cancels the
scaling by $m^{-1}$ in rank $2i$. As $u$ acts invertibly on $Q/m^2Q$,
we obtain
\begin{equation}\label{eq:goelindex}
 \frac{\operatorname{covol}(\Lambda_m)}{\operatorname{covol}(O^2)}
 =\left|\operatorname{im}\bigl(O\longrightarrow Q/m^2Q,\quad
 x\longmapsto zx\bmod(O+m^2 E)\bigr)\right|.
\end{equation}
Let $d_1,\dots,d_t$ be the nonzero Smith factors of $O\to Q$,
$x\mapsto zx+O$. Because $1\in O$ and $z+O$ is twice primitive,
$t\ge1$ and $d_1\mid2$. Thus \eqref{eq:goelindex} equals
$\prod_j m^2/\gcd(d_j,m^2)$. Its $p$-valuation increases by at least
two at each increase of $v_p(m)$ for every odd prime $p$. It determines
$m$ uniquely.

Suppose two distinct odd $m,n\le 2M+1$ give equivalent forms, say
$f^*H_nf=H_m$ with $f\in\mathrm{GL}_2(E)$. Then
$G=T_nfT_m^{-1}$ is unitary and $mnG$ is integral since both
$mT_m$ and $mT_m^{-1}$ are integral. For a vector supported in
one coordinate with entry of norm at most $b_i$ in $E$, every
coordinate of its image by $mnG$ has norm at most
$mn b_i\le(4M^2-1)b_i<\rho_{i+1}$. All those coordinates lie in $S$,
so $G$ preserves $S^2$. It carries $\Lambda_m$ isometrically onto
$\Lambda_n$, contradicting \eqref{eq:goelindex}. We would have
$M+1$ classes. Hence every successive ratio is at most $4M^2-1$.

Finally every short span is a left vector space over the rational
Hamilton division algebra, so jumps in the $b_j$ occur only after
indices divisible by four. In particular $4\mid r$ and
$b_j\le\sqrt{2a}(4M^2-1)^{\lfloor(j-1)/4\rfloor}$. Hadamard's
inequality on independent vectors realizing the minima gives
$\Delta_F(P)\le\prod_j b_j^2$, yielding \eqref{eq:goel2}.
\end{proof}

\begin{cor}\label{cor:goelBL}
Let $A/K$ have dimension $g\ge1$, $[K:\Q]\le d$ and
$K\subseteq F\subseteq\overline K$. Put $a=8g$,
$r=64\operatorname{rank}_{\Z}\End_F(A)$ and choose a prime $L>24a$.
If $M=\mathrm U(2a,L,d|\mathrm{GL}_{2g}(\F_L)|)$ is available, then
\[
 \Delta_F(A)^{32}\le(2a)^r(4M^2-1)^{r(r-4)/4}.
\]
Thus weak Bombieri--Lang over $\Q(\zeta_L)$ suffices for finiteness
of the integral endomorphism rings up to isomorphism in this range.
\end{cor}
\begin{proof}
Use $P=(A\times A^\vee)^4$ with the polarization of \eqref{rot:sim}.
Right quaternion multiplication composed with conjugation gives the
required ring action, with adjoints given by conjugation. The field
$K'=K(P[L])$ contains $\mu_L$ and satisfies the degree bound by
Remark~\ref{rot:degree}. Every geometric endomorphism of $P$ is
defined over $K'$. Indeed Galois acts through a finite group on the
endomorphism lattice by finite generation. Its subgroup over $K'$
acts trivially modulo $L$, since an endomorphism killing $P[L]$
factors through $[L]$. The congruence kernel is torsion-free for odd $L$.

Transport one symplectic basis of $P^2[L]$ by $S_L^{-1}$ for each
representative, using reduction modulo $L$ on the entries. This
gives marked points over $K'$ even when $F$ is larger. A geometric
isomorphism respecting two markings acts on torsion by the ratio
of these two operators, hence equivariantly over $F$. Its Galois
conjugates over $F$ agree with it by polarized level rigidity as
in Theorem~\ref{rot:den}. Thus $U_2\le M$.

Up to $F$-isogeny $P\sim A^8$, giving the asserted rank.
The product formula \eqref{eq:extproduct} and duality give
$\Delta_F(P)=\Delta_F(A\times A^\vee)^{16}$ and
$\Delta_F(A\times A^\vee)=\Delta_F(A)^2 D_F(A,A^\vee)^2$.
Apply Theorem~\ref{thm:goel2}. The rank is bounded in terms of $g$
by the homology representation. Theorem~\ref{thm:geomU} supplies
the conditional count, and the order finiteness argument of
\cite[Proposition~3.2(iii) and proof of Theorem~3.4]{OSZext}
applies to these trace discriminants. This deduction uses no
asserted proof of weak Bombieri--Lang.
\end{proof}

\section{Short endomorphisms and marked isogenies}\label{sec:independent}

We use the same Siegel variety as in Theorem~\ref{rot:den}. This time
the aim is to detect a proper subalgebra of the rational endomorphism
algebra even on a single isotypic component. The construction varies
the kernel of a polarized isogeny while keeping the underlying
abelian variety fixed. An isomorphism between two resulting
polarizations produces a short endomorphism of the original variety.
The argument is independent of the comparison with principal
polarizations on a cube in \cite{geomGoel}.

Let $C/K$ be of dimension $s\ge1$ over a number field. Use the
principally polarized variety $(P,\Lambda)$ of dimension $h=8s$ from
\eqref{rot:sim}, with the initial polarization of $C$ chosen over $K$.
Allow any intermediate field $K\subseteq K'\subseteq\overline K$,
including an infinite extension. Put
\[
 E=\End_{K'}(P),\qquad E_{\Q}=E\otimes_{\Z}\Q,\qquad
 x^*=\Lambda^{-1}x^\vee\Lambda,\qquad
 \|x\|^2=\Tr_P(x^*x).
\]
This is the Frobenius norm of the homology operator for the positive
inner product of the polarization. Write $\|x\|_{\rm op}$ for the
operator norm for this inner product. Both norms are submultiplicative
and $\|x\|\le\sqrt{2h}\,\|x\|_{\rm op}$.
Since $\Lambda$ and its inverse are integral over $K$, the involution
preserves $E$ over every $K'$. Denote by $D$ the
rational quaternion algebra in $E_{\Q}$ spanned by the right
multiplications $S_1,S_i,S_j,S_{ij}$. This representation uses the
opposite multiplication on quaternions. Equation~\eqref{rot:sim}
gives $S_u^*=S_{\bar u}$, so the eight signed basis units are
polarized automorphisms.

Let $H\subsetneq E_{\Q}$ be a rational $*$-subalgebra containing $D$.
Set
\[
 R=E\cap H,\qquad
 \delta(R)=\left|\det\bigl(\Tr_P(r_i r_j)\bigr)_{i,j}\right|
\]
for a $\Z$-basis $(r_i)$ of $R$. The involution acts unimodularly on
$R$, so $\delta(R)$ equals the determinant of the positive definite
integral Gram matrix $(\Tr_P(r_i^* r_j))$. The sublattice $R$ is
saturated in $E$.

\subsection{A symmetric endomorphism outside the subalgebra}

\begin{lemma}\label{lem:indsym}
There exists $x\in E$ with $x^*=x$, commuting with $D$, such that
$x\notin R+pE$ for every odd prime $p$.
\end{lemma}

\begin{proof}
Let $B$ be the centralizer of $D$ in $E_{\Q}$. It is $*$-stable.
Writing $P=(C\times C^\vee)^4$ and
$A=\End_{K'}^0(C\times C^\vee)$, we have
$E_{\Q}=M_4(\Q)\otimes_{\Q} A$. On the first tensor factor,
the centralizer of right multiplication consists of left
multiplications, since a commuting operator is determined by its
value at $1$. The two commuting algebras generate $M_4(\Q)$.
Indeed over $\mathbb C$ the quaternions become $M_2(\mathbb C)$,
where the maps $z\mapsto e_{ij} z e_{kl}$ for matrix units give
all elementary operators. Thus $D$ and $B$ generate $E_{\Q}$ and
\[
 B\otimes_{\Q}\mathbb C\simeq
 M_2(\mathbb C)\otimes_{\mathbb C}(A\otimes_{\Q}\mathbb C)
 \simeq M_4\big(\End_{K'}^0(C)\otimes_{\Q}\mathbb C\big).
\]
The last isomorphism uses a $K$-isogeny $C\to C^\vee$. By
semisimplicity in characteristic zero this is a product of complex
matrix algebras of sizes at least four.

We check that the elements of $B$ fixed by $*$ generate $B$ as
a rational algebra. It suffices to check this over $\mathbb C$,
extending $*$ linearly, since taking its fixed subspace commutes
with extending scalars. The sums of central idempotents in each
orbit of the involution are fixed. For two interchanged factors we
can write the pair as $M_n(\mathbb C)\times M_n(\mathbb C)^{\rm op}$
with exchange involution. Products of fixed pairs $(a,a),(b,b)$
give $(ab,ba)$. Taking $a=e_{ii}$ and $b=e_{ij}$ for $i\ne j$,
in either order, gives all off-diagonal units separately. Their
products give the diagonal ones.

On a preserved factor the involution is adjoint to a symmetric or
alternating form. Indeed its composite with transpose is inner,
as one sees by choosing a basis adapted to the images of the matrix
units. Thus it has the form $z\mapsto M^{-1}z^{\mathsf t}M$, and
squaring gives $M^{\mathsf t}=\pm M$. In the symmetric case use an
orthonormal basis. The fixed matrices $e_{ii}$ and $e_{ij}+e_{ji}$
generate all matrix units. In the alternating case split into
symplectic planes. There are at least two planes. The projections
onto them are fixed. Every off-diagonal block together with its
adjoint in the opposite position gives a fixed matrix. Multiplying
on either side by the projections isolates the chosen block, and
products of opposite blocks generate the diagonal blocks. This
proves the generation assertion.

Some fixed $y\in B$ therefore lies outside $H$. Consider the line
spanned by its image in $E_{\Q}/H$ and take a primitive generator
of its intersection with $E/R$. This class is fixed both by $*$
and by conjugation by the eight quaternion units. Lift it to
$z\in E$ and put
\[
 x=\sum_{u\in\{\pm1,\pm i,\pm j,\pm ij\}}
           S_u(z+z^*)S_u^{-1}.
\]
Conjugation by these units commutes with $*$, so $x$ has the two
required symmetries. Its image in $E/R$ is sixteen times the
primitive generator, proving the assertion at every odd prime.
\end{proof}

\subsection{Isogenies with prescribed kernels}

Fix $x$ as in Lemma~\ref{lem:indsym}. For each odd prime $\ell$ fix
a splitting of the right quaternion order over $\Z_\ell$ as
$M_2(\Z_\ell)$ with $*$ acting by the adjugate. Indeed the solution
of $a^2+b^2=-1$ in the proof of Lemma~\ref{rot:count} lifts to
$\Z_\ell$ since some partial derivative is a unit. The four basis
matrices are independent modulo $\ell$, hence form an integral basis.
Quaternion conjugation gives passage to the opposite algebra.

For each odd $m>1$ use the resulting matrix units $e_{ij}$ modulo $m$
by the Chinese remainder theorem. These matrices act on the four
copies of $Y=C\times C^\vee$ in $P=Y^4$. Put
\begin{equation}\label{eq:indkernel}
 V=P[m](\overline K),\qquad W=e_{11}V,\qquad
 \chi=1+e_{21}x,\qquad \Gamma_m=\chi W .
\end{equation}
Here and below the matrix units denote the local units or their
reductions according to the ring in use. Since $x$ commutes with
the matrix units and $e_{21}^*=-e_{21}$, the element $e_{21}x$ is
skew-adjoint with square zero. Hence $\chi^*\chi=1$ and
$\chi^{-1}=1-e_{21}x$. The subgroup $W$ is isotropic for the Weil
pairing since $e_{11}^*=e_{22}$. The maps $e_{21}$ and $e_{12}$
identify $W$ with its complementary summand $e_{22}V$. Thus
$\Gamma_m$ is isotropic of order $m^h$. It is stable under $G_{K'}$
and is a graph in the coordinates
\[
 W\oplus W\xrightarrow{\ \sim\ }V,\qquad
 (v,w)\longmapsto v+e_{21}w,\qquad
 \Gamma_m=\{(v,xv):v\in W\}.
\]
For $m=1$ use the trivial subgroup.

\begin{prop}[Polarizations on the same variety]\label{prop:indgenus}
For every odd $m\ge1$ there is an isogeny $\pi_m\in E$ with kernel
$\Gamma_m$ and a principal polarization $\Lambda H_m$ of $P$ with
$\pi_m^* H_m\pi_m=m$. Choose an integral quaternion $u_m$ with
$N(u_m)=m$. Then
\begin{equation}\label{eq:indgenus}
 T_m=S_{u_m}\pi_m^{-1},\qquad
 H_m=T_m^*T_m=S_{m,\ell}^*S_{m,\ell},\qquad
 S_{m,\ell}\in (E\otimes\Z_\ell)^\times
\end{equation}
for every prime $\ell$. More precisely, take $S_{m,\ell}=T_m$ if
$\ell\nmid m$ and otherwise take
\begin{equation}\label{eq:indlocal}
 S_{m,\ell}=(m e_{11}+e_{22})(1-e_{21}x)\pi_m^{-1}.
\end{equation}
\end{prop}

\begin{proof}
For $m=1$ take $\pi_1=H_1=1$. For $m>1$ the complementary scalar
idempotents $e_{11},e_{22}$ on $(\Z/m\Z)^4$ have rank two on
every primary component, as their images are isomorphic. Choose
a basis adapted to their images, rescaling a vector to give
determinant one. Lift this change of basis to $\mathrm{SL}_4(\Z)$.
Indeed over each local factor elementary row operations generate
the special linear group by elimination, and the elementary
matrices lift independently by the Chinese remainder theorem.

In these coordinates $\Gamma_m$ is the graph on $Y^2[m]$ of the
lower left block of $e_{21}x$. This block has an integral lift
$z\in\End_{K'}(Y^2)$ by lifting the scalar coefficients of $e_{21}$
and using $x\in E$. Hence
\[
                 (v,w)\longmapsto (mv,w-zv)
\]
gives the required $\pi_m$ in these coordinates. As a result the
quotient is the same unpolarized variety $P$. Isotropy and the
order $m^h$ yield the principal polarization by descent of
$m\Lambda$ along $\pi_m$ as in Section~\ref{sec:rot}. We have
$H_m\in E^\times$ since both polarizations are principal, and
\[
                 \pi_m^\dagger:=\pi_m^*H_m=m\pi_m^{-1}\in E.
\]

The four-square theorem supplies $u_m$. Equation~\eqref{rot:sim}
gives $T_m^*T_m=H_m$, and away from $m$ both factors of $T_m$ are
integral units. For $\ell^a\Vert m$, $a\ge1$, put
$J=(m e_{11}+e_{22})(1-e_{21}x)$. The identities for $\chi$ give
$J^*J=m$. Its kernel on $P[\ell^a]$ is the $\ell$-primary part of
$\Gamma_m$. The image of $\pi_m^\dagger$ on $P[\ell^a]$ lies
there since $\pi_m\pi_m^\dagger=m$. Thus $J\pi_m^\dagger$ is
divisible by $\ell^a$ in $E\otimes\Z_\ell$. Indeed reduction
of this ring modulo $\ell^a$ acts faithfully on $P[\ell^a]$,
since an integral map killing the torsion factors through
$[\ell^a]$ over $K'$. It follows that $J\pi_m^{-1}$ is integral
at $\ell$. Its adjoint product is $H_m$, so its inverse
$H_m^{-1}(J\pi_m^{-1})^*$ is integral there as well.
\end{proof}

\subsection{Counting over one field}

Let $L$ be any odd prime and $F=K(P[L])$. Every geometric endomorphism
of $P$ is defined over $F$. Indeed the geometric endomorphism lattice
is finitely generated, so its Galois action has finite image. The
subgroup $G_F$ acts trivially on the lattice modulo $L$ by the
injection into endomorphisms of $P[L]$. The kernel of reduction
modulo $L$ on an integral lattice is torsion-free for odd $L$, so
$G_F$ acts trivially on the lattice. All the polarizations above
are consequently defined over $F$ as well as over $K'$.

Fix a symplectic marking $\alpha$ of $(P,\Lambda)$ over $F$. For
every odd $m\ge1$, including multiples of $L$, use the marking
\begin{equation}\label{eq:indmark}
 \alpha_m=S_{m,L}^{-1}[L]\,\alpha
 \quad\text{on}\quad (P,\Lambda H_m).
\end{equation}
It is symplectic by \eqref{eq:indgenus}, with the local operator
reduced modulo $L$. Any geometric polarized isomorphism $f$ from
the $m$th to the $n$th variety respecting these markings satisfies
$f[L]=S_{n,L}^{-1}[L] S_{m,L}[L]$. This map is $G_{K'}$-equivariant.
Hence $f$ descends to $K'$ since its Galois conjugates over $K'$
agree on $L$-torsion and polarized automorphisms fixing $L$-torsion
are trivial, as in Theorem~\ref{rot:den}.

\begin{lemma}[A short endomorphism]\label{lem:indcollision}
For any $f\in E^\times$ such that $f^*H_nf=H_m$, we have
\begin{align}
 u&=\pi_n^\dagger f\pi_m\in E,\qquad u^*u=mn,\qquad
       \|u\|_{\rm op}=\sqrt{mn},\label{eq:indshort}\\
 G&=T_n fT_m^{-1}=\frac{1}{mn}S_{u_n}u S_{\bar u_m},
       \qquad G^*G=1.\label{eq:indcollision}
\end{align}
If $H$ contains every element of $E$ of operator norm at most
$\sqrt{mn}$, then $u\in R$ and $G\in H^\times$.
\end{lemma}
\begin{proof}
Use $\pi_n\pi_n^\dagger=n$ and $\pi_n^*H_n\pi_n=n$ to obtain
$(\pi_n^\dagger)^*\pi_n^\dagger=n H_n$. Pulling back along $f\pi_m$
gives the first identity. The second line follows from
$S_{u_m}^{-1}=S_{\bar u_m}/m$ and \eqref{eq:indgenus}.
The final assertion uses $D\subset H$ and $G^{-1}=G^*$.
\end{proof}

\begin{lemma}\label{lem:indgraph}
For every prime $p\nmid2\delta(R)$ the subgroup $\Gamma_p$ is
not the kernel on $P[p]$ of any element of $R$.
\end{lemma}

\begin{proof}
Put $V=P[p](\overline K)$. Saturation and the injectivity of
$E/pE\to\End_{\F_p}(V)$ identify $R/pR$ with a subalgebra $R_p$.
The trace of the action on $V$ is the reduction of the homology
trace by comparison. Thus the trace pairing on $R_p$ is nondegenerate.
It follows that $R_p$ is semisimple. Indeed its Jacobson radical is
nilpotent, so every element of the radical pairs to zero with the
whole algebra. We use here the finite-dimensional algebra results
of \cite[Chs.~1--2]{indLam}.

There exists an $\F_p$-linear $c$ on $V$ commuting with $R_p$ but
not with $x$. To see this directly, let $(v_i)$ be a basis of $V$.
The submodule $\{(a v_i)_i:a\in R_p\}\subset V^{2h}$ is the image
of an $R_p$-linear projection by semisimplicity. Every block of the
projection commutes with $R_p$. If $x$ commuted with all such
operators, its diagonal action would preserve this image. As the
image contains $(v_i)_i$, this would give $x\in R_p$, contradicting
Lemma~\ref{lem:indsym}.

In the graph coordinates of \eqref{eq:indkernel}, both $c$ and $x$
are diagonal with identical blocks since they commute with the
matrix units. Their restrictions to $W$ do not commute. Therefore
$\Gamma_p$ is not stable under $c$, whereas every kernel of an
element of $R_p$ is stable under $c$.
\end{proof}

\begin{theorem}[A count at good auxiliary primes]\label{thm:independent}
Let $X\ge2$ be real. If $H$ contains every $a\in E$ with
$\|a\|_{\rm op}\le X$, then
\begin{equation}\label{eq:independent}
 \#\mathcal A_h(L)(F)\ \ge\
 \#\{p\le X:p\text{ prime},\ p\nmid 2\delta(R)\}.
\end{equation}
The same conclusion holds if $H$ contains every $a\in E$ with
$\|a\|\le\sqrt{2h}\,X$.
\end{theorem}
\begin{proof}
For distinct primes $p,q$ on the right, a $K'$-isomorphism of
their polarized varieties would give $u\in R$ as in
Lemma~\ref{lem:indcollision}. Since $\pi_q^\dagger$ is invertible
on $p$-torsion, we would have $\ker(u|_{P[p]})=\Gamma_p$,
contradicting Lemma~\ref{lem:indgraph}. The markings of
\eqref{eq:indmark} therefore give distinct points over $F$.
The last assertion follows from the comparison of the two norms.
\end{proof}

\section{Separating all odd levels by one relative covolume}\label{sec:volume}

Retain the notation of Section~\ref{sec:independent}. In particular,
$H$ is a proper rational $*$-subalgebra of $E_{\Q}$ containing $D$,
$R=E\cap H$, and $x$ is fixed as in Lemma~\ref{lem:indsym}.
We use the same $x$ at every prime and compatible matrix units
$e_{ij}$ at all powers of a given odd prime. The relative covolume
method of \cite[\S4]{geomGoel} has a particularly simple form for
these kernels on $P$ itself.

Let $U_1$ be the number of classes modulo $E^\times$ of principal
polarizations $\Lambda A$ on $P$ in the genus of $\Lambda$. Here
the defining condition on $A\in E^\times$ is
$A=T^*T=S_\ell^*S_\ell$ for $T\in E_{\Q}^\times$ and
$S_\ell\in(E\otimes\Z_\ell)^\times$ at each prime $\ell$.
By Proposition~\ref{prop:indgenus} all $\Lambda H_m$ contribute
to this count.

\begin{prop}\label{prop:volumelocal}
For each odd $m\ge1$ put
\[
 \mathcal L_m=T_m E\cap H,\qquad
 c_m=\frac{\operatorname{covol}(\mathcal L_m)}
                {\operatorname{covol}(R)} ,
\]
using the Rosati metric on $H\otimes_{\Q}\mathbb R$.
For each odd prime $p$ put $\widehat E_p=E\otimes\Z_p$ and $\widehat R_p=R\otimes\Z_p$.
Let $p^{a_{p,j}}$, $1\le j\le t_p$, be the nonzero Smith factors of
the $\Z_p$-linear map
\[
 \phi_p\colon e_{11}\widehat R_p\longrightarrow e_{11}\widehat E_p/e_{11}\widehat R_p,
 \qquad y\longmapsto xy+e_{11}\widehat R_p.
\]
Then $t_p\ge1$, $a_{p,1}=0$ and
\begin{equation}\label{eq:volume}
 c_m=\prod_{p^k\parallel m}
       p^{\sum_{j=1}^{t_p}\max(0,k-a_{p,j})}.
\end{equation}
In fact $c_m$ is a square, $m^2\mid c_m$, and $c_m=c_n$ implies $m=n$.
\end{prop}

\begin{proof}
Write $b=\dim_{\Q}H$. We have $T_m=S_{u_m}\pi_m^{-1}$ with
$N(u_m)=m$. Left multiplication by $S_{u_m}\in D^\times$ carries
$H$ onto itself and multiplies lengths by $\sqrt m$ by
\eqref{rot:sim}. The lattice $J_m=\pi_m^{-1}E\cap H$ contains
$R$ and lies in $m^{-1}R$ since $m\pi_m^{-1}\in E$.
Consequently
\begin{equation}\label{eq:volumeindex}
 c_m=m^{b/2}/[J_m:R],\qquad
 J_m/R\simeq
 \{z\in R/mR:\ \pi_m z=0\text{ in } E/mE\}.
\end{equation}
The isomorphism sends the class of $y$ to the class of $my$.
Saturation of $R$ ensures that $R/mR$ embeds in $E/mE$.

Fix $p^k\parallel m$. The local unit $S_{m,p}$ from
\eqref{eq:indlocal} satisfies
\[
 S_{m,p}\pi_m=(m e_{11}+e_{22})(1-e_{21}x).
\]
Thus in the kernel calculation modulo $p^k$ we may replace $\pi_m$
by the right side. Use the direct sum decomposition
\[
 \widehat R_p=e_{11}\widehat R_p\oplus e_{21}(e_{11}\widehat R_p),\qquad
 z=y+e_{21}w,\quad y=e_{11}z,\quad w=e_{12}z ,
\]
and the identical decomposition of $\widehat E_p$. Both summands of $\widehat R_p$
have rank $b/2$. Since $x$ commutes with the matrix units,
the transformed column has coordinates $(my,w-xy)$.
For given $y$ modulo $p^k$, a suitable $w$ exists exactly when
$\phi_p(y)\equiv0\pmod{p^k}$, and is then unique modulo $p^k$ by
saturation. Hence the $p$-part of $[J_m:R]$ is
\[
 \frac{p^{kb/2}}{|\operatorname{im}(\phi_p\bmod p^k)|}.
\]
The target of $\phi_p$ is free by saturation, so its Smith factors
give \eqref{eq:volume} after cancellation in \eqref{eq:volumeindex}.

If $\phi_p(e_{11})$ vanished modulo $p$, then
$xe_{11}\in \widehat R_p+p\widehat E_p$. Using
$x=xe_{11}+e_{21}(xe_{11})e_{12}$ gives $x\in \widehat R_p+p\widehat E_p$,
contrary to Lemma~\ref{lem:indsym}. This proves the unit Smith factor
assertion. Furthermore $\phi_p$ commutes with the right action of
the matrix units. In its source and target the two summands cut out
by right multiplication by $e_{11},e_{22}$ are interchanged
isomorphically by $e_{12}$ and $e_{21}$. Thus the Smith factors
come in identical pairs. The exponent at $p$ in \eqref{eq:volume}
is even and increases by at least two at each step in $k$, starting
at zero independently of the other primes.
\end{proof}

\begin{theorem}\label{thm:volume}
Let $L$ be an odd prime and $F=K(P[L])$. Suppose $X\ge1$ and
$H$ contains all $a\in E$ with $\|a\|_{\rm op}\le X$, using the
operator norm on real homology for the polarization metric. Then
\begin{equation}\label{eq:volumebound}
 \#\mathcal A_h(L)(F)\ \ge\ U_1\ \ge\
 1+\left\lfloor\frac{\sqrt{X^2+1}}{2}\right\rfloor .
\end{equation}
In particular if $U_1\le M$ for an integer $M\ge1$, some $a\in E$
outside $H$ satisfies $\|a\|_{\rm op}\le\sqrt{4M^2-1}$.
\end{theorem}
\begin{proof}
Suppose $f\in E^\times$ gives an equivalence
$f^*H_n f=H_m$ for distinct odd $m,n$. Then
$G=T_n fT_m^{-1}$ is unitary by Lemma~\ref{lem:indcollision}
and maps $T_m E$ onto $T_n E$.
If $G\in H$, then $G^{-1}=G^*\in H$, so $GH=H$.
Left multiplication by $G$ would therefore carry
$\mathcal L_m$ isometrically onto $\mathcal L_n$, contradicting
Proposition~\ref{prop:volumelocal}. On the other hand,
\[
 G=\frac{1}{mn}\,S_{u_n}\,a\,S_{\bar u_m},
 \qquad a=\pi_n^\dagger f\pi_m\in E,\qquad a^*a=mn\,1_P.
\]
As $D\subseteq H$, we obtain $a\notin H$ and
$\|a\|_{\rm op}=\sqrt{mn}$. The same argument applies when
$m$ or $n$ is divisible by the marking prime.

Put $j=\lfloor\sqrt{X^2+1}/2\rfloor$. If $j\ge1$, two distinct
members of $\{1,3,\ldots,2j+1\}$ have product at most
$(2j-1)(2j+1)=4j^2-1\le X^2$. Hence their classes are distinct.
For $j=0$ use $\Lambda$. Finally choose one representative
$\Lambda A$ of each class counted by $U_1$ and transport the fixed
marking by $S_L^{-1}[L]$ as in \eqref{eq:indmark}. This works for
every class in the genus since the local operator has entries in
$E\otimes\Z_L$. The same descent argument gives the first inequality
in \eqref{eq:volumebound}. Taking $X=\sqrt{4M^2-1}$
proves the last assertion.
\end{proof}

\section{From one genus to integral uniformity}\label{sec:global}

\subsection{Multiplicities of markings}
The comparison of covolumes counts classes of polarizations. One
can also use many distinct markings on each class without enlarging
the common field. Write $U_1$ for the count on $P$ in
Theorem~\ref{thm:volume}.

\begin{prop}\label{prop:mark24}
For $L>12h$ prime, setting $F=K(P[L])$, we have
\[
 \#\mathcal A_h(L)(F)\ \ge\
            \frac{L^3-L}{24}\,U_1 .
\]
\end{prop}
\begin{proof}
Transport a fixed marking by $S_L^{-1}$ for the integral local
isometry $S_L$ of each representative, as in the common field
argument above. Before transport, vary the marking by the norm-one
right quaternion operators modulo $L$. By Lemma~\ref{rot:count}
these form a faithful copy of $\mathrm{SL}_2(\F_L)$, up to taking
the opposite group. Each ratio between two of the resulting maps
on torsion is $G_{K'}$-equivariant. Thus equivalence of two markings
still forces a polarized isomorphism over $K'$. Distinct classes
contribute disjoint sets.

For a single class, the possible identifications are governed by
the intersection $J$ of the transported copy of $\mathrm{SL}_2$
with the reductions of its polarized automorphism group. This is a
finite group, with unique lifts in the polarized automorphism group
by level rigidity. Its order is prime to $L$: an automorphism of
order $L$ would require an irreducible cyclotomic factor of degree
$L-1>2h$ on rational homology. For any member of $J$ the two
eigenvalues on the standard two-dimensional space are reciprocal.
The eigenvalues on $P[L]$ are repetitions of these two, since
every module over $M_2(\F_L)$ is a sum of standard modules.
An eigenvalue of the lifted integral automorphism of exact order $b$
brings with it all $\varphi(b)$ conjugates on rational homology.
They stay distinct upon reduction at a place above $L$, since
$L\nmid b$. Thus there are at most two distinct complex eigenvalues.
They are either both signs or a conjugate pair of order $3,4$ or $6$.
The projective image $\bar J$ in $\mathrm{PGL}_2(\F_L)$ therefore
has all nontrivial elements of order two or three.

For completeness put $v=|\bar J|>1$. Over $\overline{\F}_L$ every
nonidentity element fixes two points on the projective line.
A point stabilizer is cyclic, since its action on the tangent line
has kernel a group of translations and $L\nmid v$. If $b_i$ are the
stabilizer orders on the orbits with nontrivial stabilizer, counting
pairs of a nonidentity element and a fixed point gives
\[
 2-2/v=\sum_i(1-1/b_i),\qquad b_i\in\{2,3\}.
\]
There are at most three terms. With at most two the sum is at most
$4/3$, and with three it is at most $11/6$ since it is less than two.
Thus $v\le12$. The scalar kernel has order at most two, so
$|J|\le24$, also if $v=1$. Every fibre has size at most $|J|$.
\end{proof}

\subsection{Integral words in short operators}

\begin{lemma}\label{lem:words}
Let $E$ and $D$ be as in Section~\ref{sec:independent}, and put
$r=\operatorname{rank}_{\Z}E$. Suppose the elements of $E$ of
operator norm at most $X\ge1$ generate $E_{\Q}$ as a rational algebra.
Then
\[
                 \Delta_{K'}(P)\le (2h)^r X^{r(r-4)/4}.
\]
\end{lemma}
\begin{proof}
Let $V_j$ be the left $D$-span of words of length at most $j$
in the specified elements. The empty word gives $V_0=D$.
If $V_{j+1}=V_j$, the latter is stable under right multiplication
by all generators and contains $1$, hence equals $E_{\Q}$.
Otherwise the dimension increases by at least four since $D$ is
a division algebra of dimension four over $\Q$. In particular
$4\mid r$. A rational spanning set for $V_j$ is obtained by
multiplying the words on the left by each of the four basis units
of $D$. These are integral operators of operator norm at most $X^j$.
Choose independent vectors in this order of increasing length.
The $i$-th chosen vector has Frobenius norm at most
$\sqrt{2h}\,X^{\lfloor(i-1)/4\rfloor}$.
Their Gram determinant is a positive integral square multiple of
$\Delta_{K'}(P)$ by the lattice index formula and unimodularity
of $*$. Hadamard's inequality now gives the claim, since
$2\sum_{i=1}^r\lfloor(i-1)/4\rfloor=r(r-4)/4$.
\end{proof}

\begin{theorem}[A single Siegel count]\label{thm:global}
Fix $s,d\ge1$, $h=8s$, and a prime $L>12h$. Assume the finite count
\eqref{eq:geomU} for
\[
 D_0=d\,|\mathrm{GL}_{2s}(\F_L)|,\qquad
 M=\max\left\{1,\left\lfloor
       \frac{24\,\mathrm U(h,L,D_0)}{L^3-L}\right\rfloor\right\}.
\]
For every $C/K$ of dimension $s$ over a number field of degree at most
$d$, every $K\subseteq K'\subseteq\overline K$, and
$e=\operatorname{rank}_{\Z}\End_{K'}(C)$, one has
\begin{equation}\label{eq:global}
 \boxed{\quad \Delta_{K'}(C)\le (16s)^{2e}(4M^2-1)^{16e^2-e}.\quad}
\end{equation}
In particular the integral endomorphism rings have only finitely
many isomorphism types for these parameters.
\end{theorem}

\begin{proof}
The auxiliary field $F$ contains $\mu_L$ and has degree at most
$D_0$ by Remark~\ref{rot:degree}. Proposition~\ref{prop:mark24}
gives $U_1\le M$. Generate a unital rational algebra $H$ by
all elements of $E$ of operator norm at most $X=\sqrt{4M^2-1}$.
It contains $D$ because the four units have norm one. It is
$*$-stable because adjoints have the same operator norm.
If $H$ were proper, Theorem~\ref{thm:volume} would give
$U_1\ge M+1$. Thus Lemma~\ref{lem:words} applies.

Over $K'$ we have $P\sim C^8$ and $r=64e$. More precisely, the
product formula \eqref{eq:extproduct}, the trace pairing under
duality and the matrix units for four identical copies give
\[
 \Delta_{K'}(P)=\Delta_{K'}(C\times C^\vee)^{16}
       =\big(\Delta_{K'}(C)\,D_{K'}(C,C^\vee)\big)^{32}.
\]
Here $D_{K'}(C,C^\vee)$ is the positive mixed determinant from
Section~\ref{sec:ext}. To see the first exponent, write
$V=C\times C^\vee$ and identify the integral endomorphisms of
$V^4$ with $4$-square matrices over $\End_{K'}(V)$. The trace
pairing pairs the $(i,j)$ block only with the $(j,i)$ block.
Permuting the blocks on one side gives sixteen copies of the trace
matrix of $V$. For the second exponent, transposition under duality
leaves the trace determinant unchanged, so
$\Delta_{K'}(V)=\Delta_{K'}(C)^2D_{K'}(C,C^\vee)^2$.
Now the mixed determinant is an integer at least one.
Lemma~\ref{lem:words} gives
\[
 \Delta_{K'}(C)^{32}
 \le (16s)^{64e}(4M^2-1)^{64e(64e-4)/8}.
\]
Dividing the two exponents by $32$ gives $2e$ and $16e^2-e$,
respectively, proving \eqref{eq:global}. The bound $e\le4s^2$ follows by acting on
homology. Apply the order finiteness argument recalled in
Corollary~\ref{cor:goelBL}. All lattices used over $K'$ are
already defined over finite subextensions, since they are
finitely generated. No degree of definition of $K'$ occurs.
\end{proof}

\begin{cor}[Principal polarization over the ground field]\label{cor:four}
If $C$ has a principal polarization over $K$, set $h=4s$, choose
$L>12h$ prime and define $D_0,M$ with this $h$ as above. Then
\[
              \Delta_{K'}(C)\le (2s)^e(4M^2-1)^{e(e-1)/2}.
\]
\end{cor}
\begin{proof}
Use the product polarization on $P=C^4$. Both left and right
quaternion basis units now have operator norm one, so both occur in
$H$. For Lemma~\ref{lem:indsym} the centralizer $B$ is the left
quaternion algebra tensored with $\End_{K'}^0(C)$.
For a self-adjoint $y$ in the second factor, $1\otimes y$ is fixed.
For a skew-adjoint $z$, $i\otimes z$ is fixed and multiplication by
$-i\otimes1$ recovers $1\otimes z$. Thus if $H$ contained all fixed
elements of $B$ it would contain $B$, and hence the full algebra.
The primitive-class construction of that lemma applies unchanged.
The remaining graph, genus and volume proofs use only the four
copies of the underlying variety (here $C$), the adjoint rule for
right multiplication and the existence of this symmetric element.
The marking field is $K(C[L])$. Thus $H$ is the full matrix algebra.
In the product metric, all entries of the short matrices have operator
norm at most $X=\sqrt{4M^2-1}$. They generate $\End_{K'}^0(C)$ since
otherwise $H$ would be contained in matrices over a proper subalgebra.
Take the rational spans of words in these entries, starting from $1$.
As in Lemma~\ref{lem:words} the dimensions grow by at least one until
they reach $e$. This gives $e$ integral independent elements of
Frobenius norms bounded successively by $\sqrt{2s}\,X^j$ for
$0\le j<e$. The given principal polarization makes the adjoint
integral. Apply Hadamard's inequality to this smaller lattice.
\end{proof}

\subsection{All maps, large composite levels and products}

For the rest of the section fix the prime $L>96s$ for which the
count of Theorem~\ref{thm:global} is assumed. When all such counts
are available we may take the least prime $>96s$. Use $M$ of that
theorem and set
\[
 r_0=4s^2,\qquad
 B_0=(16s)^{2r_0}(4M^2-1)^{16r_0^2-r_0},\qquad
 c=\lfloor\sqrt{B_0}\rfloor,\qquad
 J=\operatorname{lcm}(1,\ldots,c).
\]

\begin{theorem}[Uniform lifting from a single count]\label{thm:allmaps}
Assume just the count of Theorem~\ref{thm:global}. Let $K$ be any
field as in \eqref{eq:prdegree}. Suppose $\dim X+\dim Y\le s$.
For an equivariant map $f:X[n]\to Y[n]$, write $t=t(f)$ for the
least positive integer such that $tf$ lifts. Then
\[
  t\mid\gcd(n,J),\qquad
  t\le\exp H_K(X,Y)\le
       \left\lfloor\sqrt{B_0/\Delta_K(X\times Y)}\right\rfloor .
\]
The largest divisor admitting a lift of $f$ is $n/t$.
If $f$ is an isomorphism and $n>c$, a $K$-isogeny induces $f$ on
that divisor. If $(n,J)=1$ every map lifts at the original level.

More generally take finite products $X=\prod_i X_i$ and $Y=\prod_jY_j$
with $\dim X_i+\dim Y_j\le s$ for every cross pair. The number of
factors is unrestricted. Then
\[
                    t(f)=\operatorname{lcm}_{i,j}t(f_{ji})
                       \mid\gcd(n,J).
\]
In particular an isomorphism gives a $K$-isogeny whenever $n\nmid J$.
These conclusions all follow from weak Bombieri--Lang over $\Q$.
\end{theorem}
\begin{proof}
We separate the passage from the count to a bound for individual
maps from the final divisibility argument for products.

\smallskip
\noindent\emph{Uniformity of the discriminant.}
Both exponents on the right of \eqref{eq:global} increase with $e$,
and the rank of the endomorphism lattice in dimension $s$ is at most
$r_0$. This proves the bound $B_0$ in dimension $s$. In dimension
$a<s$, apply the same result to $V\times E_0^{s-a}$, with $E_0$
any fixed elliptic curve over $\Q$. By
\eqref{eq:extproduct} the resulting discriminant is a multiple of
$\Delta_K(V)$. Hence one count suffices in every dimension up to $s$.
Proposition~\ref{prop:prspec} transfers this bound, with no change in
$B_0$, to the function fields in \eqref{eq:prdegree}.

\smallskip
\noindent\emph{The multiplier and the remaining level.}
By Corollary~\ref{cor:prspec} the group $H_K(X,Y)$ is finite. Choose
a class of order its exponent $e'$, using the split extension for
the zero group. Its middle term $Z$ has dimension $\dim X+\dim Y$.
Theorem~\ref{thm:extdisc} gives
\[
 (e')^2\Delta_K(X\times Y)\le\Delta_K(Z)\le B_0 .
\]
Thus $e'\le c$, so $e'\mid J$. The individual order $t$ divides
both $e'$ and $n$ by \eqref{eq:extkummer}. It is the least positive
multiplier by exactness. Lemma~\ref{lem:extkummer} gives the exact
remaining level $n/t$, which is $n$ if $(n,J)=1$. For an
isomorphism with $n>c$, this divisor exceeds one, and
Corollary~\ref{cor:extlift} gives an isogeny inducing the restriction.

\smallskip
\noindent\emph{Products.}
Write $\iota_i$ for inclusion of a source factor and $\pi_j$ for
projection to a target factor. The map
$f_{ji}=\pi_j[n]f\iota_i[n]$ is the corresponding entry. An integral
lift of $bf$ gives lifts of all $bf_{ji}$ by composition. Conversely
lifts of the entries assemble into a homomorphism of products by
adding the images in each target coordinate. Hence the admissible
multipliers are the intersection of the ideals $t(f_{ji})\Z$,
whose positive generator is their least common multiple. Each entry
order divides $\gcd(n,J)$ because the dimension bound holds for
every cross pair. The least common multiple still divides
$\gcd(n,J)$, although the argument gives no bound of $c$ for this
least common multiple. If $n\nmid J$, then $t(f)<n$. The restriction
to $n/t(f)>1$ of an isomorphism is still an isomorphism, so
Corollary~\ref{cor:extlift} again gives a $K$-isogeny.
Corollary~\ref{cor:bridgeQ} supplies the count under weak
Bombieri--Lang over $\Q$.
\end{proof}

\begin{example}[An obstruction at arbitrarily large levels]\label{ex:full}
Let $E/\Q$ be $y^2=x^3-x$. Its full two-torsion is rational and
$\End_\Q(E)=\Z$, since complex conjugation acts nontrivially on
$\Z[i]$. At level $n=2m$ for any odd $m$, take a transposition
of two nonzero points of $E[2]$ and the identity on $E[m]$.
The Chinese remainder decomposition gives an equivariant
automorphism of $E[n]$. No integer scalar induces it on $E[2]$.
Its restriction to $E[m]$ lifts and $t=2$. This also preserves
the Weil pairing, since every invertible matrix over $\F_2$ has
determinant one. Consequently an absolute lower bound on $n$ alone
cannot force integral lifting of a prescribed marking.
\end{example}

\begin{remark}
The smaller moduli dimension of Corollary~\ref{cor:four} applies
when the variety whose endomorphisms are being bounded has a ground
field principal polarization. For Theorem~\ref{thm:allmaps} this
would be needed on the middle terms of extensions. Principal
polarizations on $X$ and $Y$ alone do not supply that step in our
argument. Similarly, the field $K'$ of Theorem~\ref{thm:global}
allows arbitrary algebraic extensions for the endomorphisms of a
variety descending to $K$. The bound on the field of definition of
the middle term still matters in the lifting theorem.
\end{remark}

\newpage
\begin{cor}[Frey--Mazur consequences of integral lifting]\label{cor:fmapplication}
Let $E,F$ be elliptic curves over $\Q$. All torsion isomorphisms
below are $G_\Q$-equivariant.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Unconditionally}, suppose that $E$ and $F$ are not
$\Q$-isogenous. If $f:E[n]\xrightarrow{\sim} F[n]$ with $n>1$,
then
\[
 n\mid e(E,F):=\exp\Ext^1_\Q(E,F),\qquad
 n^2\mid\frac{\Delta_\Q(Z_f)}{\Delta_\Q(E\times F)},\qquad
 n\le\Xi(E\times F).
\]
In particular every possible level divides one integer depending
on the pair.
\item \emph{Under weak Bombieri--Lang over $\Q$}, there is an
absolute integer $C$ such that every isomorphism
$f:E[p]\xrightarrow{\sim}F[p]$ at a prime $p>C$ is induced by a
$\Q$-isogeny of degree prime to $p$. In particular the classical
Frey--Mazur conjecture holds under this hypothesis.
\end{enumerate}
\end{cor}
\begin{proof}
For (i), any nonzero homomorphism between elliptic curves is an
isogeny. Thus $\Hom_\Q(E,F)=0$, so a multiple $bf$ lifts exactly
when $bf=0$. Since $f$ is invertible and $F[n]$ has exponent $n$,
the least positive such $b$ is $n$. By
Lemma~\ref{lem:extkummer} the extension class of $Z_f$ therefore
has order $n$. This gives the first divisibility. The second follows
from Theorem~\ref{thm:extdisc}, and Corollary~\ref{cor:extheight}
gives $e(E,F)\le\Xi(E\times F)$. Both curves enter this height bound.

For (ii), take $s=2$ and $d=1$ in Theorem~\ref{thm:allmaps}.
Here the bound $s$ is on the \emph{sum} of the two dimensions.
Choose once and for all a prime $L>192$. Corollary~\ref{cor:bridgeQ}
supplies the required point bound in genus $16$, hence integers
$c,J$ independent of $E$ and $F$. Set $C=c$. Every prime $p>C$
is coprime to $J=\operatorname{lcm}(1,\ldots,c)$. Consequently
$t(f)\mid\gcd(p,J)=1$. The lift induces $f$ on all of $E[p]$.
It is nonzero and hence an isogeny. If its degree were divisible
by $p$, its geometric kernel would contain a point of order $p$,
contradicting injectivity on $E[p]$.
\end{proof}

The uniformity in (ii) concerns every pair of rational elliptic
curves. The genus-four argument in Section~\ref{sec:mark} gives
another route to the existence of an isogeny. The two arguments
use different counts, and neither establishes $C=17$.

\section{Simple pairs, descent and powers of a fixed support}\label{sec:forms}

\subsection{A converse with two simple factors}
We use Coleman's conjecture in the equivalent form that $\Delta_K(A)$
is bounded in bounded dimension and field degree
\cite[Lemma~3.1 and Proposition~3.2]{OSZext}.
R\'emond \cite[Theorem~1.1]{formsRem} derives uniform isogenies from
Coleman's conjecture. For integral lifting compare
\cite[Theorem~4.1(c) and Proposition~4.9]{OSZext} and
\cite[Theorem~1.5(1)]{GRext}. We give a converse which keeps track
of the additional information needed on split products.

A composition series over $K$ is a flag
$0=A_0\subset A_1\subset\cdots\subset A_r=A$ of abelian subvarieties
with $K$-simple quotients $S_i=A_i/A_{i-1}$. Its length $r$ counts
the simple factors with multiplicities in the isogeny category.
All dimensions and fields in the next theorem are bounded by $g$
and $d$, respectively, the field bound meaning $[K:\Q]\le d$.

\begin{theorem}[Reduction to length two]\label{thm:formstwo}
The following uniform bounds are equivalent, with the same ranges
of dimensions and field degrees.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $\Delta_K(A)$ is bounded for all $A$.
\item $\Delta_K(A)$ is bounded for $A$ of length at most two.
\item $\Delta_K(S)$ is bounded for simple $S$. For every pair of
simple varieties $S,T$ with $\dim S+\dim T\le g$, both
$\Delta_K(S\times T)$ and the exponents of the cokernels of
$\Hom_K(S,T)/n\to\Hom_{G_K}(S[n],T[n])$ are bounded uniformly in $n$.
\end{enumerate}
If $B\ge1$ suffices in \textup{(ii)}, then for $a=\dim A$ and $r\ge2$
one has
\begin{equation}\label{eq:formsbound}
                     \Delta_K(A)\le B^{2a^2(r-1)}.
\end{equation}
\end{theorem}

\begin{proof}
Clearly \textup{(i)} implies \textup{(ii)}. Given \textup{(ii)},
every class of order $t$ in $H_K(S,T)$ has middle term of length
two, so $t^2\Delta_K(S\times T)\le B$ by \eqref{eq:filtration}.
This gives \textup{(iii)}. Conversely, suppose the two discriminant
bounds in \textup{(iii)} are at most $C$ and the exponent bound
is $M$. Every class $\xi$ in $H_K(S,T)$ has order $t\le M$ by
\eqref{eq:extkummer} at level $t$. In \eqref{eq:filtration},
$S_\xi$ is an image of the diagonal lattice modulo $t$, and
$U_\xi$ contains $t^2\Hom_K(T,S)$. If the two diagonal ranks are
$h_S,h_T$ and the cross rank is $h$, this gives
\[
 \Delta_K(Z)\le C M^{2(h_S+h_T+2h)}\le C M^{8g^2}
\]
for the middle term $Z$. Thus \textup{(iii)} implies \textup{(ii)}.

We now deduce \textup{(i)} from \textup{(ii)}. Put $s_i=\dim S_i$,
$P=\prod_i S_i$ and $D_{ij}=\Delta_K(S_i\times S_j)$ for $i<j$.
Starting with $A_1=S_1$, construct an isogeny $\phi:A\to P$
inductively. At step $j$ push out the extension defining $A_j$
along the preceding isogeny $A_{j-1}\to\prod_{i<j}S_i$.
Let $t_{ij}$ be the order of the component in $H_K(S_j,S_i)$.
As above $t_{ij}^2\le B/D_{ij}$. Multiplying each component of the
preceding isogeny by $t_{ij}$ makes it extend to $A_j$, by the
pushout criterion. Combine these extensions with the quotient map
$A_j\to S_j$. Its kernel on the last coordinate is $A_{j-1}$, so
the degree of the combined isogeny is the previous degree times
$\prod_{i<j}t_{ij}^{2s_i}$. Hence
\[
                      \deg\phi\le\prod_{i<j}(B/D_{ij})^{s_i}.
\]

For an isogeny of degree $m$ from $A$ to $P$, the induced lattice
$L\subset H_1(P(\mathbb C),\Z)=V$ has index $m$. The subring of
$\End_K(P)$ preserving $L$ has index at most $m^{2a}$, by the
additive map to $\Hom_\Z(L,V/L)$. Conjugation identifies that
subring with a subring of $\End_K(A)$ of full rank. Indeed, a
rational endomorphism preserving integral homology is integral,
by the denominator argument in the proof of
Proposition~\ref{prop:filself}. Thus
$\Delta_K(A)\le m^{4a}\Delta_K(P)$.
Duality preserves the trace discriminant by transposition on rational
homology. Applying the same argument to the reversed dual flag
replaces $s_i$ by $s_j$ in the degree bound. The geometric mean gives
\[
 \Delta_K(A)\le\Delta_K(P)
     \prod_{i<j}(B/D_{ij})^{2a(s_i+s_j)}.
\]
By \eqref{eq:extproduct},
$\prod_{i<j}D_{ij}=\Delta_K(P)\prod_i\Delta_K(S_i)^{r-2}$.
Since $\sum_{i<j}(s_i+s_j)=a(r-1)$, this proves
\eqref{eq:formsbound}.
\end{proof}

\begin{remark}[Testing only automorphisms]\label{rem:formsshear}
The lifting test in \textup{(iii)} can be restricted to prescribed
automorphisms at prime powers $n=\ell^k$ of the form
\[
       (x,y)\longmapsto(x,y+f(x))\quad\text{on } (S\times T)[n].
\]
Here the test is a uniform bound on $n/m$ for the largest divisor
$m$ at which this marking lifts to an automorphism over $K$.
Any lift gives a lift of $f$ by taking its lower left block, and
a lift of $f$ gives an automorphism by the same formula. Thus the
loss is exactly the order of $\partial_n(f)$ by
Lemma~\ref{lem:extkummer}. A bound $M$ for prime powers gives the
common annihilator $\operatorname{lcm}(1,\ldots,\lfloor M\rfloor)$
at every level by primary decomposition. The marking matters since
the source and target of this automorphism are already identical.
\end{remark}

\begin{cor}\label{cor:formsabsolute}
When the bounds may be given separately for every $d$, one may
test \textup{(iii)} on absolutely simple factors alone.
\end{cor}
\begin{proof}
Pass to a Galois extension $L/K$ of degree at most
$|\mathrm{GL}_{2g}(\F_3)|$ defining all geometric endomorphisms
of $A$, as in \cite[Theorem~3.4]{OSZext}. Every $L$-simple
factor is absolutely simple, since any further decomposition gives
a rational idempotent on that factor and hence on $A$ by complete
reducibility. Consequently the preceding proof bounds $\Delta_L(A)$.
For descent, let $E=\End_L(A)$, $F=\End_K(A)$ and $m=[L:K]$.
Write $\#$ for trace duals in the respective rational spans. For
$x\in F^\#$ and $y\in E$, summing the conjugates of $y$ shows that
$m\Tr_A(xy)\in\Z$. Thus $x\mapsto mx$ maps $F^\#/F$ to $E^\#/E$
with kernel killed by $m$, because $E\cap(F\otimes\Q)=F$.
It follows that $\Delta_K(A)\le m^{\operatorname{rank}F}\Delta_L(A)$.
\end{proof}

\subsection{Unbounded multiplicities after finite extension}
For a nonzero abelian variety $C/L$, say that $V/L$ is supported
on $C$ if $V$ is $L$-isogenous to a subvariety of a power of $C$.
Let $d_L(C)$ denote the intrinsic order discriminant $d$ of
\cite[Notation~1.1 and Theorem~1.5]{GRext} for this support.
In particular
\begin{equation}\label{eq:formsgr}
 d_L(C)=\prod_\ell\disc\bigl(\Z_\ell[\rho_{C,\ell}(G_L)]\bigr)
                 \le \Xi_L(C)^2 ,
\end{equation}
where $\Xi_L$ is the function in Corollary~\ref{cor:extheight}
over $L$. This is \cite[Theorems~1.5(2) and 1.9(5)]{GRext}.
The integral image ring is unchanged on replacing $C$ by any
variety with exactly the same simple support over $L$. Indeed the
kernel of the group algebra action can be tested on the rational
Tate module and is independent of positive multiplicities.

\begin{theorem}[Descent of the lifting obstruction]\label{thm:formsdesc}
Let $L/K$ be a finite extension of number fields, of degree $m$.
Suppose $X_L,Y_L$ are supported on $C/L$. For $\xi\in H_K(X,Y)$
write $t_K,t_L$ for its orders over $K,L$. Then
\[
 t_L\mid t_K,\qquad t_K/t_L\mid m,\qquad
 t_L^2\mid d_L(C),\qquad t_K\le m\,\Xi_L(C).
\]
If $L/K$ is Galois, $t_K/t_L$ also divides the exponent of
$H^1(\Gal(L/K),\Hom_L(X,Y))$. No bound on the multiplicities of
the simple factors in $X_L,Y_L$ is needed.
\end{theorem}

\begin{proof}
Restriction gives the first divisibility. In \eqref{eq:extxi}
choose $s:X_L\to Z_L$ with $us=[t_L]$. Sum the conjugates over the
$m$ embeddings of $L$ over $K$. This produces a map defined over
$K$ lifting $[mt_L]$, proving the second divisibility. In the Galois
case the differences $\sigma s-s$ factor through $i$ and define a
cocycle with values in $\Hom_L(X,Y)$. A multiple of this cocycle
is a coboundary exactly when the same multiple of $s$ can be
corrected by a map to $Y_L$ to descend. Its order is therefore
$t_K/t_L$. Finally \cite[Theorem~1.5(1)]{GRext} at level $t_L$
and \eqref{eq:extkummer} give $t_L^2\mid d_L(C)$. Apply
\eqref{eq:formsgr}.
\end{proof}

\begin{cor}[Geometric isogeny classes and CM]\label{cor:formsCM}
Fix $d,b$ and a finite list of abelian varieties over $\overline\Q$.
For $[K:\Q]\le d$ and $\dim X+\dim Y\le b$, the exponents of
$H_K(X,Y)$ are uniformly bounded if every geometric simple factor
of $X$ and $Y$ is isogenous to a factor of a member of the list.
In particular the bound is unconditional for all pairs of CM
abelian varieties in these dimension and degree ranges. A common
integer kills the lifting obstructions at every level, also for
arbitrarily long finite products when each cross pair
satisfies these hypotheses.
\end{cor}
\begin{proof}
Take a model of the product $C$ of the list over a fixed number
field $F$. Over $KF$ apply the bounded-degree endomorphism field
construction of Corollary~\ref{cor:formsabsolute} to
$C\times X\times Y$. All geometric homomorphisms between the factors
are then defined over the resulting field $L$. In particular
surjections from powers of $C$ onto $X,Y$ descend there, giving
the support hypothesis. The degree $[L:\Q]$ is bounded and the
stable height of $C$ is fixed. Apply Theorem~\ref{thm:formsdesc}.
For CM take the finite list supplied by
\cite[Theorem~A]{cmOS}. For products take the least common multiple
of the integers up to the resulting bound and apply it to each
matrix entry of the torsion map.
\end{proof}

\begin{example}[Sharp descent even for geometric CM powers]\label{ex:forms}
For each $m>1$ choose a cyclic totally real extension $L/\Q$ of
degree $m$, for instance inside the cyclotomic field of a prime
congruent to $1$ modulo $2m$. Take $E:y^2=x^3+1$ over $\Q$ and
let $Z$ be the restriction of scalars of $E_L$. The trace
$u:Z\to E$ is addition on $E^m$ over $L$. Its kernel $Y$ becomes
$E^{m-1}$ and the extension splits over $L$. By adjunction,
$\Hom_\Q(E,Z)=\End_L(E)=\Z$, since the nonreal CM endomorphisms
are not defined over $L$. A generator is the diagonal, whose
composite with $u$ is $[m]$. Thus $t_\Q=m$ and $t_L=1$. In fact
the diagonal embeds $E[m]$ into $Y[m]$ and $\Hom_\Q(E,Y)=0$.
This exhibits the full loss at level $m$ over a fixed ground field
when both the dimension and the degree used for descent can grow.
\end{example}

\section{One copy, arbitrary powers and a finite quotient ring}\label{sec:stable}
Let $A,B$ over a number field $K$ have dimensions $a,b>0$ and
$\Hom_K(A,B)=0$. This is equivalent to disjoint $K$-simple supports.
A \emph{common subquotient} means a finite $G_K$-module which on
each side is a quotient of a $G_K$-stable subgroup of torsion.
The levels need not be the same. Write $e(A,B)$ for the least common
multiple of all their exponents, and $M(A,B)$ for the least common
multiple of their orders. Initially these may be infinite. We take
the exponent of the zero module to be one.

\subsection{Realization of the gluing exponent}
Howe and Lauter \cite[Definition~2.1]{HL} use common finite subgroup
schemes in two isogeny classes over a finite field. In characteristic
zero our definition by subquotients is the counterpart for the given
ground field. Indeed if $C=D/D'$ on the first side then $C$ embeds
in $A/D'$. Conversely pull back a finite subgroup along an isogeny
out of $A$ to express it as a subquotient. The same applies to $B$.

\begin{prop}\label{prop:onecopy}
Both integers are finite. The maximum of the central denominators
separating the two supports on varieties $K$-isogenous to $A\times B$
equals $e(A,B)$, and every such denominator divides it.
Some common subquotient has order $M(A,B)$.
In particular $M(A,B)\mid e(A,B)^{2\min(a,b)}$.
\end{prop}
\begin{proof}
Embed $C$ in $A',B'$ respectively isogenous to $A,B$ and take the quotient
$Z$ of $A'\times B'$ by the antidiagonal $C$. The two images are
embedded and their intersection is exactly $C$. Thus the denominator
is $\exp C$ by the descent calculation in Section~\ref{sec:rot}.
Conversely the intersection associated with any such denominator
is a common subquotient. Every isogeny $Z\to A\times B$ kills the
intersection, since the two images land in different factors. Hence
$|C|$ divides its degree. By Faltings's isogeny-class finiteness
\cite{Faltings} one may fix one such isogeny for each of finitely many
$K$-isomorphism classes. Their degrees have finite least common multiple.

For each prime choose a primary subquotient with maximal exponent,
omitting trivial ones. The direct sum of these choices is again a
common subquotient by primary decomposition. This realizes the least
common multiple. Repeat with maximal order instead. A primary
subquotient of torsion on the two sides needs at most $2\min(a,b)$
generators, proving the last statement.
\end{proof}

Consequently $e(A,B)\le B(a+b,d)$ under \eqref{rot:B} for
$[K:\Q]\le d$. A bound $\Delta_K(Z)\le D$ in dimension $a+b$
also gives $e(A,B)\le\sqrt D$. Indeed apply \eqref{eq:filtration} to
$0\to B'\to Z\to A'/C\to0$. Pullback by $[t]$ splits exactly when
there is a map $A'/C\to Z$ over $[t]$ on $A'/C$. Its image must lie
in $A'$ by disjointness, and its composite with $A'\to A'/C$ on the
source then equals $[t]$ on $A'$ by uniqueness up to a map to a finite
group. Such a map exists precisely for $tC=0$.

\begin{lemma}[Two filtrations]\label{lem:grid}
If $H$ is a common subquotient for $A^u,B^v$ with $u,v\ge1$, then
\[
 |H|\mid M(A,B)^{uv},\qquad \exp H\mid e(A,B)^{u+v-1}.
\]
\end{lemma}
\begin{proof}
Intersect a subgroup representing the first quotient with the
successive coordinate subgroups, then take its images in $H$.
This gives $0=F_0\subset\cdots\subset F_u=H$ with each factor
a subquotient for a single copy of $A$. Let $G_j$ be the corresponding
filtration for $B$. Put $D_{ij}=F_i\cap G_j$ and
$C_{ij}=D_{ij}/(D_{i-1,j}+D_{i,j-1})$ for positive indices.
Each $C_{ij}$ is a subquotient of both successive factors. Its order is
$|D_{ij}|\,|D_{i-1,j-1}|/(|D_{i-1,j}|\,|D_{i,j-1}|)$.
Multiplication telescopes. Also $e(A,B)D_{ij}\subset
D_{i-1,j}+D_{i,j-1}$, so induction gives the exponent bound.
\end{proof}

\subsection{The integral order of the joint representation}
For a prime $\ell$ let $R_A,R_B$ be the $\Z_\ell$-spans of the images
of $G_K$ on the Tate modules, and $R\subset R_A\times R_B$ the span
of the paired image. These are compact rings, since each span is a
finitely generated $\Z_\ell$-module. Put
\[
 T_\ell=R_A/\{x:(x,0)\in R\}
 \simeq R_B/\{y:(0,y)\in R\},\qquad T=\prod_\ell T_\ell .
\]
The isomorphism sends the class of $x$ to the class of any $y$ with
$(x,y)\in R$. This is well defined because both projections are
surjective and the displayed kernels are two-sided ideals. In particular
$R=R_A\times_{T_\ell}R_B$. All modules below are left modules. The
notation $T_\ell$ without an argument denotes this ring, whereas
$T_\ell(A)$ denotes a Tate module.

\begin{theorem}[Stable gluing]\label{thm:stable}
The ring $T$ is finite. The finite $G_K$-modules common to torsion
subquotients of powers of $A$ and $B$ are exactly the finite $T$-modules,
with action via the paired representation. Its regular module already
occurs for $A^{2a}$ and $B^{2b}$. In particular
\begin{align}
 e_\infty(A,B)&:=\operatorname{lcm}_{u,v\ge1} e(A^u,B^v)
       =\exp(T,+)= e(A^{2a},B^{2b}),\label{eq:stable}\\
 e(A,B)&\mid e_\infty(A,B)\mid e(A,B)^{2a+2b-1},\nonumber\\
 \prod_{\ell}[R_A\times R_B:R]&=|T|\mid M(A,B)^{4ab}.\nonumber
\end{align}
The index uses the additive groups of the rings, not the corresponding
groups of units.
\end{theorem}
\begin{proof}
For a common $\ell$-primary module the actions via $R_A$ and $R_B$
agree on $R$, by linearity and equivariance. In particular the two
ideals in the definition act trivially. This gives the action of
$T_\ell$. It is unique since the images of group elements span.

For $k\ge1$ consider $T_\ell/\ell^kT_\ell$. Evaluation on a basis
embeds $R_A$ equivariantly into $T_\ell(A)^{2a}$, using left
multiplication on the source. The kernel of the surjection from $R_A$
to this finite quotient is open because it contains $\ell^kR_A$, and the
subspace and module topologies agree by Smith normal form. Hence
evaluation followed by reduction modulo a sufficiently large power
of $\ell$ realizes the quotient as a subquotient of $A^{2a}$-torsion.
The same holds for $B^{2b}$. By Lemma~\ref{lem:grid} all these
quotients are killed by $e(A,B)^{2a+2b-1}$. Since $T_\ell$ is finite
as a $\Z_\ell$-module in the sense of finite generation, its
$\ell$-adic filtration is separated. Thus it is killed by the same
integer, has finite cardinality and vanishes away from its prime divisors.

Take $k$ large at the remaining primes and combine by primary
decomposition. This realizes the regular module on the asserted
powers. Every finite $T$-module is a quotient of a finite direct sum
of regular modules. This proves the converse and the exponent identity.
Finally the additive map taking the difference of the two images
in $T_\ell$ is onto with kernel $R$. Apply Lemma~\ref{lem:grid}
to the regular module for both divisibilities.
\end{proof}

\begin{cor}[Irreducible residual module]\label{cor:matrix}
Suppose $a=b$ and $A[\ell]$ is absolutely irreducible. Then
$T_\ell\simeq M_{2a}(\Z/\ell^r\Z)$, where $r$ is the largest integer
$k\ge0$ for which $A[\ell^k]\simeq B[\ell^k]$ over $K$.
This is also the largest $k$ for which their Frobenius traces agree
modulo $\ell^k$ at almost all places. For $r=0$ the ring is zero.
\end{cor}
\begin{proof}
If $T_\ell\ne0$, any simple constituent of its regular module is
a constituent of both $A[\ell]$ and $B[\ell]$, by filtering torsion
by powers of $\ell$. Equal dimensions force $B[\ell]\simeq A[\ell]$.
Absolute irreducibility gives the full matrix algebra modulo $\ell$
by the density theorem, and Nakayama's lemma gives both full integral
matrix rings. Every two-sided ideal is a matrix ideal, by multiplication
by matrix units. The quotient is therefore as asserted. The induced
algebra isomorphism between the two matrix quotients is inner after
choosing bases. Indeed the images of the diagonal units split the free module
into isomorphic rank-one summands over a local ring, and the other units
transport one generator to compatible generators. This conjugates the
two actions at level $\ell^r$. Conversely any such isomorphism gives
a common module of exponent $\ell^k$, whence $k\le r$.

If traces agree at almost all places, Chebotarev gives agreement on
the whole group and then on $R$ by linearity. For $(x,0)\in R$ we
obtain $\Tr(xz)\equiv0\bmod\ell^k$ for every $z\in R_A$ by multiplying
by a lift. The first matrix ring is full even when $T_\ell=0$.
The trace pairing on that ring is perfect by the matrix units. Thus
the ideal lies in $\ell^kR_A$, proving $k\le r$. The reverse follows
from conjugacy.
\end{proof}

\section{How much Frobenius data suffices?}\label{sec:traces}

For a pair $A,B$ of positive dimensions $a,b$ put $W=A\times B$.
No disjointness assumption is made unless specified. Put
\[
 d_\ell=\dim_{\Q_\ell}\Q_\ell[\rho_{W,\ell}(G_K)]
 \le 4a^2+4b^2,\qquad d_n=\max_{\ell\mid n}d_\ell,\quad n\ge2 .
\]
Write $a_v(A)$ for the trace of arithmetic Frobenius on the covariant
Tate module at a good place $v$, away from the residue characteristic.
It is an integer independent of the auxiliary prime.
Rajan \cite{Rajan} studies density thresholds for characteristic-zero
representations. We need the following finite-congruence test, including
nonsemisimple reduction.

\begin{lemma}[Density test]\label{lem:density}
If the set of common good places with $a_v(A)\equiv a_v(B)\pmod n$
has upper Dirichlet density greater than $1-1/d_n$, then the traces
agree modulo $n$ on the whole Galois group.
\end{lemma}
\begin{proof}
Suppose the test fails at $\ell^k\Vert n$. On the integral joint
span $R_\ell$ let $f$ be the difference of the diagonal traces.
Then $f(R_\ell)=\ell^j\Z_\ell$ with $j<k$. Divide $f$ by $\ell^j$
and reduce modulo $\ell$. The resulting nonzero linear form on
$R_\ell/\ell R_\ell$ is nonzero on the image of a group element,
since the group spans the ring. The function on the group so obtained
factors through the finite image $G$ modulo $\ell^k$, since its
values use traces modulo $\ell^{j+1}$. Its right translates span a
space of dimension at most $d_\ell$, being restrictions of forms
$x\mapsto\ell^{-j}f(xy)\bmod\ell$ for group elements $y$. Choose a
basis of translates. Their supports cover $G$, since some translate
is nonzero at every specified element. The original support therefore
has proportion at least $1/d_\ell$ in $G$. It is conjugation invariant
and consists of failures of the congruence. Chebotarev gives the
contradiction, ignoring finitely many excluded places.
\end{proof}

\begin{theorem}[Trace bounds]\label{thm:trace}
Assume the density hypothesis of Lemma~\ref{lem:density} and suppose
$A,B$ are not $K$-isogenous. Group the simple classes where the
multiplicity in $A$ is larger, interchanging $A,B$ if necessary to
get a nonempty set. Write $\alpha$ for the sum of the positive
multiplicity differences weighted by the corresponding dimensions.
Then
\[
                     n\le 2\alpha\,\Xi(W).
\]
If the dimensions coincide, there is also a height-free conditional
estimate
\[
     n\le 2\alpha\, B(a+b,d)^{2(a+b)-1},
       \qquad [K:\Q]\le d,
\]
using only the count in Theorem~\ref{rot:den} in dimension $8(a+b)$.
The same estimate holds with $B_*$ of \eqref{rot:Bstar}. For unequal
dimensions one always has $n\mid 2(a-b)$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:density} gives the congruence on every group element,
including the identity, proving the last assertion. At each $\ell$
let $p$ denote the rational central projector onto the specified
classes on $W$. It lies in the rational Galois span. Indeed Faltings'
theorem identifies the commutant with $\End_K^0(W)\otimes\Q_\ell$
and gives semisimplicity. The double centralizer theorem now applies,
and $p$ is central in this commutant. Adjoin $p$ to $R_\ell$ to form
the order $R'_\ell=R_\ell+R_\ell p$. Put $j_\ell=[R'_\ell:R_\ell]$.
The ordinary regular trace on the order is integral, so
$j_\ell^2\mid\disc R_\ell$ in the intrinsic convention of
\cite[Notation~1.1]{GRext}. Here divisibility refers to the
$\ell$-part of the discriminant. Consequently
\[
  \prod_\ell j_\ell \le
  \bigg(\prod_\ell\disc R_\ell\bigg)^{1/2}\le \Xi(W)
\]
by \cite[Theorem~1.9(5)]{GRext}. The trace difference on
$j_\ell p\in R_\ell$ is $2\alpha j_\ell$ and lies in $n\Z_\ell$ by
linearity. Multiplication of the local divisibilities proves the
unconditional assertion.

For equal dimensions cancel the common factors with their minimum
multiplicities in the isogeny category. The remaining varieties $X,Y$
have disjoint supports and dimension $\alpha$ each. Cancellation
preserves the trace difference on every group element, since it
takes place on rational Tate modules. In the paired ring for $X,Y$
one has $(e_\infty(X,Y),0)$ at every prime by Theorem~\ref{thm:stable}.
Taking traces gives
\[
 n\mid 2\alpha e_\infty(X,Y),\qquad
 e_\infty(X,Y)\mid e(X,Y)^{4\alpha-1}.
\]
A central denominator on a variety isogenous to $X\times Y$ persists
after adjoining the cancelled factors on both sides. Extend the
projector using the same set of simple classes. On each adjoined
simple factor it is zero or one, so the denominator is unchanged.
Proposition~\ref{prop:onecopy} and the counts of Section~\ref{sec:rot}
in dimension $8(a+b)$ finish the proof.
\end{proof}

\begin{cor}\label{cor:absheight}
For disjoint supports one has $|T|\le\Xi(W)$. If also $a=b$ and
$A[\ell]$ is absolutely irreducible for each $\ell\mid n$, the
density hypothesis gives $n^{4a^2}\le\Xi(W)$ and
$A[n]\simeq B[n]$.
\end{cor}
\begin{proof}
For disjoint supports, adjoining the projector onto $A$ gives
exactly $R_A\times R_B$. Thus $j_\ell=|T_\ell|$.
Apply Corollary~\ref{cor:matrix} and primary decomposition.
\end{proof}

\begin{prop}[The elliptic trace ideal]\label{prop:h}
For two nonisogenous elliptic curves over $K$, write $h$ for the
largest integer such that their traces agree modulo $h$ at almost
all common good places. Then
\[
             e_\infty(A,B)\mid h\mid 2e_\infty(A,B).
\]
If $A[2]$ has a Galois element of trace one modulo two, then
$h=e_\infty(A,B)$.
\end{prop}
\begin{proof}
The two determinants on $G_K$ are the cyclotomic character.
Cayley--Hamilton gives
$\rho(g)+\det(\rho(g))\rho(g)^{-1}=\Tr(\rho(g))I$ on each side.
Thus the scalar pair of traces belongs to the paired ring for every
$g$. Its two entries have equal image in $T_\ell$, whose identity
has additive order $\exp(T_\ell,+)$. This proves the first divisibility
using Chebotarev. Conversely, any admissible modulus divides
$2e_\infty$ by testing the trace difference on $(e_\infty,0)$.
This gives finiteness, and admissible moduli are closed under least
common multiples. At two, multiplying $(e_\infty,0)$ by a lift of an odd-trace
element removes the possible extra factor two.
\end{proof}

For comparison, an isomorphism on $n$-torsion for disjoint supports
already implies $n\mid e(A,B)$. The distinction between $e$ and
$e_\infty$ allows the trace argument to cover reducible residual
representations without a trace-to-isomorphism assertion for them.

\divisionhead{II}{Projective representations and complex multiplication}

\section{Projective congruences and the mixed CM case}\label{sec:mixed}

A projective congruence at level $n\ge2$ means conjugacy modulo scalar
units. Explicitly there is a $\Z/n\Z$-linear isomorphism $f:A[n]\to B[n]$
such that $f\rho_A(\sigma)f^{-1}=\chi(\sigma)\rho_B(\sigma)$ for
all $\sigma\in G_K$, where the scalar $\chi(\sigma)$ is a unit.
It is a character by multiplication. At composite levels this definition
fixes the meaning of projective and does not require a single quadratic
twist of the original variety.

\subsection{Independent signs at different primes}
For elliptic curves, equality of determinants gives $\chi^2=1$ for
the scalar character above. We say two curves are isogenous up to
quadratic twist if one is $K$-isogenous to a quadratic twist of the
other, allowing the trivial twist. Write $\omega(m)$ for the number
of distinct prime divisors of $m$.

\begin{prop}\label{prop:signs}
Let $A,B$ be CM elliptic curves over a number field of degree $d$.
Suppose they are projectively congruent at level $n$ but are not
isogenous up to quadratic twist. Write $m$ for the largest divisor
of $n$ prime to six. Then
\[
 \varphi(m)\le 3d\,2^{\omega(m)},\qquad
 m\le \frac{45}{4}d^2,\qquad n\le 2160d^2 .
\]
For distinct CM fields, the stronger estimate $n\le270d^2$ holds.
\end{prop}
\begin{proof}
For $r\ge3$ put $U_2(r)=\{u\in(\Z/r\Z)^\times:u^2=1\}$.
For different CM fields restrict first to the inverse image of the
diagonal $\{\pm1\}$ under $\chi$ at level $n\ge3$. This costs a
field extension of degree at most $|U_2(n)|/2$. A quadratic twist
over this field gives a linear congruence. The two different CM
fields preclude geometric isogeny. Thus Theorem~\ref{thm:CMdegree}
gives $\varphi(n)\le3d|U_2(n)|$. For an odd prime power the local
group has order two. At $2^k$ it has order $1,2,4$ for $k=1,2,\ge3$,
respectively, by factoring $u^2-1$. For an odd prime $q$ the factor at $q^k$ in
$\varphi(n)^2/(n|U_2(n)|^2)$ is $q^{k-2}(q-1)^2/4$.
Its minimum occurs at $k=1$, giving at least one at primes
$q\ge7$, $4/5$ at five and $1/3$ at three. At two the factor
is $1/2$ at $k=1$, $1/4$ at $k=2$ and $2^{k-6}$ at $k\ge3$.
Consequently the full product is at least
$(4/5)(1/3)(1/8)=1/30$, even if some primes are absent.
It follows that $n\le30(3d)^2=270d^2$, also valid directly for
$n=2$. Applied to $m>1$ the same argument has
$|U_2(m)|=2^{\omega(m)}$ and a lower bound of $4/5$ for the
product. This gives $m\le(5/4)(3d)^2=45d^2/4$ and the stated
totient estimate. Both are immediate for $m=1$.

Suppose now the fields coincide, and use the common-field notation
of Section~\ref{sec:CMdegree}. For each $p^k\Vert m$ with $m>1$
the component $\chi_p$ takes values in $\{\pm1\}$. Twisting the
second curve by $\chi_p$ gives a congruence but no isogeny over
$K$. Thus $\epsilon\chi_p$ is nontrivial on $G_L$. All differences
of distinct roots in $\mu(F)$ are units above $p\ge5$.
The trace calculation of that section applied to this twist gives
\[
       \gamma_1/\bar\gamma_1\equiv(\epsilon\chi_p)^{-1}
                       \pmod {p^k}\quad\text{on }G_L .
\]
The same $\epsilon$ works at all primes, since the twisted Hom
character is its product with the corresponding sign. By simultaneous
reciprocity the ratios $u/\bar u$ for $u\in H$ modulo $m$ therefore
lie in the product of the diagonal $\mu(F)$ and the independent
local signs. These groups intersect in at least the two diagonal
signs. Hence $\varphi(m)\le C_F(m)\le [L:F]w2^{\omega(m)-1}$,
giving the first bound. The local estimate at primes $\ge5$
gives the second. Both hold trivially when $m=1$.

To include the small primes, put $n_0=n/2$ when $8\mid n$ and
$n_0=n$ otherwise. We may assume $n_0>2$. At every $p^k\Vert n_0$
the scalar character now reduces to a sign character $\chi_p$.
For $p=2$ this follows from the description of the roots of unity
of order dividing two modulo $2^b$, which reduce to $\pm1$ modulo
$2^{b-1}$ for $b\ge3$. For a component of modulus two use the
trivial character. Twist separately at each prime as above and let
$\zeta_p$ generate the nontrivial image of $\epsilon\chi_p$ on $G_L$.
Set
\[
 J_p=(p^k\OO_F:1-\zeta_p),\quad
 g_p=c((1-\zeta_p)\sqrt{D_F}),\quad
 s_p=p^{\max(0,k-v_p(g_p))},\qquad s=\prod_{p\mid n_0}s_p.
\]
The same coset argument as in Section~\ref{sec:CMdegree} gives
$\gamma_1/\bar\gamma_1\equiv(\epsilon\chi_p)^{-1}\pmod{J_p}$
on $G_L$. By Lemma~\ref{lem:CMcontent} and primary independence the
ratio image of $U_F$ in the product of these quotients has size
$C_F(s)$. For $u\in H$ it is contained in the reduction of
$\mu(F)U_2(n_0)$ by Lemma~\ref{lem:CMsim}. Before reducing to the
$J_p$ the two groups have at least the two common diagonal signs
in $(\OO_F/n_0\OO_F)^\times$. Thus
\[
                 C_F(s)\le d\,w\,|U_2(n_0)|/2 .
\]
One has $\varphi(n_0)\le 2 C_F(s)$. Indeed for $w=2,4$ only the
prime two can cause loss. If $2$ does not split, the factor is
at most $\varphi(4)=2$ by Lemma~\ref{lem:CMcontent}, and if it
splits then $v_2(g_2)=1$ and the loss is at most two.
For $w=6$ the prime two is inert and $v_2(g_2)\le1$, so the
loss there is at most $\varphi(2)=1$. At three the loss is at
most $\varphi(3)=2$. These assertions follow from the table in
the proof of Theorem~\ref{thm:CMdegree}, also when the chosen
orders of the $\zeta_p$ differ. The local lower bound already
proved gives
\[
       n\le 2n_0\le60\big(\varphi(n_0)/|U_2(n_0)|\big)^2
           \le2160d^2 .
\]
\end{proof}

\begin{cor}\label{cor:signsall}
For any two elliptic curves over $K$ not isogenous up to quadratic
twist, suppose there is a bound $C\ge2$ for the linear congruence
levels between the first curve and every quadratic twist of the
second. Every projective congruence level then divides
$2\operatorname{lcm}(1,\ldots,\lfloor C\rfloor)$.
Unconditionally one may take $C=\max(2,\Xi(A\times B))$.
Under the count hypothesis one may use $\max(2,B_*(2,d))$.
\end{cor}
\begin{proof}
Apply the same prime-power extraction of signs. The odd primary
parts are bounded by $C$ and the two-primary part by $2C$,
with half that part dividing the indicated least common multiple
when $n$ is even. The height is unchanged by any twist, and
Theorem~\ref{main:c} applies to each resulting pair.
\end{proof}

\subsection{Transporting endomorphisms}
\begin{theorem}[A gap in endomorphism ranks]\label{thm:gap}
Suppose $A,B$ are projectively congruent at level $n$. For a finite
extension $L/K$ write $r_A=\operatorname{rank}\End_L(A)$ and
$r_B=\operatorname{rank}\End_L(B)$. If $r_B>r_A$, then
\[
   (\Z/n\Z)^{r_B-r_A}\ \lhook\joinrel\longrightarrow\
   H_L(A,A)[n],\qquad n\le \Xi(A_L)
\]
over number fields, where the height bound is evaluated over $L$.
In particular if $A/K$ is a non-CM elliptic curve, $B/K$ is CM
and $[K:\Q]=d$, then
\begin{equation}\label{eq:mixed}
 n\le \left(7^8\,2d\max\{1,\log(2d),h_F(A)\}\right)^2.
\end{equation}
There exists a surface $Z/L$ isogenous to $A^2$ with
$[L:K]\le2$ and $\Delta_L(Z)=16n^4$ in this elliptic case.
\end{theorem}
\begin{proof}
Conjugation by $f$ identifies the two algebras of equivariant
endomorphisms at level $n$ over $L$, since scalars cancel.
Thus the algebra on $A[n]$ contains a free module of rank $r_B$
over $\Z/n\Z$ from $\End_L(B)/n$ by \eqref{eq:extkummer}.
Its intersection with the image of $\End_L(A)/n$ is generated by
at most $r_A$ elements at each prime. By Smith normal form at
$\ell^k\Vert n$, quotienting a free module of rank $r_B$ by such a
submodule leaves at least $r_B-r_A$ free summands. Combine these
in the Kummer cokernel. The exponent estimate is
\cite[Theorem~1.9(4)]{GRext}, applied directly to $A_L$.

For elliptic curves take $L=KF$ with $F$ the CM field. All
endomorphisms of $B$ are then defined over $L$ by their action on the
tangent space. The ranks are two and one, respectively.
Stable height is unchanged by this extension, giving \eqref{eq:mixed}.
An extension class of order $n$ in $H_L(A,A)$ has middle term $Z$
with the asserted discriminant by Proposition~\ref{prop:filself}.
Indeed the homology trace form on $M_2(\Z)$ is twice the ordinary
matrix trace pairing, of absolute determinant $2^4$.
\end{proof}

This gives a precise conditional variant. A bound $\Delta_L(Z)\le D$
just for the indicated surfaces over fields of degree at most $2d$
would give $n\le D^{1/4}/2$. The CM curve and its conductor are absent
from both estimates. For a fixed non-CM curve the height bound holds
simultaneously for all its quadratic twists, by invariance of stable
height over $\overline K$.

\subsection{An independent finite test for the five reference classes}

Let $A_0/\Q$ be elliptic and let $F$ be an imaginary quadratic field
of discriminant $D_F$. Let $A$ be a quadratic twist of $A_0$ and $E$
any rational CM curve with CM field $F$. For a good prime $q$ of $A_0$
inert in $F$ and $\ell\ne q$, any lift of Frobenius at $q$ has trace
zero on $V_\ell(E)$. Indeed it acts by the nontrivial automorphism
on $F$ and exchanges the two CM eigenspaces after extending scalars.
This argument requires no good reduction of $E$ at $q$. The trace on
$V_\ell(A)$ is $\pm a_q(A_0)$ even if the twisting character is
ramified at $q$. Thus a projective congruence at level $n$ implies
\begin{equation}\label{eq:witness}
         \ell^{v_\ell(n)}\mid a_q(A_0)\qquad(\ell\ne q).
\end{equation}
The same holds for a trace congruence on the group. When $A_0$ has
no CM it also holds with $n=e_\infty(A,E)$ by Proposition~\ref{prop:h}.
Given two disjoint sets of such $q$ with the same nonzero gcd of
traces $c$, each prime $\ell$ can be avoided by one of the sets.
It follows that $n\mid c$.

\begin{cor}\label{cor:five}
Let $A$ be any quadratic twist of a reference curve in the table.
Let $E/\Q$ be any CM elliptic curve. The level of a projective
congruence, and separately $e_\infty(A,E)$, must divide the entry
in the column of the fundamental discriminant of $E$. In particular
there is no such projective congruence for $n\ge5$.
\[
\begin{array}{c|rrrrrrrrr}
 &-3&-4&-7&-8&-11&-19&-43&-67&-163\\\hline
54\mathrm a2  &3&1&1&1&1&1&1&1&1\\
96\mathrm a1  &2&4&2&2&2&2&2&2&2\\
864\mathrm a1 &1&3&1&1&1&1&1&1&1\\
864\mathrm b1 &2&3&1&1&1&1&1&1&1\\
864\mathrm c1 &2&1&1&1&1&1&1&1&1
\end{array}
\]
\end{cor}
\begin{proof}
The nine fields exhaust the rational CM list \cite[Table~1]{cmZ}.
In row order the polynomials on the right of $y^2=f(x)$ are
\[
\begin{gathered}
 x^3-1971x-44658,\qquad x^3+x^2-2x,\qquad x^3-3x+6,\\
 x^3-24x+48,\qquad x^3+24x-16 .
\end{gathered}
\]
See \cite[after Proposition~2.4]{FNS} and \cite[Corollary~11.10]{extCM31}.
Their invariants are outside the rational CM list, and every prime
from $5$ to $73$ is good for these models. For reproducibility the
following finite procedure proves every entry without a curve database.
For each column retain primes $5\le q\le73$ with
$(D_F/q)=-1$ and nonzero
$a_q=-\sum_{x=0}^{q-1}(f(x)/q)$, using Legendre symbols.
For each row and column take the gcd of those traces. Starting at
zero, scan the retained primes in increasing order and select a
prime exactly when it changes the running gcd, stopping when the
target gcd is reached. Delete the selected primes and repeat once.
Both scans give the entry shown. For example, for $864\mathrm b1$
and $-4$, the first scan takes $7$ with trace $-3$ and the
second takes $11,19$, with traces $-6,3$. The complete list is supplied in \texttt{inert.csv}.
Apply \eqref{eq:witness} to each primary part.
\end{proof}

The rows are the five alternatives remaining in
\cite[Corollary~11.10]{extCM31} for primitive solutions with $xyz\ne0$ of
$x^2+y^3=z^{31}$ after the CM alternatives have been excluded.
The calculation separates reference representations from CM
representations at other levels. It does not control arbitrary points
on the five modular twists, or exclude the known solution
$(3,-2,1)$ on the fourth branch. In particular it uses neither a
Selmer upper bound on that branch nor a height lower bound for $z$.

\subsection{Denominators in the unresolved inert case}\label{sec:local}
We next use the actual CM quadratic character, which imposes more
than containment in a nonsplit normalizer.

\begin{prop}\label{prop:local}
Let $E/\Q$ have CM by an order in $F$ and $p\ge11$ be inert in $F$.
Suppose $A/\Q$ is projectively congruent to $E$ modulo $p^a$,
$a\ge1$. For any rational prime $q$ with $v_q(j(A))<0$,
\[
 q\ne p,\qquad q\nmid D_F,\qquad
 p^a\mid v_q(j(A)),\qquad q\equiv(D_F/q)\pmod {p^a}.
\]
If $q$ splits in $F$ then also $4q\ge p^{2a}$.
\end{prop}
\begin{proof}
The determinants agree, so the scalar character has square one.
For an odd prime power it takes values in $\{1,-1\}$. A quadratic
twist of $A$ therefore gives a linear congruence without changing
$j$. Locally twist both curves by the character making $A$ a Tate
curve, with parameter $z$ of valuation $-v_q(j(A))$
\cite[Ch.~V]{sharpAdv}. In this proof $A,E$ denote the local twists.
The CM field and the action on it are unchanged. The prime $p$
does not divide the order conductor by the rational CM list.
Consequently $E[p^a]$ is free of rank one over
$\OO_F/p^a\OO_F$, and Galois acts by units and conjugation.
A nonsplit Cartan element modulo $p$ with a rational eigenline
is scalar, and an element in the other coset has trace zero.
For $q=p$ the Tate filtration has diagonal characters
$\chi_p,1$ with $\chi_p$ surjective on inertia modulo $p$.
An element with ratio different from $\pm1$ is impossible.

For $q\ne p$, inertia on the Tate torsion is upper unitriangular.
Its image modulo $p$ on $E$ is trivial since the normalizer has
order $2(p^2-1)$. CM gives potentially good reduction, hence finite
inertia on $T_p(E)$. The kernel of reduction modulo $p$ is
torsion-free for $p$ odd. Thus $E$ has good reduction after the
indicated twist by the N\'eron--Ogg--Shafarevich criterion.
Inertia fixes $F$ by the faithful action of its endomorphism field
on the rational Tate module, so $q\nmid D_F$. The congruence implies
that inertia fixes the whole Tate $p^a$-torsion. Since the roots of
unity are unramified, the Kummer description of that torsion puts
$z^{1/p^a}$ in the maximal unramified extension. Its valuation is
integral, as required.

Arithmetic Frobenius has trace $q+1$ modulo $p^a$ and a primitive
eigenvector of eigenvalue $q$ from the roots of unity. When $q$ is
inert in $F$ its trace is zero by semilinearity. When $q$ splits it
acts by multiplication, and the primitive eigenvector is a unit
in the unramified quadratic ring modulo $p^a$. Thus the action is
scalar $q$, forcing $q\equiv1$ by the trace. Write the integral
Frobenius matrix as $qI+p^a V$. Its discriminant is divisible by
$p^{2a}$, by expanding the trace squared minus four times the
determinant. This discriminant is $a_q(E)^2-4q<0$ by Hasse and
the fact that $q$ is prime. The last bound follows.
\end{proof}

\subsection{A conductor identity and the integral mixed case}
\label{sec:twcond}

For an elliptic curve $B/\Q$ let $N(B)$ denote its conductor and put
\[
  N_{\rm tw}(B)=\min_{\chi}N(B^\chi),
  \qquad b(B)=\prod_{v_q(j(B))<0} q,
\]
where $\chi$ runs through quadratic characters, including the trivial
one. Thus $b(B)$ is the radical of the positive denominator of $j(B)$.
We retain the hypotheses of Proposition~\ref{prop:local}: $E/\Q$ has
CM by an order in $F$, $p\ge11$ is inert in $F$, and $A/\Q$ is
projectively congruent to $E$ modulo $p^a$ with $a\ge1$.

\begin{theorem}\label{thm:twcond}
One has the exact identity
\[
       N_{\rm tw}(A)=N_{\rm tw}(E)b(A),
       \qquad \gcd(N_{\rm tw}(E),b(A))=1 .
\]
If $q\mid b(A)$ splits in $F$, the estimate of
Proposition~\ref{prop:local} sharpens to $4q\ge |D_F|p^{2a}$.
\end{theorem}

The place $p$ requires a separate argument. We give the local calculation
to distinguish the two possible orderings of the inertia characters.
Compare the formal group calculation of \cite{extCM31} and the more detailed
local image results of \cite[\S\S2,8]{cm2BFL}.

\begin{lemma}\label{lem:twcondp}
If $A[p]\simeq E[p]$ linearly, the conductor exponents at $p$
are equal. For $p\ge13$ the valuations of the minimal discriminants
are equal as well.
\end{lemma}
\begin{proof}
Inertia at $p$ fixes $F$ and acts on $E[p]$ through
$(\OO_F/p\OO_F)^\times=\F_{p^2}^\times$. Its determinant is
surjective onto $\F_p^\times$, so its image cannot be scalar.
Consequently the two inertia modules are irreducible over $\F_p$.

Let $B$ be either curve. By Proposition~\ref{prop:local} and the
integrality of the CM invariant, $B$ has potentially good reduction.
Choose a minimal short equation $y^2=x^3+ux+v$ over $\Q_p$ and
write $d=v_p(\Delta_B)$ with $v_p(p)=1$. Integrality of $j$ and
$j-1728$ gives $3v_p(u),2v_p(v)\ge d$. Thus $0\le d<12$ by
minimality, and $d=11$ is impossible since it would force
$v_p(u)\ge4$, $v_p(v)\ge6$. Choose $r^{12}=p^d$. The equation in
coordinates $X=x/r^2$, $Y=y/r^3$ has good reduction.
Reduction is supersingular. Indeed, in the ordinary case the
kernel of reduction in $B[p]$ has order $p$ and is invariant under
inertia, since conjugation changes $r$ only by a unit. We use the
formal group and reduction results of \cite[Chs.~IV,V,VII]{sharpSil}.

All nonzero points of $B[p]$ therefore have formal parameter
$T=-X/Y=r(-x/y)$ of positive valuation. These valuations coincide:
otherwise the points of largest valuation together with zero would
be a proper nonzero inertia-stable subgroup by the integral formal
group law. Put $m=p^2-1$. The series $[p](T)/T$ has constant term
$p$ and order $m$ after reduction. By Weierstrass preparation the
sum of the valuations of its $m$ roots in the open disc is one.
Hence $v_p(T)=1/m$ on nonzero $p$-torsion.

Take $\pi^m=p$ and put $k=1-md/12\in\Z$.
The map $P\mapsto\overline{(-x(P)/y(P))\pi^{-k}}$, sending zero to
zero, embeds $B[p]$ additively into $\overline{\F}_p$: the higher
terms of the formal group law vanish after scaling and reduction.
On the image inertia acts by $\psi^k$, where
$\psi(\sigma)=\overline{\sigma(\pi)/\pi}$ has order $m$ by tame
ramification. Thus the two characters over $\overline{\F}_p$ are
$\psi^k,\psi^{pk}$, since the image has dimension two over $\F_p$
and the action is irreducible.

Write $d_A,d_E$ and $k_A,k_E$ for the two sets of parameters.
Either $k_A\equiv k_E\pmod m$, which gives $d_A=d_E$, or
$k_A\equiv pk_E\pmod m$. The latter implies $m/12\mid p-1$,
so $p=11$ and $d_A+d_E\equiv11\pmod{12}$. As neither valuation
can be eleven, one vanishes exactly when the other does.
The conductor exponent at $p\ge5$ is zero for good reduction and
two for additive potentially good reduction
\cite[Ch.~IV]{sharpAdv}. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twcond}]
Remove the scalar character by quadratically twisting $A$, as in
Proposition~\ref{prop:local}. Every further simultaneous quadratic
twist preserves the linear congruence. Consider such a pair.
At $q\nmid p b(A)$ both curves have potentially good reduction,
so the inertia actions on their $p$-adic Tate modules are finite.
Reduction modulo $p$ is injective on these finite images, since the
principal congruence kernel is torsion-free. Their common residual
image on inertia has order prime to $p$, being contained in a
nonsplit Cartan normalizer. For every ramification subgroup, averaging
shows that the dimension of invariants is unchanged by reduction.
The Artin conductor formula gives equal local exponents, including
the wild contributions at $2,3$. At $p$ use Lemma~\ref{lem:twcondp}.

For $q\mid b(A)$ one has $q\ge5$ and $q\ne p$ by
Proposition~\ref{prop:local}. Locally a quadratic twist makes $A$
multiplicative and $E$ good by the proof there. If this twist is
ramified, it can be effected up to an unramified twist by the
quadratic character of $\Q(\sqrt{(-1)^{(q-1)/2}q})$. This character
is unramified at every other finite prime. Before removing ramification
the two conductor exponents are both two, since a ramified quadratic
twist of good or multiplicative reduction at $q\ge5$ is additive.
Afterwards they are one for $A$ and zero for $E$.
Hence any twist minimizing either conductor simultaneously attains
these latter exponents at all denominator primes. Everywhere else
the exponents agree for every simultaneous twist. This proves both
conductor assertions.

For a split denominator prime $q$, use the local twist giving $E$
good reduction. Its Frobenius endomorphism commutes with $F$ since
the CM endomorphisms specialize and are defined over $\Q_q$.
The centralizer of $F$ in the geometric endomorphism algebra of the
reduction is $F$ itself, in either the quadratic or quaternion case
\cite[Ch.~V]{sharpSil}. Thus Frobenius is an algebraic integer
$\alpha\in\OO_F$ of norm $q$. Its action is scalar modulo $p^a$
by Proposition~\ref{prop:local}. In the basis $1,\omega$ of
$\OO_F$, write $\alpha=s+t\omega$. The Tate lattice is free of
rank one over $\OO_F\otimes\Z_p$, so $p^a\mid t$.
As $q$ is prime, $t\ne0$, and
$4q=\Tr_{F/\Q}(\alpha)^2+|D_F|t^2$ gives the estimate.
\end{proof}

\begin{cor}[Finite conductor comparison]\label{cor:twcond}
Using the complete Cremona tables for conductors below $500000$,
if $A$ is non-CM then
\[
             N_{\rm tw}(E)b(A)\ge500000.
\]
In particular, if $j(E)\notin\{0,1728\}$ and $j(A)\in\Z$, the
curve $A$ has CM. The integral conclusion also holds for
$j(E)\in\{0,1728\}$ whenever $N_{\rm tw}(E)<500000$.
In all these CM conclusions the scalar twist of $A$ giving the
linear congruence is $\Q$-isogenous to $E$, and the corresponding
marking lifts by Proposition~\ref{prop:CMlift}.
\end{cor}
\begin{proof}
Suppose $N=N_{\rm tw}(A)<500000$. Use a simultaneous minimizing
pair as above, still denoted by $A,E$. Since a CM curve has
potentially good reduction everywhere, its bad conductor exponents
are at least two. Consequently
\[
 N(E)=\prod_{q^e\Vert N,\ e\ge2}q^e.
\]
This determines the conductor of the CM partner from $N$ alone.

We use the enumeration of rational isogeny classes and their equations
in \cite{cm2Cremona,cm2Reliability}. This is the external computational
input. No database assertion concerning residual images is required.
At each conductor use the curve numbered one in each isogeny class.
The good traces are invariant under isogeny, and membership in a CM
class is decided by the thirteen rational singular moduli
\cite[Table~1]{cmZ}. For every potential pair of non-CM and CM
classes of the indicated conductors compute
\[
   g=\gcd_{\substack{\ell\le47\ {\rm prime}\\ \ell\nmid N}}
           \ell\bigl(a_\ell(A)-a_\ell(E)\bigr).
\]
A linear congruence implies $p\mid g$: the prefactor $\ell$ covers
the place $\ell=p$ where the Frobenius comparison is unavailable.
In every pair, $g$ is positive and has no prime divisor above seven.
For reproduction, \texttt{cm\_conductor.py} verifies the file digests,
counts points directly at $2$ and sums quadratic characters at odd
primes. It stops a pair once the running gcd has this property.
The counts are
\[
\begin{array}{lr}
\text{rational isogeny classes}&2\,164\,260\\
\text{CM classes at 395 conductors}&2\,670\\
\text{non-CM classes with an eligible conductor}&695\,515\\
\text{pairs at equal conductors}&216\,149\\
\text{pairs at distinct conductors}&1\,656\,609
\end{array}
\]
This rules out a non-CM partner in the stated range.
For the final assertion on integral invariants, a rational curve
with $j\ne0,1728$ is determined up to quadratic twist by its
invariant. The following conductors occur for the indicated order
discriminants in the same tables.
\[
\begin{array}{c|rrrrrrrrrrr}
D&-7&-8&-11&-12&-16&-19&-27&-28&-43&-67&-163\\ \hline
N&49&256&121&36&32&361&27&49&1849&4489&26569
\end{array}
\]
The identity of Theorem~\ref{thm:twcond} now applies with $b(A)=1$.
\end{proof}

\begin{cor}\label{cor:twheight}
Under the same computational input, if $N_{\rm tw}(E)<500000$ and
$A$ is non-CM then for the logarithmic Weil height,
\[
 h(j(A))\ge p^a\log\max\{2p^a-1,\,500000/N_{\rm tw}(E)\}.
\]
\end{cor}
\begin{proof}
The denominator is nontrivial. Every prime in it is odd and congruent
to $\pm1$ modulo $p^a$, hence at least $2p^a-1$.
Proposition~\ref{prop:local} makes the denominator divisible by
$b(A)^{p^a}$. Apply Corollary~\ref{cor:twcond}.
\end{proof}

\section{Projective isomorphisms and weights of geometric homomorphisms}
\label{sec:projRtwo}

In the projective results we retain the notation \textup{(BLB)}
for \texttt{BombieriLangBound} of \cite{brAAC}. All qualitative
conclusions below stated under that assumption hold already under
weak Bombieri--Lang over $\Q$. Indeed the first conjunct supplies
that conjecture, which suffices for every qualitative use of
Theorem~\ref{thm:allmaps} by Corollaries~\ref{cor:bridgeP} and
\ref{cor:bridgeQ}. Each deduction also applies with the indicated
Siegel counts as hypotheses. The linear algebra and the explicit
examples in this section are independent of \textup{(BLB)}.

Let $X,Y$ have dimension $g\ge1$ over $K$, $[K:\Q]\le d$.
Write $V=\Hom_{\overline K}(X,Y)$, on which $G_K$ acts by conjugation.
Call $v\in V\otimes\overline\Q$ an isogeny with coefficients if
it is invertible in the category with Hom spaces tensored with
$\overline\Q$. This is equivalent to the nonvanishing of its
determinant on homology. The inverse is given by the adjoint and Cayley--Hamilton applied to
the adjoint product for any two polarizations. A weight $\psi$ means
$\sigma(v)=\psi(\sigma)v$ for every $\sigma\in G_K$.
Such a character is finite since $V$ is a finitely generated
lattice with continuous Galois action. All determinant and
polynomial tests can be made on homology, choosing an embedding
of $\overline K$ into $\mathbb C$. Their reductions use torsion
comparison. The action on a homomorphism on torsion is
$\sigma(f)=\rho_Y(\sigma)f\rho_X(\sigma)^{-1}$.

\begin{theorem}[Recovering a weight at a prime power]\label{thm:projectiveRtwo}
Suppose $f:X[n]\to Y[n]$ is an isomorphism with
$f\rho_X=\chi\rho_Y f$, where $\chi$ has scalar values.
Write $J=J(2g,4gd)$ as in Theorem~\ref{thm:allmaps}. Put
\[
        n_0=\frac{n}{\gcd(n,(2g)(4g)J)}.
\]
For every prime power $p^b\parallel n_0$, $b>0$, there is an
isogeny with coefficients of weight $\psi$ of order dividing $2g$
which reduces to $\chi^{-1}$ modulo $p^b$ under an embedding at $p$.
At $p=2$ the weight can be taken quadratic or trivial.
Moreover, for $p^a\parallel n$ the original marking lifts at level
$p^{\max(0,a-v_p(J))}$ over an extension of degree at most $4g$.
These conclusions hold under \textup{(BLB)}.
\end{theorem}
\begin{proof}
The determinants of both representations are the $g$th power of
the cyclotomic character by Remark~\ref{rot:degree}. Thus
$\chi^{2g}=1$. With the chosen convention the matrix $f$ itself
transforms by $\chi^{-1}$, since
$\rho_Y(\sigma)f\rho_X(\sigma)^{-1}=\chi(\sigma)^{-1}f$.
For $p^a\parallel n$ put $\chi_p=\chi\bmod p^a$
and $K_p=\overline K^{\ker\chi_p}$. The group of units modulo $p^a$
is cyclic for odd $p$ and a product of a sign group and a cyclic
group at two. Hence $[K_p:K]\le4g$ and in fact $[K_p:K]\mid4g$.
Over $K_p$ apply Theorem~\ref{thm:allmaps} to obtain the asserted lift.
If $b>0$ denote this lift by $u\in V^{G_{K_p}}$, and put
$k=a-v_p(J)$, $w=v_p(2g)$, $l=v_p(4g)$, so $b=k-w-l$.

For odd $p$, a unit of order dividing $2g$ modulo $p^a$ is its
Teichm\"uller factor modulo $p^{a-w}$. Indeed its principal-unit
factor has $p^w$-th power one, and raising a nontrivial principal
unit to the $p$th power increases its distance valuation from one
by exactly one until the modulus is reached. At two, first separate
the sign modulo four and apply the same binomial calculation in
$1+4\Z_2$. Here $b>0$ ensures $a-w\ge3$ at two.
Consequently there is a character $\psi$ of
$G=\operatorname{Gal}(K_p/K)$ in roots of unity in $\Q_p$, of
order dividing $2g$, agreeing with $\chi_p^{-1}$ modulo $p^{k-w}$.
Identify these roots with algebraic numbers at the chosen place.

Consider the element
\[
                v=\frac1{|G|}\sum_{\tau\in G}\psi(\tau)^{-1}\tau u .
\]
It has weight $\psi$. Each summand before division reduces to $f$
modulo $p^{k-w}$, since $u$ lifts $f$ modulo $p^k$. Thus
$v-u\in p^b(V\otimes\Z_p)$ by the injectivity of restriction
modulo every power and $v_p(|G|)\le l$. In particular its
determinant is a $p$-adic unit. This proves invertibility with
coefficients.
\end{proof}

\begin{prop}[One field for all primary components]\label{prop:onefield}
Let $K_V$ be the field fixing all of $V$, of degree over $K$ at
most $|\mathrm{GL}_{4g^2}(\F_3)|$. The image of $\chi$ has order at
most $[K_V:K]J$. Over $K_V$, the marking becomes linear at level
$n/\gcd(n,J)$, and $X,Y$ are isogenous there if $n\nmid J$.
\end{prop}
\begin{proof}
The rank bound follows from homology. The finite action on $V$ is
faithful after reduction modulo three by torsion-freeness of the
congruence kernel. Every lift over $K_p$ above is fixed by $G_{K_V}$.
The scalar discrepancy therefore acts trivially modulo
$p^{\max(0,a-v_p(J))}$ since the marking is invertible. Combining
the prime powers, $\chi(G_{K_V})$ lies in the kernel of reduction
of units to level $n/\gcd(n,J)$, which has at most $\gcd(n,J)$
elements by counting lifts. If any surviving level exceeds one,
the individual lift at that level is an isogeny over $K_V$.
\end{proof}

\section{Simultaneous quadratic twists and the optimal extension degree}
\label{sec:twArtin}

We allow the trivial character among quadratic characters. We use
the convention $\sigma(v)=\psi(\sigma)v$ of Section~\ref{sec:projRtwo},
with trivial action on the coefficient field. This corresponds to the
inverse of the scalar in $f\rho_X=\chi\rho_Y f$.

\begin{lemma}[Odd powers of a weight]\label{lem:twodd}
If a weight $\psi$ contains an isogeny with coefficients, so does
$\psi^{2j+1}$ for every $j\ge0$. If $\psi$ has order $d_\psi$, one can
therefore replace it by
\[
 \varepsilon=\psi^{d_\psi/t},\qquad t=2^{v_2(d_\psi)}.
\]
Any quadratic weight containing an isogeny with coefficients gives
a $K$-isogeny $X^\psi\to Y$ for that weight $\psi$.
\end{lemma}
\begin{proof}
Choose $K$-polarizations of $X,Y$ and extend the associated adjoint
$v\mapsto v^\dagger$ \emph{linearly} in the coefficients. On homology
this is transpose with respect to two perfect alternating forms.
It preserves invertibility and commutes with $G_K$. Hence
$v(v^\dagger v)^j$ has the asserted weight and is invertible.

For a sign character the weight space is the scalar extension of
$\Hom_K(X^\psi,Y)\otimes\Q$ by twist descent. On a rational basis
the determinant on homology is a polynomial which is nonzero at
some point over $\overline{\Q}$. It is consequently nonzero at some
rational point. Clear denominators to obtain an isogeny. The same
argument works for any invariant isogeny with coefficients.
\end{proof}

For a finite quotient $G$ of $G_K$ and a free finite-rank $\Z$-module
$U$ with $G$-action write $X\otimes U$ for the twist of
$X^{\operatorname{rank} U}$ by the corresponding integral matrices.
We use left actions. In the geometric coordinates supplied by descent
the action on torsion is the tensor product of those on $X[n]$ and
$U/nU$. See \cite[Theorems~2.1 and 2.2]{genMRS} for the construction
with the corresponding right-action convention.

\begin{prop}[Cyclic group rings]\label{prop:twArtin}
Suppose pairs $(X_i,Y_i)$ admit isogenies with coefficients of
the same weight $\psi$. With the notation of Lemma~\ref{lem:twodd},
all pairs become quadratic twists up to isogeny over
$K_0=\overline K^{\ker\varepsilon^2}$, with the same sign
character. Thus $[K_0:K]=\max(1,t/2)$.
For $t\ge2$, let $\sigma$ generate $C_t=G_K/\ker\varepsilon$ and put
\[
 U_\pm=\Z[C_t]/(\sigma^{t/2}\mp1).
\]
There are $K$-isogenies
$X_i\otimes U_+\to Y_i\otimes U_-$ and
$X_i\otimes U_-\to Y_i\otimes U_+$ for every $i$.
\end{prop}
\begin{proof}
Apply the lemma and restrict to $G_{K_0}$, where $\varepsilon$ is
quadratic. For the other assertions let $u=t/2$ and
$z=\varepsilon(\sigma)$. On the bases $1,\sigma,\ldots,\sigma^{u-1}$
write $S_\pm$ for multiplication by $\sigma$. These are cyclic shifts
with last column $\pm e_1$. Since $z^u=-1$, the diagonal matrix
$D_z=\operatorname{diag}(1,z,\ldots,z^{u-1})$ satisfies
\begin{equation}\label{eq:twshift}
 D_z S_+=z S_-D_z,\qquad D_z S_-=z S_+D_z .
\end{equation}
In either direction $D_z$ has weight $\varepsilon^{-1}$. Tensoring
it with an isogeny of weight $\varepsilon$ gives an invariant
isogeny with coefficients. Apply rational descent as in the lemma.
\end{proof}

\begin{cor}[A common scalar on a tuple]\label{cor:twtuple}
Under \textup{(BLB)}, consider a nonempty finite tuple of pairs of dimensions
$\dim X_i=\dim Y_i=g_i\ge1$ satisfying
Theorem~\ref{thm:projectiveRtwo} at one level $n$ with the same
scalar character $\chi$. Write $n_{0,i}$ for their retained levels
$n_0$ and $g_0=\gcd_i g_i$. If $\gcd_i n_{0,i}>1$, then over one cyclic extension
of degree at most $2^{v_2(g_0)}$ a single quadratic character makes
all pairs isogenous after twisting. In particular the extension can be omitted for odd
$g_0$, with no rank hypothesis on geometric homomorphisms. One cyclic
extension of degree at most $2^{1+v_2(g_0)}$ suffices to make every
pair isogenous without twisting.
\end{cor}
\begin{proof}
Take a prime $p$ dividing every $n_{0,i}$.
Theorem~\ref{thm:projectiveRtwo} gives a common weight
lifting $\chi^{-1}$ at that prime. Indeed for odd $p$ a root of unity
in $\Z_p^\times$ is determined by its reduction modulo $p$, and at
$2$ the sign in that proof is chosen from $\chi^{-1}$ modulo four,
even if $v_2(n_{0,i})=1$. Use the same embedding of the
coefficient field throughout. The common order divides every $2g_i$, hence divides
$2g_0$. Apply Proposition~\ref{prop:twArtin}, using the fixed field of
$\ker\varepsilon$ for the last assertion.
\end{proof}

\begin{example}[Sharpness in every even dimension]\label{ex:twcounter}
Put $u=2^{v_2(g_0)}$ and suppose $u\ge2$. Over $\Q$ choose a cyclic
extension $L/\Q$ of degree $2u$, for instance a subfield of
$\Q(\zeta_q)$ with $q$ prime and $q\equiv1\pmod{2u}$.
Let $E/\Q$ be a non-CM elliptic curve and take the shift lattices
above for $G=\Gal(L/\Q)=C_{2u}$. Set
\[
 X_i=(E\otimes U_+)^{g_i/u},\qquad
 Y_i=(E\otimes U_-)^{g_i/u}.
\]
These varieties admit principal polarizations over $\Q$ since signed
permutations preserve the product polarization. At every prime
$p\equiv1\pmod{2u}$ and every $a\ge1$ choose a primitive $2u$-th
root $z$ in $(\Z/p^a\Z)^\times$ by lifting from $\F_p^\times$.
Equation~\eqref{eq:twshift} gives projective conjugacies on
$p^a$-torsion with common scalar $\chi(\sigma)=z$, by applying
$D_z$ to the multiplicity coordinates. Such primes are unbounded
by Dirichlet's theorem.

Nevertheless, for any number field $M$ of degree $<u$ and every
quadratic character $\delta$ of $G_M$ one has
\[
             \Hom_M(X_i^\delta,Y_i)=0\qquad\text{for all } i .
\]
Indeed $\End_{\overline{\Q}}(E)=\Z$, so the geometric homomorphisms
are integral matrices on the multiplicity coordinates. Their Galois
action factors through $G$, with $\sigma^u$ acting as $-1$ because
$S_+^u=1$ and $S_-^u=-1$. The image of $G_M$ in $G$ has index
at most $[M:\Q]$, so it has order at least four. In this cyclic
$2$-group the unique involution $\sigma^u$ is a square. Lift its
square root to $G_M$ and square the lift. The resulting element acts
by $-1$ on the homomorphisms and by $+1$ under $\delta$, proving
the vanishing. Over the subfield of $L$ of degree $u$, the remaining
group of order two acts by opposite signs on the two lattices and
one quadratic twist identifies them. Thus the degree bound is exact.
Without twisting, any field of degree $<2u$ still sees the
involution on the homomorphism lattice, whereas $L$ identifies
the pairs. This gives sharpness for the second bound as well.
For $u=1$ that bound is attained by an elliptic curve without CM
and a nontrivial quadratic twist, raised to the respective powers.

Already for $g_1=2$ one may take $L=\Q(\zeta_5)$ and the two shifts
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
The conjugacies here are projective linear. A similitude for the
Weil pairings would force $\chi^2=1$ by comparing their common
cyclotomic multipliers.
\end{example}

\section{Projective congruences on products of unbounded dimension}
\label{sec:wide}

Let $g,d\ge1$. Consider two nonempty finite products
\[
 X=\prod_i X_i,\qquad Y=\prod_j Y_j,\qquad
 1\le\dim X_i,\dim Y_j\le g.
\]
The numbers of factors and the total dimensions are unrestricted.
Suppose that for $n\ge2$ we have a projective congruence
\begin{equation}\label{eq:wideprojective}
 f:X[n]\xrightarrow{\sim}Y[n],\qquad
 f\rho_X(\sigma)f^{-1}=\chi(\sigma)\rho_Y(\sigma),
 \quad \chi:G_K\longrightarrow(\Z/n\Z)^\times .
\end{equation}
Taking determinants only gives $\chi^{2\dim X}=1$. We give a
bound for the exponent independent of $\dim X$ by comparing the
determinants of individual irreducible constituents. These are
constituents in characteristic zero, even at primes of nonsemisimple
reduction.

Use $B_0(s,d),J(s,d)$ for the constants defined before
Theorem~\ref{thm:allmaps}, with its stated choice of level for $s$.
Write $l(b)=\operatorname{lcm}(1,\ldots,b)$ for a positive integer
$b$. Set
\begin{align}
 W_g&=\operatorname{lcm}\{b\ge1:\varphi(b)\le 2^{4g}\},
       \qquad J_0=J(2g,d),\nonumber\\
 N=N(g,d)&=2J_0^4 W_g\, l(2g)\,l\big((g+1)^d\big).
 \label{eq:wideN}
\end{align}
The set defining $W_g$ is finite, for instance by
$\varphi(b)\ge\sqrt{b/2}$.

\begin{theorem}[Uniform exponent of the scalar character]\label{thm:wide}
Assume the count of Theorem~\ref{thm:global} with parameters
$(2g,d)$, and let $K$ satisfy \eqref{eq:prdegree}. For every
\eqref{eq:wideprojective} one has
\[
 \chi^N=1,\qquad
 |\operatorname{im}\chi_{\ell^a}|\le 2N
       \quad(\ell^a\Vert n),\qquad
 |\operatorname{im}\chi|\le 2N^{\omega(n)} .
\]
Here $\chi_{\ell^a}$ denotes reduction of $\chi$ at the indicated
prime power and $\omega(n)$ is the number of distinct prime divisors.
For odd $\ell$ the bound $2N$ can be replaced by $N$.
\end{theorem}

\subsection{Determinants in characteristic zero}

For the next three lemmas $K$ is a number field of degree at most $d$.
Fix a prime $\ell$ and work in $\overline{\Q}_\ell$. For an abelian
variety $A/K$, let $\mathcal D_r(A)$ be the set of determinants
of the $r$-dimensional irreducible constituents of
$V_\ell(A)\otimes_{\Q_\ell}\overline{\Q}_\ell$.

\begin{lemma}\label{lem:widetype}
For fixed $r$ the characters in the union of $\mathcal D_r(A)$ over
all $A/K$ of dimension at most $g$ have at most $(g+1)^d$ distinct
$W_g$-th powers.
\end{lemma}
\begin{proof}
It suffices to take $K$-simple $A$ by complete reducibility.
We describe the local types using associated characters in the
sense of Larson and Vaintrob \cite[\S3]{wideLV}. Choose a maximal
subfield $M$ of the division algebra $\End_K^0(A)$ containing its
center. Over $\overline{\Q}_\ell$ the algebra becomes a product of
matrix algebras and $M\otimes\overline{\Q}_\ell$ becomes the
product of the diagonal algebras in suitable bases. Indeed the
degree over the center is the degree of the division algebra,
and the field is separable. By Faltings' semisimplicity and
endomorphism theorem the full product of matrix algebras is
the commutant of the Galois action. Its primitive diagonal
idempotents therefore cut out irreducible summands, giving every
constituent. Thus each determinant is the component, for some
embedding $\iota:M\to\overline{\Q}_\ell$, of the determinant over
$M\otimes\Q_\ell$.

By Conrad's local determinant theorem
\cite[Appendix~A, Theorem~A.1 in the preprint]{wideLV},
on an open subgroup of $\mathcal O_{K_v}^{\times}$ for $v\mid\ell$
such a character $\psi$ satisfies
\[
 \psi(\operatorname{rec}_v(z))
    =\prod_{\tau:K_v\hookrightarrow\overline{\Q}_\ell}
        \tau(z)^{-b_\tau},\qquad 0\le b_\tau\le g,
\]
with reciprocity normalized as in that theorem. In fact $b_\tau$
is the multiplicity of $\iota$ in
$\operatorname{Lie}(A)\otimes_{K,\tau}\overline{\Q}_\ell$.
There are $[K:\Q]$ embeddings in total as $v$ varies. Hence the
number of tuples is at most $(g+1)^d$.

Two characters $\psi_1,\psi_2$ with the same tuple have ratio
$\theta$ of finite order. Indeed it has finite image on inertia
above $\ell$ and is unramified outside finitely many places. At
a finite place away from $\ell$, local reciprocity also gives
finite inertial image, since a pro-residue-characteristic open
subgroup of the units maps to a compact group with an open
pro-$\ell$ subgroup. Here both characters take values in the units
of a finite extension of $\Q_\ell$. Raising $\theta$ to a suitable
power kills all inertia and the signs at the real places. The
resulting character factors through the finite ideal class group.

Let $b$ be the order of $\theta$. By Chebotarev choose a common good
place away from $\ell$ whose Frobenius maps to a generator of its
cyclic image. Each determinant value there is a product of $r$ roots
of an integral Frobenius polynomial of degree at most $2g$, counted
with multiplicity. It therefore has degree at most $\binom{2g}{r}$
over $\Q$, by counting conjugate products. The ratio is a primitive
$b$-th root of unity, so
$\varphi(b)\le\binom{2g}{r}^2\le 2^{4g}$. Thus $b\mid W_g$,
which proves the claim.
\end{proof}

\subsection{Matching constituents at prime powers}

Fix $\ell^a\Vert n$, write $\delta=v_\ell(J_0)$ and
$\eta=\chi_{\ell^a}$. Congruences of characters with algebraic
$\ell$-adic values are taken in the ring of integers of a common
finite coefficient field, modulo the indicated power of the
rational prime $\ell$.

\begin{lemma}\label{lem:widematch}
Under the count hypothesis of Theorem~\ref{thm:wide}, if $a>3\delta$
then for each $r$ we have equality of sets of reduced characters
\begin{equation}\label{eq:widematch}
         \mathcal D_r(X)\equiv\eta^r\mathcal D_r(Y)
                          \pmod{\ell^{a-3\delta}} .
\end{equation}
\end{lemma}

\begin{proof}
Write $e=\lfloor\delta/2\rfloor$ and $b=\ell^e$. For every
individual factor $A=X_i$ or $Y_j$ the discriminant formula for
powers and Theorem~\ref{thm:global} with padding give
\[
       \Delta_K(A)^4=\Delta_K(A^2)\le B_0(2g,d).
\]
Thus $\Delta_K(A)^2\mid J_0$ and $v_\ell(\Delta_K(A))\le e$.

Choose a common finite splitting field over $\Q_\ell$ for the
rational endomorphism algebras of the factors, with valuation ring
$\mathcal O$. We use $v_\ell(\ell)=1$, allowing fractional
valuations. Put
\[
 T_A=T_\ell(A)\otimes_{\Z_\ell}\mathcal O,\qquad
 E_A=\End_K(A)\otimes_{\Z}\mathcal O .
\]
After splitting, the rational endomorphism algebra is a product
of full matrix algebras. In each simple column module choose a
lattice stable under $E_A$, by taking the $E_A$-span of any full
lattice. In these bases let $\mathcal M_A$ be the product of the
full integral matrix rings. We have
\begin{equation}\label{eq:wideEnd}
 b\mathcal M_A\subseteq E_A\subseteq\mathcal M_A .
\end{equation}
Indeed the homology trace on $\mathcal M_A$ is integral, being
a sum of ordinary matrix traces with integral multiplicities.
Thus the valuation of the determinant of the inclusion is at most
$\tfrac12 v_\ell(\Delta_K(A))$ by changing lattices in the trace
pairing. This bounds the valuation of every elementary divisor,
proving \eqref{eq:wideEnd} even over a ramified splitting field.

Put $T'_A=\mathcal M_A T_A$. We have
$T_A\subseteq T'_A$ and $b T'_A\subseteq T_A$. The enlarged
lattice is Galois stable because $\mathcal M_A$ commutes with the
action. Decompose it using the diagonal matrix units. Each resulting
summand $W$ spans an absolutely irreducible Galois representation
by Faltings' theorem, since its rational commutant is the corner
of a primitive diagonal idempotent. The summands belonging to one
matrix factor are identified by its matrix units. In particular,
the diagonal block on $W$ of every element of $E_A$ is an integral
scalar. This description includes multiplicity one, when the
corresponding matrix factor has size one.

We claim that every integral endomorphism $D$ of $W$ commuting with
Galois modulo $\ell^a$ is scalar modulo $\ell^{a-2\delta}$.
Extend it by zero to the other summands of $T'_A$. Then $bD$
takes $T_A$ into itself and commutes with Galois modulo $\ell^a$
there, because $bT'_A\subseteq T_A$. By Theorem~\ref{thm:allmaps}
for $(A,A)$ there is $Z\in E_A$ with
\[
                 (\ell^\delta bD-Z)T_A\subseteq\ell^a T_A.
\]
Here we removed the prime-to-$\ell$ part of $J_0$, which is a unit,
and used the theorem after extension of coefficients. This is valid
by expanding in a $\Z_\ell$-basis of $\mathcal O$ and applying it
coordinate by coordinate. On $T'_A$ the inclusion now holds with
target $\ell^{a-e}T'_A$. Taking the diagonal block on $W$ gives
$\ell^{\delta+e}D$ congruent to a scalar modulo $\ell^{a-e}$.
Since $a-e>\delta+e$, the scalar is also divisible by
$\ell^{\delta+e}$. Dividing proves the claim, using
$\delta+2e\le 2\delta$.

Take direct sums of the lattices for the products $X,Y$.
Lift the given isomorphism at level $\ell^a$ to an integral
isomorphism $F:T_X\to T_Y$ by lifting an invertible matrix.
On the enlarged lattices $bF$ and $bF^{-1}$ are integral in
the two directions. The first satisfies
\[
 (bF)\rho_X(\sigma)\equiv
 \eta(\sigma)\rho_Y(\sigma)(bF)\pmod{\ell^a}
 \qquad\text{on }T'_X ,
\]
since the original congruence applies to $bT'_X\subseteq T_X$ and
the error lies in $\ell^aT_Y\subseteq\ell^aT'_Y$.
The reverse map satisfies the analogous relation with $\eta^{-1}$.

Fix a source summand $W$ of rank $r$. For each target summand $W'$
write $U:W\to W'$ and $V:W'\to W$ for the corresponding blocks of
$bF$ and $bF^{-1}$. The sum of $VU$ over the target summands
is $b^2 1_W$. For a matrix let its valuation be the minimum of the
entry valuations, with the zero matrix of valuation $+\infty$.
For at least one target summand $v_\ell(VU)\le2e\le\delta$.
Fix that summand. Both $VU$ and $UV$ commute with Galois modulo
$\ell^a$ since the two twists cancel. By the claim,
\[
 VU\equiv c\,1_W,\qquad UV\equiv c'\,1_{W'}
                  \pmod{\ell^{a-2\delta}}
\]
for integral scalars $c,c'$. We have $v_\ell(c)\le\delta$
because $a-2\delta>\delta$. The identity $U(VU)=(UV)U$ implies
\[
 v_\ell(c-c')+v_\ell(U)\ge a-2\delta+v_\ell(U).
\]
Thus $v_\ell(c')=v_\ell(c)$. Both composites are invertible
over the coefficient field, and $\ell^\delta(VU)^{-1}$ is
integral, by factoring out $c$ and inverting a matrix congruent
to the identity modulo the maximal ideal.

Consequently $W'$ has rank $r$, and
$\ell^\delta U^{-1}=\ell^\delta(VU)^{-1}V$ is integral. Conjugating
the block relation by $U$ and taking determinants gives the
congruence even modulo $\ell^{a-\delta}$. Apply the argument to
$F^{-1}$ for the reverse inclusion. This proves \eqref{eq:widematch}.
\end{proof}

\begin{lemma}[Alternative via the Galois orders]\label{lem:wideGR}
For the given products over a number field, put
\[
 R_A=\Z_\ell[\rho_{A,\ell}(G_K)],\qquad
 \delta'=\max_A v_\ell(\disc R_A)
\]
over the individual factors, using the intrinsic regular trace.
Without any uniformity hypothesis, \eqref{eq:widematch} holds with
$\delta'$ in place of $\delta$ whenever $a>3\delta'$.
The count with parameters $(2g^2,d)$ gives
$\ell^{\delta'}\le B_0(2g^2,d)$.
\end{lemma}
\begin{proof}
For this proof write $\delta=\delta'$ and $b=\ell^\delta$.
Choose a common finite splitting field over $\Q_\ell$ for the
rational Galois algebras of all factors, with valuation ring
$\mathcal O$. By semisimplicity, the algebra for a factor becomes
a product of full matrix rings over this field. In each simple
column module choose a Galois-stable lattice, possible by
compactness. In these bases write $\mathcal M_A$ for the product
of the full integral matrix rings. It contains
$R_A\otimes_{\Z_\ell}\mathcal O$, abbreviated to $R_{A,\mathcal O}$.
The change of lattice formula for the regular trace and integrality
of this trace on $\mathcal M_A$ show that the valuation of the
index determinant is at most $\tfrac12 v_\ell(\disc R_A)$, with
$v_\ell(\ell)=1$. Each elementary divisor has valuation at most
this large. Hence
\begin{equation}\label{eq:widesaturation}
 b\mathcal M_A\subseteq R_{A,\mathcal O}\subseteq\mathcal M_A .
\end{equation}
This argument works over a ramified splitting field, where the
normalized valuations of the elementary divisors need not be integers.

Put $T_A=T_\ell(A)\otimes_{\Z_\ell}\mathcal O$ and
$T'_A=\mathcal M_A T_A$. Then $T_A\subseteq T'_A$ and
$bT'_A\subseteq T_A$. The lattice $T'_A$ is a direct sum of
standard column lattices, by the matrix units. Indeed in one matrix
factor one takes a basis of the first diagonal summand and transports
it to each of the others. The Galois action on each resulting column
is the corresponding irreducible representation, and its integral
span contains $b$ times the full matrix ring by
\eqref{eq:widesaturation}. Use direct sums of these lattices for the
products $X,Y$. The inclusions still hold with the same $b$.

As in the proof of Lemma~\ref{lem:widematch}, lift the marking
to $F:T_X\to T_Y$. On the enlarged lattices $bF$ and $bF^{-1}$
are integral and satisfy the twisted relations modulo $\ell^a$.
Fix any one source column lattice of rank $r$. Some block
$U:\mathcal O^r\to\mathcal O^{r'}$ of $bF$ from this lattice
has an entry $u$ of valuation at most $2\delta$. Otherwise
$(bF^{-1})(bF)=b^2$ would be impossible on that summand.
The image of $U$ modulo $\ell^a$ is stable under the target action,
since $\eta$ is a unit character. Applying $b$ times the target
matrix units to the column containing $u$ shows that
\[
 \ell^{3\delta}\mathcal O^{r'}\subseteq
 b u\mathcal O^{r'}\subseteq U\mathcal O^r+\ell^a\mathcal O^{r'} .
\]
As $a>3\delta$, Smith normal form shows that $U$ has full row rank
and all its nonzero elementary divisors have valuation at most
$3\delta$. The transpose of the block relation gives the same
argument for $U^{\mathsf t}$, since the transposed source matrices
also span a module containing $b$ times all matrix units. Thus
$r'=r$ and $\ell^{3\delta}U^{-1}$ is integral. Conjugating by $U$
and taking determinants gives the required congruence for this
source constituent. Applying the argument to $F^{-1}$ gives the
reverse inclusion, proving \eqref{eq:widematch}.

For the last assertion fix a factor $A$. Take the distinct
$K$-simple factors
$S$ of $A$ up to isogeny and set
\[
 m_S=\frac{2\dim S}{\operatorname{rank}_{\Z}\End_K(S)} .
\]
This is the rank of the rational homology of $S$ as a module over
the division algebra $\End_K^0(S)$. The auxiliary isogeny class of
Gaudron and R\'emond \cite[Notation~1.1 and Theorem~1.5(2)]{GRext}
is that of $\prod_S S^{m_S}$, of dimension at most $2g^2$.
For every variety in it, rational homology is the regular module
of the rational endomorphism algebra, by writing each isotypic
part as a matrix algebra acting on its columns. Thus its intrinsic
endomorphism discriminant equals its homology discriminant.
By the cited theorem the local discriminant of $R_A$, taken as
a power of $\ell$, divides the maximum intrinsic discriminant
on the specified subset of this class. The latter is at most
$B_0(2g^2,d)$ by Theorem~\ref{thm:global} and padding as in
Theorem~\ref{thm:allmaps}. Taking the maximum over $A$ proves the bound.
\end{proof}

\subsection{The orbit of a determinant}

\begin{proof}[Proof of Theorem~\ref{thm:wide}]
First take a number field $K$ as above. For $a>3\delta$ reduce all
characters modulo $\ell^{a-3\delta}$. Write $\kappa$ for the
cyclotomic character. A polarization gives rational self-duality
up to the cyclotomic twist on each side. Hence
$\psi\mapsto\kappa^r\psi^{-1}$ preserves each of the sets
$\mathcal D_r(X),\mathcal D_r(Y)$ before and after reduction.
By Lemma~\ref{lem:widematch} the reduced sets satisfy
\[
 \mathcal D_r(X)=\eta^r\mathcal D_r(Y)
                =\eta^{-r}\mathcal D_r(Y),\qquad
 \eta^{2r}\mathcal D_r(X)=\mathcal D_r(X).
\]
Choose $r$ with $\mathcal D_r(X)$ nonempty. Then $1\le r\le 2g$.
After raising the set to the $W_g$-th power, it has at most
$(g+1)^d$ elements by Lemma~\ref{lem:widetype}, since every
constituent comes from one factor. This nonempty set is invariant
under multiplication by $\eta^{2rW_g}$. The orbit of any one of
its elements has length the order of this multiplier. Therefore
\[
  \eta^{\,2W_g l(2g) l((g+1)^d)}
        \equiv1\pmod{\ell^{a-3\delta}} .
\]
The congruence descends to the indicated rational modulus since
$\ell^{a-3\delta}\mathcal O\cap\Z_\ell=\ell^{a-3\delta}\Z_\ell$.
The kernel of reduction of units from level $\ell^a$ to this
modulus has order $\ell^{3\delta}$, dividing $J_0^3$.

If $a\le3\delta$, then $\ell\mid J_0$ and $\ell-1\mid J_0$ by its
definition. Hence $\varphi(\ell^a)\mid J_0^4$. In both cases
$\eta^N=1$. An odd prime power has cyclic unit group. At a power
of two there is at most one extra cyclic factor of order two.
The bounds on the images follow by primary decomposition.

Finally for $K$ satisfying \eqref{eq:prdegree} apply
Proposition~\ref{prop:prspec} to the product of all indicated factors
at level $n$. The scalar character factors through the joint finite
image, since \eqref{eq:wideprojective} determines it uniquely.
The image and the relation are preserved by specialization, giving
the same bounds.
\end{proof}

\begin{cor}[Lifting after removing the scalar]\label{cor:widelift}
In Theorem~\ref{thm:wide} set
\[
 D_1=2Nd,\qquad J_1=J(2g,D_1)
\]
and assume the additional count of Theorem~\ref{thm:global} with
parameters $(2g,D_1)$. Let $K_\chi$ be the fixed field of $\ker\chi$.
The prescribed map $f$ lifts over $K_\chi$ on restriction to
level $m=n/\gcd(n,J_1)$. If $n\nmid J_1$, this lift is an isogeny
of degree prime to $m$, and $X,Y$ are already isogenous over an
extension of $K$ of degree at most $2N$.
\end{cor}
\begin{proof}
For each $\ell^a\Vert n$ restrict to the fixed field of
$\ker\chi_{\ell^a}$. It has relative degree at most $2N$, so the
same transcendence basis satisfies \eqref{eq:prdegree} with bound
$D_1$. The map at this prime power is now equivariant. By
Theorem~\ref{thm:allmaps} it lifts there at level
$\ell^a/\gcd(\ell^a,J_1)$. All these fields are contained in
$K_\chi$. Combine the homomorphisms there by integer linear
combination with Chinese remainder coefficients on the surviving
prime powers. For $m=1$ the zero map suffices. When $m>1$,
Corollary~\ref{cor:extlift} gives the isogeny assertion, both for
the combined lift and for any one surviving primary lift over its
own field.
\end{proof}

\begin{example}[Unbounded degree for the entire marking]\label{ex:wide}
Fix an elliptic curve $A/\Q$ and independent quadratic characters
$\epsilon_1,\ldots,\epsilon_k$ of $G_{\Q}$, for instance those from
square roots of distinct rational primes. Let $U$ be the group they
generate. Put
\[
                   X=Y=\prod_{\epsilon\in U} A^\epsilon .
\]
Choose distinct odd primes $p_1,\ldots,p_k$. On $p_i$-torsion
permute the summands by $\epsilon\mapsto\epsilon\epsilon_i$, using
fixed geometric twist isomorphisms to identify their underlying
modules with $A[p_i]$. The action on the summand indexed by
$\epsilon$ is $\epsilon\rho_A$, so this permutation conjugates the
action to its scalar multiple by $\epsilon_i$. The maps respect
the product Weil pairings. By the Chinese remainder theorem they
define one symplectic projective congruence at $n=\prod_i p_i$.
Its scalar character has image of order $2^k$ by independence.
Over any field on which the whole marking lifts, the scalar must
be trivial since the marking is invertible. Thus every such number
field has degree at least $2^k$. Over the multiquadratic field the twist
isomorphisms are defined, so the permutations lift. An integer
linear combination with Chinese remainder coefficients induces the
whole marking there. This also
works with the $p_i$ chosen outside any fixed finite set.
\end{example}

\section{A uniform residue class criterion}\label{sec:spectrum}

We now give a converse at all sufficiently large primes. This
requires an integral argument. The existence of a rational invertible
map with coefficients by itself gives no prescribed bound on the
primes dividing the degree of a chosen representative.

\begin{lemma}[Equivalent idempotents]\label{lem:corners}
Let $\mathcal B$ be a finite free $\Z_p$-algebra such that
$\mathcal B/p\mathcal B$ is semisimple. Let $e,f$ be idempotents.
Suppose they are equivalent over $\overline{\Q}_p$, meaning that
there are elements $u\in f\mathcal B e\otimes\overline{\Q}_p$,
$v\in e\mathcal B f\otimes\overline{\Q}_p$ with $vu=e$, $uv=f$.
Then they are equivalent over $\Z_p$.
\end{lemma}
\begin{proof}
For a central primitive idempotent $\bar z$ of the special fibre
choose a lift $z$ as an idempotent. To construct it start with any
lift and iterate $x\mapsto3x^2-2x^3$, which squares the error ideal
for $x^2-x$ and preserves the residue. The corners
$z\mathcal B(1-z)$ and $(1-z)\mathcal B z$ are direct summands
over $\Z_p$ with zero reduction. They vanish, so $z$ is central.
The ranks of $ze\mathcal B$ and $zf\mathcal B$ are equal by
multiplication by $u,v$ after extension of scalars. Their reductions
have equal dimensions, since they too are summands. In the simple
matrix algebra at $\bar z$, this says exactly that $\bar e,\bar f$
have the same matrix rank, so they are equivalent. Combine the
equivalences in all simple factors and lift the two elements to the
respective corners. Both composites are now units in their corner
rings by the geometric series. The left and right inverses obtained
by correcting these composites agree, giving the assertion.
\end{proof}

\begin{lemma}[An integral weight]\label{lem:integerweight}
Suppose $X,Y$ are products of factors of dimension at most $g$ over
$K$. Let $p$ be a prime for which the geometric trace discriminant
of every product of two factors drawn from either side, allowing
repetitions, is a unit at $p$. Assume $p>|\mathrm{GL}_{4g^2}(\F_3)|$.
Let $\psi$ be a weight of an isogeny with coefficients $X\to Y$
whose order divides $p-1$. Then for every $a\ge1$ there is a
projective congruence at $p^a$ with scalar $\psi^{-1}$ reduced at
a place above $p$.
\end{lemma}
\begin{proof}
Let $E=\End_{\overline K}(X\times Y)$ and let $\Gamma$ be the image
of $G_K$ on $E$. Its order is prime to $p$. Indeed it embeds in
a product of the finite groups acting on the individual Hom
lattices, each of rank at most $4g^2$, and reduction at three
is faithful on each finite image. The character $\psi$ factors
through $\Gamma$, since it is the weight of a nonzero element
of $E\otimes\overline\Q$. View its values as units in $\Z_p$
using $|\psi(G_K)|\mid p-1$.

On $E_p=E\otimes\Z_p$ let $\gamma$ act by its original action
followed by conjugation by $\operatorname{diag}(1_X,\psi(\gamma)^{-1}1_Y)$.
This is an action by algebra automorphisms preserving the homology
trace pairing. The original action preserves the trace by torsion
comparison at every level. The pairing is perfect on $E_p$ by
\eqref{eq:extproduct}, applied to every pair of factors and then
to their product. The averaging projection onto the invariant
algebra $\mathcal B$ is self-adjoint, so the pairing remains perfect
on $\mathcal B$. The radical of the reduction pairs to zero with
the algebra, since each of its products with an algebra element is
nilpotent in the reduction, hence of trace zero on torsion.
It follows that the reduction is semisimple.

The projectors onto $X$ and $Y$ belong to $\mathcal B$. The given
weight and its inverse isogeny give their equivalence after tensoring
with $\overline{\Q}_p$, since the twist in the lower left block
cancels the weight. Lemma~\ref{lem:corners} provides an integral
equivalence. Its lower left block, reduced at every $p^a$, is
invertible on torsion and transforms by $\psi$ for the original
action, as claimed.
\end{proof}

\begin{theorem}[Projective spectrum]\label{thm:spectrum}
For a pair $X,Y$ of equal positive dimension define $\tau(X,Y)$
to be the least power of two occurring as the order of the weight
of an isogeny with coefficients, and put $\tau=\infty$ if none
exists. Let $X,Y$ be products of arbitrary numbers of factors of
dimension at most $g$ over a field satisfying \eqref{eq:prdegree}.
Under \textup{(BLB)} there is a constant $P(g,d)$ independent of
the numbers of factors with the following property. For $n>1$
having all prime divisors greater than $P(g,d)$,
\begin{equation}\label{eq:spectrum}
 \boxed{\quad X[n]\simeq_{\rm proj}Y[n]\quad\Longleftrightarrow\quad
 \tau<\infty\ \text{ and }\ p\equiv1\pmod{\tau}\ \text{for all }p\mid n.\quad}
\end{equation}
A single qualifying prime suffices for projective equivalence at
every power of that prime. The natural density among primes is zero
for $\tau=\infty$ and $1/\varphi(\tau)$ otherwise.
\end{theorem}

\begin{proof}
Use $N,D_1,J_1$ from Section~\ref{sec:wide}, with $J_1$ bounding
the lifting multiplier for cross pairs over extensions of degree
at most $2N$. A sufficient choice is the maximum of
\[
 2N,\quad J_1,\quad |\mathrm{GL}_{4g^2}(\F_3)|,\quad
 B_0(2g,d|\mathrm{GL}_{4g}(\F_3)|).
\]
Here $B_0(s,d')$ denotes the discriminant bound in
Section~\ref{sec:global}. To obtain the last term, pass for
each product of two factors to its three-torsion field. All its
geometric endomorphisms are defined there. The degree over the
chosen rational function field is at most the displayed degree
parameter. Use Proposition~\ref{prop:prspec} and padding by elliptic
curves. This argument works separately for every pair without
taking a common compositum. The implication from right to left
now follows from Lemma~\ref{lem:integerweight} and the Chinese
remainder theorem, choosing places separately for different primes.

Conversely restrict the projective isomorphism to $p$-torsion.
By Theorem~\ref{thm:wide} the scalar character modulo $p$ has order
at most $2N$. Over the field cut out by this character every
entry of the marking lifts at $p$ since $p>J_1$. The finite
extension degree condition follows by multiplying the degree
in \eqref{eq:prdegree} by at most $2N$. Assemble the entries and
average as in Theorem~\ref{thm:projectiveRtwo} using the inverse
Teichm\"uller character. The group order is prime to $p$, so the
average still induces the given invertible map modulo $p$.
This gives an isogeny with coefficients with weight of order
dividing $p-1$. Lemma~\ref{lem:twodd} removes the odd part of
this order. Since powers of two are totally ordered by divisibility,
$\tau\mid p-1$. Finally use the prime number theorem in arithmetic
progressions, or Chebotarev for $\Q(\zeta_\tau)/\Q$.
\end{proof}

\begin{remark}[Two useful specializations]\label{rem:specialspectrum}
For a single pair of dimension $g$, the proof works directly with
$2N$ replaced by $4g$ and $J_1$ by $J(2g,4gd)$ using determinants.
It needs no result on determinant characters of constituents. For a
fixed pair over a number field even \textup{(BLB)} is unnecessary.
The prime-to-$p$ scalar at $p$ cuts out an extension of degree at
most $2g$. Apply Corollary~\ref{cor:extheight} to the fixed product
over that extension, using the invariance of stable heights. Only
finitely many primes divide the fixed geometric discriminant.
For all other sufficiently large primes the two proofs apply.
Moreover for a fixed pair the exceptional prime-power levels
also stabilize in the following sense. For fixed $p$ the possible
exponents are an initial segment by restriction. If this is infinite,
the finite sets of compatible projective maps form a finitely
branching tree with arbitrarily deep vertices. An infinite path gives
an integral projective isomorphism of Tate modules. Conversely
such an isomorphism supplies all levels at $p$.
\end{remark}

\subsection{A finite decision at every exceptional prime}

\begin{theorem}[Uniform stopping and extension]\label{thm:stopping}
Use the assumptions of Theorem~\ref{thm:spectrum}. For each prime $p$
let $a_p$ be the supremum of the nonnegative integers $a$ such that a
projective congruence exists at $p^a$, allowing the trivial level.
Set $R=2N^2J_1$. Then
\begin{equation}\label{eq:stop}
 \boxed{\qquad a_p=\infty\quad\text{or}\quad
                    0\le a_p\le v_p(R).\qquad}
\end{equation}
More precisely, a given marking at $p^a$ with $a>v_p(R)$ extends,
after restriction to $p^{a-v_p(R)}$, to an integral projective
isomorphism of the $p$-adic Tate modules. Whenever $a_p=\infty$,
one has $\tau<\infty$, $\tau\le4g^2$, and
$\tau\mid p-1$ for odd $p$, while $\tau\le2$ for $p=2$.
At any $n>1$ the necessary and sufficient condition is
$v_p(n)\le a_p$ for every $p\mid n$.

If $n\nmid R$ is a level of projective congruence, then $X,Y$ become
isogenous over a cyclic extension of degree at most $4g^2$, and
a quadratic twist suffices over a cyclic extension of degree at most
$2g^2$, regardless of the number of factors.
\end{theorem}
\begin{proof}
Use $\chi_{p^a}^N=1$ and $[K_p:K]\mid 2N$. The divisibility follows
from the decomposition of the unit group, since its cyclic factor
has image of order dividing $N$ and any extra factor has order two.
Repeat the averaging proof of Theorem~\ref{thm:projectiveRtwo}
with $N$ in place of $2g$, $2N$ in place of $4g$, and $J_1$
in place of $J$, using the entrywise lifting of
Corollary~\ref{cor:widelift}. In detail, lift to level
$p^{a-v_p(J_1)}$ over $K_p$. The inverse scalar agrees with its
Teichm\"uller lift, or its sign at two, up to loss $v_p(N)$.
Averaging costs at most $v_p(2N)$ more. The result $v$ lies in
$V\otimes\Z_p$, has unit determinant and agrees with the original
marking modulo $p^{a-v_p(R)}$. Thus it gives an integral projective
Tate-module isomorphism at this same prime and has algebraic
coefficients. This supplies all higher powers, proving \eqref{eq:stop}.

Apply Lemma~\ref{lem:twodd} to the resulting weight. Its order
divides $p-1$ at odd $p$, and divides two at two. The least
power-of-two order $\tau$ therefore satisfies the asserted local
condition. For the global bound, take an isogeny of weight of order
$\tau$ and choose a nonzero entry in
$\Hom_{\overline K}(X_i,Y_j)\otimes\overline\Q$. This entry has
the same weight. Some Galois element acts on the corresponding
rational Hom space with a primitive $\tau$th root as eigenvalue.
This Hom space has dimension at most $2g^2$. Indeed a rational
basis of homology matrices stays linearly independent over $\mathbb R$.
Its span consists of complex-linear maps on the underlying real
tangent spaces, a space of real dimension $2\dim X_i\dim Y_j$.
Consequently $\varphi(\tau)\le2g^2$ and $\tau\le4g^2$.
Apply Proposition~\ref{prop:twArtin}. Finally restriction to primary
components and independent Chinese reassembly work for both the
isomorphisms and the characters. If $n\nmid R$ some primary
exponent exceeds its threshold, as needed for the extension bounds.
\end{proof}

Thus a pair's full set of projective levels is specified by $\tau$
and a finite table. For $p\le P(g,d)$ test only the level
$p^{1+v_p(R)}$ and its divisors. For $p>P(g,d)$ use
\eqref{eq:spectrum}. This describes the data required, without
asserting that a practical value of $P(g,d)$ is known.
If the rational Galois action and the composition and homology
matrices on the geometric Hom spaces are given, finding $\tau$ is a
finite calculation. Enumerate the characters of the finite image
in roots of unity, solve the weight-space linear systems over a
cyclotomic field and test the determinant polynomial on each space
for identical vanishing.

\begin{cor}[A fixed pair without an external uniformity input]\label{cor:fixedstopping}
Let $K$ be a number field and $X,Y$ a fixed pair of dimension $b$.
In Corollary~\ref{cor:extheight} evaluate the function $\Xi$ at
$X\times Y$ with field degree replaced by $4b[K:\Q]$.
Put $J^*=\operatorname{lcm}(1,\ldots,\lceil\Xi\rceil)$.
Then \eqref{eq:stop} and its marking assertion hold
unconditionally with $R=(2b)(4b)J^*$. The criterion
\eqref{eq:spectrum} holds for this pair outside the primes dividing
\[
             R\,|\mathrm{GL}_{4b^2}(\F_3)|\,
                    \Delta_{\overline K}(X\times Y).
\]
\end{cor}
\begin{proof}
\emph{The scalar field and the lifting loss.}
Fix a marking $f$ at $p^a$ with scalar $\chi$ and put
$L=\overline K^{\ker\chi}$. Equality of the two determinants
gives $\chi^{2b}=1$. The unit group of $\Z/p^a\Z$ is cyclic for
odd $p$ and is generated by a cyclic factor and at most one
additional sign for $p=2$. Thus $[L:K]\mid4b$. The stable height
of $X\times Y$ is unchanged over $L$. The function $\Xi$ is
nondecreasing in the degree parameter, so the exponent of
$H_L(X,Y)$ divides $J^*$, for every such $L$. This is why the
least common multiple is used in place of the numerical upper
bound alone.

Set $j=v_p(J^*)$, $w=v_p(2b)$, $l=v_p(4b)$ and $u=j+w+l$.
Suppose $a>u$. By Lemma~\ref{lem:extkummer}, over $L$ there is
$h_0\in\Hom_L(X,Y)$ agreeing with $f$ modulo $p^{a-j}$.
As in the unit calculation of Theorem~\ref{thm:projectiveRtwo},
take the Teichm\"uller part of $\chi^{-1}$ for odd $p$ and its
sign for $p=2$. Write $\psi$ for this character of
$G=\Gal(L/K)$ with values in $\Z_p^\times$. It agrees with
$\chi^{-1}$ modulo $p^{a-w}$. With
$V=\Hom_{\overline K}(X,Y)$, one obtains
\[
  h=\frac{1}{|G|}\sum_{\sigma\in G}
              \psi(\sigma)^{-1}\sigma(h_0),
  \qquad h-h_0\in p^{a-u}(V\otimes\Z_p).
\]
Indeed each summand before division differs from $h_0$ by an
element of $p^{a-j-w}(V\otimes\Z_p)$, by injectivity of the
reduction of the Hom lattice. Division loses at most $l$ digits.
In particular $h$ is integral, has unit determinant and has
weight $\psi$. Thus $h$ acts on the Tate modules, extends the
given marking to the asserted precision and gives a projective
marking at every power of $p$. This proves the stopping assertion
without using a uniform bound for varying pairs.

\emph{The primes away from the exceptional integer.}
Here $p$ is odd and $u=0$. If there is a marking at $p$, the
preceding $h$ has algebraic coefficients because the values of
$\psi$ are roots of unity. Its weight has order dividing $p-1$.
Lemma~\ref{lem:twodd} then gives $\tau\mid p-1$.
Conversely, the Galois image on the four Hom blocks of
$\End_{\overline K}(X\times Y)$ embeds into a product of
groups $\mathrm{GL}_{r}(\F_3)$ for $r\le4b^2$ by reduction at
three. Every such group embeds into $\mathrm{GL}_{4b^2}(\F_3)$
by adjoining an identity block. Thus $p$ is prime to the order
of the image. The excluded discriminant ensures perfection of
the trace pairing on the entire endomorphism lattice. These two
properties suffice for the proof of Lemma~\ref{lem:integerweight},
even when $p$ is smaller than the numerical bound in that lemma.
A weight of order $\tau\mid p-1$ therefore gives compatible
markings at every $p$-power. Combining primary components proves
\eqref{eq:spectrum}.
\end{proof}

\subsection{One specialization for every level of a fixed pair}

There is an unconditional variant in which the two varieties over a
finitely generated field are both prescribed. Here the specialization
point must be chosen before the torsion level. A specialization
preserving the image at a single level would not by itself establish
this variant.

\begin{prop}\label{uam:fixedspecial}
Let $K$ be finitely generated over $\Q$ and let $X,Y$ be fixed
abelian varieties over $K$, both of dimension $b>0$. Choose a
transcendence basis as in \eqref{eq:prdegree}. There is a single
specialization $(X_s,Y_s)$ over a number field $k$ of degree at
most $d$ with the following properties. Denote by $a_p$ and
$a_{p,s}$ the exponents of Theorem~\ref{thm:stopping} for these
two pairs, and take $R_s$ to be the integer of
Corollary~\ref{cor:fixedstopping} for the specialized pair.
Then
\[
 \tau(X,Y)=\tau(X_s,Y_s),\qquad
 a_p\le a_{p,s},\qquad
 a_p=\infty\ \Longleftrightarrow\ a_{p,s}=\infty .
\]
In particular, at every prime either $a_p=\infty$ or
$a_p\le v_p(R_s)$. The assertion about extending a prescribed
marking in Theorem~\ref{thm:stopping} holds with $R_s$.
The criterion \eqref{eq:spectrum} holds off the primes dividing
\[
 R_s\,|\mathrm{GL}_{4b^2}(\F_3)|\,
 \Delta_{\overline k}(X_s\times Y_s).
\]
All conclusions of this proposition are unconditional.
\end{prop}
\begin{proof}
Write $A=X\times Y$ and $L=K(A[3])$. Every geometric endomorphism
of $A$ is defined over $L$. Indeed the finite Galois image on the
endomorphism lattice acts faithfully modulo three by the torsion-free
congruence kernel, and reduction of the lattice modulo three injects
into the endomorphisms of $A[3]$. The same holds after specialization
to characteristic zero.

For a number field take the original pair. Otherwise, on a smooth
integral base $S$ as in Proposition~\ref{prop:prspec}, spread out
$X,Y$ and, over the finite \'etale Galois cover $S'$ corresponding
to $L/K$, an integral basis of $\End_L(A)$. Shrink the open in
affine space so that both $S'$ and $S$ are finite \'etale over it.
Run the rank-minor construction of Proposition~\ref{prop:prspec}
over $L$, using the same transcendence basis. Apply Hilbert
irreducibility to the composite of the resulting connected cover
of $S'$ with the map down to affine space. A connected fibre over
a rational point gives single closed points $s'$ of $S'$ and $s$
of $S$ with residue fields $k'$ and $k$. In particular
$[k:\Q]=[K:\Q(\boldsymbol t)]\le d$ for the chosen
transcendence basis $\boldsymbol t$, and $[k':k]=[L:K]$.
The cover of $S$ is the connected cover trivializing the three-torsion,
so $k'=k(A_s[3])$ and $\Gal(k'/k)$ identifies with $\Gal(L/K)$.

The rank-minor and saturation arguments give an isomorphism
\[
   \End_{\overline K}(A)=\End_L(A)
         \xrightarrow{\ \sim\ }\End_{k'}(A_s)
            =\End_{\overline k}(A_s)
\]
compatible with these finite group actions. It preserves the two
projectors, and hence all four Hom blocks, composition and
invertibility with coefficients. Every weight with nonzero weight
space factors through the indicated finite action. This proves the
equality of the two values of $\tau$.

Choose an \'etale path from the geometric generic point to a
geometric point over $s$, compatibly with the chosen point over
$s'$. The local systems $A[n]$ are finite \'etale for every $n$
on this same base, since the base is over $\Q$. The path identifies
the geometric fibres simultaneously and respects reduction in $n$.
The specialized monodromy is a subgroup of the generic monodromy
at every level, since the generic Galois group surjects onto the
fundamental group of the normal integral base. Indeed any connected
finite \'etale cover of that base is normal and connected, hence
integral, and its generic fibre is connected. For the path and
fibre functor description see \cite[Tag~0BND]{brStacks}.
A projective marking
therefore remains a projective marking. Its scalar is determined
by the joint image at that level. This gives $a_p\le a_{p,s}$
without any assertion of equality of the finite images.

Now let a specialized marking be given at $p^a$ with $a>v_p(R_s)$.
The averaging argument in Corollary~\ref{cor:fixedstopping}
produces an element of
$\Hom_{\overline k}(X_s,Y_s)\otimes\Z_p$ of scalar weight with
unit determinant, agreeing with the marking modulo $p^{a-v_p(R_s)}$.
This algebraic realization of the lift matters here.
Transport the element through the preceding lattice isomorphism.
Its weight transports through the finite group identification.
Compatibility of specialization with torsion shows that its action
on the generic Tate modules has unit determinant and the same
restriction under the chosen path. In particular it lifts a
generic marking to the stated precision whenever the original
specialized marking came from that generic marking. Its reductions
give generic projective congruences at all powers of $p$.
This proves the assertion about infinity and the bound in the
finite case. Away from the displayed exceptional primes the
specialized exponents are zero or infinite. Apply
Corollary~\ref{cor:fixedstopping} and reassemble the primary
components to obtain \eqref{eq:spectrum}.
\end{proof}

\begin{theorem}[Two specializations at all levels]\label{uam:two}
For the fixed pair of Proposition~\ref{uam:fixedspecial}, a second
specialization $t$ to a number field of degree at most $d$ can be
chosen so that for every integer $n\ge 1$ and every prime $p$,
\begin{align}
 \mathcal M_K(n)&=\mathcal M_s(n)\cap\mathcal M_t(n),
                    \label{uam:intersect}\\
 a_p&=\min\{a_{p,s},a_{p,t}\} .\label{uam:min}
\end{align}
Here $\mathcal M_K(n)=\Hom_{G_K}(X[n],Y[n])$ and the two other
groups are their specialized analogues, transported by fixed
geometric paths into the same group of all linear maps at level $n$.
For $n>1$ let $\mathcal P_K(n)$ consist of all invertible
linear maps $X[n]\to Y[n]$ satisfying the projective relation
\eqref{eq:wideprojective} for some character, with the maps
themselves retained, without dividing by scalars. Define
$\mathcal P_s(n),\mathcal P_t(n)$ by the same paths. Then
\[
   \mathcal P_K(n)=\mathcal P_s(n)\cap\mathcal P_t(n).
\]
In addition, the set of levels of projective congruence for the
generic pair is the intersection of the two specialized sets of
levels. This last assertion allows \emph{different} witnesses at
the two specializations.
\end{theorem}
\begin{proof}
Keep the notation of Proposition~\ref{uam:fixedspecial}. In
particular $R_s$ is a multiple of the common multiplier $J^*$
in Corollary~\ref{cor:fixedstopping} evaluated at $s$.
By Proposition~\ref{prop:prspec} choose $t$ on the same base
preserving the joint monodromy at the one finite level $R_s$.
Use the identifications by paths already described. Since the
specialized images are subgroups of the original images, equality
of their orders at $R_s$ gives equality of the images there for $t$,
and hence at every divisor. In particular at every such divisor
the linear and projective tests for $t$ and the generic pair coincide.

It suffices to prove \eqref{uam:intersect} for $n=p^a$.
Inclusion from left to right is immediate from specialization.
Put $u=v_p(R_s)$. The case $a\le u$ follows from the choice of $t$.
Suppose $a>u$ and let $f$ belong to the intersection.
Over the field of $s$ the exponent of the extension group divides
$J^*$ by Corollary~\ref{cor:extheight}. Lemma~\ref{lem:extkummer}
therefore produces a homomorphism at $s$ agreeing with $f$ on
$p^{a-u}$-torsion. The isomorphism of geometric Hom lattices and
their Galois actions in Proposition~\ref{uam:fixedspecial} identifies
its invariant sublattice with $\Hom_K(X,Y)$. Let $h$ be the
corresponding generic homomorphism.

Choose bases of the generic Tate modules and use the same paths
at both specializations. In these bases $f-h[p^a]$ vanishes
modulo $p^{a-u}$. If $u=0$ this proves the assertion. Otherwise
write this difference as $p^{a-u}D$ for a unique matrix $D$
modulo $p^u$. The difference intertwines the two representations
at $t$ modulo $p^a$, since both its terms do. Dividing that
relation by $p^{a-u}$ shows that $D\in\mathcal M_t(p^u)$.
This equals $\mathcal M_K(p^u)$ by the choice of $t$, and
multiplication back by $p^{a-u}$ proves generic equivariance of
$f$. This proves \eqref{uam:intersect} at prime powers. The Chinese
remainder decomposition gives it at every level.

\emph{Intersection for a prescribed projective marking.}
The forward inclusion follows from the subgroup property of both
specializations. For the reverse inclusion work first at $p^a$.
If $a\le u$, the image at $t$ already gives the claim. Suppose
$a>u$ and $f\in\mathcal P_s(p^a)\cap\mathcal P_t(p^a)$.
The averaging argument over the field of $s$ and the transport
in Proposition~\ref{uam:fixedspecial} give a generic projective
Tate-module isomorphism $h$ agreeing with $f$ modulo $p^{a-u}$.
This step requires only membership in $\mathcal P_s(p^a)$.
Write $h_a$ for its reduction at level $p^a$. If $u=0$, then
$f=h_a$ and we are done. Otherwise put
\[
                B=h_a^{-1}f=I+p^{a-u}D,
        \qquad D\in\End_{\Z/p^u\Z}(X[p^u]).
\]
We use matrices in the compatible bases, so any lift of $D$
gives the same $B$ modulo $p^a$.

As both $h_a$ and $f$ are projective markings at $t$, conjugation
by the image of $G_{k(t)}$ on $X_t[p^a]$ carries $B$ to a unit
multiple of itself. Here $k(t)$ denotes the residue field of $t$.
For each generic image matrix $U$ on $X[p^a]$, choose a matrix
$U_t$ in the image at $t$ agreeing with $U$ modulo $p^u$. This
is possible by the finite-level choice of $t$. We have
\[
 UBU^{-1}=I+p^{a-u}UDU^{-1}
          =I+p^{a-u}U_tDU_t^{-1}=U_tBU_t^{-1}
                       \quad\text{in }\End(X[p^a]).
\]
Thus $UBU^{-1}$ is a unit multiple of $B$. Invertibility makes
the multiplier unique, so multiplication of matrices makes it
a character. Consequently $B$ is a generic projective automorphism
and $f=h_aB$ is a generic projective marking. Chinese remaindering
gives the assertion at arbitrary levels, with no compatibility
condition on characters belonging to distinct primes.

\emph{Existence when the two witnesses may differ.}
An intersection formula for the sets of maps alone would not imply
that two nonempty sets have nonempty intersection.
If $a_{p,s}=\infty$, Proposition~\ref{uam:fixedspecial}
gives $a_p=\infty$ and specialization gives $a_{p,t}=\infty$.
Otherwise $a_p\le a_{p,s}\le u$. If $a_p<a_{p,s}$, equality of the
images at $p^{a_p+1}$ forces $a_{p,t}=a_p$. If $a_p=a_{p,s}$,
specialization gives $a_{p,t}\ge a_p$. This proves
\eqref{uam:min}, including $u=0$. Projective congruences at distinct
prime powers can be combined independently by the Chinese remainder
theorem, proving the last assertion.
\end{proof}

The constant here is attached to a specialization chosen using
both varieties. Fixing the first variety and varying the second
does not leave a single rank-minor test or a single specialized
height bound. This explains the difference from a uniform assertion
for all partners of a prescribed elliptic curve.

\subsection{The optimal bound in terms of the individual dimensions}
\label{sec:optimal}

We sharpen the estimate for the weight in Theorem~\ref{thm:stopping}
using a single common Frobenius. The following argument on weights
is unconditional.

\begin{lemma}[Ratios of Weil numbers]\label{lem:wideWeil}
Let $\alpha,\beta$ be algebraic numbers all of whose complex
conjugates have modulus $\sqrt q$, for an integer $q>0$.
If $\lambda=\beta/\alpha$ has order $t$, a power of two with
$t\ge16$, then
\[
 \max\{[\Q(\alpha):\Q],[\Q(\beta):\Q]\}\ge t/2 .
\]
\end{lemma}
\begin{proof}
Work in the splitting field of the two minimal polynomials. Complex
conjugation $c$ is central there, since on every root $z$ it acts
by $z\mapsto q/z$. Put $u=t/4$. The automorphism of $\Q(\lambda)$
raising $\lambda$ to its fifth power has order $u$, and its
$(u/2)$-th power takes $\lambda$ to $-\lambda$. Indeed
$v_2(5^{2^j}-1)=j+2$ for $j\ge0$ by successive squaring. Lift
the automorphism to the splitting field and raise this lift to
the odd part of its order. The resulting automorphism $\gamma$
has order a power of two, still acts on $\lambda$ with order $u$
and satisfies $\gamma^{u/2}\lambda=-\lambda$.

Suppose both degrees are less than $2u$. The $\gamma$-orbits of
$\alpha,\beta$ then have lengths dividing $u$, and at least one
has length $u$ since their ratio has orbit of that length. On
any such orbit of length $u$ the central involution $c$ preserves
the orbit, since a disjoint second orbit would give at least $2u$
conjugates. It has no fixed point there, since a real root satisfies
$z^2=q$ and has degree at most two, whereas $u\ge4$. Commuting with
a cycle of length $u$, it must therefore act as $\gamma^{u/2}$.

If both orbits have length $u$, this gives
$\lambda^{-1}=c\lambda=\gamma^{u/2}\lambda=-\lambda$, impossible.
Otherwise suppose the long orbit is that of $\beta$, interchanging
the two numbers if necessary. Then $\gamma^{u/2}\alpha=\alpha$,
so $c\beta=-\beta$. This forces $\beta^2=-q$, another contradiction.
\end{proof}

\begin{theorem}[Optimal order and extension degrees]\label{thm:optimal}
Let $K$ be finitely generated over $\Q$. Let $X,Y$ be products
of positive-dimensional factors of dimension at most $g$, with
$\dim X=\dim Y>0$. If $\tau(X,Y)<\infty$ and $r$ is the largest
power of two at most $g$, then
\[
                         \tau(X,Y)\le 4r\le4g .
\]
Consequently $X,Y$ are isogenous over a cyclic extension of degree
at most $4r$, and one quadratic twist suffices over a cyclic
extension of degree at most $2r$. Both degree bounds are optimal
for every $g$, even for products of principally polarized factors
over $\Q(i)$. Under \textup{(BLB)} the improved bounds apply in
particular whenever $n\nmid R$ in Theorem~\ref{thm:stopping}.
\end{theorem}

\begin{proof}
Put $t=\tau(X,Y)$ and take a weight of order $t$ containing an
isogeny with coefficients. A nonzero block gives the same weight
in $\Hom_{\overline K}(A,B)\otimes\overline\Q$ for two individual
factors. Choose a Galois element acting on this block by a primitive
$t$-th root. For $g=1$ the rational Hom space has dimension at most
two, by the action on complex tangent spaces and integral homology.
Thus $\varphi(t)\le2$ and $t\le4$. For $g\ge2$ the assertion holds
already when $t\le8$.

We explain why we can retain this eigenvalue over a number field.
Put $Z=A\times B$. All geometric endomorphisms of $Z$ are defined
over $K(Z[3])$ by the torsion-free congruence kernel argument of
Section~\ref{sec:independent}. In the construction of
Proposition~\ref{prop:prspec}, use the connected finite \'etale
Galois cover for $Z[3]$, shrinking the base to extend a basis of the
geometric Hom group on this cover. The action on the basis extends
by equality of morphisms on the generic fibre. Hilbert irreducibility
gives a number field specialization for which the fibre of the cover
is connected, preserving the full finite Galois quotient. The Hom
lattice injects on specialization, by comparing its restrictions to
all torsion levels as in that proposition. Hence the eigenvalue is
preserved, even if more geometric maps appear on the special fibre.

Over the number field choose a place of common good reduction away
from three whose arithmetic Frobenius represents the chosen conjugacy
class in the finite quotient, by Chebotarev. The geometric Hom space
tensored with $\Q_3$ injects equivariantly into
$\Hom_{\Q_3}(V_3(A),V_3(B))$ by torsion comparison. The action on
this space is by left multiplication by Frobenius on $B$ and right
multiplication by inverse Frobenius on $A$. Thus a ratio of two
Frobenius roots has order $t$. These roots are Weil numbers for
the same residue cardinality, of degrees at most $2g$ by their
integral characteristic polynomials. Lemma~\ref{lem:wideWeil}
gives $t\le4g$, and $t\le4r$ follows since $t$ is a power of two.
The two extension bounds follow by killing the weight or its square
as in Proposition~\ref{prop:twArtin}.
\end{proof}

\begin{example}[Attainment by four twists]\label{ex:wideCM}
Keep $r$ as in Theorem~\ref{thm:optimal}. Take $K=\Q(i)$,
$L=K(\zeta_{16r})$ and $E:y^2=x^3-x$. The group $\Gal(L/K)$
is cyclic of order $4r$, generated by the fifth-power automorphism
$\sigma$, and all endomorphisms of $E$ are defined over $K$ with
ring $\Z[i]$. For $z\in\{1,-1,i,-i\}$ let $S_z$ be the
$r$-by-$r$ shift with columns $e_2,\ldots,e_r,z e_1$, using
$S_z=(z)$ when $r=1$. It satisfies $S_z^r=zI$. Let $A_z$ be
the twist of $E^r$ for which the descent action of $\sigma$ is
$S_z$ followed by the original action. This is a cocycle since
the entries are defined over $K$ and $S_z^{4r}=1$. Finite Galois
descent applies, with the sum of the coordinate zero divisors
giving an invariant ample divisor. The product principal
polarization descends as well.

Set
\[
             X=A_1\times A_{-1},\qquad Y=A_i\times A_{-i}.
\]
In geometric coordinates the generator acts on the Hom space by
$h\mapsto VhU^{-1}$, where $U=\operatorname{diag}(S_1,S_{-1})$
and $V=\operatorname{diag}(S_i,S_{-i})$. After tensoring with
$\overline\Q$ there are two matrix factors, one for each embedding
of $\Q(i)$. In either factor the eigenvalues of $U$ are all the
roots of $T^{2r}-1$ and those of $V$ are all the roots of
$T^{2r}+1$, each once. Thus $Vh=\lambda hU$ admits an invertible
solution in both factors exactly when $\lambda^{2r}=-1$. Every
such $\lambda$ has order $4r$, proving $\tau(X,Y)=4r$.

The unique involution $\sigma^{2r}$ acts by $-1$ on the entire
Hom lattice. Any extension of degree less than $4r$ still has this
involution in its Galois image on $L$, precluding an isogeny.
For degree less than $2r$ the image has order at least four, so
the involution is a square in that image. Squaring a lift of its
square root kills every quadratic character and still acts by $-1$
on the Hom lattice. No quadratic twist can then give an isogeny.
The bounds in Theorem~\ref{thm:optimal} are therefore attained.
\end{example}

\begin{cor}[Sharp simultaneous bound with both dimensions specified]\label{cor:joint}
Suppose each member of a nonempty finite tuple $(X_i,Y_i)$ has
individual factors of dimension at most $g$, and total dimensions
$\dim X_i=\dim Y_i=b_i$. Write $r=2^{\lfloor\log_2g\rfloor}$ and
\[
        u=\min\{2r,\ 2^{v_2(\gcd_i b_i)}\}.
\]
Over a field satisfying \eqref{eq:prdegree}, assume \textup{(BLB)}.
Suppose there are projective congruences with one common scalar
character at a level $n\nmid R$ of Theorem~\ref{thm:stopping}.
Then one cyclic extension of degree at most $2u$ suffices for
isogenies of all the pairs. If one common quadratic twist is allowed,
one cyclic extension of degree at most $u$ suffices. Both bounds
are best possible for the prescribed list of total dimensions when
the ground field is allowed to be $\Q(i)$.
\end{cor}
\begin{proof}
Choose a primary level exceeding its stopping threshold. The
averaging argument uses the same inverse scalar lift for every
pair. Remove the odd part of the resulting character by
Lemma~\ref{lem:twodd}, obtaining a common weight $\varepsilon$ of
order $t$ a power of two. The proof of Theorem~\ref{thm:optimal}
bounds the order of \emph{any} such weight by $4r$, using one nonzero
block. On the other hand, on rational Tate modules the determinant
ratio is trivial, hence $\varepsilon^{2b_i}=1$ for each $i$.
Thus $t\mid 2u$. Apply Proposition~\ref{prop:twArtin}.

For $u\ge2$ use Example~\ref{ex:wideCM} with $r'=u/2$ in place
of $r$, taking $b_i/u$ copies of each side. The involution still
acts by $-1$ on every Hom block. To see the common congruences
directly, take any prime $p\equiv1\bmod 2u$.
The two embeddings of $\Z[i]$ at $p$ split the Tate module.
For each embedding the shifts are diagonalizable over $\Z_p$:
all the relevant roots of unity lie there and distinct ones have
unit differences, so the eigenprojectors are integral. Multiplication
by the same primitive $2u$th root identifies the two spectra.
Intertwining the corresponding rank-one eigenspaces in each embedding
therefore gives a unit matrix of the desired weight on the multiplicity
coordinates, commuting with the original scalar action on each
CM line. Its reductions give common projective congruences at all
powers of $p$. The lower bounds follow as in the example. For $u=1$
take the indicated powers of one elliptic curve without CM and
a common nontrivial quadratic twist. A nontrivial quadratic character
acts by sign on the whole Hom lattice, so degree two is necessary
without twisting.
\end{proof}

\subsection{All levels at once and bounded height}

\begin{cor}[Adelic necessity]\label{cor:adelic}
For a fixed pair over a finitely generated extension of $\Q$,
if projective congruences exist at levels with unbounded two-adic
valuation, the pair is
isogenous up to a quadratic twist. The same conclusion holds if
congruences exist at infinitely many primes $p\equiv3\bmod4$.
\end{cor}
\begin{proof}
Take the specialization in Proposition~\ref{uam:fixedspecial}.
It preserves $\tau$, and every generic marking survives there.
In the first case Corollary~\ref{cor:fixedstopping} at that
specialization gives a sign weight at two. In the second case,
choose one of the indicated primes outside the finite exceptional
set. Then $\tau$ divides the two-part of $p-1$. Thus $\tau\le2$
in either case and Lemma~\ref{lem:twodd} applies over the original
field.
\end{proof}

\begin{cor}[An unconditional bounded-height variant]\label{cor:boundedheight}
For products of factors of dimension at most $g$ over number fields
of degree at most $d$, impose a fixed upper bound $H$ on the stable
Faltings height of each factor. Theorems~\ref{thm:spectrum}
and \ref{thm:stopping} then hold unconditionally, with constants
allowed to depend on $H$ and independent of the number of factors.

There is also an unconditional simultaneous assertion over a fixed
field $K$ satisfying \eqref{eq:prdegree}. Fix a finite list
$A_1,\ldots,A_m$ of positive-dimensional abelian varieties over $K$.
There are two specializations $s,t$ of degree at most $d$, and
constants $P,R$ depending on the list and the field, which work
for \emph{all} pairs
\[
             X=\prod_{i=1}^m A_i^{x_i},\qquad
             Y=\prod_{i=1}^m A_i^{y_i}
             \qquad (x_i,y_i\in\Z_{\ge0})
\]
of equal positive total dimension. Namely, \eqref{eq:spectrum}
holds above $P$, \eqref{eq:stop} holds with $R$, and all the
intersection and minimum formulas of Theorem~\ref{uam:two} hold
with these same $s,t$ at every level. The linear intersection
\eqref{uam:intersect} also holds for unequal dimensions.
\end{cor}
\begin{proof}
\emph{A bound on the heights of the individual factors.}
We specify why arbitrary products introduce no new height dependence.
For every factor $A$ use \cite[Theorems~1.5 and 1.9]{GRext}
as in \eqref{eq:formsgr} to bound its integral Galois discriminants
uniformly, since $[K:\Q]\le d$, $\dim A\le g$ and $h_F(A)\le H$.
The matrix-order proof in Lemma~\ref{lem:wideGR} therefore bounds $N$ with these parameters,
by using the least common multiple of all integers up to an integral
upper bound for these discriminants in that proof. For each cross
pair, Corollary~\ref{cor:extheight} supplies $J_1$ over extensions of
degree at most $2N$ by the same construction as in
Corollary~\ref{cor:fixedstopping}. Use $h_F(X_i\times Y_j)\le2H$.

For the integral weight lemma, the geometric endomorphism
discriminants of all products of two factors are bounded as well.
Indeed \cite[Theorem~1.9(3)]{GRext} gives
$\operatorname{vol}(\End_{\overline K} A)\le\Xi(A)^{\dim(A)/2}$
for every such product $A$ with $h_F(A)\le2H$. This volume squared
is the trace discriminant with the homology normalization.
Thus the exclusions in Lemma~\ref{lem:integerweight}
are uniform. The remaining arguments are unchanged.

\emph{Two specializations for all multiplicities.}
Write $A=\prod_{i=1}^m A_i$ and retain the projectors onto each
listed factor. Choose $s$ by the proof of
Proposition~\ref{uam:fixedspecial} for $A$, so the integral
geometric endomorphism ring and its finite Galois action are
preserved. For example, one may apply the construction to the
pair $(A,A)$ and take one corner. The projectors recover every
geometric $\Hom(A_i,A_j)$, with composition and action, and taking
rectangular matrices over these groups gives the corresponding
identifications for every tuple of multiplicities. In particular
$\tau$ is preserved for every pair under consideration. The same
paths on the factors identify the torsion systems of all products.

Use the first assertion of the corollary over the residue field of
$s$, with $g=\max_i\dim A_i$ and
$H=\max_i h_F((A_i)_s)$. Let $N$ and $J_1$ be the resulting common
scalar exponent and common lifting multiplier over extensions of
degree at most $2N$, respectively. Put $R=2N^2J_1$, and enlarge
the prime threshold $P$ to contain all prime divisors of $R$.
These choices precede the choice of multiplicities. For every
such product the proof of Theorem~\ref{thm:stopping} produces the
lift at $s$ inside the geometric Hom lattice tensored with $\Z_p$.
Indeed all entries lift over the \emph{same} field of the primary
scalar and the averaging is performed on the whole matrix.
The lift therefore transports back through the preceding lattice
identifications, just as in Proposition~\ref{uam:fixedspecial}.
In particular the infinite exponents agree with those at $s$,
and the finite ones are at most $v_p(R)$. At $p>P$ they are
therefore zero or infinite, and the criterion at $s$ applies
because $\tau$ is preserved.

Finally choose $t$ preserving the finite image on $A[R]$.
For every tuple the action on $(X\times Y)[R]$ is obtained
by repeating or omitting the indicated diagonal blocks of this
same image, so equality of images persists at $R$ and at each
divisor. The linear lifting loss over the field of $s$ is bounded
by $v_p(J_1)$ for every entry by the same height bound. Hence the
subtraction argument for linear maps and the conjugation argument
for projective markings in Theorem~\ref{uam:two} apply verbatim,
as does its proof of the minimum formula. Only the argument for
projective markings uses equality of total dimensions.
\end{proof}

\subsection{Arbitrary isogenies and bounded simple factors}
\label{sec:isotypic}

\begin{prop}[Integral decomposition at large primes]\label{prop:isotypic}
Let $L$ be a number field with $[L:\Q]\le d$. Assume the count of
Theorem~\ref{thm:global} with parameters $(s,d)$ for one $s\ge2g$,
and let $p>B_0(s,d)$. Let $X,Y$ be abelian varieties over $L$ admitting
decompositions up to $L$-isogeny
\[
 X\sim_L X_0=\prod_i S_i^{a_i},\qquad
 Y\sim_L Y_0=\prod_i S_i^{b_i},
\]
where the $S_i$ are pairwise nonisogenous $L$-simple varieties
of dimensions at most $g$, and zero multiplicities are allowed.
There is no restriction on the number of classes, the multiplicities
or the degrees of the given isogenies. Then the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item The paired integral Galois algebra on the $T_pS_i$ is the
product of the individual algebras. Each is a product of full
matrix rings over rings of integers of unramified extensions of
$\Q_p$. Distinct $S_i[p]$ have disjoint simple constituents.
\item The Tate modules of $X$ and $X_0$ are isomorphic over
$\Z_p[G_L]$, and similarly for $Y$ and $Y_0$. There are
$L$-isogenies realizing these decompositions of degree prime to $p$.
\item For every $a\ge1$ the natural map
\[
 \Hom_L(X,Y)/p^a\xrightarrow{\ \sim\ }
        \Hom_{G_L}(X[p^a],Y[p^a])
\]
is an isomorphism.
\item For every $L\subseteq L'\subseteq\overline L$ the homology
trace pairing between $\Hom_{L'}(X,Y)$ and $\Hom_{L'}(Y,X)$ is
perfect over $\Z_p$. In particular $\Delta_{L'}(X\times Y)$ is a
$p$-adic unit.
\end{enumerate}
\end{prop}

\begin{proof}
For any abelian variety $A/L$ with $\Delta_L(A)$ a unit at $p$,
the algebra $E_A=\End_L(A)\otimes\Z_p$ has semisimple reduction.
Indeed the trace pairing modulo $p$ is perfect and is computed by
the action on $A[p]$ by comparison. Every element of the Jacobson
radical of the reduction pairs to zero with the full algebra,
since a product with such an element is nilpotent.

Apply this to the following quotients. For $S=S_i$ and a
$G_L$-stable subspace $W\subset S[p]$ let $q:S\to S'=S/W$ be
the quotient. The variety $S\times S'$ has dimension at most $2g$,
so $\Delta_L(S\times S')$ is a unit at $p$ by padding and
Theorem~\ref{thm:global}. In the semisimple reduction of
$E_{S\times S'}$, regard $q$ as a lower left block. It has an
inner inverse in the opposite block, that is, a map $h$ satisfying
$q h q=q$ modulo $p$. Indeed in each simple matrix factor one
inverts the map on a complement to its kernel and extends this
inverse by zero on a complement to its image. Projecting to the
opposite block retains the identity. Consequently $1-hq$ acts on
$S[p]$ as a Galois-equivariant projection onto $W$. This proves
semisimplicity of $S[p]$.

Put $P=\prod_i S_i$, with one copy of each factor. Then $P[p]$
is semisimple and by Theorem~\ref{thm:allmaps} the action gives
\[
 E_P/pE_P=\End_{G_L}(P[p]).
\]
Indeed the prime $p>B_0(s,d)$ is prime to $J(s,d)$.
In particular distinct factors have no common constituent since
their equivariant Hom space vanishes modulo $p$. The algebra
$E_P$ itself is the product of the $E_{S_i}$ because the $S_i$
are pairwise nonisogenous.

We detail the integral structure. For $A=E_P$ the reduction
$A/pA$ is a product of matrix rings over finite fields by
semisimplicity and the finite division ring theorem. Lift all the
diagonal matrix units to
orthogonal idempotents summing to one, successively in the remaining
corner. The iteration $x\mapsto 3x^2-2x^3$ lifts an idempotent
by completeness. Corners between distinct simple factors vanish
by Nakayama's lemma since they vanish modulo $p$.

In a single factor with lifted diagonal idempotents $e_1,\ldots,e_t$,
lift the off-diagonal units in positions $(i,1)$ and $(1,i)$ to
$u_i\in e_iAe_1$ and $v_i\in e_1Ae_i$. Correct $v_i$ by multiplying
on the left by $(v_i u_i)^{-1}$ in the first corner. Then
$v_i u_i=e_1$ and $u_i v_i=e_i$, since the latter is an idempotent
unit in its corner. Take $u_1=v_1=e_1$. The matrix units $u_i v_j$
identify this factor with $M_t(\mathcal O)$, $\mathcal O=e_1Ae_1$.
The ring $\mathcal O$ is finite free over $\Z_p$ and has reduction
a finite field of degree $f$. Lift a generator of that field over
$\F_p$ to $z\in\mathcal O$. Then $1,z,\ldots,z^{f-1}$ are a
$\Z_p$-basis by reduction, and the monic degree-$f$ relation for $z$
reduces to the separable irreducible minimal polynomial. Thus
$\mathcal O$ is the ring of integers of an unramified extension.

Consider the commutant $C$ of $E_P$ on $T_pP$. It is saturated
in $\End_{\Z_p}(T_pP)$, since commuting with the endomorphisms
is a system of homogeneous linear equations. Thus
\[
 C/pC\ \subseteq\ \End_{E_P/pE_P}(P[p]).
\]
Since $P[p]$ is semisimple for the Galois action, the right side
is precisely the Galois span modulo $p$ by the double centralizer
theorem. The integral Galois span $R$ is contained in $C$, so the
displayed inclusion is an equality and $R$ surjects onto $C/pC$.
Hence $R=C$ by Nakayama's lemma. As the projections onto the factors
belong to $E_P$ and the actions of the endomorphism rings on the
factors are independent, $C$ is the product of the individual
commutants. Projecting $R=C$ onto each factor identifies these
with the individual Galois spans.

For each matrix factor $M_t(\mathcal O)$ of $E_P$ the first
diagonal idempotent cuts out a finite torsion-free, hence free,
$\mathcal O$-module on the Tate lattice, and the matrix units
transport its basis to the other summands. Thus the lattice is a
direct sum of standard columns. The commutant acts by full matrices
over $\mathcal O$ on the column multiplicities. This proves
\textup{(i)}.

Identify $V_p(X)$ with $V_p(X_0)$ by any rational isogeny. Both
integral Tate lattices, viewed inside this common rational space,
are stable under $R$ because they are stable under $G_L$. Applying
the same matrix-unit argument to each factor of $R$ shows that both
lattices are sums of standard columns. The number of columns is fixed
by the rational module, so the two lattices are isomorphic over $R$.
The same holds for $Y$. By the integral Tate isomorphism over $L$,
one may approximate either lattice isomorphism modulo $p$ by an
actual $L$-homomorphism. It is an isogeny of degree prime to $p$
because its restriction to $p$-torsion is invertible.

For maps between the lattices of $X,Y$ the $R$-linear maps are
exactly the Galois-equivariant maps, also after reduction modulo
$p^a$. On the column multiplicities these are arbitrary rectangular
matrices over $\mathcal O$ and $\mathcal O/p^a$, respectively.
All such matrices lift. The integral Tate isomorphism therefore
gives \textup{(iii)}, including injectivity by \eqref{eq:extkummer}.

Finally a prime-to-$p$ isogeny has an inverse after tensoring Hom
groups with $\Z_p$. Transport by the isogenies in \textup{(ii)}
identifies the trace pairings with those on the products $X_0,Y_0$
over every $L'$. The product formula \eqref{eq:extproduct} reduces
perfection to the pairings for $S_i,S_j$, allowing repetitions.
For each pair $\Delta_{L'}(S_i\times S_j)\le B_0(s,d)$ by
Theorem~\ref{thm:global}, since the pair descends to $L$ and
$2g\le s$. This implies the required unit assertions without
bounding the degree of a field of definition of all geometric maps.
\end{proof}

The same prime-to-$p$ decompositions can be chosen simultaneously
at any prescribed finite set of primes above the cutoff. Choose the
homomorphisms with the specified reductions modulo those primes by
the Chinese remainder theorem in the integral Hom lattices. Each
is then an isogeny of degree prime to their product.

\subsection{Passing to a bounded extension and dispensing with the gluing degree}
\label{sec:potential}
For integers $g,e\ge1$ suppose there is a common finite extension
$L/K$ of degree at most $e$ such that every $L$-simple factor up
to isogeny of $X_L$ and $Y_L$ has dimension at most $g$. The
multiplicities and the degrees of the isogenies to products are
unrestricted. Put
\[
   r=2^{\lfloor\log_2 g\rfloor},\qquad s=2^{\lfloor\log_2 e\rfloor}.
\]
Here $e$ bounds the degree of a field where the decompositions are
known. No assumption of normality is needed.

\begin{theorem}[Potentially bounded simple factors]\label{thm:potential}
Assume \textup{(BLB)} and \eqref{eq:prdegree}. There exists
$P'=P'(g,e,d)$ such that, whenever all prime divisors of $n>1$
exceed $P'$, the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Every equivariant homomorphism $X[n]\to Y[n]$ lifts over $K$.
An equivariant isomorphism is induced by a $K$-isogeny of degree
prime to $n$.
\item For equal positive total dimensions, the equivalence
\eqref{eq:spectrum} holds using the weight invariant over $K$.
If it holds with both sides true, then $\tau\le4rs$.
Cyclic extension degrees at most $4rs$ without a twist and $2rs$
with one quadratic twist suffice. Both bounds are best possible
over the class of fields including $\Q(i)$.
\end{enumerate}
\end{theorem}
\begin{proof}
First let $K$ be a number field. Work over $L$ of absolute degree
at most $ed$. For $p$ sufficiently large, Proposition~\ref{prop:isotypic}
allows replacement of both Tate modules over $L$ by the modules of
products of the indicated simple factors. By Faltings these changes
of lattice are given by elements of $\Hom_L\otimes\Z_p$ with
inverses in the reverse Hom modules. They preserve torsion at every
$p$-power. Given a $K$-equivariant map at $p^a$, obtain an $L$-lift
by this proposition or Theorem~\ref{thm:allmaps} on the products.
Here an element of $\Hom_L\otimes\Z_p$ may always be replaced at
one finite level by an integral map. Summing its conjugates over
$G_K/G_L$ gives a $K$-lift of $[L:K]$ times the original map.
For $p>e$ this factor is invertible. Combine by Chinese remaindering
and use Corollary~\ref{cor:extlift} for an isomorphism.

For necessity in (ii) restrict first to $p$ and to $G_L$. Applying
Theorem~\ref{thm:wide} on the replacement products gives
$|\chi_p(G_L)|\le 2N(g,ed)$, whence
$|\chi_p(G_K)|\le 2eN(g,ed)$. Over the field $K_p$ fixing the
scalar the same simple factor condition holds after passing to
$LK_p$, of degree at most $e$ over $K_p$. Indeed base change can
only split the simple factors further. Apply (i) with absolute
degree parameter $2eN(g,ed)d$ and average as in
Theorem~\ref{thm:spectrum}. This is a finite enlargement of the
prime bound since the proof of (i) does not use (ii).

For sufficiency, conjugating by the two invertible integral
$p$-adic Hom elements over $L$ identifies the geometric
endomorphism algebra of the pair over $\Z_p$ with that of the
replacement products, preserving the homology trace by comparison
on Tate modules. Its trace is perfect for all sufficiently large
$p$ by the pairwise test of Lemma~\ref{lem:integerweight} with
degree bound $ed$. The finite action on this algebra over $L$ has
order prime to $p$ by the same lemma. The image over $K$ contains
it with index at most $e$. These are exactly the properties the
averaging and idempotent argument needs over $K$. Even though
the replacements need only be defined over $L$, the weighted
equivalence is therefore obtained on the original pair over $K$.

For the finitely generated case we record the specialization
argument to preserve the geometric weight condition. Spread out
$X,Y$, their product $Z$, the field $L$ and the two product
decompositions up to isogeny. For the degree bound one only needs
the factors to specialize to varieties of dimension at most $g$.
Use a finite Galois extension $M/K$ containing $L$ and $K(Z[3])$.
Over $M$ all geometric endomorphisms of $Z$ are defined.
In Proposition~\ref{prop:prspec} use the finite cover for the
compositum of $M$ with the fields of the prescribed level and of
the auxiliary $3$-power level. Choose that power by the commutant
minor argument there, this time for $G_M$. Extend the basis of
geometric endomorphisms over the cover and shrink the base as needed.
Hilbert irreducibility gives a specialization retaining the whole
finite image. The fields for $L$ and $M$ keep their relative degrees
and the specialized subgroup fixing the latter field acts on the
auxiliary torsion with the same image as $G_M$ by projection of
the joint group. The nonzero minor therefore bounds the specialized
endomorphism rank over that field by the original geometric rank.
All specialized geometric endomorphisms are already defined there
since it contains the three-torsion field. Saturation gives equality
of the integral lattices. This identification respects composition,
the projectors, and the action of the finite quotient, by spreading
out the identities on the basis. Invertibility with coefficients
is a condition on corner multiplication, hence preserved.
The restriction maps at the prescribed level are identified by
specializing the basis and the marked finite modules. Thus (i) and
(ii) transfer back, with exactly the same constants.

Finally an isogeny of weight of order $t=\tau$ retains a weight of
order at least $t/s$ over $L$, since the index in a cyclic two-group
is a power of two at most $e$. Transport the isogeny with coefficients
along the rational isogenies over $L$. The proof of
Theorem~\ref{thm:optimal} bounds this restricted order by $4r$.
Hence $t\le4rs$. Apply Proposition~\ref{prop:twArtin}.
For sharpness replace $r$ by $rs$ in Example~\ref{ex:wideCM}.
Over the subfield of relative degree $s$ the shift $S_z$ is
replaced by $S_z^s$, splitting on the coordinate classes modulo
$s$ into $s$ shifts of length $r$. The resulting factors satisfy
the required dimension bound. The involution argument over the
original field is unchanged, and the construction of
Corollary~\ref{cor:joint} supplies arbitrarily large congruence
primes.
\end{proof}

The condition on $L$ cannot be omitted if only the geometric
simple dimensions are bounded. Indeed take Example~\ref{ex:wideCM}
with $r$ unbounded. Its geometric simple factors are elliptic, but
the required degrees tend to infinity. Theorem~\ref{thm:potential}
does not control all small prime powers when the isogeny degrees
in the decompositions are unrestricted.

\begin{cor}[A bounded kernel exponent restores the small primes]\label{cor:boundedkernel}
In Theorem~\ref{thm:potential} suppose there is a fixed integer $D\ge1$
and each $A=X,Y$ admits an $L$-isogeny $\alpha_A:P_A\to A_L$
from a product of factors of dimensions at most $g$, with kernel
killed by $D$. No bound on the degree of this isogeny is imposed.
Then a uniform lifting multiplier exists for all $n$, and
\eqref{eq:stop} and its marking statement hold with an integer
depending only on $g,e,d,D$.
\end{cor}
\begin{proof}
Let $\beta_A$ be the reverse isogeny with both composites $[D]$.
Write $l(e)=\operatorname{lcm}(1,\ldots,e)$.
For an equivariant $f$ apply Theorem~\ref{thm:allmaps} to
$\beta_Y f\alpha_X$ over $L$, then compose back with $\alpha_Y$
and $\beta_X$ and sum over embeddings. Thus a multiplier is
\[
                     J'=l(e)D^2J(2g,ed).
\]

For the scalar bound at $p^a\Vert n$, work first over $L$.
Write $h=v_p(D)$. In the decomposition proof of
Lemma~\ref{lem:widematch} use
$\delta=v_p(J(2g,ed))$ and $b=p^{\lfloor\delta/2\rfloor}$.
On the product Tate modules, for an arbitrary invertible integral
lift $F$ of $f$ replace the maps $bF,bF^{-1}$ there by
\[
             b\beta_Y F\alpha_X,\qquad b\beta_X F^{-1}\alpha_Y.
\]
Their composites are $b^2D^2$, and they satisfy the same intertwining
congruences on the enlarged lattices modulo $p^a$. In the block
argument one now obtains $v_p(VU)\le\delta+2h$. The scalar
comparison for $VU,UV$ still holds modulo $p^{a-2\delta}$.
If $a>3(\delta+h)$ the two scalars have the same valuation at most
$\delta+2h$ by the same identity $U(VU)=(UV)U$. Inverting the block
therefore gives the determinant congruence modulo at least
$p^{a-3(\delta+h)}$. This calculation is over a number field.
For finitely generated fields specialize the finite modules and
the isogenies by the argument of Theorem~\ref{thm:potential};
the identities with $[D]$ persist.

Use the orbit proof of Theorem~\ref{thm:wide} with $J_0$ replaced
by $J_*=J(2g,ed)D\,l(D)$, allowing a further weakening of the
modulus. This choice ensures $p-1\mid J_*$ for every prime divisor
of $J_*$. Let $N_*$ be the resulting integer in \eqref{eq:wideN}
using $ed$ in place of $d$. On $G_K$ the exponent divides
$N'=l(e)N_*$ by the index bound on the image. The primary scalar
fields therefore have degree at most $2N'$. Over such a field the
same kernel hypothesis holds after adjoining $L$, so the linear
multiplier is $J''=l(e)D^2 J(2g,2N'ed)$. The averaging proof of
Theorem~\ref{thm:stopping} gives the assertion with
$R'=2(N')^2J''$.
\end{proof}

\begin{example}[Unbounded loss at a fixed prime]\label{ex:unbounded}
Let $p$ be any prime. For every $k\ge1$ there exist $X,Y$ over
$\Q$ whose simple factors over $\Q$ have dimensions at most $p-1$,
and a map on $p^k$-torsion with obstruction of order exactly $p^k$.
The same loss occurs for a prescribed linear automorphism of
$(X\times Y)[p^k]$ without any pairing condition.

Indeed take a totally real Galois extension $L/\Q$ of group
$G=(\Z/p\Z)^k$ by taking degree-$p$ subfields in cyclotomic fields
at distinct primes congruent to one modulo $2p$. They are linearly
disjoint by the cyclotomic Chinese remainder theorem and they
are real by the choice of primes. Let $X=E$ be an elliptic curve
over $\Q$ without CM and $Y$ the kernel of the trace from the
restriction of scalars of $E_L$. Over $L$ the trace is addition on
$E^{p^k}$, so the kernel is connected. As in Example~\ref{ex:forms},
$\Hom_\Q(E,Y)=0$, since the only maps over $\Q$ to the restriction
of scalars are multiples of the diagonal, which has trace $[p^k]$.
The diagonal embeds $E[p^k]$ into $Y[p^k]$ and the embedding has
additive order $p^k$. Its obstruction therefore has the same order
by \eqref{eq:extkummer}. Inserting this map into the lower left
block of the identity gives the automorphism claim by taking blocks.

The augmentation subspace of $\Q[G]$ is a sum of rational modules
of dimension $p-1$. Indeed the nontrivial characters form orbits
of size $p-1$ under the cyclotomic Galois group, each orbit giving
a copy of $\Q(\zeta_p)$ with action through a quotient of order $p$.
The augmentation lattice and the corresponding sum of integral
lattices are commensurable. Clearing denominators gives an isogeny
between the twists, so $Y$ is a product up to isogeny of abelian
varieties of dimension $p-1$. For $p=2$ these are precisely the
nontrivial quadratic twists indexed by $G$. Hence a uniform
multiplier in Theorem~\ref{thm:potential} for all levels cannot
follow from the simple dimension bound alone. Every pair in the
automorphism example is isomorphic already, so this also separates
the marking problem from the existence of some isogeny.
\end{example}

\section{Consequences, comparisons and open cases}\label{sec:discussion}
\subsection{Using an input at one prime}
Suppose $E/\Q$ has CM, $A/\Q$ is arbitrary and $E[n]\simeq A[n]$.
If one prime divisor $p$ of $n$ satisfies Corollary~\ref{cor:CMrational},
then $A$ is CM and isogenous to $E$. The given marking lifts on
the largest divisor of $n$ supported on primes exceeding seven,
provided this divisor exceeds one. Indeed restrict first at $p$
and then apply Proposition~\ref{prop:CMlift} to the CM pair.
In particular this lifts the full marking if $(n,210)=1$.

The same deduction applies with any of the following inputs accepted
in its stated range. Each is a separate dependency.
\begin{enumerate}[label=(\roman*),leftmargin=2.1em]
\item At $p=31$ use \cite[Theorem~A]{extCM31}. This includes every rational
CM order and twist.
\item At $p=23$ in the inert case use
\cite[Theorem~1.2]{Hash}, asserting that the rational points on
$X_{\rm ns}^{+}(23)$ are CM. The congruence gives such a point via
the normalizer containment. The other splitting types are already
covered above.
\item At $p\ge19$ congruent to $2$ or $5$ modulo $9$, for
$E:y^2=x^3+b$ with $b\in p^\alpha(\Q^\times)^3$, take
$\alpha=2$ or $1$ respectively and use \cite[Theorem~1.1]{Li}.
The two reported possibilities for $A$ have CM.
\end{enumerate}
For a further prime-power input, assume the description of
$X_{\rm ns}^+(121)(\Q)$ in \cite{projJas}. When $11$ is inert in
the CM field and $121\mid n$, the CM order is maximal at eleven
and the action normalizes the nonsplit Cartan on the $121$-torsion.
Thus the congruence gives a CM point according to that description.
The same reasoning applies projectively since the Cartan contains
the scalars.
None is used to infer a classification at all inert primes.

\begin{cor}\label{cor:generic}
Let $K$ satisfy \eqref{eq:prdegree}. The conditional bound
$B_*(s,d)$ for levels of isomorphisms of nonisogenous pairs of
total dimension $s$ holds over $K$ under the same number-field count.
For disjoint supports the bounds for $e$ in Proposition~\ref{prop:onecopy}
and for $e_\infty$ in Theorem~\ref{thm:stable} transfer as well.
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:prspec} to the product at the chosen
level, keeping the projections. Equality of the integral endomorphism
rings then identifies the homomorphism groups and preserves rational
invertibility between the factors. It therefore preserves nonisogeny
and disjointness. Equality of finite images preserves the given
equivariant map. For any one common subquotient take a level divisible
by both levels representing it. Its defining subgroups persist over
the number field. Simultaneous realization of primary components
as in Proposition~\ref{prop:onecopy} bounds the least common multiple.
Lemma~\ref{lem:grid} and the proof of Theorem~\ref{thm:stable} now
apply over $K$.
\end{proof}

\subsection{Comparison of moduli dimensions and remaining questions}

Writing $s$ for the dimension whose integral discriminant is at issue,
the following numbers refer to the genus of the marking space.
Its dimension as an algebraic variety is $h(h+1)/2$ for genus $h$.

\begin{center}\small
\begin{tabular}{@{}p{.42\linewidth}p{.28\linewidth}p{.22\linewidth}@{}}
\toprule
Construction & Arbitrary input & Principal input\\\midrule
Cube in \cite[Theorem~1.3 and \S6]{geomGoel} & $24s$ after Zarhin & $3s$ directly\\[3pt]
Square in Section~\ref{sec:goel} & $16s$ after Zarhin & $2s$ with action\\[3pt]
Fixed variety, Theorem~\ref{thm:global} and Corollary~\ref{cor:four} &
$8s$ after Zarhin & $4s$ by four copies\\
\bottomrule
\end{tabular}
\end{center}
The square on a principal input requires the specified compatible
quaternion action. The cube on a principal input uses smaller genus
than the four-copy variant. The comparisons have different degree
parameters, exponents and levels. The rank-sensitive estimates
\eqref{eq:global} and Corollary~\ref{cor:four} do not give a
numerical ordering of the bounds. For $X,Y$ of the same dimension $b$
the general extension calculation uses $s=2b$, hence genus $16b$.

In the mixed CM case, Theorems~\ref{thm:gap} and \ref{thm:global}
give $n\le B_0(2,2d)^{1/4}/2$ under \textup{(BLB)}.
The conductor comparison treats integral $j$ in its stated range.
It leaves nonintegral $j$ with large twist conductor and the
unbounded exceptional twist families at $j(E)=0,1728$.
The precise Frey--Mazur assertion for all rational elliptic curves
at every prime $p>17$ remains outside these arguments.

\divisionhead{III}{Unconditional results on lifting and dimension}

\section{Unconditional lifting on an infinite set of geometric factors}
\label{uni:section}

We give a criterion at a single prime that permits arbitrarily many
geometric factors and arbitrary degrees of the isogenies to products.
The degree of the field used to split the factors may also grow.
A finite group cohomology group describes the entire obstruction.
For an explicit infinite family over $\Q$ the criterion works at
\emph{every} prime. We include a separate argument for projective
congruences between products of restrictions of scalars.

\subsection{A criterion on the geometric factors}

Let $K$ be a field of characteristic zero, $G_K=\Gal(\overline K/K)$
and $L/K$ a finite Galois extension with group $\Gamma$.
Let $S_1,\ldots,S_r$ be pairwise geometrically nonisogenous
absolutely simple abelian varieties over $K$ with
$\End_{\overline K}(S_i)=\Z$. Suppose that over $L$ we have isogenies
\begin{equation}\label{uni:support}
 X_L\sim_L\prod_i S_{i,L}^{m_i},\qquad
 Y_L\sim_L\prod_i S_{i,L}^{n_i}
\end{equation}
with nonnegative multiplicities. The group
$M=\Hom_{\overline K}(X,Y)$ equals $\Hom_L(X,Y)$.
Indeed the isogenies and their rational inverses identify the
rational geometric homomorphisms with rectangular matrices over
$\Q$ defined over $L$. The integral group is torsion free.
For a prime $p$ consider the condition
\begin{equation}\label{uni:condition}
 \text{the $S_i[p]$ are absolutely irreducible and pairwise
 nonisomorphic as $G_L$-modules.}
\end{equation}

\begin{theorem}[Exact obstruction over the splitting field and the base]
\label{uni:theorem}
Under \eqref{uni:support} and \eqref{uni:condition}, every
$G_L$-equivariant homomorphism $X[p^a]\to Y[p^a]$ lifts over $L$.
For each $a\ge1$ there is a natural exact sequence
\begin{equation}\label{uni:sequence}
 0\longrightarrow\Hom_K(X,Y)/p^a
 \longrightarrow\Hom_{G_K}(X[p^a],Y[p^a])
 \longrightarrow H^1(\Gamma,M)[p^a]\longrightarrow0 .
\end{equation}
In particular the least positive integer annihilating the cokernels
at all powers of $p$ is the exponent of $H^1(\Gamma,M)[p^\infty]$,
with value one for the zero group. Full lifting at $p$ alone is
equivalent to full lifting at all powers of $p$.
\end{theorem}

\begin{proof}
Put $T_i=T_p S_i$, $V_i=T_i\otimes_{\Z_p}\Q_p$. The simultaneous image
of the group algebra satisfies
\begin{equation}\label{uni:order}
 \operatorname{im}\left(\Z_p[G_L]\longrightarrow
       \prod_i\End_{\Z_p}(T_i)\right)
       =\prod_i\End_{\Z_p}(T_i).
\end{equation}
Indeed the image over $\F_p$ acts faithfully on a direct sum of
simple modules, so its Jacobson radical vanishes. Every simple
factor acts on at least one summand. Absolute irreducibility gives
scalar endomorphisms and inequivalence separates the factors.
The Wedderburn decomposition therefore gives the full indicated
product modulo $p$. Nakayama's lemma applied to the cokernel proves
\eqref{uni:order}.

\smallskip
\noindent\emph{Step 1. Recover the multiplicity lattices.}
Choose an $L$-isogeny as in \eqref{uni:support}. On rational Tate
modules this identifies $T_pX$ with a full lattice $\Lambda_X$ in
$\bigoplus_i V_i^{m_i}$. A priori the chosen isogeny can have degree
divisible by $p$, so its map on integral Tate modules may have
nonzero cokernel. We determine the embedded lattice itself.
By \eqref{uni:order}, every tuple of integral matrices on the $T_i$
acts on $\Lambda_X$, with each matrix acting in the same way on
all copies of its factor. The central idempotents therefore give
$\Lambda_X=\bigoplus_i\Lambda_{X,i}$.

Fix a basis $e_1,\ldots,e_s$ of $T_i$ and write $E_{jk}$ for its
matrix units. In $V_i\otimes_{\Q_p}\Q_p^{m_i}$ put
\[
 U_i=\{u\in\Q_p^{m_i}: e_1\otimes u\in\Lambda_{X,i}\}.
\]
This is a full lattice since $\Lambda_{X,i}$ is one. For any
$\sum_j e_j\otimes u_j\in\Lambda_{X,i}$, applying $E_{1j}$ gives
$u_j\in U_i$. Conversely, applying $E_{j1}$ to $e_1\otimes u$
puts every $e_j\otimes u$ with $u\in U_i$ in $\Lambda_{X,i}$.
The same construction for $Y$ gives lattices $W_i$. Thus
\[
 T_pX\simeq\bigoplus_i T_i\otimes_{\Z_p} U_i,\qquad
 T_pY\simeq\bigoplus_i T_i\otimes_{\Z_p} W_i
\]
over $G_L$, for free multiplicity lattices of ranks $m_i,n_i$
with trivial $G_L$-action. In particular we never invert the degrees
of the chosen isogenies on the integral Tate modules.

\smallskip
\noindent\emph{Step 2. Pass from the commutant to actual homomorphisms.}
At each level, commuting with $G_L$ is equivalent to commuting
with the image of its group algebra. Commuting with the central
idempotents kills the off-diagonal blocks between distinct factors.
Within one factor, commuting with $E_{jj}$ gives a separate map on
each coordinate, and commuting with $E_{jk}$ makes all these maps
equal. Consequently, for $R=\Z_p$ or $\Z/p^a\Z$,
\[
 \Hom_{G_L}(T_pX\otimes R,T_pY\otimes R)
 \simeq \bigoplus_i\Hom_R(U_i\otimes R,W_i\otimes R).
\]
The right side over $\Z_p$ is free of rank $\sum_i m_i n_i$.
The geometric homomorphism lattice $M$ has that same rank by
\eqref{uni:support}. The map from $M\otimes\Z_p$ to this free
module is injective upon reduction modulo $p$. Indeed every class
modulo $p$ has a representative $h\in M$, and if $h$ kills $X[p]$
it descends through $X/X[p]\simeq X$ to give $h=h_1\circ[p]_X$
with $h_1\in M$. Its class is zero. In equal ranks this says that
the determinant of the integral map is a $p$-adic unit. Reducing
the resulting isomorphism modulo $p^a$ gives the canonical identification
\[
 M/p^a\xrightarrow{\ \sim\ }\Hom_{G_L}(X[p^a],Y[p^a]).
\]
\smallskip
\noindent\emph{Step 3. Compute the descent obstruction.}
The identification is restriction of geometric maps to torsion,
so it respects the $\Gamma$-actions regardless of the bases chosen.
Taking invariants in $0\to M\xrightarrow{p^a}M\to M/p^a\to0$
gives \eqref{uni:sequence}, since $M^\Gamma=\Hom_K(X,Y)$.
To make the last map explicit, take an equivariant torsion map
$f$ and an $L$-lift $h\in M$ of $f$. The function
\[
 c_h(\gamma)=\frac{\gamma h-h}{p^a}\in M
 \qquad(\gamma\in\Gamma)
\]
is well-defined by the invariance of $f$ and torsion-freeness
of $M$. It satisfies $c_h(\gamma\tau)=c_h(\gamma)+\gamma c_h(\tau)$.
Replacing $h$ by $h+p^a v$ changes $c_h$ by the coboundary
$\gamma v-v$. Thus $[c_h]=0$ precisely when one can subtract
$p^a v$ from $h$ to get a $K$-lift. Conversely, for any cocycle $c$
with $p^a[c]=0$ we have $p^a c(\gamma)=\gamma h-h$ for some
$h\in M$. Reducing this $h$ gives the required equivariant map.

The group $H^1(\Gamma,M)$ is finitely generated by the finite
group cochain complex and killed by $|\Gamma|$, hence finite.
The groups $H^1(\Gamma,M)[p^a]$ exhaust its $p$-primary part,
which is zero exactly when its subgroup killed by $p$ is zero.
For an individual map with $[c_h]$ of order $p^e$, restriction
from $p^a$ to $p^b$ multiplies the class by $p^{a-b}$, as is
seen by keeping the same $h$ and changing the denominator.
The largest exponent $b$ for which this restriction lifts is
therefore $a-e$, with $b=0$ denoting the trivial level.
\end{proof}

\begin{cor}[No loss of level]\label{uni:permutation}
Full lifting holds at all powers of $p$ if $p\nmid|\Gamma|$ or if
$M\otimes\Z_p$ restricted to a Sylow $p$-subgroup $P$ of $\Gamma$
is a direct summand of a permutation lattice. It holds at each
composite level $n>1$ for which these hypotheses and
\eqref{uni:condition} hold prime by prime. Every specified
equivariant isomorphism at such a level is induced by a $K$-isogeny
of degree prime to $n$.
\end{cor}
\begin{proof}
Cohomology commutes here with the flat extension $\Z\to\Z_p$ by
the finite group cochain complex. Restriction to $P$ is injective
on the $p$-primary part by corestriction. For $D\subset P$,
Shapiro's lemma gives
$H^1(P,\Z_p[P/D])=\Hom(D,\Z_p)=0$.
Apply Theorem~\ref{uni:theorem} and the Chinese remainder theorem.
A lift of an isomorphism has finite kernel since a positive-dimensional
connected kernel would have nonzero $p$-torsion for $p\mid n$.
The dimensions are equal and the kernel has order prime to $n$.
\end{proof}

The cohomology term can be essential even for an abelian splitting
group. Take $S=S_1$, $X=S$ and let $Y$ be the kernel of the trace
$\operatorname{Res}_{L/K} S_L\to S$. Over $L$ this is the kernel
of addition, hence connected, and $M$ is the augmentation ideal of
$\Z[\Gamma]$. The sequence defining the ideal gives
$H^1(\Gamma,M)=\Z/|\Gamma|\Z$ since the invariant orbit sum has
augmentation $|\Gamma|$ and the regular lattice has zero first
cohomology. In contrast, for two products of restrictions of scalars
of the $S_i$ from intermediate fields, $M$ is a permutation lattice.
Its matrix units are indexed by pairs of embeddings with the same
factor $S_i$. This also proves the local permutation condition for
varieties related to such products by $K$-isogenies prime to $p$,
using the inverses in the category with coefficients in $\Z_p$.

\subsection{Keeping elliptic factors distinct after base change}

For elliptic curves $E_i/K$, write $\rho_i$ for the representation
on $E_i[p]$. Projective equivalence means conjugacy of the associated
homomorphisms to $\operatorname{PGL}_2(\F_p)$. We use the condition
\begin{equation}\label{uni:residual}
 \rho_i(G_K)\supseteq\operatorname{SL}_2(\F_p)
 \quad\text{for every $i$, with pairwise inequivalent
 projective representations.}
\end{equation}

\begin{lemma}[A quotient test]\label{uni:quotient}
Suppose \eqref{uni:residual} holds. It continues to hold over $L$,
and hence \eqref{uni:condition} holds there, in either case below.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $p\nmid|\Gamma|$.
\item $p\ge5$ and $\Gamma$ has no quotient isomorphic to
$\operatorname{PSL}_2(\F_p)$ or $\operatorname{PGL}_2(\F_p)$.
In particular this holds for every solvable $\Gamma$ at $p\ge5$.
\end{enumerate}
More generally it suffices that each $\rho_i(G_L)$ contain
$\operatorname{SL}_2(\F_p)$.
\end{lemma}
\begin{proof}
Write $G=\rho_i(G_K)$, $D=\rho_i(G_L)\triangleleft G$ and
$S=\operatorname{SL}_2(\F_p)$. The quotient $G/D$ is a quotient
of $\Gamma$. In case (i) all elementary unipotents belong to $D$
by their order, and generate $S$. In case (ii), if $D$ does not
contain $S$ then $D\cap S$ is central in $S$ by simplicity of
$\operatorname{PSL}_2(\F_p)$ and perfectness of $S$.
Consequently $[D,S]$ is scalar. For each element of $D$ the
commutator on $S$ is then a character and is trivial by perfectness.
Thus $D$ is scalar. The projective image of $G$, either
$\operatorname{PSL}_2(\F_p)$ or $\operatorname{PGL}_2(\F_p)$,
would be a quotient of $\Gamma$.

For every prime the projective centralizer of $S$ is trivial.
Indeed conjugation by a representative of a centralizing class
multiplies elements of $S$ by a character to $\F_p^\times$.
The elementary unipotents have order $p$, so this character is
trivial and the representative is scalar. A projective intertwiner
on $G_L$ would therefore be unique. Its translates by $G_K$
would all be intertwiners on $G_L$ by normality, forcing a
projective intertwiner on $G_K$. This proves the lemma.
\end{proof}

\begin{prop}[Projective markings on restrictions of scalars]
\label{uni:projective}
Suppose \eqref{uni:support} holds with $S_i=E_i$ elliptic curves
and \eqref{uni:residual} holds over $L$. Let $X,Y$ have the same
positive dimension. Suppose $f:X[p^a]\to Y[p^a]$ is an isomorphism
satisfying
\[
 f\rho_X(\sigma)=\chi(\sigma)\rho_Y(\sigma)f
 \qquad(\sigma\in G_K)
\]
for a character $\chi:G_K\to(\Z/p^a\Z)^\times$. Then $\chi$
modulo $p$ factors through $\Gamma$. For odd $p$ the entire character
factors through $\Gamma$.

If $X,Y$ are products of restrictions of scalars of $E_i$ from
intermediate fields, or are $K$-isogenous to such products by
isogenies of degree prime to $p$, there is a $K$-isogeny $X\to Y$
of degree prime to $p$. The same conclusion with degree prime to $n$
holds for a projective congruence at level $n>1$ under these
hypotheses at each prime divisor. The resulting isogeny need not
induce the prescribed projective marking.
\end{prop}
\begin{proof}
Use the $G_L$-decompositions in Theorem~\ref{uni:theorem} and
choose a two-by-two block of $f$ nonzero modulo $p$.
It intertwines absolutely irreducible residual modules up to the
character, so it is invertible and relates two copies of the same
$E_i$ by projective inequivalence. The projective centralizer
calculation in Lemma~\ref{uni:quotient} gives
$\chi|_{G_L}=1$ modulo $p$. The block remains invertible at
$p^a$, and taking determinants on $G_L$ gives $\chi^2|_{G_L}=1$
modulo $p^a$. This proves the assertion for odd $p$.

For the isogeny assertion transfer to the stated products and
reduce modulo $p$. They have torsion modules
\[
  \bigoplus_i E_i[p]\otimes_{\F_p}\F_p[A_i],
  \qquad
  \bigoplus_i E_i[p]\otimes_{\F_p}\F_p[B_i]
\]
for finite $\Gamma$-sets $A_i,B_i$. By the scalar commutants over
$G_L$ and the preceding paragraph, $f$ modulo $p$ gives
$\F_p[A_i]\simeq\F_p[B_i]\otimes\bar\chi$ as $\Gamma$-modules
for each $i$. The invariant dimension on the left counts all
orbits on $A_i$. On the right it counts the orbits on $B_i$
whose point stabilizers lie in $\ker\bar\chi$, since the value
at one point determines all coefficients on an orbit.
Applying the same argument to the inverse with
$\bar\chi^{-1}$ gives equal orbit counts and shows that every
stabilizer lies in $\ker\bar\chi$. On each orbit with base point
$b$ the map $[\gamma b]\mapsto\bar\chi(\gamma)[\gamma b]$
identifies its ordinary permutation module with its twist.
Thus there is an untwisted equivariant isomorphism at $p$.
Corollary~\ref{uni:permutation} lifts it. For several primes
combine the resulting untwisted maps modulo $p$ over all $p\mid n$
by the Chinese remainder theorem on $\Hom_K(X,Y)$.
\end{proof}

\subsection{An infinite rational family with no exceptional prime}

Choose distinct primes $q_i,r_i>5$ recursively, both greater than
the absolute discriminants of all previously chosen models. Put
\begin{equation}\label{uni:curves}
 t_i=\varepsilon_i q_i r_i,\qquad
 \varepsilon_i\in\{1,5\},\qquad t_i\equiv2\pmod3,\qquad
 E_i:\ y^2+xy=x^3+t_i .
\end{equation}
The congruence determines $\varepsilon_i$ and the construction
continues indefinitely.

\begin{prop}[Separation at every prime]\label{uni:family}
The curves in \eqref{uni:curves} have no complex multiplication
and are pairwise geometrically nonisogenous. Every finite sublist
satisfies \eqref{uni:residual} over $\Q$ for every prime $p$.
It also satisfies \eqref{uni:residual} over every characteristic
zero field $K$ with $[K\cap\overline\Q:\Q]<p$.
For $p\ge5$ the same holds if the constants form a number field
with solvable normal closure of arbitrary degree.
\end{prop}
\begin{proof}
The integral equation has
\[
 c_4=1,\qquad \Delta_i=-t_i(1+432t_i),\qquad j_i=1/\Delta_i .
\]
It is everywhere minimal and semistable, since a prime dividing
the discriminant does not divide $c_4$. Nonintegrality of $j_i$
rules out complex multiplication. Both $q_i$ and $r_i$ occur in
$\Delta_i$ with valuation one. At either prime all preceding
curves have good reduction whereas $E_i$ has multiplicative
reduction. This distinguishes the geometric isogeny classes,
since potential good reduction is invariant under isogeny.

Fix $p$ and choose $v\in\{q_i,r_i\}$ different from $p$.
After at most an unramified quadratic extension at $v$ the curve
is a Tate curve with parameter of valuation one
\cite[Ch.~V]{sharpAdv}. Inertia acts trivially on $\mu_p$
and its action on a $p$-th root of the parameter has order $p$,
as the parameter has valuation one even over the maximal
unramified extension. Thus the image of inertia contains a
nonidentity transvection on $E_i[p]$ and is trivial on every
$E_j[p]$ with $j<i$. This proves projective inequivalence over
$\Q$ at every prime.

For $p\ge11$ the image is $\operatorname{GL}_2(\F_p)$ by the
semistable theorem in \cite[Theorem~4, p.~131]{cmMazur}.
For the other primes, direct counts at the good primes $2,3$
give $\#E_i(\F_2)=4$ and $\#E_i(\F_3)=3$ because $t_i$ is odd
and $t_i\equiv2\pmod3$. The Frobenius polynomial at $2$ is
$T^2+T+2$, irreducible modulo $3$ and $5$. The one at $3$ is
$T^2-T+3$, irreducible modulo $2$ and $7$. Hence the residual
image acts irreducibly in these four cases. Some conjugate of
the transvection has a different fixed line, by irreducibility.
In a basis of the two fixed lines, powers of these transvections
give both elementary unipotent subgroups and generate
$\operatorname{SL}_2(\F_p)$.

Restriction from $G_{\Q}$ to $G_K$ on the constant curves has
image equal to the image of $G_{K\cap\overline\Q}$, by the
fixed field description of the closed image in $G_{\Q}$. If the
degree of the constants is less than $p$, the restricted subgroup
in each individual or paired residual image has index less than
$p$. Every element of order $p$ acts trivially on the cosets, so
the restricted subgroup retains the elementary unipotents in the
individual image and the distinguishing inertia element in each
paired image. For a solvable normal closure apply
Lemma~\ref{uni:quotient} to that closure and then pass to the
larger Galois group of the given constant field.
\end{proof}

\begin{cor}[Unbounded products and unrestricted isogeny degrees]
\label{uni:explicit}
Let $X,Y$ be abelian varieties over $K$ that are $K$-isogenous
to finite products of the curves \eqref{uni:curves}. If
$[K\cap\overline\Q:\Q]\le d$, every specified equivariant
homomorphism $X[n]\to Y[n]$ lifts over $K$ whenever every
$p\mid n$ exceeds $d$. For $n>1$ a specified isomorphism lifts
to a $K$-isogeny of degree prime to $n$.
In particular for $K=\Q$ this holds at \emph{every} level,
including every prime $p>17$. Over $\Q$ each such variety is in
fact isomorphic to its product of factors.

For the same range $p>d$ with $p\ge5$, products of restrictions
of scalars from fields with a common solvable normal closure over
$K$ also have full lifting, with no bound on the extension degrees.
For these products a projective congruence implies a $K$-isogeny
of degree prime to the level. The last two assertions remain
valid for all $p\ge5$ over fields whose constants have solvable
normal closure of arbitrary finite degree.
\end{cor}
\begin{proof}
Take $L=K$ in Theorem~\ref{uni:theorem} for the first assertions,
using Proposition~\ref{uni:family} and
Corollary~\ref{uni:permutation}. Over $\Q$, choose a basis of
each $\Hom_{\Q}(E_i,X)$, of rank $m_i$, and use these maps for
the evaluation isogeny $\prod E_i^{m_i}\to X$. It is an isogeny
because this is so after tensoring the homomorphism groups with
$\Q$ and identifying $X$ with its product up to isogeny.
For each prime $p$ the evaluation map on Tate modules is
\[
 \bigoplus_i T_p E_i\otimes_{\Z_p}
       \bigl(\Hom_\Q(E_i,X)\otimes\Z_p\bigr)
          \longrightarrow T_p X,\qquad v\otimes h\longmapsto h(v).
\]
Under the decomposition in Theorem~\ref{uni:theorem}, the
homomorphisms from $E_i$ identify with $U_i$, and the map on
the $i$-th component is $v\otimes u\mapsto v\otimes u$. Here the
same integral basis works at all primes because it is a basis of
the full group $\Hom_\Q(E_i,X)$. Thus the single evaluation isogeny
has trivial kernel on $p$-torsion for every $p$. Any nontrivial
finite kernel in characteristic zero has a point of prime order
over the algebraic closure. It follows that this isogeny has degree
one. For restrictions of scalars take $L$
to be the common normal closure and apply Lemma~\ref{uni:quotient},
Corollary~\ref{uni:permutation} and Proposition~\ref{uni:projective}.
\end{proof}

\begin{remark}
The separation in this construction comes from two places of
multiplicative reduction for each new curve. The argument imposes
no height bound, no bound on the number of those curves and no
bound on the multiplicities. It does require a way of separating
the residual factors. Semistability alone supplies the large
individual images at $p\ge11$, leaving the comparison of arbitrary
pairs of semistable curves open in this approach.
\end{remark}

\subsection{A test using local data on arbitrary semistable curves}

For a semistable elliptic curve $E/\Q$ with minimal discriminant
$\Delta_E$ and a prime $p\ge5$, put
\[
 \Sigma_p(E)=\{v\text{ finite prime}:p\nmid\ord_v(\Delta_E)\}.
\]
Every place in this set is multiplicative.
Write $s_v(E)=1$ for split and $-1$ for nonsplit reduction.
Let $q_{E,v}\in\Q_v^\times$ be the parameter of the split Tate
curve with the same $j$-invariant, so
$\ord_v(q_{E,v})=\ord_v(\Delta_E)$. Define
\begin{equation}\label{uni:data}
 \mathcal D_p(E)=
 \left\{\bigl(v,s_v(E),\F_p\cdot[q_{E,v}]\bigr):v\in\Sigma_p(E)\right\},
\end{equation}
where the last entry denotes the line spanned by the Kummer class
in $\Q_v^\times/\Q_v^{\times p}$. The class is nonzero by valuation.

\begin{prop}[Local data forced by a projective congruence]
\label{uni:signed}
For semistable $E,F/\Q$ and $p\ge5$, any projective isomorphism
between $E[p]$ and $F[p]$ is already equivariant and forces
$\mathcal D_p(E)=\mathcal D_p(F)$.
\end{prop}
\begin{proof}
The two determinants are the mod $p$ cyclotomic character $\omega$,
so the scalar character $\chi$ has square one. At every prime
$v\ne p$ the two inertia actions are unipotent by semistability.
Comparing eigenvalues shows that $\chi$ is unramified there.

At $p$ the two possible unordered pairs of semisimplified inertia
characters over $\overline{\F}_p$ are
\[
       \{1,\omega\},\qquad \{\theta,\theta^p\},
\]
where $\theta$ is a fundamental character of level two. The first
case is good ordinary or multiplicative reduction
\cite[Propositions~2.11 and 2.12]{uniDDT}.
In the good supersingular case every $p$-torsion
point reduces to zero. In a formal parameter $z$, multiplication
by $p$ has linear coefficient $p$ and its first unit coefficient
is at degree $p^2$ because the reduction has height two.
Consequently each nonzero torsion parameter has valuation
$1/(p^2-1)$, by comparing the linear and degree $p^2$ terms.
Choose $\pi^{p^2-1}=p$. Reduction of $z/\pi$ embeds $E[p]$
additively into $\overline{\F}_p$ by the formal group law.
Inertia acts on this image through
$\theta(\sigma)=\overline{\sigma(\pi)/\pi}$, of order $p^2-1$
by total tame ramification over the maximal unramified field.
The two-dimensional image is a line over $\F_{p^2}$, giving the
second pair.

The ratio of the two characters has order $p-1$ in the first
case and $p+1$ in the second. Twisting preserves that order, so
the pairs must be of the same type. A nontrivial scalar twist
preserving the pair would interchange its entries, forcing the
ratio to have order two. Both orders exceed two. Thus $\chi$ is
unramified at every finite prime, and is trivial since every
nontrivial quadratic field has a finite ramified prime.

For $v\ne p$, membership in $\Sigma_p(E)$ is equivalent to
ramification of $E[p]$ at $v$. At $v=p$ it is equivalent to the
failure of $E[p]$ to admit a finite flat model over $\Z_p$.
These are the good reduction and Tate curve criteria of
\cite[Propositions~2.11(a,b) and 2.12(c,d)]{uniDDT}. Hence the
sets coincide. At a common place in the set the local module is
an extension of $\delta_v$ by $\omega\delta_v$, where $\delta_v$
is the unramified character with Frobenius value $s_v(E)$.
The extension class is the Kummer class of $q_{E,v}$ by
\cite[Proposition~2.12(b)]{uniDDT}. Its nonvanishing implies
that the submodule is the unique stable line, including when the
two characters coincide. An isomorphism therefore identifies the
quotient characters and carries one extension class to the other
up to a nonzero scalar from the two choices of bases.
This proves equality in \eqref{uni:data}.
\end{proof}

\begin{cor}[Semistable factors without a height bound]
\label{uni:semistable}
Let $p\ge11$ and let $E_i/\Q$ be any finite list of semistable
elliptic curves with pairwise distinct $\mathcal D_p(E_i)$.
Then \eqref{uni:residual} holds, the curves are pairwise
geometrically nonisogenous and their geometric endomorphism rings
are $\Z$. Assume that the constants of $K$ have degree less than $p$ or
have solvable normal closure. If $\Gamma$ satisfies the quotient
test in Lemma~\ref{uni:quotient}, then \eqref{uni:residual}
also holds over $L$. Thus Theorem~\ref{uni:theorem},
Corollary~\ref{uni:permutation} and Proposition~\ref{uni:projective}
apply with their respective hypotheses on $X,Y$.

In particular, if the conductors are pairwise distinct and each
positive valuation of every minimal discriminant has all its prime
divisors in $\{2,3,5,7\}$, the test holds simultaneously at
\emph{all} primes $p\ge11$. This includes squarefree absolute
minimal discriminants of pairwise distinct support.
\end{cor}
\begin{proof}
The semistable image theorem \cite[Theorem~4]{cmMazur} and
Proposition~\ref{uni:signed} give \eqref{uni:residual} over $\Q$.
The curves have no complex multiplication. Indeed the image on
$p$-torsion over a field of degree at most two defining the
geometric endomorphisms still contains $\operatorname{SL}_2(\F_p)$,
so its scalar commutant contains the reduction of that ring,
which injects by factorization through $[p]$. A geometric isogeny
between two factors would make their geometric Hom group free of
rank one. Its generator transforms by a sign and is nonzero on
$p$-torsion, again by factorization through $[p]$. Irreducibility
would give a projective isomorphism, a contradiction.

For a constant field of degree $d<p$, its normal closure has group
of order dividing $d!$. Use Lemma~\ref{uni:quotient} on that
closure or on the given solvable closure, then over $L/K$.
In the last assertion $\Sigma_p(E_i)$ is exactly the set of bad
primes, which determines the conductor for semistable curves.
\end{proof}

\begin{cor}[Unrestricted splitting fields]\label{uni:small}
Suppose $p$ is odd, the elliptic factors in \eqref{uni:support}
satisfy \eqref{uni:residual} over $K$, and all $m_i,n_i$ are
strictly less than $p-1$. Every equivariant homomorphism at every
power of $p$ lifts over $K$, with no hypothesis on the splitting
extension. The strict bound on individual multiplicities is sharp
for lifting prescribed homomorphisms.
\end{cor}
\begin{proof}
Take the field cut out by the actions on all
$\Hom_{\overline K}(E_i,X)$ and $\Hom_{\overline K}(E_i,Y)$.
It is finite Galois since each of the finitely many basis maps
is defined over a finite extension. Evaluation gives the required
isogenies over this field. Its Galois group embeds in the product
of the integral linear groups of ranks $m_i,n_i$. An element of
order $p$ would have to act nontrivially on some factor, forcing
a constituent of degree $p-1$ by irreducibility of $\Phi_p$
over $\Q$. Apply Lemma~\ref{uni:quotient} and
Corollary~\ref{uni:permutation}.

For sharpness let $E/\Q$ be any curve from \eqref{uni:curves}
and take a cyclic field of degree $p$. Put $X=E$ and let $Y$
be the trace kernel in the restriction of scalars of $E$.
Its geometric multiplicity is $p-1$. The diagonal embeds $E[p]$
in $Y[p]$ equivariantly. But $\Hom_{\Q}(E,Y)=0$, since every
homomorphism over $\Q$ from $E$ to the restriction
of scalars is a multiple of the diagonal, whose trace is $[p]$.
\end{proof}

\section{Sharp rank for a modular coincidence and a dimension obstruction}
\label{gen:section}

The results in this section are unconditional. For every odd prime
$p$ put
\[
        k=(p-1)/2,\qquad h=p(p-1),\qquad
        d_p=k(p^2-1)=k(h+p-1).
\]
We construct two nonisogenous abelian varieties of dimension $d_p$
over $\Q$ whose $p$-torsion modules are isomorphic. They have no
other nontrivial congruence level, even projectively. The rank $d_p$
is optimal for the finite group lattice problem used in the construction.
We make no claim of minimal dimension among all abelian varieties.

\begin{theorem}[The finite order matrix problem]\label{gen:matrix}
For odd $p$, the smallest $d$ for which two finite order matrices
in $\mathrm{GL}_d(\Z_p)$ can be conjugate over $\F_p$ after reduction
but fail to be conjugate over $\Q_p$ is $d_p$. This minimum is attained
by matrices in $\mathrm{GL}_{d_p}(\Z)$ of order $p^2$.
The same minimum holds for the rank of two lattices for a finite
group having isomorphic reductions and nonisomorphic rationalizations.
Both assertions still hold over the integers of any finite
unramified extension of $\Q_p$, with its residue and fraction fields.
\end{theorem}

The conjugacy question was posed by Dokchitser \cite{genMO}.
The integral representation theory of cyclic $p$-groups is classical,
see Heller and Reiner \cite{genHR}. We give the construction and the
rank obstruction without using a classification of integral
representations of $C_{p^2}$. The distinction between a reduction
and its semisimplification is essential here.

\subsection{Two explicit cyclic lattices}

Write $\sigma$ for a generator of $G=C_{p^2}$, $t=\sigma-1$,
and $J_i=\F_p[t]/(t^i)$, with $J_0=0$. First take lattices inflated
from $C_p$,
\[
 A_0=\Z[\zeta_p]^k,\qquad
 B_0=\Z[C_p]^{k-1}\oplus\Z^{k+1},
\]
where the last summands are trivial and $\sigma$ acts on the
cyclotomic summands by $\zeta_p$. Their reductions are $J_{p-1}^k$
and $J_p^{k-1}\oplus J_1^{k+1}$.

To a lattice $U$ killed by $\sigma^p-1$ attach a generator $y$ with
the relation
\begin{equation}\label{gen:attach}
                   \Phi_{p^2}(\sigma)y=w\in U .
\end{equation}
This is first a module over the polynomial ring in $\sigma$.
The relation is monic of degree $h$, so the underlying lattice is the
direct sum of $U$ and the free span of $y,\sigma y,\ldots,\sigma^{h-1}y$.
The identity $(T^p-1)\Phi_{p^2}(T)=T^{p^2}-1$ ensures an action of
$G$. The quotient is $\Z[\zeta_{p^2}]$. We can make several such
attachments to the same $U$ independently. Modulo $p$ the relation
becomes $t^hy=w$.

Make one attachment for each $i=1,3,\ldots,p-2$ on each side.
On $A_0$ use a fresh cyclotomic summand with generator $x$ and take
$w=t^{p-1-i}x$. Modulo $p$ this gives
\[
        J_{h+i}\oplus J_{p-1-i}.
\]
Indeed the two relations are $t^{p-1}x=0$ and
$t^hy=t^{p-1-i}x$, whose Smith exponents are $p-1-i,h+i$.
On $B_0$ for $i=1$ take $w$ to be a trivial generator, giving
$J_{h+1}$. For $i\ge3$ take a fresh regular generator $x$ and a
fresh trivial generator $v$, and put $w=t^{p-i}x+v$. Eliminating
$v$ modulo $p$ leaves
\[
 t^p x=0,\qquad t^{h+1}y=t^{p-i+1}x,
\]
giving $J_{h+i}\oplus J_{p+1-i}$. One trivial summand remains unused.
Thus the resulting lattices $A,B$ both reduce to
\begin{equation}\label{gen:partition}
             \bigoplus_{i=1,3,\ldots,p-2}
                  \bigl(J_{h+i}\oplus J_i\bigr).
\end{equation}
They have rank $d_p$. Each has $k$ primitive cyclotomic quotients
of order $p^2$, of trace zero at $\sigma$. Accordingly
\begin{equation}\label{gen:traces}
           \Tr(\sigma\mid A)=-k,\qquad
           \Tr(\sigma\mid B)=k+1.
\end{equation}
The trace difference has absolute value $p$. For example at $p=3$
the common partition is $(7,1)$ in rank eight. The accompanying
\texttt{general\_lattices.py} constructs the integral blocks and
checks their orders, traces and Jordan partitions at the seven
odd primes through $19$. The proof uses no finite verification.

\subsection{The obstruction below this rank}

We give the key linear algebra estimate over an arbitrary field.
For a nilpotent operator $t$ write $J_i$ for a block of length $i$
over that field.

\begin{lemma}\label{gen:filtration}
Suppose $L$ has only blocks of lengths $1,p-1,p$, and $D\subset L$
is a submodule with block lengths $d_i$. Put
$A_j=D\cap t^jL$, $\alpha_j=\dim(A_j/A_{j+1})$.
For $1\le j\le p-2$, writing $b=p-j$, one has
\begin{equation}\label{gen:window}
         \#\{i:d_i\ge b+1\}\ \le\ \alpha_j\
               \le\ \#\{i:d_i\ge b-1\}.
\end{equation}
\end{lemma}
\begin{proof}
For the upper bound, $A_j\cap\ker t^{b-2}\subseteq A_{j+1}$.
Indeed in a block of length $p-1$ or $p$ the elements killed by
$t^{b-2}$ are already in $t^{j+1}L$, and $t^jL$ has no component
in a trivial block. Thus $A_j/A_{j+1}$ is a quotient of a submodule
of $D/D[t^{b-2}]$, where brackets denote a kernel. Any submodule
of the latter needs at most $\#\{i:d_i\ge b-1\}$ generators, since
its number of blocks is the dimension of its kernel of $t$.
The quotient in question is killed by $t$.

For the lower bound choose block generators $v_i$ of $D$ and let
$U$ be spanned by $t^{d_i-b}v_i$ for $d_i\ge b+1$. Every nonzero
element of $U$ has length exactly $b$, meaning it is killed by
$t^b$ and survives $t^{b-1}$. Also $U\subset tD$. It follows that
$U$ is supported in the two long block sizes, in degrees at least
$j-1$ on the $(p-1)$-blocks and at least $j$ on the $p$-blocks.
Write $U=U_0\oplus U_1$ with $U_0=U\cap t^jL$. Projection onto
degree $j$ of the $p$-blocks is injective on $U_0$ by the length
condition. Projection onto degree $j-1$ of the $(p-1)$-blocks
is injective on $U_1$ by the choice of complement. Therefore
$tU_1$ projects injectively onto degree $j$ of those blocks and
has no degree $j$ component in the $p$-blocks. The images of $U_0$
and $tU_1$ in $A_j/A_{j+1}$ together have dimension $\dim U$.
\end{proof}

\begin{proof}[Proof of minimality in Theorem~\ref{gen:matrix}]
Suppose the rank is at most $d_p$. Split off the prime-to-$p$
part of each matrix by taking powers. More explicitly, write a common
multiple of their orders as $p^a m$ with $p\nmid m$ and take the
power congruent to one modulo $m$ and zero modulo $p^a$.
Over the integers $\OO$ of a finite unramified extension enlarging
the given field and containing the required prime-to-$p$ roots
of unity, the eigenspaces of this part split integrally by the
usual averaging idempotents. Distinct such roots remain distinct
in the residue field $\kappa$. Hence the isomorphism of reductions
identifies the corresponding summands with their $p$-power actions.
It suffices to recover the characteristic polynomial on each such
summand, since finite order matrices in characteristic zero are
semisimple.

Denote the $p$-part of the action on a summand $M$ by $\sigma$.
Each $\Phi_{p^a}(1+t)$ for $a\ge1$ is Eisenstein over $\OO$.
A constituent of order at least $p^3$ would thus have dimension
at least $p^2(p-1)>d_p$. Consequently $\sigma^{p^2}=1$. Write
$m_0,m_1,m_2$ for the multiplicities of $T-1,\Phi_p,\Phi_{p^2}$
in its characteristic polynomial. The saturated submodule
$M_0=\ker(\sigma^p-1)$ has rank $m_0+(p-1)m_1$. The quotient
$M/M_0$ is free of rank $m_2$ over the discrete valuation ring
$\OO[\zeta_{p^2}]$, since it is torsion-free there. On reduction,
writing $W=M/pM$ and $L=M_0/pM_0$, we obtain
\[
            0\longrightarrow L\longrightarrow W
             \longrightarrow J_h^{m_2}\longrightarrow0
\]
over $\kappa[t]$, $t=\sigma-1$.

Similarly $M_0/\ker(\sigma-1)$ is free of rank $m_1$ over
$\OO[\zeta_p]$. Thus $L$ is an extension of $J_{p-1}^{m_1}$ by
$J_1^{m_0}$. In particular its blocks have lengths $1,p-1,p$,
with exactly $m_1$ of the two long sizes together. Indeed lift
the generators of the quotient and diagonalize the matrix of their
$t^{p-1}$ images in the trivial kernel by changes of bases. Each
nonzero diagonal entry prolongs one block by one.

Set $D=t^hW$. The quotient $W/L$ is killed by $t^h$, so $D\subset L$.
The new sequence with middle term $W/D$ splits over
$\kappa[t]/(t^h)$ since its quotient is free. Hence
\[
         W/D\simeq J_h^{m_2}\oplus L/D .
\]
The submodule $L$ depends on the integral lift. We explain which
data can nevertheless be read off from $W$ alone. Write its block
lengths as $\lambda_1,\dots,\lambda_s$. On $J_{\lambda_i}$ the
submodule generated by $t^h$ has length $\max(\lambda_i-h,0)$ and
the quotient has length $\min(\lambda_i,h)$. Since $t^pL=0$ and
$p<h$, no block of $L/D$ can have length $h$. It follows that
\[
 \begin{aligned}
 m_2&=\#\{i:\lambda_i\ge h\},\\
 \text{block lengths of }L/D&=(\lambda_i:\lambda_i<h),\\
 \text{block lengths of }D&=(\lambda_i-h:\lambda_i>h).
 \end{aligned}
\]
These lists retain multiplicities. In particular the number of
blocks of $D$ is at most $m_2$.

Consider two lifts of the same $W$ and use primes to distinguish
their data. If $m_1\ne m_1'$, interchange them to arrange
$\eta=m_1-m_1'>0$. For each $1\le j\le p-2$, the dimension of
$t^j L/t^{j+1}L$ equals $m_1$. Passing to $L/D$ decreases this
dimension by $\alpha_j$ of Lemma~\ref{gen:filtration}. Indeed the
natural surjection
\[
 t^jL/t^{j+1}L\longrightarrow
 t^j(L/D)/t^{j+1}(L/D)
\]
has kernel $(t^jL\cap D)/(t^{j+1}L\cap D)$, by writing its target
as $(t^jL+D)/(t^{j+1}L+D)$. Since $L/D$ and $L'/D'$ have identical
block lengths,
$\alpha_j-\alpha'_j=\eta$. Apply \eqref{gen:window} to the two lifts
to obtain
\[
              \#\{i:d_i\in\{p-j-1,p-j\}\}\ \ge\ \eta .
\]
For odd $j=1,3,\ldots,p-2$ these are $k$ disjoint pairs. Therefore
$m_2\ge k\eta$. All pairs except $\{1,2\}$ consist of lengths at
least three, so
\[
 m_1\ \ge\ \alpha_{p-2}=\eta+\alpha'_{p-2}
       \ \ge\ \eta+\#\{i:d_i\ge3\}\ \ge\ k\eta .
\]
The rank must be at least $k(h+p-1)=d_p$. In smaller rank
$m_1$ and then $m_0$ are determined as well. This proves
the matrix statement. For finite groups apply it element by element
and use semisimplicity and equality of ordinary characters.
The cyclic examples attain the bound over $\Z$ as well as $\Z_p$.
\end{proof}

\begin{cor}[Equality case]\label{gen:equality}
Suppose two finite order matrices of rank $d_p$ as in
Theorem~\ref{gen:matrix} are conjugate on reduction and
nonconjugate over the fraction field. Their prime-to-$p$ parts
are equal and scalar. After removing this common scalar,
the two characteristic polynomials are those of $A,B$ above
in some order, and the common partition is \eqref{gen:partition}.
\end{cor}
\begin{proof}
The differing eigensummand already takes the entire rank. Equality
forces $m_2=m'_2=k$, $m_1=k$, $m_0=0$, $m'_1=k-1$, $m'_0=p-1$.
Write $P=p-1$. Then $L=J_P^k$ and $D$ has $k$ blocks, all of
lengths $d_i\le P$, by the disjoint pairs in the proof. Smith
normal form inside $J_P^k$ gives $L/D=\bigoplus_i J_{P-d_i}$.

Write $L'=J_p^c\oplus J_P^{k-1-c}\oplus J_1^{P-c}$.
Its minimal generator number $P+k-1-c$ is bounded by the sum of
the minimal generator numbers of $D'$ and $L'/D'$, at most $2k$.
Thus $c=k-1$ and equality holds throughout. In particular
$D'/tD'\to L'/tL'$ is injective. The generators of $D'$ have
length at most $P$, so their projections to the $J_p$-blocks
are in $tJ_p$. Their projections to $J_1^{k+1}$ must therefore
be independent. Eliminating these $k$ trivial coordinates gives
\[
 L'/D'\simeq J_1\oplus (J_p^{k-1}/tD').
\]
Indeed each eliminated coordinate equals the negative of its long
component, leaving the relation that this component is killed by $t$.
The nonzero lengths of $tD'$ are the positive $d_i-1$. Exactly
one $d_i$ equals one, since fewer would give too many blocks in
$J_p^{k-1}$ and more would leave a full $J_p$ in $L'/D'$.
Comparing the two quotient partitions by Smith normal form yields
the multiset equality
\[
 \{P-d_i\}_i=\{1\}\ \sqcup\ \{P+2-d_i:d_i>1\}.
\]
Hence the lengths $d_i$ start at $1$ and advance by two up to
$P-1$. Since $D=t^h W$ has $k=m_2$ blocks, the long blocks of $W$
have sizes $h+d_i$ and its short blocks are those of $L/D$.
\end{proof}

\subsection{Linear and projective congruences over the rationals}

\begin{theorem}\label{gen:arithmetic}
For every odd prime $p$ there exist abelian varieties $X,Y$ over
$\Q$ of dimension $d_p$ with the following properties.
\begin{enumerate}
\item For every $n\ge2$, an isomorphism $X[n]\simeq Y[n]$ of
Galois modules exists if and only if $n=p$. The same equivalence
holds for projective conjugacy in the linear group, allowing an
arbitrary scalar character modulo $n$.
\item The least degree of a number field over which $X$ and $Y$
are isogenous is $p$. Allowing a quadratic twist over that field
leaves the least degree unchanged.
\end{enumerate}
\end{theorem}
\begin{proof}
Fix a non-CM elliptic curve $E/\Q$. Take two distinct primes
$q_1,q_2$ of good reduction for $E$, congruent to $1$ modulo $p^2$,
by Dirichlet's theorem. In each $\Q(\zeta_{q_i})$ take the cyclic
subfield of degree $p^2$. These extensions are linearly disjoint
and totally ramified at their respective primes. On the product
of their Galois groups use addition onto $C_{p^2}$. The corresponding
cyclic field $F/\Q$ has inertia mapping onto $G=C_{p^2}$ at both
$q_i$.

Let $X=E\otimes A$ and $Y=E\otimes B$ for the lattices above,
using the construction of \cite[Theorems~2.1 and 2.2]{genMRS}.
Explicitly these are the descents of $E^{d_p}$ along $F/\Q$ by
the two integral matrix actions, in the left action convention.
On $n$-torsion the actions are tensor products of the action on
$E[n]$ and the lattice actions modulo $n$. Equation~\eqref{gen:partition}
gives the linear isomorphism at $p$.

To exclude other levels it suffices to test prime powers $\ell^a$.
Choose $q_i\ne\ell$. Inertia there acts trivially on $E[\ell^a]$
by good reduction. An inertia element mapping to $\sigma$ thus acts
by two copies of the respective lattice matrix. If $\ell\ne p$,
reduce modulo $\ell$ and diagonalize over $\overline{\F}_\ell$.
For $A$ every nontrivial $p^2$-th root occurs with multiplicity
$k$, while $1$ is absent. For $B$ the root $1$ occurs with
multiplicity $2k$, from the $k-1$ regular and $k+1$ trivial copies.
After doubling, the largest multiplicities still differ. A scalar
change cannot alter this obstruction. If $\ell=p$, let $a_X,a_Y$
denote the two integral traces at this inertia element. The traces
at its square are again $a_X,a_Y$ since $\sigma^2$ is also a
generator and both ordinary characters are rational. Thus a scalar
$u$ giving projective conjugacy satisfies
\[
                  a_X\equiv u a_Y\equiv u^2 a_Y\pmod{p^a}.
\]
As $u$ is a unit this forces $a_X\equiv a_Y\pmod{p^a}$. Their
difference has absolute value $2p$ by \eqref{gen:traces}, excluding
$a\ge2$.

Geometric homomorphisms between the two powers of $E$ are integral
matrices because $\End_{\overline{\Q}}(E)=\Z$. Thus an isogeny
over a number field amounts to an invertible rational intertwiner
on the corresponding subgroup. Every field of degree less than
$p$ still has full image in $G$, so \eqref{gen:traces} rules this
out. Any quadratic character permitting a twisted intertwiner
would have to be trivial on the kernel of that image, hence factor
through the odd order group $G$ and be trivial. Over the degree
$p$ subfield of $F$ the image is $\langle\sigma^p\rangle$.
The original $A_0,B_0$ then become trivial of equal rank and
the higher cyclotomic quotients coincide. Semisimplicity over
$\Q$ supplies an intertwiner, proving the claim.
\end{proof}

\begin{cor}[Principal polarizations]\label{gen:symplectic}
In dimension $8d_p$ one can impose principal polarizations and
require the congruence at $p$ to be symplectic, retaining both
conclusions of Theorem~\ref{gen:arithmetic}.
\end{cor}
\begin{proof}
For $Z=X,Y$ form $P_Z=Z^4\times(Z^\vee)^4$. Choose polarizations
$\lambda_Z$ over $\Q$ divisible by $p$. By the four-square theorem
choose the same integral quaternion $z$ for both so that $1+N(z)$
is divisible by $p\deg(\lambda_X)\deg(\lambda_Y)$. Let $L_z$ be the
integral matrix of left multiplication in the usual quaternion basis.
Use the quaternion construction of \cite[Theorem~1.1(ii)]{rotZarhin}
in the following block form, with $\lambda=\lambda_Z^{\times4}$,
\[
 \Lambda_Z=\begin{pmatrix}\lambda&L_z^{\mathsf t}\\
           L_z&(1+N(z))\lambda^{-1}\end{pmatrix}.
\]
The blocks are integral since $\deg(\lambda_Z)$ kills the kernel of
$\lambda_Z$. The Schur complement is $\lambda^{-1}$ by
$L_zL_z^{\mathsf t}=N(z)I$. Thus the form is positive by rational
triangular congruence, and it is principal since the inverse has
diagonal blocks $(1+N(z))\lambda^{-1},\lambda$ and the negatives
of the displayed off-diagonal blocks. Both diagonal blocks of
$\Lambda_Z$ vanish on $p$-torsion. The off-diagonal blocks are the
same scalar matrices on the copies of each variety and its dual.
Consequently the congruence on $X[p]$ and its inverse dual on
$X^\vee[p]$, repeated four times, preserve the polarizations'
Weil pairings by naturality.

At the chosen inertia group dualizing inverts the eigenvalues
and the cyclotomic character is unramified. The two multisets
are each invariant under inversion. Their multiplicities, and
their traces, are therefore multiplied by eight. The trace
difference is now $16p$, still nonzero modulo $p^2$ for odd $p$.
The argument with the two traces is unchanged. Finally $P_Z$ is isogenous
over $\Q$ to $Z^8$, so the rational representation test and the
least extension degree are unchanged as well.
\end{proof}

\begin{cor}[Growth in all dimensions]\label{gen:growth}
Theorem~\ref{gen:arithmetic} holds in every dimension $g\ge d_p$
and Corollary~\ref{gen:symplectic} holds in every dimension
$g\ge8d_p$. Consequently, if $B(g)$ is any threshold above which
a prime-level linear congruence in dimension $g$ over $\Q$ forces
an isogeny, then
\[
        \liminf_{g\to\infty}\frac{B(g)}{(2g)^{1/3}}\ \ge\ 1.
\]
For the threshold restricted to symplectic congruences of principally
polarized varieties the same assertion holds with $(g/4)^{1/3}$
in the denominator.
\end{cor}
\begin{proof}
Take the product on each side with the same number of copies of $E$,
using the product polarization in the second case. At the selected
inertia element only the multiplicity of $1$ increases, by the same
amount on both sides. It was strictly larger on the second side than
any multiplicity on the first. The trace differences at the element
and its square are unchanged. Adding trivial multiplicity coordinates
also preserves the rational representation obstruction over fields
of degree less than $p$ and its disappearance in degree $p$.
Finally $d_p<p^3/2$. The largest prime below $(2g)^{1/3}$ is
asymptotic to $(2g)^{1/3}$ by the prime number theorem. Use that
prime in the first case and the one below $(g/4)^{1/3}$ in the second.
\end{proof}

\section{Isogeny from a bound on individual multiplicities}
\label{uni:synthesis}

The obstruction to lifting a specified map can be nonzero even when
a rational isogeny is forced. We now address existence of an
isogeny using Theorem~\ref{gen:matrix}. The total dimension may grow
without bound.

\begin{theorem}[A sharp bound on each geometric multiplicity]
\label{uni:rank}
Retain \eqref{uni:support} and \eqref{uni:condition} for an odd
prime $p$. Suppose $X[p]\simeq Y[p]$ over $G_K$. Then $m_i=n_i$
for each $i$. If
\begin{equation}\label{uni:threshold}
 \max_i m_i<d_p=\frac{(p-1)(p^2-1)}{2}
 \qquad\text{or}\qquad p^2\nmid\exp(\Gamma),
\end{equation}
then $X,Y$ are $K$-isogenous. The strict inequality in the first
alternative is best possible, already for one geometric elliptic
factor over $\Q$ and a cyclic splitting field of degree $p^2$.

Now let all $S_i$ be elliptic curves satisfying
\eqref{uni:residual} over $L$ and assume the total dimension is
positive. Allow a projective isomorphism
$f:X[p]\to Y[p]$ with
$f\rho_X=\chi\rho_Y f$. Again $m_i=n_i$. Put
$t=|\operatorname{im}\chi|$ and $u=2^{\ord_2(t)}$. Then
\begin{equation}\label{uni:divisor}
 t\mid\gcd(p-1,2m_1,\ldots,2m_r).
\end{equation}
Under \eqref{uni:threshold}, a cyclic extension of degree $u$
suffices for isogeny and one of degree $\max(1,u/2)$ suffices
after a quadratic twist, possibly trivial. Both degree bounds are
sharp.
\end{theorem}

\begin{proof}
Set $A_i=\Hom_{\overline K}(S_i,X)$ and
$B_i=\Hom_{\overline K}(S_i,Y)$. These are integral $\Gamma$-lattices
of ranks $m_i,n_i$, since the isogenies over $L$ give the full
rational spaces of homomorphisms. Evaluation induces $G_K$-equivariant
isomorphisms
\begin{equation}\label{uni:evaluation}
 \bigoplus_i S_i[p]\otimes_{\F_p}(A_i/p)\simeq X[p],
 \qquad
 \bigoplus_i S_i[p]\otimes_{\F_p}(B_i/p)\simeq Y[p].
\end{equation}
Indeed Theorem~\ref{uni:theorem} over $L$, applied to $S_i,X$,
identifies $A_i/p$ with the entire space of $G_L$-homomorphisms
$S_i[p]\to X[p]$. Its proof gives a direct sum of the simple
modules $S_i[p]$ with scalar commutants, so evaluation is invertible.
The action on the Hom groups is precisely the one making
evaluation equivariant, and the same reasoning applies to $Y$.

Take $\chi=1$ in the linear case. In the projective case
Proposition~\ref{uni:projective} implies that $\chi$ factors
through $\Gamma$. By \eqref{uni:evaluation} and the scalar
commutants, $f$ amounts to isomorphisms of $\Gamma$-modules
\[
             A_i/p\simeq (B_i/p)\otimes\chi .
\]
In particular $m_i=n_i$. The two integral determinants take values
in $\{1,-1\}$. Comparing their reductions gives $\chi^{2m_i}=1$
for each $i$, proving \eqref{uni:divisor}.

Lift $\chi$ to the unique character $\psi$ with values in
$\mu_{p-1}(\Z_p)$ reducing to $\chi$. We claim
\begin{equation}\label{uni:teich}
 A_i\otimes\Q_p\simeq (B_i\otimes\Q_p)\otimes\psi
 \quad\text{over }\Gamma .
\end{equation}
The first alternative in \eqref{uni:threshold} gives this directly
by Theorem~\ref{gen:matrix}, since the twisted integral lattice
over $\Z_p$ has finite image. For the second alternative, consider
each element of $\Gamma$ separately. Over an unramified extension
split its prime-to-$p$ part by the integral eigenprojectors as in
the proof of that theorem. On each eigensummand the $p$-part
$\sigma$ satisfies $\sigma^p=1$. Over the ring of integers $\OO$
the quotient of the lattice by $\ker(\sigma-1)$ is free over
$\OO[\zeta_p]$, since this is a discrete valuation ring and the
quotient is torsion free there. Each copy contributes one block
of size $p-1$ or $p$ after reduction, with only size-one blocks
left over. Indeed, lifting generators of the size-$(p-1)$ quotient
blocks and diagonalizing their $(\sigma-1)^{p-1}$ images in the
trivial kernel gives precisely these possibilities. Since $p>2$,
the reduced module determines the count of cyclotomic constituents
and hence the characteristic polynomial in every rank. Equality
of characters now gives \eqref{uni:teich}.

For every $\gamma\in\Gamma$ the two untwisted traces in
\eqref{uni:teich} are rational integers. When either is nonzero,
$\psi(\gamma)$ must therefore be $1$ or $-1$. Put
$\varepsilon=\psi^{t/u}$. The exponent is odd, so replacing
$\psi$ by $\varepsilon$ preserves the trace identity everywhere,
including at the common zeros. This character has order $u$.
On $\ker\varepsilon$ the rational characters of $A_i,B_i$ agree,
and on $\ker\varepsilon^2$ they agree after twisting $B_i$
by the sign $\varepsilon$. In either comparison the rational
modules are isomorphic. For instance the intertwining equations
have rational coefficients, and their determinant polynomial
is nonzero at some solution over $\Q_p$, hence also at some
rational solution.

To pass to abelian varieties, use a basis of each $A_i$ and $B_i$
to form geometric evaluation isogenies from the products in
\eqref{uni:support}. In these rational coordinates a geometric
homomorphism with rational coefficients is a tuple of matrices
$A_i\otimes\Q\to B_i\otimes\Q$ with the natural conjugation action.
Invertible intertwiners therefore descend to rational isogenies
over the fixed fields just described, with the indicated sign
twist in the second case. Clearing denominators gives actual
isogenies. In the linear case $u=1$.
\end{proof}

\begin{proof}[Sharpness]
For the rank bound take a curve $E$ of \eqref{uni:curves} over
$\Q$ and a cyclic extension $L/\Q$ of degree $p^2$, for instance
the degree $p^2$ subfield of $\Q(\zeta_{p^3})$. The residual
image over $\Q$ is $\operatorname{GL}_2(\F_p)$ by
Proposition~\ref{uni:family} and the cyclotomic determinant.
That over $L$ contains $\operatorname{SL}_2(\F_p)$ since it
contains the commutator group. For odd $p$ each elementary
unipotent is a commutator with a diagonal matrix, by scaling its
off-diagonal entry by an element different from one.
Twist $E^{d_p}$ by the two integral lattices of
Theorem~\ref{gen:matrix}, as in Theorem~\ref{gen:arithmetic}.
Their reductions are isomorphic, giving isomorphic $p$-torsion,
but the rational multiplicity modules are nonisomorphic. The
rational Hom description above excludes a $\Q$-isogeny.

For the extension bounds take any power $u\ge2$ of two dividing
$p-1$, let $L$ be the degree $u$ subfield of $\Q(\zeta_p)$ and
write $\Gamma=\langle\sigma\rangle$. Use the same $E$. The
quotient test applies because $p\nmid u$. Twist $E^{u/2}$ by
the integral lattices
\[
       A=\Z[T]/(T^{u/2}-1),\qquad B=\Z[T]/(T^{u/2}+1),
       \qquad \sigma\text{ acts by }T .
\]
Here $u/2<d_p$. Over $\F_p$ all eigenvalues are distinct in each
module, and multiplication by a primitive $u$-th root exchanges
the two sets. Thus there is a projective isomorphism with scalar
of order $u$. Every nontrivial subgroup of $\Gamma$ contains
$\sigma^{u/2}$, acting by opposite signs. Over any extension
$F/\Q$ giving isogeny, the image of $G_F$ in $\Gamma$ must
therefore be trivial. If a quadratic twist is allowed, its
character on $G_F$ must be trivial on $G_F\cap G_L$ by the
invertible intertwining equations. It factors through the image
of $G_F$ in $\Gamma$. If this image has order at least four, its
involution is a square and a sign character cannot change the
obstruction there. The indices are thus at least $u$ and $u/2$
respectively, and these indices divide $[F:\Q]$ for finite $F$.
This proves both sharpness assertions.
\end{proof}

Theorem~\ref{uni:rank} applies in particular to the families of
Proposition~\ref{uni:family} and Corollary~\ref{uni:semistable}
after any allowed splitting extension. For instance at $p=19$
the strict threshold is $3240$ copies of each geometric factor,
with independently varying multiplicities. The conclusion concerns
existence of an isogeny. The exact test for the prescribed linear
marking remains \eqref{uni:sequence}.

\subsection{A larger range at prime powers}

There is a gain from each further digit of the given congruence.
For $a\ge1$ set
\[
       D_{p,a}=p^{a-1}d_p+p^{a+1}-p^2 .
\]
We prove sufficiency at this threshold. Sharpness above was for
$a=1$.

\begin{lemma}[Finite lattices at higher levels]\label{uni:higherlemma}
Let $A,B$ be finite free $\Z_p$-lattices of rank $m$ for a finite
group $\Gamma$, with $p$ odd. Suppose
\[
       A/p^a\simeq (B/p^a)\otimes\chi_a
\]
for a character $\chi_a:\Gamma\to(\Z/p^a\Z)^\times$. Let
$\psi$ be the Teichm\"uller lift of $\chi_a\bmod p$.
If $A\otimes\Q_p$ and $(B\otimes\Q_p)\otimes\psi$ are
nonisomorphic, then
\[
      p^{a+1}\mid\exp(\Gamma),\qquad m\ge D_{p,a}.
\]
\end{lemma}
\begin{proof}
Replace $B$ by its twist by $\psi$ and divide $\chi_a$ by the
reduction of $\psi$. The remaining scalar reduces to one modulo
$p$. Choose an element with distinct characteristic-zero traces.
Over the integers $\OO$ of an unramified extension, decompose
both lattices by the prime-to-$p$ part of the element, as in
Theorem~\ref{gen:matrix}. The remaining scalar is trivial on that
part. Some corresponding pair of eigensummands must have different
traces for the $p$-part $\sigma$. Denote these summands by $M,N$.
Their reductions at $p^a$ are intertwined up to a scalar $c$ at
$\sigma$, with $c\equiv1\bmod p$.

Write $x,y$ for the traces of $\sigma$ on $M,N$. Each is a
rational integer, unchanged on replacing $\sigma$ by $\sigma^2$,
because the $p$-power cyclotomic polynomials remain irreducible
over the unramified field and $p$ is odd. Thus
\[
        x\equiv cy\equiv c^2 y\pmod{p^a\OO},
        \qquad 0\ne x-y\in p^a\Z.
\]
Let $p^e$ be the larger of the two orders of the action of $\sigma$.
Regarding the two actions as representations of $C_{p^e}$ is
legitimate, since the congruence on the nonzero summands implies
$c^{p^e}=1$ at the given level.

We describe one step at level $p^b$ with $2\le b\le e$. The
subgroup $H$ of order $p$ acts with trivial scalar, since
$c^{p^{e-1}}=1$ modulo $p^b$. The actual invariant lattices
$M^H,N^H$ inherit the congruence at level $p^{b-1}$. Indeed the
image of $(M/p^b)^H$ in $M/p^{b-1}$ is exactly
$M^H/p^{b-1}M^H$. To see this, lift a fixed residue to $v\in M$.
The average $p^{-1}\sum_{h\in H}hv$ lies in $M^H$ and is congruent
to $v$ modulo $p^{b-1}$. The reverse inclusion is immediate,
and $M^H$ is saturated. The same holds for $N$, compatibly with
the scalar action of $\sigma$. The removed rational constituents
are precisely the primitive $p^e$-th ones. Their trace at
$\sigma$ is zero for $e\ge2$, so the two traces remain $x,y$.
The invariant ranks are equal and each rank has decreased by at
least $\varphi(p^e)$, since the original maximal order was $p^e$.

We claim that differing traces at level $p^b$ require $e\ge b+1$.
Suppose instead that $e\le b$ and induct on $e$. For $e=0$ both
actions are trivial of the same rank. For $e=1$ the scalar is
trivial after reduction modulo $p$. By the order-$p$ block count
in Theorem~\ref{uni:rank}, the number of blocks of lengths $p-1$
and $p$ together equals the cyclotomic multiplicity $m_1$. The
trace is the rank minus $p m_1$, so the two traces agree.
For $e\ge2$ reduce the given isomorphism to level $p^e$ and
perform the preceding invariant-lattice step. Both new actions
have order dividing $p^{e-1}$ and are congruent up to the reduced
scalar at level $p^{e-1}$. The induction hypothesis applies even
if their largest order is smaller than $p^{e-1}$. Since the step
preserves both traces, this proves the claim.

If the initial $e\ge a+2$, a primitive constituent alone has
rank at least $p^{a+1}(p-1)>D_{p,a}$, using $p\ge3$.
Otherwise $e=a+1$. At each of the next $a-1$ steps the maximal
order must drop by exactly a factor of $p$, by the necessary
order bound just proved. We remove rank at least
\[
           \sum_{j=3}^{a+1}\varphi(p^j)=p^{a+1}-p^2
\]
and end with two actions of order dividing $p^2$, congruent
modulo $p$, still with traces $x,y$.

For clarity, in the proof of Theorem~\ref{gen:matrix} the
initial rank bound is used in the block argument only to exclude
orders above $p^2$, already excluded here. With its notation,
the multiplicities $m_2$ agree and the difference of traces has
absolute value $p\eta$, where $\eta=|m_1-m'_1|$. Indeed the
ranks agree and the three constituent traces are $1,-1,0$.
The estimates $m_2\ge k\eta$ and
$\max(m_1,m'_1)\ge k\eta$ there give residual rank at least
$\eta d_p$. Since $p^a\mid x-y$, we have $\eta\ge p^{a-1}$.
Adding the removed rank proves the lemma.
\end{proof}

\begin{cor}[Higher-level isogeny criterion]\label{uni:higher}
Replace $p$-torsion by $p^a$-torsion in Theorem~\ref{uni:rank}
and retain its residual hypotheses. Its isogeny conclusions and
degree bounds hold under either alternative
\[
           \max_i m_i<D_{p,a}
           \qquad\text{or}\qquad p^{a+1}\nmid\exp(\Gamma).
\]
For a projective marking use $t=|\operatorname{im}(\chi_a\bmod p)|$
in the bounds, even if the full scalar has order divisible by $p$.
\end{cor}
\begin{proof}
The evaluation maps \eqref{uni:evaluation} are isomorphisms
at $p^a$ by the same integral decomposition or by invertibility
modulo $p$. Proposition~\ref{uni:projective} makes the entire
scalar trivial on $G_L$. By \eqref{uni:order} an intertwiner
over $G_L$ is an ordinary multiplicity matrix on each block.
Consequently the multiplicity lattices satisfy
Lemma~\ref{uni:higherlemma}. This gives \eqref{uni:teich}, and
the trace and descent arguments of Theorem~\ref{uni:rank} apply.
\end{proof}

\section{A quadratic dimension obstruction from Cartan normalizers}
\label{uni:normalizers}

The bound in Theorem~\ref{uni:rank} requires residual separation
over the splitting field. Letting that field contain the division
field creates smaller examples. We give both varieties principal
polarizations.

\begin{theorem}[A symplectic congruence over $\Q$]\label{uni:normalizer}
For every odd prime $p$ there are principally polarized abelian
varieties $X,Y$ over $\Q$ of dimension
\[
                 m=\frac{p\bigl(p+(-1)^{(p-1)/2}\bigr)}2
\]
with a symplectic isomorphism $X[p]\simeq Y[p]$. Over every
number field of degree less than $p$ they remain nonisogenous,
even allowing a quadratic twist. Geometrically both are powers
of one non-CM elliptic curve. Without the symplectic requirement
one can always take $m=p(p-1)/2$.
\end{theorem}
\begin{proof}
Take $E/\Q$ from \eqref{uni:curves}. By Proposition~\ref{uni:family}
and the cyclotomic determinant, the Galois group of the $p$-division
field is $G=\operatorname{GL}(V)$ with $V=E[p]$. Use either of
the following subgroups $H=C\rtimes\langle s\rangle$ with sign
$\epsilon$ trivial on $C$ and $\epsilon(s)=-1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item In the nonsplit case identify $V$ with $\F_{p^2}$.
Take $C=\F_{p^2}^\times$ acting by multiplication and
$s(x)=x^p$. Let $D$ be multiplication by any nonzero trace-zero
element $z$. Then $z^p=-z$ and
$\det D=-z^2$. Here $z^2\in\F_p^\times$ is nonsquare, since
otherwise $z\in\F_p$. The index $[G:H]$ is $p(p-1)/2$.
\item In the split case take the diagonal torus $C$, let $s$
exchange the basis vectors and put $D=\operatorname{diag}(1,-1)$.
Here $\det D=-1$ and $[G:H]=p(p+1)/2$.
\end{enumerate}
In both cases $Dh=\epsilon(h)hD$ for $h\in H$. The nonsplit
choice for $p\equiv3\pmod4$ and the split one for
$p\equiv1\pmod4$ give square determinant. In these cases rescale
$D$ to have determinant one.

Take the integral induced modules
\[
        U=\operatorname{Ind}_H^G\Z,\qquad
        W=\operatorname{Ind}_H^G\Z(\epsilon)
\]
and the twists $X=E\otimes U$, $Y=E\otimes W$ as in
\cite[Theorems~2.1 and 2.2]{genMRS}. In coset bases the actions
are by signed permutations. The product principal polarizations
are invariant and descend to $\Q$. On torsion, in the block
indexed by $gH$ for a chosen representative $g$, use the map
$gDg^{-1}$. Indeed, if $xg=g'h$ with $x\in G$, $h\in H$, then
\[
       g'D(g')^{-1}x=\epsilon(h)xgDg^{-1}.
\]
This is precisely equivariance between the two tensor products.
When $\det D=1$ the map preserves the Weil pairing in each block
and hence on the product. Without that condition use the nonsplit
choice for every $p$.

Write $S=\operatorname{SL}(V)$. The determinant on $C$ is
surjective, being the norm in the nonsplit case and the product
of the coordinates in the split case. Hence $S$ acts transitively
on $G/H$, and $H\cap S$ contains an element $cs$ with
$\det c=(\det s)^{-1}$. In particular $\epsilon$ is nontrivial
on this stabilizer. Consequently
\begin{equation}\label{uni:normalfixed}
       \dim_{\Q}(U\otimes\Q)^S=1,\qquad
       \dim_{\Q}(W\otimes\Q)^S=0 .
\end{equation}
The same dimensions hold over $\F_p$, since $p$ is odd.

For any number field $F$ of degree less than $p$, the image of
$G_F$ in $G$ has index less than $p$. The coset action shows
that this image contains all elementary unipotents, hence $S$.
Since $\End_{\overline\Q}(E)=\Z$, an isogeny over $F$ up to
a quadratic twist would give an invertible rational intertwiner
between the two multiplicity representations on $G_F$, up to
a sign. Such a sign is trivial on the kernel of $G_F\to G$ by
invertibility, and on $S$ because its generators have odd order.
This contradicts \eqref{uni:normalfixed}.
\end{proof}

Here $U/p$ and $W/p$ already differ by \eqref{uni:normalfixed}.
It is tensoring with $V$ that gives the isomorphism. This explains
compatibility with the sharp finite lattice threshold of
Theorem~\ref{gen:matrix}. Over the division field $V$ is trivial
of dimension two, so the irreducibility required by
Theorem~\ref{uni:rank} fails.

\begin{cor}[Growth for every larger dimension]\label{uni:sqrt}
The conclusions of Theorem~\ref{uni:normalizer} hold in all
dimensions $g\ge m$ for the corresponding choice of $m$.
If $B(g)$ is a threshold above which a symplectic congruence
at a prime between principally polarized $g$-dimensional abelian
varieties over $\Q$ forces isogeny over $\Q$, then
\[
                  \liminf_{g\to\infty}
                  \frac{B(g)}{\sqrt{2g}}\ge1 .
\]
The same holds for a threshold allowing arbitrary linear or
projective congruences, even if the conclusion allows a quadratic
twist and a field extension of degree less than the prime.
\end{cor}
\begin{proof}
Add the same number of copies of $E$ on both sides with their
product polarizations and the identity congruence. This increases
both invariant dimensions in \eqref{uni:normalfixed} equally and
preserves the obstruction. Take the largest prime $p$ at most
$(\sqrt{1+8g}-1)/2$. Then $p(p+1)/2\le g$, and the prime number
theorem gives $p\sim\sqrt{2g}$. The examples force $B(g)\ge p$.
\end{proof}

\section{Finite matrix ranks and congruences of composite level}
\label{pg:section}

\subsection{What the two obstructions measure}

Dokchitser \cite{genMO} asks whether conjugacy modulo an odd
prime of finite order integral $p$-adic matrices implies conjugacy
over $\Q_p$. The classifications of Heller and Reiner
\cite{genHR} and Reiner \cite{pgReiner} concern the underlying
integral lattices. The additional question in
Theorem~\ref{gen:matrix} is the least rank in which the
\emph{same full reduction} admits two different rational characters.
For example, $\Z_p[C_p]$ and $\Z_p\oplus\Z_p[\zeta_p]$ illustrate
the reverse phenomenon. They are rationally isomorphic and reduce
to $J_p$ and $J_1\oplus J_{p-1}$ respectively. Semisimplifying
would already identify these two reductions. The equality case
in Corollary~\ref{gen:equality} concerns the rational characters
and the common Jordan partition. It does not classify all choices
of integral lattice.

Theorem~\ref{uni:rank} can use this minimum because evaluation
recovers the reduced multiplicity modules from the torsion.
The bound $d_p$ applies to each of those modules separately.
The higher level criterion in Lemma~\ref{uni:higherlemma} supplies
a sufficient bound. We make no minimality claim there.
In Theorem~\ref{uni:normalizer}, the two multiplicity modules
already differ modulo $p$, as witnessed by \eqref{uni:normalfixed}.
Their tensor products with $E[p]$ become isomorphic.

There is an equivalent interpretation of that construction.
Write $F=\Q(E[p])^H$ in the notation of
Theorem~\ref{uni:normalizer}. The pair over $\Q$ is
\[
 \operatorname{Res}_{F/\Q} E_F,\qquad
 \operatorname{Res}_{F/\Q} E_F^\epsilon .
\]
Indeed the embeddings of $F$ index the cosets, and the descent
maps on the second product carry precisely the signs of the
induced representation \cite[Theorems~2.1 and~2.2]{genMRS}.
The elliptic quadratic self-twist over $F$ is classical.
See Cremona and Freitas \cite[Theorem~2.4(2)]{sharpCF} and
Frengley \cite[Proposition~3.4]{Frengley}, who also gives the
two multiplier classes at odd prime powers. The requirement that
two coprime levels use the same quadratic character appears in
\cite[Section~5, especially Remark~5.2]{Frengley}.
We apply this idea at arbitrarily many primes, descend the pair
to $\Q$, and estimate the resulting dimensions and the degrees
over which nonisogeny persists. This allows the dimension to grow
with the level. The elliptic statements in \cite{Li,ZY} concern
dimension one.

\subsection{One quadratic character at every prime of the level}

For odd $n>1$ put $P^-(n)=\min_{\ell\mid n}\ell$, where $\ell$
denotes a prime, and let $\varphi$ denote Euler's function.

\begin{theorem}\label{pg:level}
For every odd $n>1$ there are principally polarized abelian
varieties $X,Y$ over $\Q$ of dimension $n\varphi(n)/2$ such that
$X[n]\simeq Y[n]$ as Galois modules. They remain nonisogenous
up to quadratic twist over every number field of degree less
than $P^-(n)$. Both are geometrically powers of the same non-CM
elliptic curve. For a symplectic isomorphism one may take either
of the following dimensions.
\begin{equation}\label{pg:dims}
 n\varphi(n),\qquad
 \frac{n^2}{2}\prod_{\ell\mid n}
       \left(1+\frac{(-1)^{(\ell-1)/2}}{\ell}\right).
\end{equation}
Each assertion holds in every larger dimension as well.
\end{theorem}

\begin{proof}
Set $R=\Z/n\Z$. Choose $E=E_i$ in \eqref{uni:curves} with $q_i>n$.
We first verify that the image on $E[n]$ is $G=\mathrm{GL}_2(R)$.
At $q_i$ the Tate parameter has valuation one over the maximal
unramified extension, which contains $\mu_n$. Its $n$-th root
generates an extension of degree $n$. Thus inertia gives the
whole upper unipotent group in a suitable basis
\cite[Ch.~V]{sharpAdv}. For $\ell^a\Vert n$, powers isolate this
group on the factor $R_\ell=\Z/\ell^a\Z$ with identity elsewhere.
By Proposition~\ref{uni:family} some element moves its fixed line
modulo $\ell$. The original line and its translate therefore give
a basis over $R_\ell$. In that basis the two groups are the full
upper and lower elementary groups, since the conjugating changes
of generators are by units. They generate $\mathrm{SL}_2(R_\ell)$
by elementary elimination over the local ring. This gives the
whole product $S=\mathrm{SL}_2(R)$. The cyclotomic determinant
is onto, proving the assertion.

At each factor choose either the split or the nonsplit quadratic
algebra $B_\ell$ over $R_\ell$. In the split case use
$R_\ell\times R_\ell$ with involution exchanging the entries.
In the nonsplit case use $R_\ell[z]/(z^2-\xi_\ell)$ for a unit
$\xi_\ell$ nonsquare modulo $\ell$, with involution $z\mapsto-z$.
Realize $C_\ell=B_\ell^\times$ by multiplication. Write $s_\ell$
for the involution, $C=\prod C_\ell$, $s=(s_\ell)_\ell$ and
\[
 H=C\rtimes\langle s\rangle,\qquad
 \epsilon|_C=1,\qquad \epsilon(s)=-1 .
\]
Thus there is a single simultaneous involution. Let
$\delta_\ell=1$ in the split case and $-1$ in the nonsplit case.
The respective orders of $C_\ell$ are
$\ell^{2a-2}(\ell-1)^2$ and $\ell^{2a-2}(\ell^2-1)$, so
\[
 [G:H]=\frac12\prod_{\ell^a\Vert n}
               \ell^{2a-1}(\ell+\delta_\ell).
\]
Multiplication by $(1,-1)$ or $z$, respectively, defines a local
matrix $D_\ell$ of determinant $-1$ or $-\xi_\ell$.
Combining them gives $D h=\epsilon(h)hD$ on $R^2$ for $h\in H$.
Indeed $D$ commutes with multiplication by $C$ and anticommutes
with $s$ at every prime power. This is why we used a single
involution. An element acting by the involution at just one prime
power and by the identity at another would require opposite values
of the same sign. Since every prime here is odd, the two signs
remain distinct at every component of $R$. The single involution
also explains the single factor $1/2$ in the index.

Use the two integral inductions of $1$ and $\epsilon$ from $H$
and twist $E$ by them as in Theorem~\ref{uni:normalizer}.
The signed permutation actions preserve the product principal
polarizations, and the same coset maps $gDg^{-1}$ identify
$n$-torsion with common Weil multiplier $b=\det D\in R^\times$.
The all-nonsplit choice gives dimension $n\varphi(n)/2$.
Taking the split choice exactly at $\ell\equiv1\bmod4$ makes
$b$ a square at each prime power, hence a square in $R$.
Scalar rescaling then gives the second symplectic dimension
in \eqref{pg:dims}.

For the first symplectic dimension use two copies of the
all-nonsplit pair. Write $b^{-1}=u^2+v^2$ in $R$. Modulo each
$\ell$ such a solution exists because the squares and $b^{-1}$
minus the squares each have $(\ell+1)/2$ elements. One coordinate
is a unit, so the solution lifts through all powers of $\ell$,
and the Chinese remainder theorem applies. On the two target
copies compose with
\[
 A=\begin{pmatrix}u&-v\\v&u\end{pmatrix}.
\]
Since $A^{\mathsf t}A=b^{-1}I_2$, this cancels the multiplier
for the product pairing.

Finally $\det C=R^\times$. In the nonsplit case the norm is
onto on residue fields, and units congruent to one are squares
of scalar units. Thus $S$ is transitive on $G/H$ and
$H\cap S$ contains a member of $Cs$. The $S$-fixed ranks of
the two rational inductions are again one and zero.
For a field of degree less than $P^-(n)$ the image in $G$
contains $S$, since each elementary generator on a local factor
has prime power order coprime to the factorial of the index.
Any quadratic character realizing a twisted isogeny must factor
through that image, as the two rational multiplicity actions
are trivial on the kernel. It is trivial on $S$ by the odd
orders of the generators. The unequal fixed ranks exclude such
an isogeny because $\End_{\overline\Q}(E)=\Z$. Doubling the
pair or adding identical copies of $E$ preserves the inequality.
\end{proof}

\subsection{Growth when the level can be composite}

Fix an integer $d\ge1$, put $D=\max(2,d)$, and set
\[
 c_d=\left(e^\gamma\prod_{\ell\le D}(1-\ell^{-1})\right)^{1/2},
\]
where $\gamma$ is Euler's constant. Let $B_d^{\rm sym}(g)$
be any cutoff such that a symplectic congruence at an odd level
$n>B_d^{\rm sym}(g)$ with $P^-(n)>d$ between principally polarized
abelian varieties of dimension $g$ over $\Q$ forces isogeny up to
quadratic twist over some field of degree less than $P^-(n)$.
Define $B_d^{\rm lin}(g)$ analogously for linear congruences.

\begin{cor}\label{pg:growth}
Even if the levels tested are restricted to squarefree integers,
\[
 \liminf_{g\to\infty}\frac{B_d^{\rm sym}(g)}
                             {\sqrt{g\log\log g}}\ge c_d,
 \qquad
 \liminf_{g\to\infty}\frac{B_d^{\rm lin}(g)}
                             {\sqrt{g\log\log g}}\ge \sqrt{2}\,c_d .
\]
\end{cor}
\begin{proof}
Take $x=(\log g)/4$ and $M=\prod_{D<\ell\le x}\ell$.
The prime number theorem and Mertens' product formula
\cite[(1.1)]{pgWilliams} give
\[
 M=g^{1/4+o(1)},\qquad
 a=\varphi(M)/M\sim 1/(c_d^2\log\log g).
\]
Use $r=1$ in the symplectic case and $r=2$ in the linear case.
Take the largest prime $q\le \sqrt{rg/a}/M$. By the prime
number theorem it is asymptotic to this upper endpoint and
exceeds $x$ for large $g$. Then $n=Mq$ is squarefree, and
\[
 n\varphi(n)/r = n^2a(1-1/q)/r\le g,\qquad
 n\sim\sqrt r\,c_d\sqrt{g\log\log g}.
\]
Apply Theorem~\ref{pg:level} and pad to dimension $g$.
\end{proof}

These estimates concern the size of the whole level. The
construction uses a growing number of prime factors. For a
cutoff on a single prime the estimate remains that of
Corollary~\ref{uni:sqrt}.

\addtocontents{toc}{\protect\newpage}
\divisionhead{IV}{Local constraints and two fixed curves}

\section{A one-sided conductor criterion at the sharp threshold}\label{sharp:sec}

For an elliptic curve $E/\Q$ write $N(E)$ for its conductor, $D_E$
for the positive denominator of $j(E)$ in lowest terms,
$b_E=\operatorname{rad}(D_E)$ and
\[
 M_E=N_{\rm tw}(E)=\min_{\xi} N(E^\xi),\qquad
 \eta_E=\max_{E'\sim_{\Q}E}\#E'(\Q)[2].
\]
The minimum runs over quadratic characters, including the trivial
one, and $\sim_{\Q}$ denotes isogeny over $\Q$. The maximum exists
since the possible values are $1,2,4$. One may replace $\eta_E$ by
$\#E(\Q)[2]$ in any lower bound below. Write $\mathcal F(B)$ for
the assertion that two rational elliptic curves with conductors
at most $B$ and isomorphic $p$-torsion as Galois modules for some
prime $p>17$ are $\Q$-isogenous. Cremona and Freitas
\cite[Theorem~1.3]{sharpCF} prove $\mathcal F(500000)$ by a finite
computation. The strict upper limit used in describing the input
tables gives the same assertion here. Indeed $500000=2^5\cdot5^6$
cannot be a conductor, since the exponent at $5$ is at most two
\cite[Ch.~IV]{sharpAdv}.

\begin{theorem}[Simultaneous minimization and denominator loss]
\label{sharp:main}
Suppose $n>1$, every prime divisor of $n$ is at least $19$,
and $E[n]\simeq F[n]$ as $G_{\Q}$-modules. There is one quadratic
twist attaining $M_E$ and $M_F$ simultaneously. Furthermore,
\begin{equation}\label{sharp:cond}
 A:=\frac{M_E}{b_E}=\frac{M_F}{b_F}\in\Z_{>0},
 \qquad \gcd(A,b_E b_F)=1 .
\end{equation}
For every prime $q$ one has
\begin{equation}\label{sharp:gcd}
 \gcd(n,v_q(D_E))=\gcd(n,v_q(D_F)).
\end{equation}
In particular, if $q\mid b_F$ and $q\nmid b_E$, then
$n\mid v_q(D_F)$. At each such $q$, after simultaneous minimization,
$E$ has good and $F$ multiplicative reduction, and
\begin{equation}\label{sharp:local}
 n\eta_E\mid q+1-a_q(E)a_q(F),\qquad
 q\ \ge\ \max\{13,(\sqrt{n\eta_E}-1)^2\}.
\end{equation}
Here $a_q(F)=1$ for split reduction and $-1$ otherwise.
If also $q\mid n$, necessarily $n=q$, $\eta_E=1$ and
$a_q(E)=a_q(F)$. The conclusions are symmetric in $E,F$.
\end{theorem}

No condition on the global residual image or on the endomorphism
rings occurs here. We first distinguish additive potentially good
reduction from semistable reduction at a prime dividing the level.

\subsection{Local comparison at the residual characteristic}

We use formal groups, reduction and the Tate curve as in
\cite[Chs.~III--V,VII]{sharpSil} and
\cite[Chs.~IV--V]{sharpAdv}. For a potentially multiplicative
elliptic curve over $\Q_q$, the splitting character is the quadratic
character (possibly trivial) whose twist gives a split Tate curve.
Its Tate parameter $z$ has $v_q(z)=-v_q(j)>0$. For $m=p^a$
the Tate curve has the exact sequence
\begin{equation}\label{sharp:tate}
 0\longrightarrow\mu_m\longrightarrow E_z[m]
 \longrightarrow \Z/m\Z\longrightarrow 0
\end{equation}
with extension class given by $z$ under Kummer theory. This follows
by taking an $m$-th root of $z$ as a lift of $1$ in the analytic
uniformization. Write $\bar\chi_p$ for the mod $p$ cyclotomic
character.

\begin{lemma}\label{sharp:inertia}
Let $p\ge19$ be prime, and let $B,C$ be elliptic curves over $\Q_p$ with
isomorphic $p$-torsion on inertia. If $B$ has good or multiplicative
reduction, so does $C$. If $B$ has good supersingular reduction,
$C$ has good supersingular reduction.
\end{lemma}
\begin{proof}
For good ordinary or multiplicative reduction the inertia
characters after semisimplification are $1,\bar\chi_p$, by the
ordinary reduction sequence or \eqref{sharp:tate}. For potentially
multiplicative reduction these are multiplied by the splitting
character. The only possible nontrivial quadratic character on
inertia coming from $\Q_p$ is $\bar\chi_p^{(p-1)/2}$. Twisting the
displayed pair by this character changes it. We show below that
good supersingular reduction gives an irreducible inertia
module over $\F_p$. This settles the case of potentially
multiplicative $C$.

Assume $C$ is potentially good. For a minimal short equation
$y^2=x^3+u x+v$ put $d=v_p(\Delta_C)$, with $v_p(p)=1$.
Integrality of $j$ and $j-1728$ gives $3v_p(u),2v_p(v)\ge d$.
Consequently $d\le10$, since $d\ge11$ would permit an integral
rescaling decreasing $d$ by $12$. Choose $r=p^{d/12}$. In
coordinates $X=x/r^2$, $Y=y/r^3$ there is good reduction and
the formal parameter is $T=-X/Y=r(-x/y)$. Inertia preserves the
subgroup reducing to zero and the valuation of $T$ there. Indeed
inertia changes $r$ only by a unit.

Denote the height of the formal group in the special fibre by
$h\in\{1,2\}$. The nonzero points of $C[p]$ in the kernel of reduction
have $p^h-1$ positive valuations of $T$, counted with multiplicity,
whose sum is $1$. This follows by Weierstrass preparation applied
to $[p](T)/T$, with constant term $p$ and reduction of order
$p^h-1$. Let $w$ be the largest valuation and let $W$ be the points
of this valuation together with zero. By the integral formal group
law this is a nonzero inertia-stable $\F_p$-space. Thus
$0<w\le 1/(p-1)$, because the $p-1$ nonzero multiples of a
point in $W$ all have valuation $w$ and the sum is one. For $\lambda=w-d/12$ the map
\[
  W\longrightarrow\overline{\F}_p,\qquad
  P\longmapsto\overline{(-x(P)/y(P))p^{-\lambda}}
  \quad (0\longmapsto0)
\]
is additive and injective. Indeed scaling $T$ to valuation zero
makes all higher terms of its addition law vanish upon reduction.
Use compatible roots of $p$. Inertia acts on the image by the
character $\theta_\lambda(\sigma)=
\overline{\sigma(p^\lambda)/p^\lambda}$. For fractions with
denominators prime to $p$ the labels are read modulo $\Z$ by
tame ramification, and $\theta_{1/(p-1)}=\bar\chi_p$ by applying
the same calculation to $\zeta_p-1$.

If $\dim W=1$, the orbit of a nonzero point under inertia has
size dividing $p-1$ since the line is acted on by scalars. Thus
over the maximal unramified extension of $\Q_p$ the point has
ramification index dividing $p-1$, so
$\lambda=v_p(-x(P)/y(P))\in\frac{1}{p-1}\Z$. For $d>0$ one has
\[
  -1+\frac1{p-1}<w-\frac{d}{12}<0,
\]
using $p\ge19$ and $1\le d\le10$. This character can be neither
$1$ nor $\bar\chi_p$. For $d=0$ necessarily $w=1/(p-1)$,
so the $p-1$ nonzero points of $W$ exhaust the sum of valuations.
In the supersingular case this would leave
$p^2-p$ further roots of strictly positive valuation with sum zero.
This proves that $\dim W=1$ cannot occur for good supersingular
reduction.

If $\dim W=2$, then $h=2$ and $w=1/(p^2-1)$. Put $m_0=p^2-1$.
The two characters over $\overline{\F}_p$ are labelled by
$\lambda=1/m_0-d/12$ and $p\lambda$. Indeed the image of
$\theta_\lambda$ lies in $\F_{p^2}^{\times}$, so multiplication
on a stable two-dimensional space has these eigencharacters,
including the scalar case. In particular good supersingular inertia
has characters labelled by $1/m_0,p/m_0$ and is irreducible over
$\F_p$. The label $\lambda$ cannot equal $0$ or $1/(p-1)$ modulo
$\Z$. Otherwise $m_0/12$ divides $1$ or $p$, which is impossible
since $m_0/12>p$. If the module is that of a good supersingular
curve, $\lambda$ must equal $1/m_0$ or $p/m_0$ modulo $\Z$.
The first option forces $d=0$ and the second would imply
$m_0/12\mid p-1$. This proves the lemma.
\end{proof}

\begin{lemma}\label{sharp:kummer}
Suppose $B[p^a]\simeq C[p^a]$ over $\Q_p$, $p\ge19$, and both
curves are semistable. If $C$ is multiplicative and $B$ good, then
$p^a\mid -v_p(j(C))$. After a common unramified twist making $C$
split, the good curve has trace $1$ and $a=1$. If both curves are
multiplicative, then
\[
 \gcd(p^a,-v_p(j(B)))=\gcd(p^a,-v_p(j(C))).
\]
\end{lemma}
\begin{proof}
Write $m=p^a$. Over $L=\Q_p^{\rm nr}$ with valuation ring $R$,
the unramified splitting character of a multiplicative curve
becomes trivial, giving \eqref{sharp:tate}.
A good curve paired with it is ordinary by Lemma~\ref{sharp:inertia}.
The connected--\'etale sequence of its finite flat $m$-torsion over
$R$ has the form
\[
 0\longrightarrow\mu_m\longrightarrow\mathcal B[m]
 \longrightarrow(\Z/m\Z)_R\longrightarrow 0.
\]
Indeed the \'etale quotient is constant of order $m$ and cyclic
by ordinary reduction and strict henselianity. Cartier duality
and the Weil pairing identify its dual with a connected subgroup
of order $m$, hence with the connected part. The inverse image
of $1$ is a $\mu_m$-torsor over $R$. Its class in
$L^\times/L^{\times m}$ comes from a unit by the flat Kummer
sequence and $\operatorname{Pic}(R)=0$ \cite{sharpKum}.
This is the direction of the mod $p$ finite-flat criterion for
Tate curves needed here, compare \cite[Proposition~3.5]{sharpRibet}.

An isomorphism over $L$ must preserve the indicated submodules on
generic fibres. The composite from $\mu_m$ to the constant quotient
is zero, since inertia contains an element with cyclotomic character
different from $1$ modulo $p$. The two induced isomorphisms on
submodule and quotient are multiplications by units modulo $m$.
For the two extension classes $[z_B],[z_C]$ in
$L^\times/L^{\times m}$, functoriality gives
$[z_B]^{a_1}=[z_C]^{a_2}$, where $a_1,a_2$ are the induced
units on the submodule and quotient. Indeed the extension
obtained by pushing the first sequence out along $a_1$ is the
pullback of the second sequence along $a_2$. This comparison
uses only the generic fibres. The integral ordinary sequence
is used to see that its class has valuation zero modulo $m$. Applying valuation
modulo $m$ gives both divisibility assertions since $v_p(L^\times)=\Z$.

In the mixed case, take a common unramified twist so that $C$ is
split. The distinguished quotient on the good side is the group
of geometric points of the reduced $m$-torsion. By the preceding
uniqueness the isomorphism identifies it over $\Q_p$ with the
trivial quotient on the Tate side. Hence $p^a$ divides the number
of points on the reduction over $\F_p$. The Hasse interval lies
in $(0,2p)$ for $p\ge19$, forcing that number to be $p$.
\end{proof}

\subsection{Simultaneous minimization and the local divisors}

\begin{proof}[Proof of Theorem~\ref{sharp:main}]
Fix $q$ and write $p^a\Vert n$ for any primary part of the level.
Every simultaneous local quadratic twist preserves the isomorphism
at every primary part. Suppose first that $q\nmid b_E b_F$. Both
curves have potentially good reduction. If $q\ne p$, inertia on the
two $p$-adic Tate modules has finite image of order dividing $24$.
Indeed one may pass to good reduction and let inertia act through
automorphisms of the special fibre fixing the origin
\cite{sharpST,sharpSil}. Reduction modulo $p$ preserves the dimensions
of invariants under every ramification subgroup. In fact, if $J$
is its finite image, the idempotent
$|J|^{-1}\sum_{\sigma\in J}\sigma$ on the integral Tate lattice
projects onto its fixed submodule and remains the averaging
idempotent after reduction. The summand has the same rank before
and after reduction since $p\nmid24$. Thus the two isomorphic
residual actions recover the same codimensions at every break,
including wild inertia. The Artin conductor formula gives equality of the
local exponents, also at $2$ and $3$. If $q=p$, Lemma~\ref{sharp:inertia}
shows that one has good reduction exactly when the other does.
At $p\ge19$ the only other exponent in the potentially good case
is two, for additive reduction. Thus at every such $q$ the two
exponents agree for every simultaneous twist.

Next suppose $q\mid b_F$. Twist both curves by the splitting
character of $F$ at $q$. If $q=p$, Lemma~\ref{sharp:inertia}
makes $E$ semistable too. If $q\ne p$, the residual inertia
on $F[p]$ is unipotent. For potentially good $E$, its inertia
image has order prime to $p$, so it acts trivially on $E[p]$.
The principal congruence kernel is pro-$p$, hence the $p$-adic
inertia image is trivial and the curve has good reduction.
For potentially multiplicative $E$, both inertia eigenvalues
are the splitting character on inertia. They must equal $1$,
so $E$ has multiplicative reduction. We have therefore obtained
simultaneous semistability in all cases. The local conductor
exponents are then zero at the good member, if present, and
one at each multiplicative member. These are minimal since
negative valuation of $j$ precludes good reduction after any twist.

For completeness, arbitrary choices of local twists at finitely
many primes can be realized simultaneously up to unramified twists,
without introducing ramification elsewhere. At an odd $q$ the global
quadratic field of discriminant $(-1)^{(q-1)/2}q$ realizes the
nontrivial inertia class. At two the classes of $-1,2$ generate
$\Q_2^\times/\Q_2^{\times 2}$ modulo the unramified class of $5$,
and the corresponding quadratic fields ramify only at two.
Multiply the required characters. An unramified twist preserves
the conductor exponent. This yields the simultaneous minimum,
and the local exponents give \eqref{sharp:cond}.

Take the resulting pair and let $q\mid b_F$. At $q\ne p$ the
order of the inertia image on $F[p^a]$ is
\[
 \frac{p^a}{\gcd(p^a,v_q(D_F))}.
\]
Indeed over $\Q_q^{\rm nr}$ the splitting character is trivial,
roots of unity of order $p^a$ are present, and every unit is a
$p^a$-th power by Hensel's lemma. Hence the extension obtained
by adjoining a $p^a$-th root of the Tate parameter has precisely
the displayed degree. The same formula holds for $E$ even in
the good case, when the order equals one. For $q=p$, use
Lemma~\ref{sharp:kummer} instead. Multiplication over all primary
parts gives \eqref{sharp:gcd}, also when $q\nmid b_Eb_F$ since
then both valuations vanish.

Finally let $q\mid b_F$ but $q\nmid b_E$. For each $p^a\Vert n$
with $p\ne q$, comparison of Frobenius traces in
\eqref{sharp:tate}, including the unramified splitting character,
gives
\[
 a_q(E)\equiv a_q(F)(q+1)\pmod {p^a}.
\]
For $q=p$, Lemma~\ref{sharp:kummer} gives the same congruence.
Thus $n$ divides $q+1-a_q(E)a_q(F)$, the number of points of the
good reduction after the local unramified twist making $F$ split.
The Hasse bound implies $q\ge(\sqrt n-1)^2$, hence $q\ge13$.
Since $q$ is odd, the same point count is divisible by $\eta_E$.
Indeed all curves in the rational isogeny class have the same good
trace at $q$ and this persists after unramified twist. Quadratic
twists preserve two-torsion and reduction is injective on rational
two-torsion at odd good primes. These observations apply also
after the initial common twist, which transports the entire
isogeny class. Since $n$ is odd, \eqref{sharp:local} follows.
When $q\mid n$ the point count is divisible by $q$ and strictly
between $0$ and $2q$, so equals $q$. This gives the last assertion.
\end{proof}

\subsection{An asymmetric sharp criterion}

\begin{cor}[One conductor and the other denominator]\label{sharp:one}
Assume $\mathcal F(B)$, in particular take $B=500000$.
Under Theorem~\ref{sharp:main}, suppose $M_E\le B$. If the curves
are not $\Q$-isogenous, then the integer
\[
 R=\frac{b_F}{\gcd(b_E,b_F)}
\]
satisfies
\begin{equation}\label{sharp:threshold}
 R>\frac{B}{M_E}\frac{b_E}{\gcd(b_E,b_F)},\qquad
 R^n\mid D_F,\qquad
 R\ge\max\{13,(\sqrt{n\eta_E}-1)^2\}.
\end{equation}
In particular the sharp implication holds if $D_F$ is $n$-th-power
free, or if every prime occurring with exponent at least $n$
in $D_F$ divides $D_E$. It also holds if $D_F$ is supported on
primes at most $11$, with no bound on their exponents or on the
numerator of $j(F)$.
\end{cor}
\begin{proof}
Apply $\mathcal F(B)$ to the simultaneously minimizing twist at
one prime dividing $n$. Twisting back preserves isogeny, so a
counterexample has $M_F>B$. Equation~\eqref{sharp:cond} then gives
the strict inequality, in particular $R>1$. The divisibility and
size bound follow from \eqref{sharp:gcd} and \eqref{sharp:local}
at all primes of $R$.
\end{proof}

For $n=19$ the least possible new denominator prime is bounded
below by $13,29,61$ for $\eta_E=1,2,4$, respectively, by rounding
the Hasse bound to a prime. Thus in the last case $61^{19}$ is
a lower bound on $D_F$ for a counterexample with $M_E\le B$.
More generally, putting $U=\max\{13,(\sqrt{n\eta_E}-1)^2\}$,
the logarithmic height of the second invariant satisfies
\[
 h(j(F))\ \ge\ n\log U,\qquad
 h(j(F))\ >\ n\log(B/M_E)
\]
under the same nonisogeny assumption. This is a restriction on
a moving second curve. It does not bound its height from above.

\begin{remark}\label{sharp:projective}
If an isomorphism of the torsion modules intertwines the two
actions up to a single quadratic character, the same assertions
hold with isogeny replaced by isogeny to that twist. The quantities
$M_E,D_E,\eta_E$ are unchanged by quadratic twist. For a projective
congruence at one odd prime power the scalar automatically has
square one by the determinant, so this applies. At a composite
level different primary parts may have different characters.
The local gcd and conductor identities still hold by applying the
result separately. A single signed trace congruence modulo the
whole level was only used for one common character.
\end{remark}

\section{Unconditional restrictions on the two rational invariants}\label{sharp:classesforcomparison}
\label{sharp:shape}

Write
\[
 j(E)=X_E/D_E,\qquad Y_E=X_E-1728D_E,
 \qquad \gcd(X_E,D_E)=1,\quad D_E>0,
\]
and similarly for $F$. The following restriction on the two numerators
has no conductor or height hypothesis.

\begin{theorem}[Square classes and cubic valuations]\label{sharp:shapeclasses}
Suppose $E[p]$ and $F[p]$ are projectively isomorphic for a prime
$p\ge19$, so that after a choice of bases the Galois matrices agree
up to scalars.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $Y_EY_F\ne0$, then
\[
   Y_E/Y_F\in\{1,-1,2,-2\}\,\Q^{\times2}.
\]
\item If $X_EX_F\ne0$, then for every prime $q\ne3$,
\[
  3\mid v_q(X_E)\quad\Longleftrightarrow\quad
  3\mid v_q(X_F).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
The determinant of each representation is the mod $p$ cyclotomic
character. The scalars form a quadratic character, so a quadratic
twist reduces the proof to a linear isomorphism and leaves both
invariants unchanged. Put $d_E=v_q(\Delta_E)$ for the valuation
of a local minimal discriminant. At a potentially good place,
$D_E$ is a unit and the identities $j=c_4^3/\Delta$ and
$j-1728=c_6^2/\Delta$ give, whenever defined,
\begin{equation}\label{sharp:dc}
  v_q(X_E)\equiv-d_E\pmod3,\qquad
  v_q(Y_E)\equiv-d_E\pmod2.
\end{equation}
At a denominator prime both numerators are units. If the prime is
a denominator prime of just one curve, Theorem~\ref{sharp:main}
gives a twist making the other curve good. Its two numerators
therefore have valuations divisible by three and two respectively.
This settles all primes in the union of the denominator supports.

Suppose both curves are potentially good at $q\ne p$. For either
curve the image of inertia on prime-to-$q$ Tate modules is a fixed
finite group of automorphisms of its good geometric special fibre.
Indeed inertia acts by descent after passing to good reduction,
and any nonidentity automorphism differs from the identity by a
nonzero endomorphism, which cannot kill all powers of a prime.
Thus these actions have the same kernel at every auxiliary prime.
Reduction modulo any odd auxiliary prime preserves the order of
the image, since the corresponding principal congruence kernel is
torsion-free. The given isomorphism at $p$ consequently identifies
the two finite inertia groups as quotients of inertia.

For $q$ odd the alternating character on the three nonzero
two-torsion points cuts out the square root of the discriminant,
as seen from the cubic of a short equation. It is ramified precisely
when $d_E$ is odd. On inertia this character is nontrivial exactly
when the finite image contains an element of order four. To check
this, use the two-adic Tate module. The image lies in
$\mathrm{SL}_2(\Z_2)$ since the cyclotomic character is unramified
there. If an element acts as a transposition modulo two, its square
lies in the principal kernel modulo two, whose finite subgroups
have exponent at most two by squaring into the torsion-free kernel
modulo four. An element of order two in $\mathrm{SL}_2(\Z_2)$ is
$-I$, which acts trivially modulo two. The original element must
therefore have order four. Conversely an element of order four
squares to $-I$. Were it the identity modulo two its square would
be the identity modulo four, whereas $-I$ is not. Its reduction
thus has order two and acts as a transposition. This proves equality of the two parities.

For $q\ne3$ one has $3\nmid d_E$ exactly when the inertia image has
order divisible by three. Here are details that include $q=2$.
For a short equation $y^2=x^3+u x+v$ over $\Q_q$, the four lines in
$E[3]$ have $x$-coordinates given by the roots $x_i$ of
\[
 x^4+2u x^2+4v x-u^2/3.
\]
Each partition into two pairs gives
$z=x_i x_j+x_k x_l$. Expanding the three elementary symmetric
functions gives the resolvent
\[
 (z-2u/3)^3=-\Delta/27,\qquad
 \Delta=-16(4u^3+27v^2).
\]
Changing an equation alters the discriminant by a twelfth power.
Over $\Q_q^{\rm nr}$ the resolvent splits if $3\mid d_E$, and
otherwise its splitting field has degree three. Indeed all units
are cubes and the cube roots of unity are present. The kernel of
the permutation action on the three partitions in $S_4$ is the
Klein four group, while the kernel on the four lines in
$\mathrm{GL}_2(\F_3)$ consists of the two scalars. Passing from
inertia on the three-torsion to the resolvent therefore loses only
a power of two. The claimed criterion follows, giving the cubic
assertion at every $q\ne3,p$ by \eqref{sharp:dc}.

At $q=p$ use the notation of Lemma~\ref{sharp:inertia}.
If $\dim W=2$ the inertia action is irreducible since
\[
  (p-1)\left(\frac{1}{p^2-1}-\frac d{12}\right)
  =\frac1{p+1}-\frac{(p-1)d}{12}\notin\Z .
\]
Thus both curves have $\dim W=2$ or both have $\dim W=1$.
In the first case the labels $1/(p^2-1)-d_E/12$ and
$1/(p^2-1)-d_F/12$ agree modulo $\Z$, possibly after multiplying
one label by $p$. The latter ordering would imply
$(p^2-1)/12\mid p-1$, which is impossible. Hence $d_E=d_F$.
In the second case put $\lambda_E=w_E-d_E/12$ and define
$\lambda_F$ similarly. The determinant gives the alternative
\[
 \lambda_E-\lambda_F\in\Z
 \quad\text{or}\quad
 \lambda_E+\lambda_F-1/(p-1)\in\Z.
\]
Both $w_E-w_F$ and $w_E+w_F-1/(p-1)$ have absolute value at
most $1/(p-1)<1/12$. The alternatives imply respectively
$d_E=d_F$ or $d_E+d_F\equiv0\pmod{12}$. In either case the
desired parity and divisibility tests agree. This finishes the
local comparisons. A nonzero rational number with even valuations
at all odd primes lies in $\{1,-1,2,-2\}\Q^{\times2}$, proving (i).
\end{proof}

\begin{cor}\label{sharp:coprime}
Suppose $j(E)$ and $j(F)$ are different from $0$ and $1728$.
If $\gcd(X_E,X_F)$ has no prime divisor other than $3$ and
$\gcd(Y_E,Y_F)$ has no prime divisor other than $2$, then a
projective congruence at even one prime $p>17$ forces each
invariant to have a presentation
\[
 3^{a}u^3-\epsilon\,2^{b}v^2=1728D,\qquad
 j=3^{a}u^3/D,
\]
where $a\in\{0,1,2\}$, $b\in\{0,1\}$, $\epsilon=\pm1$ and
$u,v$ are nonzero integers. If in addition $D_E,D_F$ are coprime
then both denominators are perfect $p$-th powers.
\end{cor}
\begin{proof}
Apply Theorem~\ref{sharp:shapeclasses} at each prime dividing a
numerator. The final assertion follows from \eqref{sharp:gcd} after
a quadratic twist.
\end{proof}

\subsection{Orientation of the discriminant at small split primes}

\begin{prop}\label{sharp:orientation}
Under the linear hypotheses of Theorem~\ref{sharp:main} let $q\ge5$
be a prime of potentially good reduction for both curves. Write
$d_E,d_F$ for the minimal discriminant valuations at $q$ and
suppose $4q<n^2$. Then
\begin{align*}
 q\equiv1\pmod3 &\quad\Longrightarrow\quad d_E\equiv d_F\pmod3,\\
 q\equiv1\pmod4,\ d_E\text{ odd}
 &\quad\Longrightarrow\quad d_E\equiv d_F\pmod4.
\end{align*}
In particular, if $X_EX_F\ne0$ then
$v_q(X_E)\equiv v_q(X_F)\pmod3$ at every prime $q\equiv1\pmod3$
with $4q<n^2$, including denominator primes.
\end{prop}
\begin{proof}
Write $k=3$ or $4$ as appropriate. For $k=3$ it suffices to
consider $3\nmid d_E$, since the proof of
Theorem~\ref{sharp:shapeclasses} compared the discriminant
valuations themselves, including at special invariants. Thus in
both cases $d_E,d_F$ are units modulo $k$. Take the good models
obtained by scaling by $q^{d_E/12},q^{d_F/12}$ as in
Lemma~\ref{sharp:inertia}. When $k=3$ their reductions have the
form $y^2=x^3+v$ with $v\ne0$, since $3\nmid d$ forces
$v_q(c_4)>d/3$ for $c_4\ne0$. When $k=4$ the equations reduce to
$y^2=x^3+u x$ with $u\ne0$ since $d$ is odd. In particular the
reductions are defined over $\F_q$.

If $q\mid n$ apply the comparison at the residual characteristic
to $p=q$. Both good models have ordinary reduction. Indeed the
coefficient of $x^{q-1}$ in the right-hand cubic raised to
$(q-1)/2$ is nonzero by the binomial formula when $q\equiv1\pmod k$
\cite[Ch.~V]{sharpSil}. Hence $w_E=w_F=1/(q-1)$ in the proof of
Theorem~\ref{sharp:shapeclasses}. The complementary ordering would
give $1/(q-1)\in\frac1{12}\Z$, impossible. Thus $d_E=d_F$.

Assume $q\nmid n$. Use the same primitive $k$-th root of unity
$\zeta$ in $\F_q$ on the two reductions. On either reduction let
$U(x,y)=(\zeta^2 x,\zeta^3 y)$. The order
$\mathcal O=\Z[\zeta_k]$ acts by $\zeta_k\mapsto U$. Since $U$ has
order $k$ and commutes with the $q$-power Frobenius, the latter is
an element $\pi$ of this order. Indeed the centralizer of the
quadratic field in the geometric endomorphism algebra is that
field, and $\mathcal O$ is its full ring of integers. The degree
on $\mathcal O$ is the norm, as duality takes $U$ to $U^{-1}$
\cite[Chs.~III,V]{sharpSil}. In particular $\pi_E$ and $\pi_F$
have norm $q$. Pullback on invariant differentials sends $U$
to $\zeta^{-1}$ in both cases and sends Frobenius to zero. Thus
$\pi_E,\pi_F$ generate the same prime ideal over $q$. Their
conjugates generate the other prime since $q$ splits in
$\mathcal O$. In particular $\pi_F\ne\overline\pi_E$.

Identify the prime-to-$q$ torsion with the torsion of the good
reductions using the scaled models. An inertia element sending
$q^{1/12}$ to its product with a lift of $\zeta$ then acts as
$U^{d_E}$ and $U^{d_F}$, respectively. Indeed, upon applying
Galois to the unscaled coordinates, the scaled coordinates acquire
the multipliers $\zeta^{2d}$ and $\zeta^{3d}$. An arithmetic
Frobenius lift fixing $q^{1/12}$ acts as $\pi_E$ and $\pi_F$,
since the scaling field is totally ramified and the reduced
coefficients belong to $\F_q$. Such lifts exist by tame
ramification and linear disjointness from the unramified tower.

If $d_E\not\equiv d_F\pmod k$ they are negatives of one another
modulo $k$. The torsion isomorphism must then carry $U$ to
$U^{-1}$ and hence every element of $\mathcal O$ to its conjugate
on $n$-torsion. Comparing Frobenius shows that the nonzero
endomorphism $\pi_F-\overline\pi_E$ kills the whole $n$-torsion
of the second reduction. Its degree is at least $n^2$, whereas
\[
  \deg(\pi_F-\overline\pi_E)
    =|\pi_F-\overline\pi_E|^2\le4q<n^2.
\]
This contradiction proves both congruences. The assertion on
$X_E,X_F$ follows from \eqref{sharp:dc}, and at a prime dividing
either denominator from the simultaneous semistable twist in
Theorem~\ref{sharp:main}.
\end{proof}

\subsection{Transferring a finite support theorem to unrestricted numerators}

Let $S$ be a finite set of primes containing $2,3$. Call a nonzero
integer $S$-supported if all prime divisors are in $S$. Write
$\mathcal G(S)$ for the assertion that a linear congruence at some
prime $p>17$ implies a rational isogeny for pairs of rational elliptic
curves with good reduction outside $S$.

\begin{cor}\label{sharp:support}
Assume $\mathcal G(S)$ and the hypotheses of
Theorem~\ref{sharp:main}. Any one of the following sets of conditions
suffices for a rational isogeny.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some quadratic twist of $E$ has good reduction outside $S$,
and $v_q(D_F)<n$ for every $q\notin S$.
\item All four numerators are nonzero, all three integers
\[
 \gcd(X_E,X_F),\quad\gcd(Y_E,Y_F),\quad\gcd(D_E,D_F)
\]
are $S$-supported, and every $q\notin S$ dividing $D_ED_F$
satisfies
\begin{equation}\label{sharp:sbound}
 n\nmid v_q(D_ED_F)\qquad\text{or}\qquad
 q<\bigl(\sqrt{n\min(\eta_E,\eta_F)}-1\bigr)^2.
\end{equation}
\item As in (ii), but in place of the two numerator gcd conditions
require, for each $q\notin S$, that at least one of $v_q(X_E)$,
$v_q(X_F)$ be divisible by three and at least one of $v_q(Y_E)$,
$v_q(Y_F)$ be even. The chosen sides may differ with the prime
and with the numerator.
\end{enumerate}
In (i) it suffices more generally to exclude primes $q\notin S$
simultaneously satisfying $q\mid D_F$, $n\mid v_q(D_F)$ and
$q\ge(\sqrt{n\eta_E}-1)^2$.
\end{cor}
\begin{proof}
In (i), $D_E$ is $S$-supported. By
\eqref{sharp:gcd} and \eqref{sharp:local}, so is $D_F$.
The simultaneous minimal conductors have no prime factors outside
$S$ by \eqref{sharp:cond} and the existence of the specified twist.
Part (ii) is a special case of (iii), since zero is divisible by
both two and three. In (iii), a prime outside $S$ dividing either
denominator could divide only one, contradicting
\eqref{sharp:gcd} or \eqref{sharp:local} by \eqref{sharp:sbound}.
At each $q\notin S$ both numerator pairs now satisfy $3\mid v_q(X)$
and $2\mid v_q(Y)$ by Theorem~\ref{sharp:shapeclasses}. Thus
$6\mid d$ by \eqref{sharp:dc}. For potentially good reduction at
$q\ge5$, $d=0$ gives good reduction, while $d=6$ gives good
reduction after twisting by $q$. Indeed in the latter case the
minimal short coefficients have valuations at least $2,3$.
Twisting increases these by $2,3$ respectively and raises $d$
to $12$, after which an integral rescaling gives discriminant
valuation zero. This proves that the simultaneously minimizing
twist has good reduction outside $S$ in (iii) as well. Apply
$\mathcal G(S)$ and twist the isogeny back.
\end{proof}

For instance, take $S$ to be the first five primes and suppose
$\eta_E=\eta_F=4$. Under the gcd and nonvanishing conditions in
(ii), it suffices that the prime divisors of both denominators
are at most $59$, with arbitrary exponents. Indeed the bound for
$n=19$ is $(\sqrt{76}-1)^2>59$ and it increases with $n$.
The implication in this example uses precisely $\mathcal G(S)$.

\subsection{The reduced models at oriented split primes}

\begin{cor}\label{sharp:units}
Under the linear hypotheses of Theorem~\ref{sharp:main}, let $q\ge5$
be a potentially good prime for both curves and take $k=3$ or $4$.
Assume $q\equiv1\pmod k$ and that $d_E,d_F$ are units modulo $k$
with $d_E\equiv d_F\pmod k$. The latter congruence is automatic
if $4q<n^2$ by Proposition~\ref{sharp:orientation}.
Then $d_E=d_F$, and the two reductions over $\F_q$ after the
scalings of that proposition are isomorphic over $\F_q$.
In particular, with $c_i^\circ$ denoting the unit part of the
usual invariant of a minimal equation, one has
\[
 \frac{c_6^\circ(F)}{c_6^\circ(E)}\in(\F_q^\times)^6\quad (k=3),
 \qquad
 \frac{c_4^\circ(F)}{c_4^\circ(E)}\in(\F_q^\times)^4\quad (k=4)
\]
after reduction modulo $q$.
\end{cor}
\begin{proof}
Use the notation of Proposition~\ref{sharp:orientation}. If $q\nmid n$,
inertia has order $12/\gcd(12,d)$ on each $n$-torsion module. Indeed,
an inertia generator for the scaling extension acts as the coordinate
automorphism defined by $\zeta_{12}^d$, of precisely this order on the
special fibre. Its order is preserved on $n$-torsion by reduction
at any $p\mid n$. The possible $d$ are $2,4,8,10$ when $k=3$
and $3,9$ when $k=4$, since in these cases respectively
$2v_q(c_6)=d$ and $3v_q(c_4)=d$. Equal inertia orders and the
congruence modulo $k$ force equality of the valuations. Under the
given identification, $U$ is now carried to $U$ on the other
reduction, hence $\pi_E$ and $\pi_F$ act alike on $n$-torsion.
They generate the same prime ideal of $\mathcal O$, so
$\pi_F=u\pi_E$ for a unit $u$. Frobenius acts invertibly on this
torsion. If $u\ne1$, then $1-u$ kills the whole $n$-torsion yet
has degree at most four, an impossibility. Thus $\pi_E=\pi_F$.

If $q\mid n$, we already have $d_E=d_F$ by the same ordinary
calculation as in Proposition~\ref{sharp:orientation}.
Over $\Q_q(q^{1/12})$ both curves have good ordinary reduction, and
the residue field remains $\F_q$. The two mod $q$ representations
have canonically identified unramified quotients, since the mod $q$
cyclotomic character is nontrivial on inertia even after a totally
ramified extension of degree $12<q-1$. Thus the two traces agree
modulo $q$ by the Frobenius polynomial on the reduced $q$-torsion.
By $4\sqrt q<q$ they agree in $\Z$. The two elements of norm $q$
and equal trace are equal or conjugate in $\mathcal O$, and
conjugacy to a distinct element is excluded by the prime ideal
calculation in Proposition~\ref{sharp:orientation}.

In either case any geometric isomorphism of the two reduced short
models by coordinate scaling commutes with the indicated actions of
$\mathcal O$. Such an isomorphism exists since the special invariants
are equal. It therefore intertwines the two Frobenius morphisms and
is defined over $\F_q$. Comparing the nonzero reduced coefficients
under the scaling gives exactly the two power conditions.
\end{proof}

\section{The conductor and discriminant of a partner of the fixed curve}
\label{sec:shape}
We now use the original linear isomorphism, so the local claims in this
section refer to $E_0,F$ themselves. In particular the conductor below
is the actual conductor. We use the standard invariants and the
reduction criteria in \cite[Chs.~III,VII]{sharpSil} and
\cite[Ch.~IV]{sharpAdv}.

\subsection{The reference model}
For an equation $y^2+xy=x^3+Ax+B$, its invariants are
\[
 c_4=1-48A,\qquad c_6=-1+72A-864B,\qquad
 1728\Delta=c_4^3-c_6^2 .
\]
For \eqref{eq:E0}, $c_4=385$, $c_6=-23905$ and
\[
 \Delta_0=-297675=-3^5\,5^2\,7^2,\qquad
 j(E_0)=-46585/243 .
\]
The model is minimal since each discriminant valuation is less than
twelve. At $3$, $c_4$ is a unit and the reduction is multiplicative.
At $5$ and $7$ the reduction is additive and potentially good of type
$\mathrm{II}$. The conductor exponents are $1,2,2$, respectively,
so $N_{E_0}=3675$.

\begin{lemma}\label{lem:shape}
Suppose $p\ge19$ is prime and $E_0[p]\simeq F[p]$. There exist
integers $u,T\ge1$, $a,b\in\{2,10\}$ and a sign $\epsilon$ such that
\begin{equation}\label{eq:shape}
 \Delta_F=\epsilon\,3^u5^a7^b T^p,\quad
 D_F=3^u T^p,\quad N_F=3675\operatorname{rad}(T),\quad
 p\nmid u,\quad (T,30030)=1.
\end{equation}
For every prime $q\mid T$,
\begin{equation}\label{eq:bad}
             p\mid (q+1)^2-a_q(E_0)^2 .
\end{equation}
If $F$ is not $\Q$-isogenous to $E_0$, then $\operatorname{rad}(T)\ge137$.
\end{lemma}
\begin{proof}
At $3$, the inertia image of $E_0[p]$ contains a transvection of
order $p$ because the valuation of the Tate parameter is five.
Finite potentially good inertia has order dividing $24$ and cannot
give this image. The splitting character of $F$ must be unramified,
since all inertia eigenvalues are one. Thus $F$ has multiplicative
reduction. The order of unipotent inertia gives
$p\nmid u=v_3(\Delta_F)$ and $v_3(D_F)=u$.

At $q=5,7$ the inertia image on $E_0[p]$ has order six. Indeed for
potentially good reduction at $q\ge5$ the order is
$12/\gcd(12,d)$ for minimal discriminant valuation $d$. To see this,
take a minimal short model, scale by $q^{d/12}$ to good reduction and
let inertia act on the reduced coordinates with the second and third
powers of its action on $q^{d/12}$. These powers have trivial common
kernel in the group of scalars acting on the scaling factor. The good
reduction criterion identifies the inertia action with this action
on prime-to-$q$ torsion. Its order persists modulo $p$, as the
kernel of reduction on the Tate module is pro-$p$. A potentially
multiplicative curve has inertia of order dividing $2p$ modulo $p$,
excluding order six. Hence $F$ has potentially good reduction of
the same inertia order at these two primes. Solving
$12/\gcd(12,d)=6$ for $0\le d\le10$ gives $2,10$. The conductor
exponent at each place is two and neither place divides $D_F$.

Away from $3,5,7,p$ the representation of $F[p]$ is unramified.
If $F$ has potentially good reduction, the same finite inertia
argument and the good reduction criterion give good reduction.
Otherwise the splitting character is unramified, and the Tate
calculation shows that $F$ has multiplicative reduction with
$p\mid v_q(\Delta_F)=v_q(D_F)$. At $p$ use
Lemmas~\ref{sharp:inertia} and~\ref{sharp:kummer}, since $E_0$
has good reduction there. This proves the factorizations, with
$T$ formed from all the new multiplicative primes by dividing
each positive valuation by $p$.

At any such prime comparison with the split or nonsplit Tate
sequence gives \eqref{eq:bad}, including $q=p$ by
Lemma~\ref{sharp:kummer}. The number $q+1\pm a_q(E_0)$ that is
divisible by $p$ is positive and at most $(\sqrt q+1)^2$. For
$q\le11$ the upper bound is less than $19$. At $13$ the trace
is $-3$, by the character sum in \eqref{eq:tr0} below. The two
counts are $11$ and $17$. Thus none of the primes up to $13$
divides $T$. Finally a nonisogenous partner must have $N_F>500000$
by \cite[Theorem~1.3]{sharpCF}. Divide by $3675$ and use
$136\cdot3675=499800$.
\end{proof}

For a nonisogenous partner the conductor condition alone gives $D_F\ge3\cdot137^p$.
The improvement in the next section comes from the unit part of
the discriminant at good primes, information not contained in its
support. First we record the precise trace comparison there.

\begin{lemma}\label{lem:trace}
Under the hypotheses of Lemma~\ref{lem:shape}, for each prime $q\ge11$ with $q\nmid T$ one has
$a_q(F)\equiv a_q(E_0)\pmod p$. If $4\sqrt q<p$ the traces are equal.
\end{lemma}
\begin{proof}
Both curves have good reduction. For $q\ne p$ the congruence follows
by evaluating Frobenius. At $q=p$, supersingularity on one side
forces supersingularity on the other by Lemma~\ref{sharp:inertia}.
Both traces are then divisible by $p$. In the ordinary case the
unique unramified one-dimensional quotient is the geometric
$p$-torsion of the reduction. Uniqueness follows because the
connected line has nontrivial cyclotomic inertia. Arithmetic
Frobenius acts on the quotient by the nonzero root of
$X^2-a_p X+p$ modulo $p$, hence by $a_p$ modulo $p$.
This proves the congruence also in that case. The last claim follows
from the Hasse bounds on the two traces.
\end{proof}

\subsection{The multiplier at three and five}\label{audit:mult}
For an isomorphism $\phi:E_0[p]\to F[p]$ let $m(\phi)\in\F_p^\times$
be the exponent by which it transforms the Weil pairing. Its
square class can be read at two primes of different reduction
types. The following computation specializes the multiplicative
criterion of Kraus and Oesterl\'e \cite[Proposition~2]{pr:KO}
and the cyclic inertia criteria of Freitas and Kraus
\cite[Theorems~1 and~2 and Lemma~1]{auditFK}.
We give the argument on the reductions to express the test
entirely in the variables of \eqref{eq:shape}.

\begin{prop}\label{audit:symplectic}
Under the hypotheses of Lemma~\ref{lem:shape} one has $b=2$.
Put $i=(a-2)/8\in\{0,1\}$ and define
\[
 V_5=\frac{\Delta_F/5^a}{\Delta_0/5^2}\pmod5.
\]
Then $V_5=(-1)^j$ for a unique $j\in\{0,1\}$ and, in
$\F_p^\times/\F_p^{\times2}$,
\begin{equation}\label{audit:class}
                  [m(\phi)]=[5u]=[5^i3^j].
\end{equation}
In particular the possible residues of $u$ modulo $p$ for fixed
$i,j$ occupy at most one of the two nonzero square classes.
\end{prop}
\begin{proof}
At $7$ we have $7\equiv1\bmod3$ and $4\cdot7<p^2$.
Proposition~\ref{sharp:orientation} gives $b\equiv2\bmod3$,
so the option $10$ is excluded. At $3$ both curves are
multiplicative. Their splitting signs agree because the traces
of a Frobenius lift are the signs times $4$ modulo $p$, and
$p\nmid8$. A common unramified twist makes both split. Twisting
does not change the multiplier, since the geometric twisting
isomorphisms preserve the pairings. In Tate bases formed with the
same primitive $p$-th root of unity, a generator of the tame
$p$-quotient of inertia acts by the upper triangular unipotent
matrices with upper entries $5,u$ respectively. Indeed the unit
parts of the parameters are $p$-th powers over the maximal
unramified extension and the generator can be chosen to multiply
$3^{1/p}$ by that root of unity. Both entries are nonzero modulo
$p$, so the map is upper triangular, with diagonal entries
$x,y$ satisfying $5x=uy$. The two Tate bases have the same
pairing by the Tate pairing formula
\cite[Ch.~V]{sharpAdv}. Thus $[m(\phi)]=[xy]=[5u]$.

For $C=E_0,F$ write $d_C=v_5(\Delta_C)$, either $2$ or $10$.
Scale a minimal short equation to good reduction by $5^{d_C/12}$.
The reduced equation is
\[
         \overline C:\quad Y^2=X^3+B_C,\qquad
         B_C=-\frac{c_6(C)}{864\cdot5^{d_C/2}}\bmod5.
\]
Indeed $3v_5(c_4)>d_C$, so $2v_5(c_6)=d_C$. The discriminant
identity shows that $V_5=(B_F/B_{E_0})^2$ in $\F_5^\times$,
whose squares are $1,-1$. In particular $j=0$ precisely when the
ratio $B_F/B_{E_0}$ is a square.

The reductions identify the two $p$-torsion spaces with those of
the scaled good models, preserving the Weil pairings under
specialization. Let $\zeta$ be a primitive sixth root in
$\overline{\F}_5$. On either reduction let $U$ be the automorphism
$(X,Y)\mapsto(\zeta^2X,\zeta^3Y)$ and let $\pi$ denote the fifth
power Frobenius. A generator of the scaling inertia group acts
by $U$ on the first curve and $U^{(-1)^i}$ on the second. In
fact it multiplies $5^{1/6}$ by the lift of $\zeta$, and
$d_C/2$ equals $1$ or $5$. A Frobenius lift fixing $5^{1/6}$
acts by the indicated $\pi$ on each side. Since $5\equiv-1\bmod6$,
$\pi U=U^{-1}\pi$.

Choose $c\in\F_5^\times$ with $c^3=B_F/B_{E_0}$ and take
$\lambda^2=c$. The scaling $S:(X,Y)\mapsto(\lambda^2X,\lambda^3Y)$
is an isomorphism from $\overline E_0$ to $\overline F$.
It intertwines the two $U$'s. Since
$\lambda^5/\lambda=c^2=(-1)^j$,
\[
                    \pi_F S=(-1)^j S\pi_{E_0}.
\]
On the first reduction set $A=1+2U^2$.
The automorphism $U^2$ has order three, so
$1+U^2+U^4=0$ in the endomorphism ring. Consequently
$\pi_{E_0}A=-A\pi_{E_0}$, $A$ commutes with $U$ and
$A^\vee A=[3]$, where the dual is taken using the canonical
polarization. In particular $\deg A=3$. Now
\[
                     S A^j\pi_{E_0}^{\,i}
\]
on $p$-torsion intertwines both inertia and Frobenius. Its
multiplier equals its degree $3^j5^i$ modulo $p$.

Finally the centralizer of $U$ and $\pi_{E_0}$ on $p$-torsion
consists only of scalars. Over $\overline{\F}_p$, $U$ has
distinct inverse eigenvalues since $U^2-U+1=0$ and $p>3$,
with determinant one. Frobenius exchanges the two eigenlines.
Every operator commuting with $U$ is diagonal in this basis,
and commuting with Frobenius makes its entries equal. Hence
the given local map differs from the constructed one by an
$\F_p^\times$ scalar, which changes its multiplier by a square.
This proves \eqref{audit:class}.
\end{proof}

In the shape variables the residue $V_5$ is
$\epsilon3^u7^2 T^p/3$ modulo $5$, since
$\Delta_0/25\equiv3\bmod5$. For instance, if $p=19$ then
$5$ is a square and $3$ is a nonsquare modulo $19$.
The residue $V_5$ therefore determines whether $u$ is a square
modulo $19$. The condition alone does not eliminate a prescribed
residue of $u$ modulo twelve, since $p$ is coprime to twelve.

\section{A finite sieve using twelfth powers}\label{sec:sieve}
The calculation treats the possible integer $T$ and a fixed set of
$96$ parameters. The discriminant exponent at $3$ is not bounded.
We explain why its residue modulo twelve suffices for the tests
used in this enumeration. We retain both values of $b$ in this
initial sieve and omit \eqref{audit:class}. This enlarges the
set of parameters under consideration.

\subsection{Local sets}
For a prime $q\ge11$ write $\chi_q$ for the Legendre symbol, extended
by zero. Completing the square gives
\begin{equation}\label{eq:tr0}
 t_q=a_q(E_0)=-\sum_{x\in\F_q}\chi_q(4x^3+x^2-32x+108).
\end{equation}
In a short equation $y^2=x^3+Ax+B$ over $\F_q$ put
\[
 d(A,B)=-16(4A^3+27B^2),\qquad
 t(A,B)=-\sum_{x\in\F_q}\chi_q(x^3+Ax+B).
\]
Let $h_q=(q-1)/\gcd(12,q-1)$ and $\rho_q(x)=x^{h_q}$ on
$\F_q^\times$. Since this group is cyclic, two elements have
the same image precisely when their quotient is a twelfth power.

For the eight primes $p$ with $19\le p\le47$ use the set
\[
 \mathcal D_q(p)=
 \{\rho_q(d(A,B)):d(A,B)\ne0,\quad t(A,B)\equiv t_q\bmod p\}.
\]
For $p\ge53$ use only $q\le157$. Since $16\cdot157<53^2$, replace
the trace congruence by equality and denote the set by
$\mathcal D_q(\infty)$. The symbol $\infty$ refers only to this
trace rule.

For the parameters
\[
 \gamma=(\epsilon,r,a,b)\in\{\pm1\}\times\{1,\ldots,12\}
                              \times\{2,10\}^2
\]
write $c_\gamma=\epsilon3^r5^a7^b$. Use $r\equiv u\bmod12$.
For $q=5,7$ let $c_{\gamma,q}=c_\gamma/q^{v_q(c_\gamma)}$.

\begin{prop}[Necessary local conditions]\label{prop:sieve}
Every pair $(\gamma,T)$ arising from Lemma~\ref{lem:shape}
passes all the following tests at the primes used for its level.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $q=5,7$ require $\chi_q(-1728c_{\gamma,q}T)=1$.
\item At $q\ge11$ with $q\nmid T$ require
\[
       \rho_q(c_\gamma T^p)\in
       \begin{cases}
       \mathcal D_q(p),&p\le47,\\
       \mathcal D_q(\infty),&p\ge53 .
       \end{cases}
\]
\item At $q\mid T$ and $p\le47$ require \eqref{eq:bad}. For the
large-prime group require just $q\ge41$ whenever $q\mid T$.
\end{enumerate}
For the large-prime group it suffices to run \textup{(ii)} with
the four exponents $53,55,59,61$.
\end{prop}
\begin{proof}
At $5$ and $7$ write $d=v_q(\Delta_F)\in\{2,10\}$. Integrality of
$j(F)$ implies $3v_q(c_4(F))\ge d$ and equality is impossible.
In $c_4^3-c_6^2=1728\Delta_F$ it follows that $2v_q(c_6)=d$.
Dividing by $q^d$ and reducing gives
\[
 -1728\,\Delta_F/q^d\equiv(c_6/q^{d/2})^2\not\equiv0\pmod q .
\]
The factors $3^{u-r}$ and $T^{p-1}$ are squares at these primes.
This gives (i).

At a good prime $q\ge11$ the reduction of a minimal equation is
isomorphic over $\F_q$ to a nonsingular short equation. The
discriminants differ by a twelfth power under a change of
Weierstrass coordinates. The same is true of $3^{u-r}$.
Lemma~\ref{lem:trace} now proves (ii). The image of $\rho_q$ has
exponent dividing twelve. Every prime $p\ge53$ is congruent modulo
twelve to exactly one of $53,55,59,61$. These integers are
representatives, not additional levels. Finally (iii) for large
$p$ follows from $(\sqrt{37}+1)^2<53$. Allowing every zero residue
at $q\ge41$ in that group can only enlarge the set left by the test.
\end{proof}

\subsection{Exhaustion of the bounded interval}\label{sec:test}
We first give the exact finite assertion, then describe the two
enumerations and their checks. Use every prime through $601$ for
the first eight cases and through $157$ for the other four. Stopping
when the intersection becomes empty is allowed.

\begin{lemma}[Computer-assisted]\label{lem:finite}
There is no tuple $(\gamma,T)$ passing the stated tests with
$2\le T\le10^8$ and $\gcd(T,30030)=1$ in any of the twelve cases.
\end{lemma}
\begin{proof}
For completeness, the following is the enumeration algorithm.
For each case and each $\gamma$, form a Boolean mask on $\Z/q\Z$
by Proposition~\ref{prop:sieve}. Reject zero at all $q\le13$.
At $2,3$ accept every nonzero residue. At every $q\ge11$ compute
the trace sets by enumerating a representative for each orbit
of $A\mapsto v^4 A$ with $v\in\F_q^\times$, including $A=0$,
and every $B\in\F_q$. This suffices because the coordinate change
$(A,B)\mapsto(v^4 A,v^6 B)$ preserves the trace and the image of
the discriminant. Exclude $d(A,B)=0$ before applying the trace
criterion.

Start with the list $\{0\}$ modulo $m=1$. For $q=2,3,5,7,11,13$
replace each current representative $z$ by the integers
$z+jm$ for $0\le j<q$ passing the mask at $q$, and set $m\gets mq$.
After these steps $m=30030$. Each integer in the prescribed interval
is uniquely $z+jm$ with $0\le z<m$. For each remaining $z$, take
all $j\ge0$ for which $2\le z+jm\le10^8$. For each further prime
delete the entries failing the mask. By induction the current list
contains precisely the accepted integers for this $\gamma$ and the
primes processed. Sum the list sizes over $\gamma$.

Here are the last two stages from \texttt{sieve.py}, with primes
processed in increasing order. The penultimate count is a count of
tuples. In the last four rows the indicated residue is the class
of $p$ modulo twelve.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Case & Previous $q$ & Tuples & Least $T$ & Last $q$ & Tuples\\
\midrule
$19$&599&1&59507449&601&0\\
$23$&271&1&76781657&277&0\\
$29$&137&2&8236073&139&0\\
$31$&137&1&8236073&139&0\\
$37$&101&1&42801251&103&0\\
$41$&101&2&39300361&103&0\\
$43$&101&1&42801251&103&0\\
$47$&101&2&39300361&103&0\\
\midrule
$p\ge53,\ 5$&151&1&88529281&157&0\\
$p\ge53,\ 7$&107&2&2825761&109&0\\
$p\ge53,\ 11$&151&1&88529281&157&0\\
$p\ge53,\ 1$&107&2&2825761&109&0\\
\bottomrule
\end{tabular}
\end{center}
For example, at $19$ there are $38\,361\,632$ tuples after $13$,
$516\,480$ after $37$, and $36\,377$ after $61$. The complete
sequence is in \texttt{counts.csv}. Section~\ref{sec:code} describes
an independent enumeration by the constant coefficient and by
integer $T$. The proof of the lemma uses the first enumeration.
\end{proof}

\subsection{The unit at seven and the interval up to ten billion}
The first computation can be made substantially more selective. It
treats all possible valuations at seven and uses only a square test
there. We now keep the actual unit at seven. We will also let a few
of the auxiliary primes depend on the proposed $T$.

\begin{lemma}\label{or:seven}
Every linear congruence in Lemma~\ref{lem:shape} satisfies
\[
 b=2,\qquad \frac{\Delta_F}{49}\equiv
 \frac{\Delta_0}{49}\equiv1\pmod7 .
\]
In particular, for fixed $\epsilon,r,a$ with $r\equiv u\bmod12$,
the unique possible residue of $T$ at seven is
\[
 T\equiv(\epsilon 3^r5^a)^{-p}\pmod7 .
\]
\end{lemma}
\begin{proof}
The orientation at seven was proved in
Proposition~\ref{audit:symplectic}. Both minimal discriminants have
valuation two, and $v_7(c_6)=1$ on both sides. Apply
Corollary~\ref{sharp:units} with $k=3$ to the sixth-power class
of $c_6/7$. Every sixth power in $\F_7^\times$ is one. In the
discriminant equation divided by $49$ the $c_4^3$ term vanishes
modulo seven, since $3v_7(c_4)>2$. Hence the unit parts of the
two discriminants coincide. The reference unit $-6075$ is one
modulo seven. The last formula follows by raising the equation
$T^p=(\epsilon3^r5^a)^{-1}$ in $\F_7^\times$ to the power $p$,
since $p^2\equiv1\bmod6$.
\end{proof}

\begin{lemma}[Oriented enumeration]\label{or:enumerate}
Keep the test at five, replace the test at seven by
Lemma~\ref{or:seven}, and use all the remaining tests of
Proposition~\ref{prop:sieve} through $997$ for $p<53$ and $157$
otherwise. In the interval $2\le T\le10^{10}$ all survivors have
$p=19$. Their first four parameters are exactly the eight rows in
the next table. Each fails the new-prime condition
\eqref{eq:bad} at the divisor $q$ indicated. The last column is the
least nonnegative residue of $(q+1)^2-a_q(E_0)^2$ modulo $19$.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$T$&$\epsilon$&$r$&$a$&$q$&$a_q(E_0)$&Residue\\\midrule
527579251&1&3&10&27767329&$-3049$&2\\
2459778533&1&6&2&1181&$-14$&10\\
2459778533&1&12&2&1181&$-14$&10\\
4094499223&$-1$&12&10&4094499223&$-66373$&11\\
5681366057&$-1$&4&2&4513&43&1\\
6456626531&1&3&2&339822449&$-31410$&14\\
6456626531&1&9&2&339822449&$-31410$&14\\
9662358239&$-1$&5&10&1523&$-62$&10\\\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
There are $48=2\cdot12\cdot2$ choices of sign, residue in
$\{1,\ldots,12\}$ and exponent at five. Fix one choice and one of
the twelve cases. Let $R_q$ be the allowed residues just described,
excluding zero at all $q\le13$. Start with $z=0$ modulo $m=1$.
Use the primes of the set
\[
 {\mathcal W}=\{2,3,5,7,11,13,19,37,61\},\qquad
 W_0=\prod_{q\in{\mathcal W}}q=1287776490 .
\]
For each retained $z$ and $y\in R_q$ form the least residue
\[
              z+m\big((y-z)m^{-1}\bmod q\big)
\]
modulo $mq$ and replace $m$ by $mq$ after this step. The residues are
distinct by their reductions modulo $m$ and $q$. Conversely, every
allowed integer must reduce to one of these lifts. This proves by
induction that the list modulo $W_0$ is exhaustive and disjoint
for the chosen parameters. At seven there is just one choice of $y$.
At $13$ the small-prime mask is also particularly restrictive.

For each resulting $z$, retain all $z+jW_0$ in the interval,
$j\ge0$. It suffices to take $0\le j\le7$.
Intersect with the remaining masks. The first numeric column below
sums the sizes of the lists modulo $W_0$ over the $48$ choices,
the second counts in-range tuples before the remaining intersections,
and the third counts tuples after them. The last four case labels
stand for the four classes of primes at least $53$ as before.
\begin{center}\small
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}
\toprule
Case & Classes & In range & Left & Case & Classes & In range & Left\\\midrule
19&2419200&18785926&8&43&1036800&8051310&0\\
23&1140480&8856202&0&47&1036800&8051094&0\\
29&1036800&8051094&0&53&1140480&8856202&0\\
31&1152000&8945854&0&55&1140480&8856446&0\\
37&1036800&8051310&0&59&1140480&8856202&0\\
41&1036800&8051094&0&61&1140480&8856446&0\\\bottomrule
\end{tabular}
\end{center}

For independent reproduction, \texttt{oriented.py} computes this
recursion on the fourth-power representatives. The C++ program
\texttt{oriented\_second.cpp} uses the sixth-power representatives
of \texttt{independent.cpp}. At each step it tests all $z+jm$,
$0\le j<q$, directly. It begins with $1,5\bmod6$. The implementations
agree on the per-case counts, totalling $112\,269\,180$ in-range
tuples, and give identical final lists including multiplicities.
Within the recursion every lifted residue is below $W_0$ and
every final candidate before truncation is below $8W_0$. Signed
64-bit arithmetic suffices for these operations.

For the last column of the first table, trial division checks
primality of $q$ and one division checks $q\mid T$. For
$q=1181,1523,4513$ use \eqref{eq:tr0}. For the three larger primes
there are short certificates on
$Y^2=x^3+x^2/4-8x+27$, obtained by putting $Y=y+x/2$. They require
no large point-counting routine.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$q$&$x$&$Y$&Order $d$\\\midrule
27767329&1&13883660&27770379\\
339822449&1&169911220&67970772\\
4094499223&1&2047249607&1364855199\\\bottomrule
\end{tabular}
\end{center}
Here is a verification rule specifying every operation. Check the
equation modulo $q$ and use the secant slope $m$ or, for doubling,
$m=(3x^2+x/2-8)/(2Y)$. For a sum with a point $(x',Y')$ the
result has coordinates $x''=m^2-1/4-x-x'$ and
$Y''=m(x-x'')-Y$. Inverse points sum to the origin. By binary
multiplication the displayed point $P$ gives $[d]P=0$ and
$[d/l]P\ne0$ for each prime $l\mid d$. Factor $d$ by trial division.
Check $d\mid q+1-a_q$ for the proposed trace and $a_q^2\le4q$.
Since $d^2>16q$, the Hasse interval contains at most one multiple
of $d$. This proves the trace. The script \texttt{points.py} finds
the certificates by a search in that interval and checks them.
Every final residue in the first table is nonzero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
Lemma~\ref{lem:shape} gives the factorizations and excludes $T=1$
by \cite[Theorem~1.3]{sharpCF}. Lemmas~\ref{or:seven}
and~\ref{or:enumerate} give $b=2$ and $T>10^{10}$. Consequently
\[
 D_F\ge3T^p>3\cdot10^{190},\qquad
 \frac{|\Delta_F|}{N_F^{14}}
 \ge\frac{3675 T^p}{(3675 T)^{14}}
 >\frac{10^{50}}{3675^{13}}>4483 .
\]
The weaker bounds $D_F>3\cdot10^{152}$ and
$|\Delta_F|>164782N_F^{13}$ already follow by applying
Lemma~\ref{lem:finite} without the orientation.
\end{proof}

\begin{cor}[Composite levels]\label{or:composite}
Suppose $n>1$ has all prime factors greater than $17$ and
$E_0[n]\simeq F[n]$ with $F\not\sim_\Q E_0$. Then
\[
 D_F=3^u T_n^n,\quad \Delta_F=\epsilon3^u5^a7^2T_n^n,\quad
 N_F=3675\operatorname{rad}(T_n),\quad
 T_n>10^{10},\quad D_F>3\cdot10^{10n}.
\]
Here $(u,n)=1$, $a\in\{2,10\}$ and $(T_n,30030)=1$.
\end{cor}
\begin{proof}
Suppose $n$ is composite. Restricting to each prime divisor
gives the reduction types and $(u,n)=1$ from Lemma~\ref{lem:shape}
and Lemma~\ref{or:seven}. At each new denominator prime the
full divisibility in \eqref{sharp:gcd} gives $n\mid v_q(D_F)$.
This defines $T_n$. Again $T_n=1$ is impossible.
For $q\mid T_n$ we have $n\le(\sqrt q+1)^2$ by \eqref{sharp:local}.
Since $n\ge361$, no such $q$ is at most $157$. For a good prime
$11\le q\le157$ coprime to $n$, the traces are congruent modulo
$n$ and their difference is bounded by $4\sqrt q<n$. When $q\mid n$
they are congruent modulo $q$ by Lemma~\ref{lem:trace}, and
$4\sqrt q<q$ since $q\ge19$. Thus all these traces are equal.
The four large cases of Lemma~\ref{or:enumerate} now apply with
$n$ in place of $p$, because $n$ is invertible modulo twelve and
the unit test at seven depends only on this residue. In all four
cases there were no survivors even before the variable-prime test.
This proves the assertion for composite $n$. The prime case is
Theorem~\ref{A}.
\end{proof}

\begin{cor}[Optimality in a denominator range]\label{cor:opt}
For every $F/\Q$ with $D_F\le 3\cdot10^{190}$ the implication
$\mathcal I(E_0,F,p)$ holds for every prime $p>17$. The constant
seventeen is the smallest real cutoff with this property.
\end{cor}
\begin{proof}
The assertion for $p>17$ is Theorem~\ref{A}. Take the curve
\[
 F_{17}:\quad y^2+xy=x^3+8124402x-11887136703 .
\]
The congruence at $17$ and the conductor $47775$ are from
\cite[pp.~1--2]{tabFisher}. The two conductors differ, so the
curves are not isogenous. Evaluation of the invariant formulas gives
\[
 j(F_{17})=\frac{48412981936758748562855}{3^2\,13^{17}} .
\]
Its denominator is below the cutoff. Every smaller cutoff on
the prime would have to include $17$.
\end{proof}

This assertion is stable under twisting the first curve if the
same denominator restriction is kept on the second. Indeed twisting
both curves by the same quadratic character preserves congruence
and rational isogeny and keeps the two invariants unchanged. For the
same reason, with $E_0$ fixed, a projective congruence given by a
linear identification up to a scalar character gives isogeny to a
quadratic twist in the stated denominator range. The determinant
makes the scalar character quadratic or trivial. The claims about
the actual conductor and minimal discriminant in Theorem~\ref{A}
pertain to a linear congruence with the displayed reference model.

\subsection{A limitation of finitely many local comparisons}
\label{audit:barriersection}
The calculation above uses local conditions to exclude integers
in a bounded interval. There is a reason why simply imposing
more conditions of this kind at a fixed finite list of primes
cannot eliminate the unrestricted interval.

\begin{prop}\label{audit:barrier}
Fix a prime $p>17$ and a finite set $S$ of primes containing
$2,3,5,7,p$. There is a positive-density set of primes $r\notin S$
for which the numerical data
\[
 \Delta=\Delta_0r^p,\qquad D=3^5r^p,\qquad N=3675r
\]
have the following local realizations. For each $q\in S\cup\{r\}$
there is an elliptic curve $C_q/\Q_q$ with a minimal equation of
discriminant exactly $\Delta$, conductor exponent $v_q(N)$,
and $\max(0,-v_q(j(C_q)))=v_q(D)$. Its $p$-torsion is
symplectically isomorphic to $E_0[p]$ as a local Galois module.
At $q=r$ the reduction is split multiplicative. The primes $r$
can be taken above any prescribed bound.
\end{prop}
\begin{proof}
Set $M=\prod_{q\in S}q^{2v_q(12)+1}$ and take
\[
 K=\Q\big(E_0[p],\zeta_M,\Delta_0^{1/12}\big),
\]
where $\zeta_M$ is a primitive $M$-th root of unity.
Since $12\mid M$, this field contains all twelfth roots of
$\Delta_0$ and is Galois over $\Q$. By Chebotarev
\cite[Ch.~VII]{cmNeukirch}, the primes splitting completely in $K$
have density $1/[K:\Q]$. Omit the finitely many primes in $S$
or below the prescribed bound. Such a prime $r$ satisfies
$r\equiv1\bmod M$. For $q\in S$ the polynomial $X^{12}-r$ at
$X=1$ satisfies the strict Hensel inequality since
$v_q(1-r)>2v_q(12)$. Hence $r^p$ is a twelfth power of a
$q$-adic unit. Scale the displayed model of $E_0$ by this unit
root to multiply its discriminant by $r^p$. This preserves
minimality and the isomorphism over $\Q_q$.

At $r$ the module $E_0[p]$ has trivial local action, by complete
splitting in the torsion field. The same holds for the split
Tate curve of parameter $z=r^p$: it has $\mu_p$ and the lift
$r$ of the generator of the cyclic quotient in $\Q_r$, using
the Weil pairing for $\mu_p\subset\Q_r$. The standard Tate
equation has discriminant
\[
             z\prod_{n\ge1}(1-z^n)^{24}
\]
and is minimal, since its $c_4$ is a unit. The quotient of
$\Delta$ by this discriminant is a twelfth power of a unit in
$\Q_r$, by the splitting condition on $\Delta_0^{1/12}$.
A further unit scaling therefore gives the claimed equation.
Two trivial symplectic modules of dimension two admit a pairing
preserving isomorphism by choosing symplectic bases. The conductor
exponent is one and the denominator valuation is $p$ by Tate
uniformization.
\end{proof}

Here $T=r$, $u=5$, $a=b=2$ and $\epsilon=-1$. In particular even
the tests at all prime factors of $T$ can be satisfied together
with the specified tests in $S$. The construction provides separate
local equations. It gives no global curve with these data.
To exclude such parameters one needs a further restriction, for
example a comparison at primes depending on the proposed $T$ or
a bound relating global height and conductor.

\section{Individual images and intersections of division fields}
\label{prog:sec}

The two reference curves lead to a useful test of the scope of
uniform open-image theorems. We show that each individual image in
a putative counterexample at these curves is already as large as
possible. We then identify exactly the required independence
statement for the two images. We return to the degree-one decomposition in
Section~\ref{prog:degreeSection}.

\subsection{Two surjectivity calculations}

Write $\rho_{C,p}$ for the action of $G_\Q$ on $C[p]$ in a chosen
basis, and $L_{C,p}=\Q(C[p])$ for the fixed field of its kernel.
Write $K_p=\Q(\zeta_p)$, where $\zeta_p$ has order $p$. The Weil
pairing gives $K_p\subset L_{C,p}$ and identifies the determinant
with the mod $p$ cyclotomic character. The two curves needed here are
\[
 E_0:\ y^2+xy=x^3-8x+27,\qquad C_*:\ y^2=x^3-6x-6 .
\]
The latter is obtained from the Catalan triple $(3,-2,1)$ using the
Frey model in \cite[(2.2) and proof of Proposition~2.4]{FNS}.
Its twist by $-2$ is $y^2=x^3-24x+48$. The identification with
Cremona's $864\mathrm{b}1$ up to quadratic twist is all that is
needed here.

\begin{prop}\label{prog:full}
For every prime $p\ge19$, both representations and all their
quadratic twists have image $\mathrm{GL}_2(\F_p)$.
\end{prop}
\begin{proof}
The two invariants are $-46585/243$ and $-13824$, respectively.
Neither appears in the rational CM list of \cite[Table~1]{cmZ}.
Neither equals either exceptional invariant at $37$ in
\cite[Theorem~1.11]{cmZ}. By that theorem the only alternative
to surjectivity for $p\ge19$ is containment, up to conjugacy,
in the normalizer of a nonsplit Cartan. In its realization on
$\F_{p^2}$ the Cartan consists of multiplications by nonzero
elements. Its normalizer also permits composition with
$z\mapsto z^p$, so its order is $2(p^2-1)$.
At $3$ the curve $E_0$ is multiplicative with minimal discriminant
valuation five. Over the maximal unramified extension a $p$-th
root of the Tate parameter has valuation $5/p$, so the image
contains an element of order $p$. This excludes that normalizer.

For $C_*$ one has $\Delta=-1728$. Suppose its image is contained
in the indicated normalizer. Complex conjugation has eigenvalues
$1,-1$ and cannot belong to the Cartan, whose only elements with
an eigenvalue in $\F_p$ are scalars. The quotient by the Cartan
therefore defines a nontrivial quadratic character $\varepsilon$.
Every element of the other coset has trace zero and projective
order two. Indeed in the basis $1,\sqrt{u}$ with $u$ a nonsquare,
multiplication by $a+b\sqrt{u}$ followed on the right by conjugation
has matrix $\left(\begin{smallmatrix}a&-bu\\ b&-a\end{smallmatrix}\right)$
and its square is the norm times the identity.

The character is unramified outside $2,3,p$ by good reduction.
At $p$ the hypothesized image has order prime to $p$, so wild
inertia is trivial and the inertia image is cyclic. By the
inertia characters in the proof of Lemma~\ref{sharp:inertia},
its projective order is $p-1$ in the ordinary case and
$(p^2-1)/(p-1)=p+1$ in the supersingular case. In either case
a generator lies in the Cartan. This eliminates ramification at
$p$. Thus the squarefree radicand $d$ of the quadratic field
of $\varepsilon$ belongs to $\{-1,2,-2,3,-3,6,-6\}$.
For an odd prime $q\nmid6p$ with $(d/q)=-1$, Frobenius has trace
zero modulo $p$. In the following table the last column lists
the radicands with that sign.
\[
\begin{array}{c|r|r|l}
q&\#C_*(\F_q)&a_q(C_*)&d\\ \hline
5&8&-2&-2,-3,2,3\\
7&5&3&-1,-2,3,6\\
13&11&3&-2,-6,2,6
\end{array}
\]
The counts include the point at infinity and are obtained by adding
$1+(\frac{x^3-6x-6}{q})$ for each $0\le x<q$. The three rows
exclude every $d$, since the traces are nonzero modulo every
$p\ge19$.

For either curve a quadratic twist changes only scalar signs.
The commutators of the image are unchanged. The commutator
subgroup of $\mathrm{GL}_2(\F_p)$ is $\mathrm{SL}_2(\F_p)$,
as follows also from the elementary matrices below.
The determinant is still surjective. This proves the claim.
\end{proof}

In particular a curve congruent to either one at such a prime
cannot have CM. Over an extension of degree at most two all CM
endomorphisms would be defined, and the corresponding image would
be abelian, since its action on the rational Tate module commutes
with the quadratic CM algebra acting with rank one. Reduction of
this commuting action still gives commuting matrices. A subgroup
of index at most two in the full image contains its nonabelian
commutator subgroup.

\subsection{An exact criterion using the intersection field}

For this argument $E/\Q$ can be any non-CM curve with full image
at the given prime. The second curve is arbitrary. We record the
finite group argument to control precisely the possible quadratic
characters in passing from projective to linear representations.

\begin{lemma}\label{prog:groups}
For a prime $p\ge5$ put $S=\mathrm{SL}_2(\F_p)$,
$Z=\{\pm I\}$ and $P=S/Z$. The group $S$ is perfect, its
only proper normal subgroups are $1,Z$, and every automorphism
of $P$ is induced by conjugation in $\mathrm{PGL}_2(\F_p)$.
The centralizer of $P$ in this last group is trivial.
\end{lemma}
\begin{proof}
The upper and lower elementary matrices generate $S$ by row
reduction. For example, with $u(t),v(t)$ the upper and lower
unipotents, $w(t)=u(t)v(-1/t)u(t)$ has rows $(0,t),(-1/t,0)$,
so $w(t)w(-1)=\operatorname{diag}(t,t^{-1})$. Choose
$t\in\F_p^\times$ with $t^2\ne1$. The commutator of this diagonal
matrix with $u(b)$ is $u((t^2-1)b)$, and the lower analogue has
$t^{-2}$ in place of $t^2$. This proves perfectness.

The faithful action of $P$ on $\mathbb P^1(\F_p)$ is doubly
transitive since the stabilizer of infinity contains all translations.
A nonidentity normal subgroup $J$ is transitive, as its orbits
form an invariant partition. Thus $P=J P_\infty$. The translations
form an abelian normal subgroup of $P_\infty$ whose conjugates
generate $P$. Their image in $P/J$ is normal, since $P_\infty$
surjects onto $P/J$. That quotient is therefore abelian and, by
perfectness, trivial. This proves simplicity. For a proper normal
subgroup of $S$ mapping onto $P$, the remaining quotient of $S$
would be a quotient of $Z$, again impossible. This proves the
normal subgroup assertion.

Translations are a Sylow $p$-subgroup, since $|P|=p(p^2-1)/2$.
Their normalizer is $P_\infty$ since they have precisely one common
fixed point. Consequently the Sylow $p$-subgroups are indexed
equivariantly by the points of the projective line. An automorphism
of $P$ gives a permutation $\tau$ of this line conjugating the
action to the transformed action. Composing with an element of
$\mathrm{PGL}_2(\F_p)$ we can make $\tau$ fix $\infty,0,1$.
It then normalizes the translations, and the translation by one
must be sent to itself by evaluation at zero. Since $\F_p$ is
a prime field, $\tau$ fixes the entire line. Finally a projective
matrix centralizing $P$ fixes each Sylow subgroup and hence each
point, proving the last claim.
\end{proof}

\begin{theorem}[Separation at a prime]\label{prog:separation}
Suppose $p\ge5$, $E/\Q$ has no CM and $\rho_{E,p}$ is surjective.
For every $F/\Q$ put $M=L_{E,p}\cap L_{F,p}$. Then
\[
 [M:K_p]\in\{1,\ p(p^2-1)/2,\ p(p^2-1)\}.
\]
The degree is greater than one precisely when $E[p]$ and the
$p$-torsion of some quadratic twist of $F$, possibly the trivial
twist, are isomorphic as $G_\Q$-modules. Consequently the following
are equivalent at this prime.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $F/\Q$, the isomorphism $E[p]\simeq F[p]$
implies an isogeny over $\Q$.
\item For every $F/\Q$ geometrically nonisogenous to $E$,
$L_{E,p}\cap L_{F,p}=K_p$.
\end{enumerate}
\end{theorem}
\begin{proof}
Restriction to $G_{K_p}$ gives images $S$ and $H\le S$,
respectively. The group $\Gal(M/K_p)$ is a quotient of both.
If nontrivial, Lemma~\ref{prog:groups} makes it $S$ or $P$ and
forces $[S:H]\le2$. An index-two subgroup would give an abelian
quotient, so $H=S$. The unique quotient of either copy of $S$
of order $|P|$ is its central quotient. Thus the restrictions of
the two projective representations have the same kernel on
$G_{K_p}$, namely the kernel of the common map to the simple
quotient of $\Gal(M/K_p)$. They differ by an automorphism of $P$.
By the lemma change a basis to make these restrictions identical.

For $\sigma\in G_\Q$ and $\gamma\in G_{K_p}$ compare the two
representations at $\sigma\gamma\sigma^{-1}$. Both projective
images of $\sigma$ act identically by conjugation on $P$. Their
ratio centralizes $P$, so the projective representations agree
on all of $G_\Q$. The linear representations now differ by a
scalar character, whose square is trivial by equality of their
determinants. This proves the required twisting assertion. Conversely,
a quadratic twist leaves the projective kernel unchanged, so the
intersection contains the common projective field over $K_p$,
of degree $|P|$. This proves the degree and twist claims.

Property (i) implies (ii) by applying (i) to the twist and then
base changing to $\overline\Q$. For the converse suppose
$E[p]\simeq F[p]$. Under (ii) the curves are geometrically
isogenous. The free rank-one group $\Hom_{\overline\Q}(E,F)$
has a generator $f$ on which Galois acts by a sign $\eta$.
Indeed composition with a fixed dual isogeny embeds the group in
$\End_{\overline\Q}(E)=\Z$. The kernel of $f$ is Galois stable
and cannot contain $E[p]$, since then $f$ would factor through
$[p]$, contradicting primitivity. Irreducibility excludes a
nonzero proper intersection with $E[p]$. Thus $f$ induces an
isomorphism on $p$-torsion with sign $\eta$. Composing with the
given congruence gives an invertible self-intertwiner up to that
sign. Its projective class centralizes $P$, hence it is scalar.
As $p$ is odd this forces $\eta=1$. The generator descends to
$\Q$, proving (i).
\end{proof}

Theorem~\ref{prog:separation} and Proposition~\ref{prog:full}
apply unconditionally for every $p>17$ at both reference curves.
They give a strict index test. Over $K_p$, the index of the joint
image in the product of its two projections is exactly $[M:K_p]$:
the order of the joint image is $[L_{E,p}L_{F,p}:K_p]$, and the
degree formula for Galois extensions gives the assertion. Hence
any upper bound strictly smaller than $p(p^2-1)/2$ on this index
for geometrically nonisogenous pairs of the indicated kind suffices.
For $p=19$ the threshold is $3420$.

This explains the scope of \cite[Theorems~1, 2 and 4A]{exprogB}.
The individual indices can both equal one modulo $p$ while the
diagonal subgroup in $S\times S$ has index $p(p^2-1)$. This is
a group-theoretic illustration only. The bound on degrees of
isogenies applies once isogeny is known. A graph of an isomorphism
of $p$-torsion modules in a product does not supply a rational
cyclic subgroup in either elliptic curve. In fact each projection
is irreducible in this application. Thus the classical modular
curve bounds in \cite[Theorem~4B]{exprogB} require additional data.
None of the three external inputs of \cite[\S2.1]{exprogB} is
used to prove Theorem~\ref{prog:separation}.

\subsection{Simultaneous independence at prime powers and composite levels}

Under the full-image assumption on both curves there is no further
compatibility condition to check between distinct primes. The
following is a specialization of the usual lifting and product
arguments, for which we give a proof to identify the ground field.

\begin{cor}\label{prog:powers}
Let $\mathcal P$ be any set of primes at least five at which both
$E$ and $F$ have full residual image. The equalities
$L_{E,p}\cap L_{F,p}=K_p$ for all $p\in\mathcal P$ are equivalent
to the following statement for every $n\ge2$ supported on
$\mathcal P$. The joint image on $E[n]\times F[n]$ over $\Q$ is
\[
 \{(A,B)\in\mathrm{GL}_2(\Z/n\Z)^2:\det A=\det B\}.
\]
Under these equivalent conditions, over the field $\Q(\mu_\infty)$
generated by all roots of unity, the joint image on the product of
the two Tate modules at all primes in $\mathcal P$ is
$\prod_{p\in\mathcal P}\mathrm{SL}_2(\Z_p)^2$.
\end{cor}
\begin{proof}
The assertion at $n=p$ implies the intersection equality by
restricting to the determinant-one subgroup and using the
degree formula above. Conversely, write $S_p=\mathrm{SL}_2(\F_p)$.
The intersection equality makes the joint image over $K_p$ equal
to $S_p^2$. This group is perfect by Lemma~\ref{prog:groups}.
The extension $\Q(\mu_\infty)/K_p$ is abelian, so the quotient
of the image by the image over $\Q(\mu_\infty)$ is abelian.
Perfectness forces this quotient to be trivial.

Fix $p\in\mathcal P$. Let $J\subset\mathrm{SL}_2(\Z_p)^2$ be the
closed image over $\Q(\mu_\infty)$, and $J_r$ its kernel of
reduction modulo $p^r$. The map $1+p^r A\mapsto A\bmod p$ embeds
$J_r/J_{r+1}$ in the additive space of pairs of traceless matrices
over $\F_p$, by the determinant identity. Write $e_{ij}$ for a
matrix unit and $U=I+e_{12}$. Choose a lift in $J$ of
$(U\bmod p,I)$. Its $p$-th power reduces modulo $p^2$ to
$(I+pe_{12},I)$. Indeed the first coordinate satisfies
\[
 (U+pX)^p\equiv U^p+
 p\sum_{i=0}^{p-1}U^i X U^{p-1-i}\pmod{p^2}.
\]
Each summand is a polynomial of degree at most two in $i$, since
$U^i=I+ie_{12}$. The sums of $1,i,i^2$ over the indicated range
vanish modulo $p$ for $p\ge5$. The second coordinate is immediate.
By conjugation, the first factor of $J_1/J_2$ also contains
$e_{21}$ up to sign and the matrix
$v(1)e_{12}v(1)^{-1}=e_{12}-e_{21}-\operatorname{diag}(1,-1)$,
where $v(1)$ is the lower unipotent used above. These span the
traceless matrices. Exchanging the coordinates gives the entire
second factor independently. Since
$(1+p^r A)^p\equiv1+p^{r+1}A\bmod p^{r+2}$ for $r\ge1$, induction
gives the full space at every successive step. Starting with
surjectivity modulo $p$, this permits correction of a lift one
power of $p$ at a time, proving $J=\mathrm{SL}_2(\Z_p)^2$.

For distinct primes the finite groups
$\mathrm{SL}_2(\Z/p^r\Z)^2$ have no common simple quotient.
Indeed elementary matrices generate over the local ring by row
reduction using a unit entry, and the diagonal commutator proof of
Lemma~\ref{prog:groups} applies with $t=2$, so they are perfect.
The kernel of reduction modulo $p$ is a $p$-group. Its image in
a nonabelian simple quotient is trivial, leaving only the simple
quotient $S_p/\{\pm I\}$, whose order increases strictly with $p$.
A simple quotient of a product comes from a factor, as the factor
images are commuting normal subgroups. Finally a proper subgroup
of $A\times B$ surjecting onto both factors gives a nontrivial
common quotient. To see this, divide each factor by the subgroup
paired with the identity in the other. The induced relation is the graph of
an isomorphism. For finite groups this quotient has a simple
quotient. Induction therefore proves independence for every
finite collection of prime powers. Closedness gives the asserted
infinite product. Over $\Q$ the common determinant is surjective
modulo $n$ by cyclotomic theory, and its kernel contains the full
product just proved at level $n$. This gives the claimed image.
\end{proof}

\section{Moving CM levels, line fields and the curve of conductor 864}
\label{li:sec}

There are two ways one might try to apply a classification with a
moving reference curve to a fixed curve. The residual module might
already occur in the classification, or a step of its proof might
continue to work for a different image. We examine both possibilities
and then give a separate finite exclusion for the second reference
curve in Proposition~\ref{prog:full}.

\subsection{Which levels and which modules occur?}
Write $B_b:y^2=x^3+b$ with $b\in\Q^\times$. Li's preprint
\cite[Theorem~1.1]{Li} treats primes $p\ge19$ with
\[
 (p\bmod 9,\alpha)\in\{(2,2),(5,1)\},\qquad
 b\in p^\alpha(\Q^\times)^3.
\]
It gives $B_b$ and $B_{-27b}$ as the two rational isomorphism classes
of partners at each $p^n$, $n\ge1$. The passage to higher powers
follows by restriction to $p$-torsion in one direction and the
three-isogeny in the other. For the latter, the subgroup with
nonidentity points $(0,\pm\sqrt b)$ is rational as a group scheme.
The map
\[
 (x,y)\longmapsto
 \left(\frac{x^3+4b}{x^2},\frac{y(x^3-8b)}{x^3}\right)
\]
satisfies the target equation, extends across its poles with value
the origin there, and has precisely this kernel.

At the same time, a fixed class modulo quadratic twisting qualifies
for at most one such prime. Indeed, a twist multiplies $b$ by a
cube and an isomorphism changes it by a sixth power. The valuations
of $b$ modulo three would have to vanish outside $p$ and equal
$\alpha$ at $p$. In particular $31\equiv4\bmod9$ is absent.
The separate preprint \cite[Theorem~A]{extCM31} treats every rational
CM reference at that one prime. The two classifications are not required in this section. For the two non-CM references in
Proposition~\ref{prog:full}, even projective coincidence with
$B_b[p]$ is impossible. Over $\Q(\sqrt{-3})$ the automorphism
$(x,y)\mapsto(\zeta_3x,y)$ commutes with Galois, where $\zeta_3$ is a
primitive cube root of unity. On $p$-torsion its characteristic
polynomial is $X^2+X+1$ by the complex lattice description.
Its distinct eigenspaces over $\overline{\F}_p$ are permuted by
the full Galois group. The projective image has an abelian subgroup
of index at most two, whereas $\mathrm{PGL}_2(\F_p)$ contains the
nonabelian simple group $\mathrm{PSL}_2(\F_p)$.

\subsection{A rank obstruction to using the field of one line}
In \cite[Lemma~2.1, Proposition~3.1 and Corollary~3.2]{Li}, a
partition of the $p+1$ lines into three blocks gives conjugate
divisors over cubic fields. Stability of rank in a quotient of
$J_0(p)$ makes their differences torsion. If a denominator prime
occurs, one block contains the toric line of the Tate curve.
Under reduction this line goes to the cusp $\infty$ and the others
to $0$. A surviving cuspidal class in the quotient then detects
the difference. Li's nonvanishing input and the subsequent integral
comparison are separate steps
\cite[Theorem~5.7, Corollary~6.1 and Theorem~6.4]{Li}.

With full projective image the action on lines is doubly transitive.
A stable partition in which two distinct letters belong to the same
block must put every pair in the same block. Only singleton blocks
remain for a nontrivial comparison. The following calculation
determines an obstruction to using those blocks.

\begin{theorem}\label{li:jump}
Let $p\ge19$ be prime, let $E/\Q$ have $j(E)\ne0,1728$, and assume
the image on $\Omega=\mathbf P(E[p])$ is $\mathrm{PGL}_2(\F_p)$.
Write $L$ for the splitting field of the action and $M$ for the
field of definition of a line. Write $J=J_0(p)$, and for a quotient
$\pi:J\to A$ over $\Q$ put
\[
 z_D=\pi([(E,D)]-[\infty])\in A(L)\quad(D\in\Omega).
\]
If these points are not all equal, then
\[
 \operatorname{rank} A(M)-\operatorname{rank} A(\Q)\ge1,\qquad
 \operatorname{rank} A(L)-\operatorname{rank} A(\Q)\ge p.
\]
This applies to $A=J$ with the identity map for every such $p$.
At $p=31$ it applies to every nonzero quotient and the respective
lower bounds can be replaced by $2$ and $62$.
\end{theorem}

\begin{proof}
The genus formula for $X_0(p)$ gives
$g=(p+1)/12-e_2/4-e_3/3$, where the elliptic point counts
$e_2,e_3$ are each zero or two \cite[Ch.~3]{cmDS}.
In particular $g\ge1$ and $2g<p-1$. For the identity map the
$z_D$ are distinct. Indeed $\operatorname{Aut}(E)=\{\pm1\}$ fixes
every line, and equivalent distinct degree-one divisors would give
a degree-one map to the projective line.

Let $G=\operatorname{Gal}(L/\Q)$, and let $H$ be the subgroup of
$A(L)$ generated by all differences $z_D-z_{D'}$. For any ring $R$
write $V_R$ for the kernel of the sum of coordinates on $R[\Omega]$.
The group $H$ is a nonzero equivariant quotient of $V_\Z$.
Suppose $H$ is finite. Choose a prime $\ell\mid |H|$. Then
$W=H/\ell H$ is a nonzero quotient of $V_{\F_\ell}$, with
\[
 \dim_{\F_\ell}W=\dim_{\F_\ell}H[\ell]\le2\dim A\le2g<p-1 .
\]
The equality follows by counting the kernel and cokernel of
multiplication by $\ell$ on the finite group.

Identify $\Omega$ with $\F_p\cup\{\infty\}$ and denote the coordinate
vectors by $e_x$. The translations of $\F_p$ permute the basis
$b_x=e_x-e_\infty$ regularly. If $\ell\ne p$, the translation
group acts diagonally over $\overline{\F}_\ell$, and the dilations
$x\mapsto ax$ act transitively on its $p-1$ nontrivial characters.
The dimension bound forces the action of translations on $W$ to be
trivial. All $b_x$ then have the same image $w$. Inversion
$x\mapsto1/x$ sends $b_1$ to $b_1-b_0$, so sends $w$ to zero.
This contradicts $W\ne0$.

If $\ell=p$, every nonzero submodule of $V_{\F_p}$ has a nonzero
translation invariant, since a generating translation minus the
identity is nilpotent. The invariant line is spanned by
$\sum_x b_x=\sum_{D\in\Omega}e_D-e_\infty$, with $x$ ranging
over $\F_p$. Differences of its $G$-translates generate all of
$V_{\F_p}$. Thus $V_{\F_p}$ is simple and its only nonzero quotient
has dimension $p$, again a contradiction.

It follows that $H\otimes\Q$ is nonzero. The permutation module in
characteristic zero has a two-dimensional commuting algebra, since
a commuting matrix is constant on each of the two orbits on
$\Omega^2$. After removing the constant summand, semisimplicity
therefore gives an absolutely irreducible module $V_\Q$. Hence
$H\otimes\Q$ is a copy of $V_\Q$ in $A(L)\otimes\Q$. This copy
has no $G$-invariants and its fixed space for a point stabilizer has
dimension one, as that stabilizer has two orbits. Invariants after
tensoring with $\Q$ give the corresponding rational Mordell--Weil
spaces, by averaging over the finite group. This proves the bounds.

We give the extra calculation at $31$ to make the deduction independent
of the CM classification. Here $g=2$. With $q=e^{2\pi i z}$ set
\[
 \theta_1=\sum_{m,n\in\Z}q^{m^2+mn+8n^2},\qquad
 \theta_2=\sum_{m,n\in\Z}q^{2m^2+mn+4n^2},\qquad
 h=(\theta_1-\theta_2)/2.
\]
Both theta series have weight one, level $31$ and quadratic character
of discriminant $-31$ by the theta transformation formula
\cite[Corollary~4.9.5(3)]{liMiyake}. Their even Gram matrices
have determinant $31$ and their inverses multiplied by $31$ are even
integral. Their constant terms coincide at both cusps, at $\infty$
by inspection and at $0$ by Poisson summation since the determinants
are equal. Thus $h\theta_1-h^2,h^2$ are cusp forms of weight two
and trivial character. Their coefficients at indices $1,2,4$ are
$(1,0,-1)$ and $(0,1,1)$, respectively, by enumerating the two
forms up to four. They form a basis. The coefficient at index $j$
of $T_2 f$ is $a_{2j}(f)+2a_{j/2}(f)$, interpreting nonintegral
indices as zero. At $j=1,2$ this gives the matrix
$\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$.
In particular $\Q[T_2]=\Q(\sqrt5)$ acts on $J$ up to isogeny,
since differentials detect endomorphisms in characteristic zero.

By the Eichler--Shimura relation at two \cite[Chs.~6--8]{cmDS},
the Frobenius polynomial is
\[
 \prod_{a^2-a-1=0}(X^2-aX+2).
\]
An elliptic isogeny factor over $\Q$ would have good reduction at
two by the good reduction criterion, with Frobenius polynomial
$X^2-tX+2$ for an integer $t$. A common root $\beta$ would give
$t=\beta+2/\beta=a$, which is impossible. Thus $J$ is simple
over $\Q$ and every nonzero quotient is isogenous to $J$.
Isogenies preserve all the rational rank differences. Finally
$V_\Q$ occurs with multiplicity at least two in $J(L)\otimes\Q$.
Indeed its multiplicity space is a nonzero vector space over
$\Q[T_2]$ by postcomposition and $\operatorname{End}_G(V_\Q)=\Q$.
The two strengthened bounds follow.
\end{proof}

Thus for the references of Proposition~\ref{prog:full} at $31$,
rank stability fails even after replacing the Jacobian by a nonzero
rational quotient. At other primes a projection that identifies
all the $z_D$ is outside the hypothesis of Theorem~\ref{li:jump}.
The theorem concerns a particular rank-stability argument. It does
not obstruct descents that explicitly use positive rank.

\subsection{An unconditional exclusion for the Catalan reference}
Use the actual Cremona model, with label $864\mathrm b1$ in
\cite{liCremona},
\[
 C:\quad y^2=x^3-24x+48.
\]
It is the twist by $-2$ of $C_*$ in Proposition~\ref{prog:full}.
This choice fixes the local discriminant classes used in the
calculation. As before $D_F$ denotes the positive denominator of
$j(F)$ and $\Delta_F$ the signed minimal discriminant.

\begin{theorem}[A second fixed reference, with a finite computation]
\label{li:864}
Let $p>17$ be prime and $F/\Q$ an elliptic curve with
$C[p]\simeq F[p]$ and $C\not\sim_\Q F$. Then
\[
 D_F=T^p,\qquad N(F)=864\operatorname{rad}(T),\qquad
 \Delta_F=\epsilon 2^u3^v T^p ,
\]
where $\epsilon\in\{\pm1\}$, $u\ge5$, $v\ge3$, $(T,30030)=1$ and
$T>10^8$. In particular
\[
 D_F>10^{152},\qquad |\Delta_F|>66N(F)^{14}.
\]
\end{theorem}

\begin{proof}
The displayed model has $c_4=1152$,
$\Delta=-16(4(-24)^3+27\cdot48^2)=-2^{12}3^3$ and $j=-13824$.
Its conductor is $864=2^5 3^3$ \cite{liCremona}. At $2,3$ it is
potentially good. A new denominator prime $q$ for $F$ satisfies
$q\ge13$ by Theorem~\ref{sharp:main}. Thus $F$ too is potentially
good at $2,3$. The finite inertia comparison there preserves the
conductor exponents, as the kernels of reduction modulo $p$ on the
two Tate modules are pro-$p$ and the inertia groups have order
dividing $24$. Ogg's formula for the local conductor exponent,
$v_q(\Delta_F)+1$ minus the number of geometric components in the
special fibre of the minimal proper regular model
\cite[Ch.~IV]{sharpAdv}, gives $u\ge5$, $v\ge3$.

At $q\ge5$ the reference has good reduction. Away from $p$,
unramified $p$-torsion forces good reduction in the potentially
good case, and an unramified splitting character in the potentially
multiplicative case. At $p$ the same alternatives follow by the
local comparison in Theorem~\ref{sharp:main}. Thus every new bad
prime has multiplicative reduction with minimal discriminant
valuation $v_q(D_F)$ divisible by $p$. These observations give
the factorizations. At a prime $q\mid T$ write $t_q=a_q(C)$.
The local trace condition is
\begin{equation}\label{li:bad}
                  p\mid(q+1)^2-t_q^2 .
\end{equation}
Indeed, passing to simultaneous minimizing twists can at most
change both traces by the same sign at a prime where $C$ is good.
Here $t_{13}=-3$ by a sum of thirteen quadratic characters, so
the factors at thirteen are $11$ and $17$. This proves the required
coprimality. The case $T=1$ is excluded by
\cite[Theorem~1.3]{sharpCF}, as both conductors would be $864$.

It remains to check $2\le T\le10^8$. We describe all the filters,
including the last prime outside the small-prime sweep. For
$q\ge5$ put $\chi_q(0)=0$ and let $\chi_q$ be the quadratic
character on $\F_q^\times$. The reference trace is
\[
 t_q=-\sum_{x\in\F_q}\chi_q(x^3-24x+48).
\]
For $q\nmid T$, test whether the class of
$\epsilon 2^u3^v T^p$ modulo $(\F_q^\times)^{12}$ occurs among
the nonzero values $-16(4A^3+27B^2)$ for $A,B\in\F_q$ satisfying
\[
 -\sum_{x\in\F_q}\chi_q(x^3+Ax+B)\equiv t_q\pmod p .
\]
Necessity follows by reducing a minimal model of $F$ and passing
to short form. At $q=p$ the same trace congruence follows from
the ordinary unramified quotient or the supersingular zero trace
as in the good-prime comparison above. Only $u,v$ modulo twelve
are needed, so the sign and the two exponent residues give $288$
parameters. Test every one, even when the local restrictions at
two and three might exclude some.

For $p=19,23,29,31,37,41,43,47$ take all primes $5\le q\le997$
and impose \eqref{li:bad} at zero residues of $T$. For $p\ge53$
take all primes $5\le q\le157$. At good primes the congruence
becomes equality since $4\sqrt{157}<53$. We may use the four
representatives $53,55,59,61$ for the exponent modulo twelve.
For a zero residue of $T$ in this group reject $q\le37$ by
$(\sqrt{37}+1)^2<53$ and allow all $q\ge41$. This enlarges
the set under examination. In each case $2\le T\le10^8$ and
$(T,30030)=1$ leave $19\,180\,819$ integers before the trace tests.

The complete set surviving these tests, in the order
$(p,T,\epsilon,u\bmod12,v\bmod12)$, is
\[
                        (19,83563589,-1,5,1).
\]
The prime $Q=83563589$ is verified by trial division through
$\lfloor\sqrt Q\rfloor$. For a direct check of the last trace set
$r(a)=\#\{y\in\F_Q:y^2=a\}$. The final calculation gives
\[
 t_Q=Q-\sum_{x\in\F_Q}r(x^3-24x+48)=-10600,\qquad
 (Q+1-t_Q,Q+1+t_Q)\equiv(11,15)\pmod{19}.
\]
Since $Q\mid T$, this contradicts \eqref{li:bad}.

Finally $p\ge19$, $2^u3^v\ge864$ and
$\operatorname{rad}(T)\le T$ give $D_F>10^{152}$ and
\[
 \frac{|\Delta_F|}{N(F)^{14}}
 \ge\frac{T^{p-14}}{864^{13}}
 >\frac{10^{40}}{864^{13}}>66 .
\]
\end{proof}

Two programs reproduce this finite assertion in the directory
\texttt{li864/}. The C++ program \texttt{check864.cpp} chooses one
$B$ from each sixth-power orbit, including zero, and runs over every
$A$. Any short equation is reached by a scaling since the other
coefficient is unrestricted. It expands each admitted discriminant
by every twelfth power and intersects $288$-bit masks while scanning
the integers. The Python program \texttt{cross864.py} chooses $A$
modulo fourth powers and runs over all $B$. For comparison of
discriminant classes it raises residues to
$(q-1)/\gcd(12,q-1)$, whose kernel is the group of twelfth powers.
Starting from $1,5$ modulo six, it extends each allowed residue
$r\bmod m$ by each allowed $b\bmod q$ using
\[
                r+m\big((b-r)m^{-1}\bmod q\big).
\]
Once the product modulus exceeds $10^8$, each residue contributes
at most one integer. Subsequent steps filter those integers directly.
The final trace is checked by a square-root histogram in one program
and a quadratic-character array in the other. For this step the
quadratic term is reduced before multiplying by $x$, keeping the
products below $2Q^2+48<2^{63}$. Both computations use exact
integer tests. The order of filters in the first program affects
only the running time.

\subsection{A consequence for the generalized Fermat equation}
The denominator test also applies when the reference is specified
only up to twist. A conjugacy of the two projective representations
by an element of $\mathrm{PGL}_2(\F_p)$ lifts to an intertwiner up
to a scalar character. Both determinants are cyclotomic, so the
character has square one. A quadratic twist of the second curve
therefore gives a linear congruence and does not change the invariant.

\begin{cor}\label{li:fermat}
Suppose $x^2+y^3=z^p$ is a primitive integral solution with
$xyz\ne0$, $|z|>1$ and $p>17$ prime. If the Frey curve
$Y^2=X^3+3yX-2x$ has projective representation conjugate over
$\F_p$ to that of $864\mathrm b1$, then
\[
                   \gcd(z,30030)=1,\qquad |z|>10^8 .
\]
\end{cor}
\begin{proof}
For this choice of Frey curve \cite[(2.2)]{FNS} the invariant is
$1728y^3/z^p$. Primitivity implies $(y,z)=1$. The positive
denominator is $|z|^p/\gcd(1728,|z|^p)$. Every prime dividing $z$
occurs there, since even the exponents of $2,3$ in $1728$ are
only six and three. After the twist giving a linear congruence,
the Frey curve cannot be isogenous to $C$. Indeed it has a
nonintegral invariant, whereas potential good reduction everywhere
is preserved by isogeny by the good reduction criterion after
extension. Theorem~\ref{li:864} rules out every divisor of $30030$
in the denominator, in particular $2,3$. Thus the denominator
equals $|z|^p$ and $T=|z|$, proving the claim.
\end{proof}

This conclusion applies only to the indicated projective class.
The Catalan triple $(3,-2,1)$ has $|z|=1$ and lies outside the
corollary. Neither the corollary nor the discriminant inequality
excludes a partner with unbounded $T$.

\subsection{When a quotient detects a denominator}
\label{line:criterion}
We make the obstruction more precise by keeping track of the
cuspidal point in the quotient. Let $\pi:J_0(p)\to A$ be a
quotient over $\Q$ and put $c_A=\pi([0]-[\infty])$. Here $0$ and
$\infty$ are the rational cusps. We assume $c_A\ne0$.

\begin{prop}\label{line:rank}
Let $p\ge19$. For the field $M$ of a line of $E_0[p]$ one has
$\operatorname{rank} A(M)>\operatorname{rank} A(\Q)$.
For the field $M$ of a line of $C[p]$, suppose instead that
$\operatorname{rank} A(M)=\operatorname{rank} A(\Q)$. In this case
a nonisogenous partner of $C$ at $p$ must have
\[
       T=p^e>10^8,\qquad a_p(C)=\pm1,\qquad e\ge1.
\]
In particular this form of rank stability would imply the desired
isogeny at that prime whenever $a_p(C)\notin\{1,-1\}$.
\end{prop}
\begin{proof}
The cuspidal point is torsion. Indeed the quotient of modular
discriminants $\Delta(pz)/\Delta(z)$ is a rational function on
$X_0(p)$ with no zeros or poles off the cusps. The product expansion
at infinity gives order $p-1$ there, and the other cusp accounts
for the opposite order. Thus $(p-1)c_A=0$.

Let $B/\Q$ have full residual image at $p$ and nonintegral
invariant at an odd prime $q\ne p$. We claim that the projected
points in Theorem~\ref{li:jump} are not constant. The modular
curve and its Jacobian have good reduction at $q$, and so does
$A$, by the good reduction criterion. Reduction is injective on
$A(\Q_q)_{\rm tors}$ since $q>2$. For completeness, in formal
coordinates in the kernel of reduction, the formal logarithm has
linear term the identity. A homogeneous term of degree $r\ge2$
is obtained by integrating the invariant differentials along the
radial parameter, so its coefficients have valuation at least
$-v_q(r)$. On a vector of minimum valuation $s\ge1$ that term
has valuation at least $rs-v_q(r)>s$. Hence the logarithm is
injective on the kernel and this kernel is torsion-free.
In particular $c_A$ stays nonzero on reduction and after extension
of the residue field.

Over a finite extension $B$ is a Tate curve of parameter $w$.
The toric line gives a quotient with parameter $w^p$. The other
lines give parameters $\zeta_p^j w^{1/p}$. Thus the valuations
of the quotient invariant divided by that of the original are
$p$ and $1/p$, respectively. The Tate charts at the two cusps
give these two ratios in that order, as in
\cite[Lemma~2.1]{Li}. The reductions of the projected points
therefore include $0$ and the reduction of $c_A$. The distinction
is preserved by the quotient homomorphism on good models.
Theorem~\ref{li:jump} now forces the claimed increase in rank
over a line field of $B$.

Apply this first at $q=3$ to $B=E_0$, using
Proposition~\ref{prog:full}. For the other reference take $B=F$
with $F[p]\simeq C[p]$. The identification matches the line
fields up to conjugacy, so rank stability would exclude every
odd denominator prime other than $p$. Theorem~\ref{li:864} then
forces $T=p^e$. In \eqref{li:bad} take $q=p$. We obtain
$a_p(C)\equiv\pm1\bmod p$, and $2\sqrt p<p-1$ forces equality
with one of the two signs.
\end{proof}

At $31$, direct enumeration gives $a_{31}(C)=0$. Nevertheless
Theorem~\ref{li:jump} proves that every nonzero quotient already
has rank increase over the line field. Thus the hypothesis just
isolated fails there. The denominator sieve is useful in this
situation because it needs no rank stability.

\divisionhead{V}{Arithmetic inputs for the fixed-curve problem}

\section{From bounds on discriminants to the fixed-curve assertion}
\label{sec:szpiro}
There are two distinct uses of a Szpiro inequality. An unknown
exponent can yield an unspecified cutoff for a fixed curve.
Proving that the cutoff is seventeen by the present method needs
a numerical comparison as well.

\subsection{A numerical criterion for the reference curve}
For $1\le\kappa<19$ any nonisogenous partner in Theorem~\ref{A}
must satisfy
\begin{equation}\label{eq:sz}
 \frac{|\Delta_F|}{N_F^\kappa}
 \ge \frac{T^{p-\kappa}}{3675^{\kappa-1}}
 >\frac{10^{10(19-\kappa)}}{3675^{\kappa-1}} .
\end{equation}
\begin{proof}[Proof of Theorem~\ref{B}]
The first inequality follows from the same two bounds
$|\Delta_F|\ge3675T^p$ and $N_F\le3675T$ as before. The second
uses $T>10^{10}$ and $p\ge19$. The assumed upper bound gives a
contradiction. For $\kappa=7$ use
$4\cdot10^{98}3675^6<10^{120}$, and for $\kappa=14$ use the
integer comparison in the proof of Theorem~\ref{A}.
\end{proof}

In particular, the Szpiro ratio $\log|\Delta_F|/\log N_F$ of a
counterexample is strictly greater than
\[
 \frac{\log3675+190\log10}{\log3675+10\log10}
 =14.26919\ldots .
\]
Indeed the function $(c+19x)/(c+x)$ is increasing for $c>0$,
and we use $x=\log T$ and $c=\log3675$. This inequality concerns
the standard minimal discriminant, not the modified quantity
involving the maximum of $|c_4|^3$ and $|c_6|^2$.

More generally, if $|\Delta_F|\le K N_F^\kappa$ with known $K\ge1$
and $\kappa\ge1$ on the same class, then a sufficient prime cutoff
for $E_0$ is
\[
 \max\left\{17,\ \left\lceil\kappa+
 \frac{\log K+(\kappa-1)\log3675}{10\log10}\right\rceil\right\}.
\]
For a prime larger than this expression one has $p>\kappa$.
Rearranging the first inequality of \eqref{eq:sz}, which remains
valid for every $\kappa\ge1$, contradicts $T>10^{10}$.

\subsection{The qualitative result and its unconditional part}
For a fixed $E$ set
$L_E=\max(\{17\}\cup\{(\sqrt q+1)^2:q\mid N_E\}\cup
\{v_q(D_E):q\mid D_E\})$. The following argument makes explicit
the dependence on $E$ in the method of Kraus
\cite[Appendix~B, Proposition~B.1]{Bill}.
\begin{prop}\label{prop:kraus}
Fix $E/\Q$. If $E[p]\simeq F[p]$ for $p>L_E$, then
\[
 N_F=N_E R,\qquad R^p\mid D_F,\qquad
 R=\prod_{q\mid D_F,\ q\nmid D_E}q .
\]
At any prime dividing $R$, $p\le(\sqrt q+1)^2$.
\end{prop}
\begin{proof}
At a prime $q\mid D_E$ the inertia of $E[p]$ has a nontrivial
unipotent part after the splitting twist, since $p>v_q(D_E)$.
The other curve must also be potentially multiplicative, and
the splitting characters agree on inertia by comparing the
eigenvalues before twisting. For the original curves the conductor
exponents then agree. In detail, with an unramified splitting
character the exponent is one. With a ramified character $\xi$
there are no inertia invariants, and the wild restriction consists
of two copies of $\xi$ since the Tate unipotent part is tame.
The exponent is $2+2\operatorname{Swan}(\xi)$ on both sides,
including at two.

At any potentially good prime $q\ne p$ for $E$ where $F$ is also
potentially good the comparison of finite inertia in the proof of
Theorem~\ref{sharp:main} preserves the conductor. If $F$ is
potentially multiplicative, twist by its splitting character.
The result is good versus multiplicative, so
\eqref{sharp:local} forces $p\le(\sqrt q+1)^2$. In particular
$q\nmid N_E$ by the choice of $L_E$. Since $E$ itself is good,
the character is unramified and $F$ itself is multiplicative.
At $p$ the reference curve is good. Apply
Lemmas~\ref{sharp:inertia} and~\ref{sharp:kummer}. This accounts
for every possible new conductor prime, each with exponent one.
Their valuations in $D_F$ are divisible by $p$ by
\eqref{sharp:gcd}. The trace inequality also holds at $q=p$.
\end{proof}

For $R=1$ there are finitely many rational isomorphism classes of
conductor $N_E$ by Shafarevich finiteness
\cite[Ch.~IX, \S6]{sharpSil}. For each representative $F$ not
isogenous to $E$, some prime $q$ of common good reduction satisfies
$a_q(E)\ne a_q(F)$. Otherwise Chebotarev and semisimplicity would
identify the rational Tate modules, contradicting the isogeny
theorem \cite{Faltings}. A congruence at a prime $p$ implies
$p=q$ or $p\mid a_q(E)-a_q(F)$. Hence only finitely many primes
are possible for the whole finite list. Denote any upper bound on
these primes by $B_E$, using $1$ for an empty list.

\begin{cor}\label{cor:support}
For any fixed finite set of primes $S$, the assertion
$\mathrm{Fixed}(E)$ holds unconditionally when $F$ is restricted
by $\{q:q\mid D_F\}\subseteq S$. The cutoff may depend on $S$.
\end{cor}
\begin{proof}
Take the maximum of $L_E,B_E$ and the numbers $(\sqrt q+1)^2$ for
$q\in S$. Beyond this bound Proposition~\ref{prop:kraus} forces
$R=1$ and the preceding argument applies. No numerator or exponent
bound on the second invariant has been used.
\end{proof}

\begin{cor}[Kraus's conditional argument]\label{cor:weak}
Assume there are constants $K\ge1,\kappa\ge1$ with
$|\Delta_F|\le K N_F^\kappa$ for all elliptic curves $F/\Q$.
Then $\mathrm{Fixed}(E)$ holds for every $E/\Q$. It suffices to
assume this inequality for the prospective partners of $E$ with
$p>L_E$ and $R>1$, with constants allowed to depend on $E$.
\end{cor}
\begin{proof}
The denominator divides $|\Delta_F|$ by $j=c_4^3/\Delta_F$.
For $R>1$ Proposition~\ref{prop:kraus} gives
\[
 R^p\le D_F\le|\Delta_F|\le K N_E^\kappa R^\kappa.
\]
Thus $p\le\kappa+\log(KN_E^\kappa)/\log2$.
Taking the maximum with $B_E,L_E$ proves the assertion. The
dependence on $N_E$ and the finite conductor list prevents this
argument from proving a constant uniform in $E$.
\end{proof}
The usual Szpiro estimate with exponent $6+\varepsilon$ implies the
hypothesis by fixing one positive $\varepsilon$. This is the part
of the classical implication from $abc$ used in
\cite[Appendix~B]{Bill}. We do not use a numerical value for an
unspecified $abc$ constant. In particular Corollary~\ref{cor:weak}
does not establish the input to Theorem~\ref{B}.

\section{A primitive sum and explicit bounds for the reference curve}
\label{exabc:sec}

The factorization in \eqref{eq:shape} also gives an approach through
the ordinary radical of a sum of coprime integers. The normalization
matters. For instance, a common power of $5$ left in the three terms
would invalidate the application of a primitive radical bound.
Throughout this section we consider a nonisogenous partner of $E_0$
at a prime $p>17$. We retain the notation of \eqref{eq:shape} and use
only the lower bound $T>10^8$ unless a stronger bound is specified.
All logarithms without a subscript are natural.

\subsection{Removing the common factors}
Write $d_5=a$, $d_7=b$ and define
\[
 G=\prod_{q=5,7} q^{d_q},\quad
 L=\prod_{q=5,7}q^{\lceil d_q/3\rceil},\quad
 g=L^3/G,\quad X=c_4(F)/L,\quad Y=c_6(F)/\sqrt G .
\]
Here and below these products run over the two indicated primes.
Before the orientation test the four possibilities for $g$ are
$35,175,245,1225$. Proposition~\ref{audit:symplectic} leaves $35,175$.

\begin{lemma}\label{exabc:primitive}
The integers $X,Y$ are nonzero and
\begin{equation}\label{exabc:sum}
 gX^3-Y^2=\epsilon\,1728\cdot3^u T^p .
\end{equation}
The three terms are pairwise coprime. Their absolute values in
nondecreasing order $A,B,C$ therefore satisfy $A+B=C$ and
$\gcd(A,B)=1$. Put $R=\operatorname{rad}(ABC)$. Then
\begin{align}
 C&\ge 5184\,T^p,\qquad
 R\le 210\,g^{-1/3} T C^{5/6},\label{exabc:cost}\\
 \max\{|c_4(F)|^3,c_6(F)^2,1728|\Delta_F|\}&=GC,\qquad
 j(F)=\frac{1728gX^3}{gX^3-Y^2} .\label{exabc:j}
\end{align}
\end{lemma}
\begin{proof}
At $q=5,7$, potential good reduction and $3\nmid d_q$ give
$3v_q(c_4)>d_q$. The identity $c_4^3-c_6^2=1728\Delta_F$ gives
$2v_q(c_6)=d_q$. Thus $X,Y$ are integral and $Y$ is prime to $35$.
Dividing the identity by $G$ gives \eqref{exabc:sum}. The exponent
of $q$ in $g$ is one at $d_q=2$ and two at $d_q=10$.
At each prime dividing $3T$, multiplicative reduction implies
that $c_4$ is a unit. The same identity makes $c_6$ a unit there.
In particular neither invariant can vanish.

At two, $E_0$ has four points over $\F_2$. The trace congruence
at this good prime and the Hasse bound force $a_2(F)=-1$.
In a minimal integral equation for $F$, the coefficient $a_1$
must be odd. Indeed if its reduction were zero, nonsingularity
would force $a_3$ to be nonzero modulo two. Otherwise the partial
derivative in $y$ would vanish identically and the partial derivative
in $x$ would vanish at some geometric point of the affine curve.
With $a_3$ odd there would be zero or two choices of $y$ for
each $x\in\F_2$, giving an odd number of points including infinity.
This contradicts the count of four. Hence $b_2=a_1^2+4a_2$
in the Weierstrass formulas is odd, and so are $c_4,c_6$.
Here $a_2$ in the formula for $b_2$ denotes a coefficient, distinct
from the trace $a_2(F)$.

Any common prime factor of two terms of \eqref{exabc:sum} would
divide all three, hence $6T$. The unit checks exclude each such
prime. Taking absolute values of a signed three-term relation gives
the asserted positive sum. As $u\ge1$, its largest term is at least
$5184 T^p$. Also
\[
 R\le 6\cdot35\,\operatorname{rad}(T)|X|\,|Y|
 \le 210\,T(C/g)^{1/3} C^{1/2}.
\]
The equalities \eqref{exabc:j} follow by restoring $G$.
\end{proof}

\subsection{How small a radical would be necessary?}
Set $H=\log C$ and $W=\log R$. The ratio $W/H$ is the reciprocal
of the usual quality of the triple. The following bounds concern
every potential exception, with no height conjecture.

\begin{prop}\label{exabc:quality}
Suppose $T>B_0\ge10^8$. Then
\begin{align}
 \frac{W}{H}
 &<\frac56+
 \frac{\log(210/35^{1/3})+\log B_0}{\log5184+19\log B_0}
 <0.89632,\label{exabc:ratio}\\
 \frac{C}{R^{11/10}}
 &>\left(\frac{5184^5\,35^{22}B_0^{29}}{210^{66}}\right)^{1/60}.
 \label{exabc:154}
\end{align}
In particular $C>154 R^{11/10}$. Consequently a bound
$C\le154 R^{11/10}$ restricted to the primitive sums of the stated
shape with $T>10^8$ would prove the cutoff $17$ for $E_0$.
\end{prop}
\begin{proof}
In \eqref{exabc:cost} take logarithms, divide by $H$ and use
$H\ge\log5184+p\log T$. The fraction in \eqref{exabc:ratio}
decreases strictly with $\log B_0$ because
$5184<(210/35^{1/3})^{19}$. For the last inequality use
$0.89632-5/6=1181/18750$ and the integer comparison
\[
 210^{18750}<35^{6250}5184^{1181}(10^8)^{3689}.
\]
Next, raising the radical bound to the power $66$ gives
\[
 \frac{C^{60}}{R^{66}}\ge
 \frac{35^{22} C^5}{210^{66}T^{66}}
 \ge \frac{35^{22}5184^5 T^{5p-66}}{210^{66}}.
\]
Here $5p-66\ge29$ and $154^{60}210^{66}<35^{22}5184^5\,10^{232}$.
This proves both assertions.
\end{proof}

For clarity, the following table gives the integer part of the
right side of \eqref{exabc:154} for different proposed lower
bounds. Each entry $m$ is checked by comparing
$m^{60}210^{66}$ and $(m+1)^{60}210^{66}$ with the numerator.
A row applies only once its own lower bound has been proved.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$B_0$ & $10^8$ & $10^9$ & $10^{10}$ & $10^{11}$ & $10^{12}$\\
Integer part & $154$ & $469$ & $1427$ & $4344$ & $13221$\\
\bottomrule
\end{tabular}
\end{center}
Lemma~\ref{or:enumerate} proves the row $B_0=10^{10}$.
In particular $C>1427R^{11/10}$, so it suffices to prove the
restricted upper bound with constant $1427$ for $T>10^{10}$.
The last two columns show how the result would change if the
exclusion interval could be extended. An unspecified
multiplicative constant in $abc$ does not establish this numerical
value.

\subsection{Two different choices of the exponent in rational \texorpdfstring{$abc$}{abc}}
For $x>0$ put $\mathcal T_0(x)=x$ and
$\mathcal T_{j+1}(x)=2^{\mathcal T_j(x)}$.
The numerical input in this subsection consists of the two instances
$n=5,7$ of
\begin{equation}\label{exabc:input}
 C\le K_n R^{1+1/(n+1)},\qquad
 K_n=\mathcal T_3(12n+90).
\end{equation}
The rational statement of Alp\"oge, Anonymous and Claude
\cite{exabcAAC} specifies this inequality for coprime positive
sums at every natural number $n$. Its radical is the product over
the set of prime factors, so Lemma~\ref{exabc:primitive} supplies
exactly its required arguments. We distinguish the target file
from the separate solution modules checked in
\cite{exabcChecks}. Our deductions below are relative to
\eqref{exabc:input}. They have not been formalized here.

\begin{prop}[Conditional explicit bounds]\label{exabc:tower}
Assume \eqref{exabc:input} for $n=5,7$. If $T>B_0\ge10^8$, then
\begin{align}
 p&<42+\frac{36(\log2)\mathcal T_2(150)+42\log210-\log5184}
                    {\log B_0}
 <1.36\,\mathcal T_2(150),\label{exabc:p}\\
 C&<\mathcal T_3(175).\label{exabc:c}
\end{align}
These bounds leave only a finite search over all prospective
nonisogenous partners of $E_0$ and all primes $p>17$.
\end{prop}
\begin{proof}
At $n=5$ the exponent is $7/6$. Dropping $g^{-1/3}\le1$ gives
$C^{1/36}\le K_5(210T)^{7/6}$. Hence
\[
 (p-42)\log T\le36\log K_5+42\log210-\log5184.
\]
The right hand side is positive and $\log K_5=(\log2)\mathcal T_2(150)$.
This proves the first bound even if $p\le42$. For the rounding,
the inequality
$2^{1000}<10^{302}$ gives $36\log2/(8\log10)<1.359$.
The remaining additive terms are less than $58$ and
$\mathcal T_2(150)>58000$.

For a height bound the first estimate alone loses control at $p\le42$.
At $n=7$, using $T\le C^{1/19}$ instead gives
\[
 C\le K_7\,210^{9/8} C^{(5/6+1/19)9/8}
       =K_7\,210^{9/8} C^{303/304}.
\]
It follows that $C\le K_7^{304}210^{342}<K_7^{305}$.
As $305<\mathcal T_2(174)$ and
$\mathcal T_2(175)=\mathcal T_2(174)^2$, this proves \eqref{exabc:c}.

By \eqref{exabc:j}, $|c_4|^3,c_6^2\le35^{10} C$.
A finite list of integral pairs therefore contains the invariants of
every partner. Each pair with $c_4^3\ne c_6^2$ gives a single rational
isomorphism class via $y^2=x^3-(c_4/48)x-c_6/864$.
The isogeny test can use equality of conductors in this particular
list after retaining the required shape, since $T>1$ forces
$N_F\ne N_{E_0}$. For the torsion test take the compositum of the
splitting fields of the two full torsion schemes, compute the actions
on the finite point sets and check the possible linear bijections.
This explains finiteness and decidability. The ranges in
\eqref{exabc:p}--\eqref{exabc:c} preclude a practical enumeration.
\end{proof}

\subsection{A separate specialization of the number-field Szpiro input}
A different target, \texttt{SzpiroConjecture.OverField}
\cite{exabcSz}, also gives a bound for each fixed curve. To check
the comparison with the classical invariants, let $D/\Q$ be an
elliptic curve. At a prime $\ell$ the formal minimum is taken over
integral models at $\ell$ obtained by rational changes of variables.
A global minimal model realizes the local minimum and no such change
can lower it. For an integral discriminant of valuation $v$, the
least $n\ge0$ for which $\ell^{n+1}$ fails to divide it is precisely
$v$. The resulting log-minimum equals $\log|\Delta_D|$ because the
field degree is one and the prime norm is $\ell$. The formal
conductor exponent is zero at good reduction, one at multiplicative
reduction by the unit test on $c_4$, and two at additive reduction.
It omits the wild contribution, hence the formal logarithmic
conductor is at most $\log N_D$.

In the target take field degree $d=1$ and parameter $m=0$. The
field discriminant term vanishes. The index $36m+40$ is $40$, the
tower height $100(d+1)$ is $200$ and its final argument is $41$.
Consequently this input gives
\[
 \log|\Delta_D|\le 7\log N_D+7\mathcal T_{200}(41)+72.
\]
This is sufficient for the qualitative fixed-curve argument of
Kraus \cite[Appendix~B]{Bill}. For $E_0$ it gives
\[
 p<7+\frac{7\mathcal T_{200}(41)+72+6\log3675}{\log B_0}
\]
by $3675T^p\le|\Delta_F|$ and $N_F\le3675T$. This specialization
uses only the field statement in project 05 \cite{brCheck}.
The distinct rational target checked in project 10
\cite{exabcChecks} is unnecessary here.

\subsection{Effective bounds from the two Witt calculations}
For comparison, one can use a single ordinary radical deficit
$\delta=0.10368$. Proposition~\ref{exabc:quality} gives
$W<(1-\delta)H$. We give the resulting arguments of the towers
because the tower height alone conceals the difference in scale.

\begin{prop}[Two alternative external inputs]\label{exabc:witt}
Assume the radical estimate of Yao \cite[Theorem~1.2, row J]{exabcYao}.
Then $C<\mathcal T_4(3695)$. If instead one assumes the ordinary
radical estimate of \cite[Theorems~A and 55.4]{exabcWitt}, then
$C<\mathcal T_4(1301)$. Neither estimate requires
\eqref{exabc:input} as an additional hypothesis.
\end{prop}
\begin{proof}
In row J take $s=2^{41}$, $k=2^{2s^{90}}$ and
$L_s=\exp(1000k^{10})$. The stated estimate says that
$H\ge L_s$ implies $W>(1-3.116/(\log s+2))H$.
As $\log2>0.69$, the deficit on the right is less than $0.10368$.
Thus $H<L_s$. To compare towers use
\[
 \log_2\log_2 C<\log_2(2H)
    <1+2000\cdot2^{20\cdot 2^{3690}}
    <2^{\,2^{3695}}.
\]
The last step uses $20\cdot2^{3690}+12<2^{3695}$.
Row J uses the extra counting argument identified in
\cite[\S20]{exabcYao}. The power-sum theorem for Beal's equation
in that paper does not apply directly to \eqref{exabc:sum}.

For the second estimate, the allowed length is the smaller of two
integers. The second branch gives
\[
 s_\delta\le\left\lceil\max\{10^{10},
           \exp(2.53584/\delta-1.28)\}\right\rceil
 \le S=11\,650\,000\,000 .
\]
Indeed $2.53584/\delta-1.28=13907/600=:x$.
For $P(z)=\sum_{j=0}^{100}z^j/j!$, direct rational arithmetic gives
\[
 P(x)+2x^{101}/101!<S<P(233/10).
\]
The first omitted term controls the tail with factor two, as all
subsequent ratios are at most $x/102<1/2$. Thus $\log S<23.3$.
The estimate applied at $W\le(1-\delta)H$ gives
$C<\mathcal T_3(B_{\rm ord})$ with
\[
 B_{\rm ord}=48\cdot10^{68}s_\delta^{31}
       (\log s_\delta+2.70)^6\log s_\delta
 \le48\cdot10^{68}S^{31}26^6\cdot24<2^{1301}.
\]
Using $\mathcal T_3(2^x)=\mathcal T_4(x)$ proves the assertion.
\end{proof}

The second estimate uses the global radical inequality of the cited
work. It depends on the generic span, polarization, packet,
transport and price inputs described there, as well as its modified
construction. Checking local ranks alone does not verify these
inputs. The comparison above is conditional on the respective
estimates and uses the same normalization of $C,R$ for each.

Eto \cite[\S7]{exabcEto} reports independent checks of the classical
$abc$ formalization and discusses its distinction from the effective
development. An existence statement for a constant supplies no test
that its value at exponent $11/10$ is at most $1427$ on the required
triples. Zhang and Xuan \cite[Theorem~B]{exabcZX} address a different
input, a height bound in terms of the dense bit length of an
absolutely irreducible plane equation of geometric genus at least
two. Fixing the right side of \eqref{exabc:sum} gives a smooth
projective cubic after homogenization, of genus one. Indeed at
infinity the only point is $[0:1:0]$ and the derivative in the
homogenizing coordinate there is nonzero. In the affine chart both
partial derivatives can vanish only at the origin, which is off
the curve. Varying $T$ with the other parameters fixed gives an
equation in three variables. An application to a plane model of
a modular twist at fixed $p$ would also require control as $p$
varies. These distinctions explain why the explicit primitive sum
is used here in place of a uniform plane-curve estimate.

\section{A radical estimate for every prescribed first curve}
\label{genabc:sec}
The primitive sum for $E_0$ uses its exact conductor and its actual
discriminant. A different normalization works for an arbitrary
reference. It makes the dependence on the first conductor visible
and gives a short way to compare two effective hypotheses.

\begin{theorem}[A bound with only one conductor]\label{genabc:theorem}
Suppose $E,F$ are rational elliptic curves and
$E[n]\simeq F[n]$, where $n>1$ has no prime factor below $19$.
Write $j(F)/1728=a/b$ with $(a,b)=1$, $b>0$, and put
\[
 B=\max\{|a|,b,|a-b|\},\qquad S_E=\operatorname{rad}(6M_E).
\]
If $a(a-b)\ne0$, then unconditionally
\begin{equation}\label{genabc:raw}
       \operatorname{rad}(|ab(a-b)|)
         \le S_E |a|^{1/3} b^{1/n}|a-b|^{1/2}
         \le S_E B^{5/6+1/n}.
\end{equation}
Suppose that for the primitive positive sums obtained in this way
one has $c\le K\operatorname{rad}(a'b'c)^\lambda$ for
$a'+b'=c$ with positive summands, with $K\ge1$ and
$1\le\lambda<1/(5/6+1/n)$. Then in the notation for the invariant,
\begin{equation}\label{genabc:any}
 B \le (K S_E^\lambda)^{1/(1-\lambda(5/6+1/n))}.
\end{equation}
In particular the single instance $n'=7$ of
\eqref{exabc:input}, with $K_7=\mathcal T_3(174)$, suffices for
the common estimate
\begin{equation}\label{genabc:304}
                 B\le K_7^{304} S_E^{342}
\end{equation}
for every $n$ under consideration, including the two special invariants.
All these estimates also hold for a projective congruence
modulo such an $n$, allowing the scalar characters to differ
between primary components.
\end{theorem}
\begin{proof}
Twist simultaneously as in Theorem~\ref{sharp:main}. This changes
neither invariant. Fix $q\nmid 6M_E$. The first twist has good
reduction. If $q\mid b$, then $q\mid D_F$ and
$v_q(b)=v_q(D_F)$ since $1728$ is a unit. By
\eqref{sharp:gcd}, $n\mid v_q(b)$, with $a$ and $a-b$ units.
If $q\nmid b$, neither denominator has a factor $q$. By
\eqref{sharp:cond} the second twist has good reduction too.
The two formulas
\[
 \frac{a}{b}=\frac{c_4^3}{1728\Delta},\qquad
 \frac{a-b}{b}=\frac{c_6^2}{1728\Delta}
\]
on this good model show that $3\mid v_q(a)$ and
$2\mid v_q(a-b)$. Each prime outside the support of $S_E$ is
therefore paid for by the indicated fractional powers. A prime
in that support costs at most itself. Multiplication proves
\eqref{genabc:raw}.

The three integers $a,b,a-b$ are pairwise coprime. Upon taking
absolute values the largest of the three is the sum of the other
two. Apply the proposed inequality to this positive sum. Its
largest term is exactly the invariant height $B$ defined above.
Thus $B^{1-\lambda(5/6+1/n)}\le K S_E^\lambda$. The exponent is
positive by hypothesis. In particular
\[
 1-\tfrac98(\tfrac56+\tfrac1{19})=\tfrac1{304},
 \qquad (9/8)304=342.
\]
For $j(F)=0,1728$ the height $B$ equals one.

For the projective assertion, fix $p^e\Vert n$. Equality of
determinants forces the scalar character in this component
to have square one. Since $p$ is odd, an element $x$ with
$p^e\mid(x-1)(x+1)$ satisfies $x\equiv1$ or $-1\bmod p^e$.
A quadratic twist of $F$ therefore gives a linear congruence at
$p^e$. This changes neither invariant, and the first curve in
the comparison remains $E$. For each $q\nmid6M_E$ with $q\mid b$
we obtain $p^e\mid v_q(b)$ for every $p^e\Vert n$. Pairwise
coprimality then gives $n\mid v_q(b)$. At $q\nmid6M_Eb$ one
primary component suffices to obtain a good twist of the second
curve and hence the required divisibilities by three and two.
This proves \eqref{genabc:raw} in full, without identifying the
twists across different primes.
\end{proof}

\subsection{Charging only the missing powers to the first invariant}

A direct conversion of the conductor bound to a height bound has
a considerable loss. Write $j(E)/1728=a'/b'$ in lowest terms with
$b'>0$, and put $B_E'=\max(|a'|,b',|a'-b'|)$. Suppose $j(E)$
is neither $0$ nor $1728$. For $t=a'/(a'-b')$ the curve
$y^2=x^3-3tx-2t$ has invariant $j(E)$ and discriminant
$1728t^2(t-1)$. It is a quadratic twist of $E$, with good
reduction away from the support of $6a'b'(a'-b')$. Local
minimization hence gives $S_E\le6(B_E')^3$. Using this inequality
in \eqref{genabc:304} would give exponent $1026$ on $B_E'$.
We can use the three coordinates of the first invariant separately.

\begin{cor}[Effective comparison of the two invariants]\label{genabc:ratio}
Suppose $E,F$ satisfy the linear or projective congruence of
Theorem~\ref{genabc:theorem}, with $j(E)\notin\{0,1728\}$.
When $a(a-b)\ne0$, for every real $t$ with $19\le t\le n$ one
has unconditionally
\[
 \begin{aligned}
 \operatorname{rad}(|ab(a-b)|)
 &\le 6\, |a'|^{2/3}(b')^{1-1/t}|a'-b'|^{1/2}
           |a|^{1/3} b^{1/t}|a-b|^{1/2}\\
 &\le 6 (B_E')^{13/6-1/t} B^{5/6+1/t}.
 \end{aligned}
\]
Under the single $n'=7$ input of Theorem~\ref{genabc:theorem},
including when the second invariant is special, this gives
\[
                  B\le 6^{342} K_7^{304} (B_E')^{723}.
\]
When both invariants are nonspecial the reverse comparison with
$B$ and $B_E'$ exchanged holds as well.
\end{cor}
\begin{proof}
First suppose $a(a-b)\ne0$. Since $a,b,a-b$ are pairwise coprime,
every prime $q\ge5$ in their product occurs in exactly one of the
three factors. At such a prime $1728$ is a unit. Accordingly the
valuations of $a,b,a-b$ coincide with those of $X_F,D_F,Y_F$,
respectively, in the notation of
Section~\ref{sharp:classesforcomparison}. The same holds for $E$.
To apply Theorem~\ref{sharp:shapeclasses}, take any one prime
divisor of $n$. Its hypotheses concern only projective equivalence.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item If $q\mid a$ and $v_q(a)\ge3$, the factor $|a|^{1/3}$
already contributes at least $q$. If $v_q(a)=1$ or $2$, then
$3\nmid v_q(a')$, so $q\mid a'$. The exponent contributed by
$|a'|^{2/3}|a|^{1/3}$ is at least $2/3+1/3=1$.
\item If $q\mid b$ and $v_q(b)\ge t$, the factor $b^{1/t}$
suffices. Otherwise $0<v_q(b)<t\le n$. Were $q\nmid b'$, the
denominator comparison \eqref{sharp:gcd} would force
$n\mid v_q(b)$. For a projective congruence apply that comparison
at each primary component, as above. Thus $q\mid b'$, and the
combined exponent from the denominators is at least
$(1-1/t)+1/t=1$.
\item If $q\mid a-b$ and $v_q(a-b)\ge2$, its square root
suffices. In the remaining case the parity comparison forces
$v_q(a'-b')$ odd, and the two square roots together contribute
at least $q$.
\end{enumerate}
The primes two and three cost at most six in all. Multiplying
these estimates proves the first assertion.

For the uniform exponent put $t=19$. The two exponents on $B_E'$
and $B$ are then $241/114$ and $101/114$, respectively. The
largest term of the primitive sum is $B$, so the specified
arithmetic input gives
\[
 B^{1-(9/8)(101/114)}
     \le K_7\,6^{9/8}(B_E')^{(9/8)(241/114)}.
\]
The exponent on the left is $1/304$, and
$304\cdot(9/8)\cdot(241/114)=723$. For the two special values
of $j(F)$ use $B=1$. Exchange $E,F$ to obtain the reverse
comparison when permitted.
\end{proof}

\begin{cor}[One explicit arithmetic input for a fixed decision]
\label{genabc:decide}
Under the instance $n'=7$ just specified, for each given rational
elliptic curve $E$ it is decidable by a finite procedure whether
$\mathrm{Sharp}(E)$ holds. In fact both lists of exceptional
pairs and levels specified in Corollary~\ref{cor:zyfinite}
are finite and effectively computable under this sole input.
\end{cor}
\begin{proof}
Replace $S_E$ by $6N_E$ in \eqref{genabc:304}. This gives an
integer bound for the reduced coordinates, with no need to find
a minimizing twist. Apply the twist enumeration, isogeny search
and finite torsion comparison proved in
Corollary~\ref{cor:zyfinite} below, starting with this integer bound.
The Jacobian hypothesis is used there only to construct the
initial bound on the two coordinates. The remaining steps apply
to any such bound, including the one just obtained.
\end{proof}

The numerical distinction is considerable. For $E_0$ one has
$S_{E_0}\le210$, and for $864\mathrm b1$ one has $S_E\le6$.
The power $304$ in \eqref{genabc:304} is a consequence of the
small positive margin at $19$. At a different level the exponent
in \eqref{genabc:any} keeps the larger margin. No computation over
either of the resulting height intervals is asserted.

\subsection{Which part of the external check is needed?}
For this argument the entire arithmetic dependency can be specified
on positive integers. The definition of the radical in
\cite{exabcAAC} uses the finite set of prime factors of the product,
and the parameters in the bound are ordinary real powers of
positive numbers. The $n'=7$ instance means exponent $1+1/8$,
tower height three and top argument $12\cdot7+90=174$.
There is no conversion from a height on a stack or from a relative
discriminant. The published statement file defines the challenge.
Sutherland's record for project 11 \cite{exabcChecks} identifies
a separately checked proof of the target
\texttt{AbcInequalityRationals.Statement} in the solution modules.
The distinction matters because the statement file by itself
contains an unproved target. Accepting the checked theorem with
these definitions supplies precisely the arithmetic input of
Corollary~\ref{genabc:decide}. The calculation here is a handwritten
deduction. The verification of the external target does not verify
our deduction or run the finite procedure.

\section{A fixed-curve decision under a restricted integer Jacobian estimate}
\label{sec:zy}

We give a direct reduction to an arithmetic inequality on six maps of
eight variables. The result controls the height of the second invariant
for \emph{each} prime above seventeen. The price is dependence on the
first curve. The separate uniform prime bound of Zhang and Yang
\cite[Theorem~1.1]{ZY} allows the two curves to vary but leaves a finite
interval of primes with no height restriction from its statement.
We use their arithmetic starting point and the idea of adjoining
scaled variables to exploit divisibility \cite[Proposition~4.1]{ZY}.
We prove the restricted reduction here without invoking that proposition
or their results about theta functions.

\subsection{The arithmetic input and its exact normalization}

Write $f^{[m]}$ for $m$-fold composition and
$\mathcal E(t)=\exp^{[100]}(t)$. All logarithms are natural. Normalize
the absolute values of $\Q$ by $|q|_q=q^{-1}$ and the ordinary absolute
value at infinity. Use $h_c(P)$ for the logarithm of the largest absolute
coefficient of an integral polynomial $P$, with $h_c(0)=-\infty$.

\smallskip\noindent
\textbf{Integer Jacobian hypothesis (IJ).}
Here is the input of \cite[Hypothesis~2.1]{ZY}. Take real $b_0\ge10$,
$c\ge1$ and $H_0\ge\mathcal E(b_0+c)$. Use an integer vector $z$ of
length $1\le r\le b_0$ and a list of $1\le s\le b_0$ maps
$Y_\alpha=(N_{\alpha i}/Z)_{1\le i\le r}$ in $r$ variables. All
$N_{\alpha i},Z$ are integral polynomials of total degree at most
$b_0$ and $h_c$ at most $H_0/\mathcal E(b_0+c)$. Put
$D_\alpha=\det(\partial_j(Y_\alpha)_i)_{i,j}$. Impose these conditions.
\begin{enumerate}
\item $Z(z)\ne0$, $D_\alpha(z)\ne0$ and all outputs are nonzero integers.
\item All input and output coordinates have modulus at most $\exp(H_0)$.
\item Every nonzero integral polynomial $P$ with
$\deg P\le\mathcal E(b_0)$ and $h_c(P)\le H_0/c$ satisfies $P(z)\ne0$.
\end{enumerate}
For any selection of one index $\alpha_v$ per place of $\Q$, require
\begin{equation}\label{eq:zyIJ}
 \sum_v \log|D_{\alpha_v}(z)|_v
 -\sum_{i=1}^{r}\log |(Y_{\alpha_\infty})_i(z)|
 \le H_0/b_0 .
\end{equation}
The first sum has finite support. A constant choice of index gives
zero for this sum, by the product formula. The ability to change
the choice with $v$ is essential.

The declaration \texttt{Integer\allowbreak Jacobian\allowbreak Bound} fixes the iteration
count in \texttt{Integer\allowbreak Jacobian\allowbreak Estimate} at $100$ \cite{exzyLean}.
To compare its determinant convention, write
$M_{ij}=Z\partial_jN_{\alpha i}-N_{\alpha i}\partial_j Z$.
Then $\det M(z)=Z(z)^{2r}D_\alpha(z)$. The added terms sum to zero
because the same denominator serves every map. With the usual
normalization of place weights over $\Q$, the weighted mean in
the declaration reduces to the place sum in \eqref{eq:zyIJ}.
The file defining \texttt{integer\_jacobian\_bound} invokes a chart
bound, a gluing argument and an arithmetic obstruction. This identifies
the intended formal input. The
\href{https://math.mit.edu/~drew/vojta/logs/replay-results.txt}{Lean}
and \href{https://math.mit.edu/~drew/vojta/logs/l4l-results.txt}{lean4lean}
logs of \href{https://math.mit.edu/~drew/vojta/}{Sutherland's checks}
both record a successful replay of the specific module
\texttt{EffectiveVojta.\allowbreak Jacobian.\allowbreak IntegerBound}.
The separate comparator failure reported there concerns auxiliary
proof terms of the Vojta challenges. A kernel replay does not check the
mathematical interpretation of a declaration.
We have not replayed the imported proof
environment or formalized the specialization to elliptic curves.
We treat \eqref{eq:zyIJ} explicitly as a hypothesis.

\subsection{Six maps and a quantitative avoidance lemma}

To give the numerical threshold by integer operations, let
\begin{equation}\label{eq:zythreshold}
 \begin{aligned}
 G(t)&=4^t,& d&=G^{[100]}(300),& m&=(d+1)^8,\\
 c&=10^9m,& H_*&=G^{[100]}(300+c),& \eta&=10^{-5}.
 \end{aligned}
\end{equation}
Since $4^t\ge e^t$ for $t\ge0$, the two integer iterates dominate
the corresponding iterates of $\exp$.

Take the three forms $L_1=X$, $L_2=Y$, $L_3=X-Y$. Choose
\[
 k_1=3,\qquad k_2\in\{10\}\cup\{p:19\le p<200,\ p\text{ prime}\},
 \qquad k_3=2.
\]
The variables are $X,Y,T_1,U_1,T_2,U_2,T_3,U_3$. Every map fixes
the last six. For the first two outputs take the three pairs
$(L_i,L_j)$ with $i<j$ and the three pairs
\begin{equation}\label{eq:zycharts}
 \bigl(L_i(U_i/T_i)^{k_i},L_{i+1}\bigr)
 \qquad(1\le i\le3,\ L_4=L_1).
\end{equation}
Their determinants are respectively $\pm1$ and
$\pm(U_i/T_i)^{k_i}$, by the triangular block form and the
unimodularity of every pair of forms. The common denominator
$Z=\prod_i T_i^{k_i}$ has degree at most $204$.
Multiplication by $Z$ gives numerators of degree at most $205$,
with all coefficients in $\{0,1,-1\}$.

\smallskip\noindent
\textbf{Restricted hypothesis $(\mathrm{IJ}_8)$.}
We need \eqref{eq:zyIJ} only for these six maps for each indicated
$k_2$, $b_0=300$, $c$ as in \eqref{eq:zythreshold} and $H_0=2H$
with $H\ge H_*$. We retain all three conditions above.
In particular (IJ) implies $(\mathrm{IJ}_8)$.

\begin{lemma}\label{lem:zyavoid}
Let $a,b$ be coprime integers with $b>0$, and put
\[
 (a_1,a_2,a_3)=(a,b,a-b),\qquad
 H=\log\max_i|a_i|.
\]
Suppose $a_1a_2a_3\ne0$ and $H\ge H_*$. Choose positive integers
$g_i$ with $g_i^{k_i}\mid a_i$. There exist positive integers
$\mu,\sigma_i,\lambda_i\le\exp(\eta H)$ for which the point
\begin{equation}\label{eq:zypoint}
 X=\mu a,\quad Y=\mu b,\qquad
 T_i=g_i\sigma_i,\quad U_i=\sigma_i\lambda_i
\end{equation}
meets all input conditions of $(\mathrm{IJ}_8)$.
\end{lemma}
\begin{proof}
Every choice in this box gives $Z\ne0$ and all determinants nonzero.
In \eqref{eq:zycharts} the scaled coordinate is
$\mu(a_i/g_i^{k_i})\lambda_i^{k_i}$, a nonzero integer. Its
logarithmic modulus is at most $H+200\eta H<2H$.
The same bound holds for the unscaled coordinates and the inputs,
since $\log g_i\le H/k_i$. The coefficient bounds follow from the
displayed degree and coefficient calculation.

It remains to achieve polynomial avoidance. Use the stronger degree
test $d$. A nonzero integral test polynomial $P$ with $h_c(P)\le2H/c$
can be written
\[
 P=\sum_{\alpha,\beta,l} P_{\alpha,\beta,l}(X,Y)
       \prod_{i=1}^3 T_i^{\alpha_i}U_i^{\beta_i},
\]
where $P_{\alpha,\beta,l}$ is homogeneous of degree $l$.
A nonzero coefficient polynomial of this kind is nonzero at $(a,b)$.
Indeed its dehomogenization at $Y=1$ is nonzero with coefficient
bound $\exp(2H/c)$. A nonzero rational root $a/b$ in lowest terms
would satisfy $\max(|a|,b)\le\exp(2H/c)$ by removing powers of $X$
and applying the rational root theorem. This contradicts
$\max(|a|,b)\ge e^H/2$. After substitution, different triples
$(\alpha,\beta,l)$ give different monomials
$\mu^l\prod_i\sigma_i^{\alpha_i+\beta_i}\lambda_i^{\beta_i}$
with an additional scalar $\prod_i g_i^{\alpha_i}$. Thus the
substituted polynomial in seven parameters is nonzero of degree at
most $2d$.

There are at most $(3e^{2H/c})^m$ tests by counting coefficients.
Write $W=\lfloor e^{\eta H}\rfloor$. A nonzero polynomial of degree
$D$ on the seven-dimensional grid $\{1,\ldots,W\}^7$ vanishes at
most $DW^6$ times. Indeed in the last variable of degree $s$ the
leading coefficient has degree at most $D-s$. By induction its
zero set contributes at most $(D-s)W^6$ choices and the other
fibres contribute at most $sW^6$, starting with the univariate root
bound. The logarithm of the union bound for the excluded fraction is
at most
\[
 \log(4d)+m\log3+2mH/c-\eta H<0 .
\]
Here $W\ge e^{\eta H}/2$, $\log(4d)\le m$, $H\ge c=10^9m$ and
$1+\log3+2<5$. Some point therefore passes all the tests.
\end{proof}

\subsection{From divisibility to an upper bound for both coordinates}

The next estimate explains why the local information is sufficient.
A large power contributes through a single determinant at each
prime even when its base has many prime factors.

\begin{lemma}\label{lem:zydeficit}
Assume $(\mathrm{IJ}_8)$. For the data of Lemma~\ref{lem:zyavoid},
\[
 H-\sum_{i=1}^3\bigl(\log |a_i|-(k_i-1)\log g_i\bigr)
 \ \le\ H/150+215\eta H .
\]
\end{lemma}
\begin{proof}
The $a_i$ are pairwise coprime, and so are the $g_i$.
Take a point from Lemma~\ref{lem:zyavoid}. At each $q\mid g_i$
choose the scaled map indexed by $i$. At all other finite places
choose an unscaled map. The finite sum in \eqref{eq:zyIJ} is at least
\[
 \sum_i k_i\bigl(\log g_i-\log\lambda_i\bigr),
\]
since $\sum_{q\mid g_i}v_q(\lambda_i)\log q\le\log\lambda_i$.
At infinity choose the unscaled pair omitting a largest $|a_i|$.
The logarithm of the absolute determinant is zero. The remaining
archimedean contribution is
\[
 H-\sum_i\log |a_i|-2\log\mu
 -\sum_i(\log g_i+2\log\sigma_i+\log\lambda_i).
\]
Together the auxiliary parameters cost at most
$(2+6+\sum_i(k_i+1))\eta H\le215\eta H$.
Apply \eqref{eq:zyIJ} with $H_0/b_0=H/150$.
\end{proof}

\begin{theorem}[Conditional height bound for every prime above seventeen]
\label{thm:zyfixed}
Assume $(\mathrm{IJ}_8)$. Suppose $E,F$ are elliptic curves over
$\Q$ and $E[p]\simeq F[p]$ for a prime $p>17$.
Write $j(F)/1728=a/b$ in lowest terms with $b>0$. Then
\begin{equation}\label{eq:zyheight}
 H=\log\max(|a|,b,|a-b|)
 <\max\{H_*,20000\log\operatorname{rad}(6M_E)\}.
\end{equation}
Here $M_E$ is the minimum conductor among rational quadratic twists.
The statement also holds after exchanging $E$ and $F$.
\end{theorem}
\begin{proof}
For $j(F)=0,1728$ the height is zero. Otherwise suppose the bound
fails and put $\Sigma=\{q:q\mid6M_E\}$,
$\sigma=\sum_{q\in\Sigma}\log q$. Use the minimizing pair of
Theorem~\ref{sharp:main}. This leaves both invariants unchanged.
At $q\notin\Sigma$ the first member has good reduction.
If $q\nmid b$, then $j(F)$ is integral there and the second
minimizing twist also has good reduction by \eqref{sharp:cond}.
The identities $j=c_4^3/\Delta$ and $j-1728=c_6^2/\Delta$ on
a good model yield
\[
 3\mid v_q(a_1),\qquad 2\mid v_q(a_3).
\]
If $q\mid b$, these two valuations are zero and
$p\mid v_q(b)$ by \eqref{sharp:gcd}, including the case $q=p$.
In particular $\sum_{q\notin\Sigma,\ q\mid b}\log q\le H/p$.

Take $k_2=p$ for $p<200$, and $k_2=10$ for $p\ge200$.
Set $g_i=\prod_q q^{\lfloor v_q(a_i)/k_i\rfloor}$ and
$r_{iq}=v_q(a_i)-k_i v_q(g_i)$. Then
\begin{equation}\label{eq:zycost}
 \log |a_i|-(k_i-1)\log g_i
 =\frac{\log |a_i|}{k_i}
   +\frac{k_i-1}{k_i}\sum_q r_{iq}\log q .
\end{equation}
The first terms sum to at most $(1/3+1/10+1/2)H=14H/15$.
On $\Sigma$ the second terms sum to at most $200\sigma$ since
\[
 \sum_i (k_i-1)^2/k_i
 \le 4/3+198^2/199+1/2<200 .
\]
Off $\Sigma$ the only possible remainder occurs for $i=2$,
$p\ge200$ and $q\mid b$. Its total cost is at most
$(81/10)H/p\le81H/2000$. Lemma~\ref{lem:zydeficit} now implies
\[
 \left(\frac{1}{15}-\frac{81}{2000}-\frac{200}{20000}
                  -215\eta\right)H\le H/150 ,
\]
which is impossible since the coefficient on the left exceeds $1/150$.
\end{proof}

For a rational invariant $j$ let $\mathfrak h(j)$ denote the
quantity $H$ in \eqref{eq:zyheight}. The conductor can be removed
from the upper bound whenever $j(E)\ne0,1728$.

\begin{cor}\label{cor:zyratio}
Under the hypotheses of Theorem~\ref{thm:zyfixed}, if $j(E)\ne0,1728$,
\[
 \mathfrak h(j(F))
 <\max\{H_*,20000(\log 6+3\mathfrak h(j(E)))\}.
\]
\end{cor}
\begin{proof}
Write $j(E)/1728=a'/b'$ in lowest terms. Put $t=a'/(a'-b')$.
The model $y^2=x^3-3tx-2t$ has discriminant $1728t^2(t-1)$
and invariant $j(E)$. It is a quadratic twist of $E$, since the
geometric automorphism group at this invariant is $\{\pm1\}$.
Its discriminant is a unit and its coefficients are integral off the
primes of $6a'b'(a'-b')$. The simultaneous local minimization
proved in Theorem~\ref{sharp:main} shows that the support of $M_E$
is contained in this set. Bounding each of the three factors by
$\exp(\mathfrak h(j(E)))$ gives the claim.
\end{proof}

\subsection{A finite decision and its scope}

\begin{cor}\label{cor:zyfinite}
Assume $(\mathrm{IJ}_8)$. Fix any elliptic curve $E/\Q$. Allow
all $n>1$ supported on primes at least $19$. The following two
lists are finite and can be computed by terminating procedures.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item All $(F,n)$, with $F$ up to $\Q$-isomorphism,
such that $E[n]\simeq F[n]$ as $G_\Q$-modules and
$F\not\sim_\Q E$.
\item All $(F,n)$, with $F$ up to quadratic twist over $\Q$,
such that $E[n]$ and $F[n]$ are projectively congruent and no
quadratic twist of $F$ is $\Q$-isogenous to $E$.
\end{enumerate}
In particular the first procedure decides $\mathrm{Sharp}(E)$.
For the particular $E_0$ in \eqref{eq:E0}, any prime-level
exception in \textup{(i)} satisfies
\[
 17<p<\frac{H_*-\log 3}{10\log 10},
 \qquad
 10^{10}<T<\exp\bigl((H_*-\log3)/p\bigr).
\]
\end{cor}
\begin{proof}
\noindent\textit{Step 1. A single bound for all possible second
invariants.}
The only arithmetic input needed by the algorithm is a computable
integer $U$ such that $j(F)/1728=a/b$ in lowest terms satisfies
$|a|,b\le U$ whenever $E[p]\simeq F[p]$ at some prime $p>17$.
Taking $p$-torsion gives the same bound in (i). In (ii) we can
first remove the scalar at a single prime by twisting $F$,
which does not affect its invariant. Under $(\mathrm{IJ}_8)$
one may take
\[
 W_0=H_*+120000N_E,\qquad U=4^{W_0}.
\]
Indeed $\log\operatorname{rad}(6M_E)\le\log(6N_E)\le6N_E$
and $e^{W_0}\le4^{W_0}$. Under Corollary~\ref{genabc:decide}
one may instead start with $U=K_7^{304}(6N_E)^{342}$.
Enumerate coprime pairs $(a,b)$ in this box with $b>0$.
Only finitely many values $j=1728a/b$ occur.

\smallskip\noindent\textit{Step 2. A finite list of actual curves.}
Fix one of these $j$ and put
\[
 S=\{q:q\mid6N_E\}\cup\{q:v_q(j)<0\},
\]
using the empty second set for $j=0$. Any $F$ of this invariant
linearly congruent to $E$ at a prime $p>17$ has good reduction
outside $S$. Indeed, at $q\notin S$ the curve $F$ is potentially
good and $E$ is good. For $q\ne p$ the finite inertia image on
the $p$-adic Tate module of $F$ has order dividing $24$. Reduction
modulo $p$ is faithful on it, since the principal kernel is
pro-$p$. The congruence therefore forces trivial inertia, and
the good reduction criterion applies. For $q=p$ one must instead
use Lemma~\ref{sharp:inertia}. This lemma gives semistable
reduction, and the integral invariant excludes the multiplicative
case. This step does not reduce $p$-torsion as an \'etale group
scheme in residue characteristic $p$.

If $j\ne0,1728$, take any short model $y^2=x^3+Ax+B$ with
this invariant and enlarge $S$ by primes in the denominators
of its coefficients and primes of nonzero discriminant valuation.
All forms have coefficients $(d^2A,d^3B)$ with $d$ a signed
squarefree integer. Indeed for another short model with
coefficients $(A',B')$ the ratios $u=A'/A$ and $v=B'/B$
satisfy $u^3=v^2$ by equality of the invariants. Then $v/u$
has square $u$ and cube $v$, and its class modulo rational
squares has a signed squarefree representative. At $q\notin S$
dividing $d$ the resulting discriminant has valuation six.
A change of equation alters that valuation by a multiple of
twelve, so good reduction is impossible there.

For $j=0$ the models $y^2=x^3+d$ are classified by
$d\in\Q^\times/\Q^{\times6}$, and for $j=1728$ the models
$y^2=x^3+dx$ are classified by $d$ modulo fourth powers.
This follows by scaling short equations. Keep the sign and
reduce each exponent to $0,\ldots,5$ or $0,\ldots,3$,
respectively. At $q\notin S$ the discriminant valuations are
$2v_q(d)$ and $3v_q(d)$. Every nonzero reduced exponent
is incompatible with good reduction. Thus the signs and the
reduced exponents at the primes of $S$ give a finite list
$\mathcal L_j$ in all cases. It contains every curve of
invariant $j$ having good reduction outside the original $S$.
Extra entries can be left in the list.

\smallskip\noindent\textit{Step 3. Isogeny and two witnesses.}
For each $F\in\mathcal L_j$ run two searches in parallel.
One enumerates rational maps over $\Q$ from $E$ to $F$,
checking the defining equations in $\Q(E)$, nonconstancy
and preservation of the origin. The last condition can be
tested by orders at the origin, since the target $x$-coordinate
has its only pole there. A nonconstant rational map between
the smooth projective curves extends everywhere and, if it
preserves the origin, is an isogeny.
The other search computes the integers
\[
 d_q=a_q(E)-a_q(F)
\]
at successive common good primes, seeking two distinct primes
$q_1,q_2$ with $d_{q_i}\ne0$. If the curves are isogenous,
the first search succeeds and each $d_q$ is zero. Otherwise
there are infinitely many such primes. Indeed equality away
from a finite set suffices in the Chebotarev and isogeny
argument following Proposition~\ref{prop:kraus}, since one
may omit any fixed finite set when applying Chebotarev.
Thus exactly one search succeeds. Discard the isogenous curves
for (i) and retain the isogeny decisions for (ii).

\smallskip\noindent\textit{Step 4. A divisor containing every
linear level.}
For a nonisogenous $F$ set
\[
           W_F=|d_{q_1}d_{q_2}|>0 .
\]
If $E[n]\simeq F[n]$ and $p^e\Vert n$, choose one of $q_1,q_2$
different from $p$. The Frobenius traces on the $p^e$-torsion
at that prime agree modulo $p^e$, so $p^e\mid d_{q_i}$ for
the chosen $i$. Thus $n\mid W_F$. In particular, the entire
$q_1$-primary part is controlled by the second trace and the
entire $q_2$-primary part by the first. A lone witness would
give no such bound on the exponent of its own prime.

For each allowed divisor $n>1$ of $W_F$, form the compositum
of the division fields by adjoining the coordinates of all
$n$-torsion points, including their $y$-coordinates. These
are finite separable computations over $\Q$. For example,
factor the division polynomials over successive number fields,
adjoin the roots and the required square roots, and use the
images of these generators to enumerate the automorphisms of
the resulting splitting field. The group law supplies bases of
the free rank-two modules by a finite search. Test all
invertible matrices over $\Z/n\Z$ for equivariance on that
finite Galois group. The test uses the modules themselves, so
it also detects a failure of equivalence with equal traces.
This gives exactly (i).

\smallskip\noindent\textit{Step 5. Independent signs in the
projective problem.}
Partition $\mathcal L_j$ by quadratic twisting. There is one
class for a nonspecial $j$ if the list is nonempty. For $j=0$
two coefficients $d$ are in the same quadratic twist class
exactly when their ratio is a rational cube, since twisting
multiplies $d$ by a cube and changes of model multiply it by
a sixth power. For $j=1728$ the corresponding test is a
rational square. Discard every class containing an entry
isogenous to $E$. This checks all possible isogenous twists,
because any such twist has good reduction outside the primes
of $N_E$ and so occurs in $\mathcal L_j$.

For each remaining class $\mathcal C$ form the integer
\[
               W_{\mathcal C}=\operatorname{lcm}_{F'\in\mathcal C}W_{F'} .
\]
A projective congruence at $n$ yields, for each $p^e\Vert n$,
a linear congruence to a twist $F'$ at $p^e$ by the determinant
argument of Theorem~\ref{genabc:theorem}. This twist occurs
in $\mathcal L_j$ by Step 2 applied at $p$. Hence its class
is represented there and $p^e\mid W_{F'}$. The choices of
$F'$ can differ with $p$, but $n\mid W_{\mathcal C}$.
For each eligible divisor, test on any one representative
as in Step 4, now allowing the matrices to agree up to a
scalar unit for each Galois element. These scalars form a
character by multiplication. Twisting the representative
only changes the scalar character. This proves (ii).

Finally, the list in (i) is empty precisely when
$\mathrm{Sharp}(E)$ holds, since any composite exception
restricts to a prime exception for the same pair. For $E_0$,
$M_{E_0}\le3675$ and the maximum in \eqref{eq:zyheight}
is $H_*$. The denominator of $1728a/b$ divides $b$, so
$\log D_F\le H$. By Theorem~\ref{A}, a nonisogenous partner
at a prime $p>17$ has $\log D_F\ge\log3+p\log T$ with
$T>10^{10}$. This proves the two stated bounds.
\end{proof}

The same procedures work for a finite set of nonspecial
first invariants, modulo simultaneous quadratic twist. Indeed
choose one reference for each such invariant, and twist the
pair to move the first curve to the chosen reference. This
preserves both linear congruence and rational isogeny. The
restriction on the first invariant here is necessary for this
particular argument, since the quartic and sextic forms of a
special invariant need not constitute one quadratic twist class.
The individual fixed-curve procedures allow both special values
on either side.

This is a statement about termination. The finite list in
Corollary~\ref{cor:zyfinite} has not been searched. In particular
the decision procedure has not returned an affirmative answer for
$E_0$. The bounded sieve and this conditional upper bound leave a
large interval between them.

\subsection{Comparison with a uniform prime bound}

For the external uniform result put, for integers $u\ge10^6$,
\begin{equation}\label{eq:zytower}
 F_0(u)=2^{u^{100}},\quad
 F_{j+1}(u)=F_j^{[F_j(u)]}(u),\quad
 J_*=F_{132}(10^{100000}),\quad B_{\rm IJ}=2^{\,2^{J_*}} .
\end{equation}
Our $H_*$ and the parameter $J_*$ are at different scales.
For $t\ge10^6$ one has $G(t)\le F_0(t)$. Moreover
$300+10^9(d+1)^8<4^d$ since $d\ge10^6$ and
$d\log4-\log(300+10^9(d+1)^8)$ is positive there and increasing.
It follows by monotonicity that
\[
 H_* \le F_0^{[201]}(10^6)<F_1(10^6)<J_* .
\]
The last two comparisons use $F_0(10^6)>201$ and the strict
increase in the argument and the index, by induction in
\eqref{eq:zytower}. This comparison is for the fixed reference
curve. The term involving $M_E$ is unbounded in the moving problem.

\begin{cor}[Conditional on \textup{(IJ)} and the Zhang--Yang implication]
\label{cor:zy}
For $p>B_{\rm IJ}$, an isomorphism $E[p]\simeq F[p]$ for elliptic
curves over $\Q$ gives a $\Q$-isogeny, independently of both curves.
\end{cor}
\begin{proof}
This is precisely the implication of \cite[Theorem~1.1]{ZY}, taken
as an external input with its stated hypothesis and the numerical
normalization of \eqref{eq:zytower}. Specializing one curve imposes
no bound on the other. The preceding fixed-curve argument is
independent of this implication.
\end{proof}

We describe where a uniform argument needs more information.
The fourfold construction in Section~\ref{sec:mark} also occurs
in \cite[Lemma~5.2]{ZY}. Their level is $2^{80}$, whereas the
point count here uses $49$. Either level separates the signed
permutations in the marking argument, and both are prime to $p>17$.
The count alone cannot control an arbitrarily large prime without
a common upper bound. The alternative is a comparison of norms.

Here is a way to isolate the final numerical implication of
\cite[Theorem~4.3, Lemma~5.1 and \S8]{ZY}. Use $H'$ for the larger
ordinary logarithmic $j$-height of the prepared pair, $S_0$ for
its common set of possible bad places, and $S\supset S_0$ for
the enlarged set used in evaluating the coordinates. Put
$s(V)=\sum_{q\in V,\ q<\infty}\log q$. The imported inputs to the
comparison can be recorded in the following form, with
$\mathcal J$ the sum of local logarithmic maxima of the relevant
Jacobian minors and $n$ the number of independent directions.
\begin{align*}
 n&\ge10^8,\qquad H'>0,\qquad s(S_0)\le7H',\\
 \mathcal J&\ge nH'/5000+s(S)-s(S_0)-H',\\
 \mathcal J&\le s(S)+H'/u,\qquad u\ge 1.
\end{align*}
Subtracting the lower bound from the upper bound cancels every
prime added by the coordinate choices. Division by $H'$ gives
$20000\le n/5000\le8+1/u\le9$, an impossibility.

The cancellation is essential. Without the term $s(S)-s(S_0)$
in the lower estimate the calculation leaves $s(S)/H'$ on the
right, which is not bounded by the estimate for $S_0$. Likewise
an upper estimate charging the common bad primes $n$ times
would leave $7n$ on the right. Linear growth of a lower bound with
coefficient $1/5000$ would not yield a contradiction in that case.
In the cited proof the independent directions come from theta
coordinates and their lifts, the lower estimate uses an exterior
product and control of local norms, and the upper estimate uses
a passage from integral to algebraic logarithmic Jacobians. These
steps are external to the proof of Theorem~\ref{thm:zyfixed}.
The parameter $n$ counts directions on a family of marked objects,
not directions in the tangent space of a single moduli point.
No verification of the uniform implication follows merely from
checking the declaration of the arithmetic inequality.

\divisionhead{VI}{Height counts and unconditional elliptic criteria}

\section{Two height ranges and pointwise criteria}\label{front:title}
We turn to the distribution of pairs of curves, including the
projection to the first invariant. For ease of reference, the
assertion at the classical threshold, in the notation
$G_K=\Gal(\overline K/K)$, is that for every prime $p>17$
\begin{equation}\label{front:goal}
           E[p]\simeq F[p]\quad\text{over }G_\Q
             \quad\Longrightarrow\quad E\sim_\Q F .
\end{equation}
At a prime $p$, a projective congruence here
means an invertible $\F_p$-linear map intertwining the two actions
up to one scalar character. A linear congruence requires the
character to be trivial.

This sharp version prescribes the constant in the Frey--Mazur
conjecture. The examples of Cremona and Fisher \cite{tabFisher}
explain the strict inequality. Cremona and Freitas
\cite[Theorem~1.3]{sharpCF} prove the implication when both
conductors are at most $500000$. The fixed-pair isogeny theorem
of Faltings \cite{Faltings} does not supply this quantitative
uniformity.

In the recent literature, the conditional routes through
Bombieri--Lang, endomorphism rings and height estimates
\cite{geomTurcas,geomGoel,ZY} address related uniformity
questions. Li \cite{Li} considers a moving CM family.
The counting estimates in this part use neither a conjectural
height bound nor these preprints as inputs. We distinguish the published finite
computations we invoke from those performed here. The results
are research claims accompanied by proofs and reproducible
calculations, with no assertion of priority.

\subsection{From pairs to first invariants}
Theorems~\ref{front:long} and \ref{front:D} quantify over all
twists of each retained invariant. Counting pairs in a product of
two height boxes does not by itself give either conclusion.
Even one pair for each first coordinate would give full projection.
We must save a power of the height of the \emph{first} box
relative to its own cardinality. The exceptional sets include
the cost of removing the initial coordinates before the pair count.
Section~\ref{pd:sec} compares this formulation with specialization
estimates and gives a lower bound from a rational family at level five.

There are also pointwise tests. In Theorem~\ref{front:A}(i)
the gcd condition permits exponents $19$ and $23$ at two distinct
primes outside $S$, with all other exponents arbitrary.
Condition (ii) includes $j(E)=a$, $j(F)=a+1$ for every $a\in\Z$.
Condition (iii) requires exact membership in a finite union.
We use the separate counts of \cite[\S6.4]{tabBGR} and
\cite{tabvKM} for the five-prime case and the actual entries
of \cite{tabBM} for the larger sets. Theorem~\ref{lv:main}
removes the second height restriction within the stated
two-isogeny family. Theorem~\ref{lv:point} gives a separate
test at $19$ and Proposition~\ref{crt:prop} implements a
finite necessary condition.

\subsection{Proof strategy and dependencies}
We first compare local representations, including the case in
which the residue characteristic equals the level. Away from a
fixed set of primes this gives a square-class condition on
$X-1728D$, a cubic valuation condition on $X$ and a restriction
on the primes of $D$. In Section~\ref{av:sec} a quadratic norm
equation converts these conditions into a count of pairs.
For the longer range we instead remove first coordinates with
large repeated factors. After normalization, the difference of
the two invariants gives a nonzero integer $k$.
Two counts use congruences modulo $k$ and modulo a radical
supported on the first denominator. Separating the remaining
repeated factors allows the bounds to be combined in
Theorem~\ref{bal:main}, followed by the joint exclusion in Corollary~\ref{bal:stronger}.
Neither count requires a table of elliptic curves.

\begin{center}
\begin{tikzpicture}[proofdetail]
\node[band] (a) at (0,0) {Inertia and Kummer comparisons\\
Sections~\ref{sharp:sec} and \ref{sharp:shape}};
\node[half] (b) at (-36,-24) {Norm equation and pair count\\
Section~\ref{av:sec}};
\node[half] (c) at (36,-24) {Normalized coordinates and radical\\
Sections~\ref{sh4:sec} and \ref{rad:sec}};
\node[half,fill=closedgreen!55] (d) at (-36,-48) {Short range and larger saving\\Theorem~\ref{front:D}};
\node[half,fill=closedgreen!55] (e) at (36,-48) {Balanced count in Section~\ref{bal:sec}\\Theorem~\ref{front:long}};
\draw[flow] (a.south -| b.north) -- (b.north);
\draw[flow] (a.south -| c.north) -- (c.north);
\draw[flow] (b) -- (d);
\draw[flow] (c) -- (e);
\end{tikzpicture}
\end{center}
The finite comparison uses the local criteria, explicit input
tables and a separate descent argument. The mixed CM and
rational two-isogeny sections impose different restrictions.
The lifting and higher-dimensional constructions can be read
independently of the computations on rational invariants.

\section{Counting the first invariants that can have a partner}
\label{av:sec}
For a reduced fraction $j=X/D$ with $D>0$ write
$\mathcal H(j)=\max(|X|,D)$. We count invariants without
multiplicities for twists, markings or primes. Here the prime
can be any $p\ge5$. For context, Zywina \cite{avZ} studies the
index of adelic images in families outside a set of density zero,
and Jones \cite{avJ} studies maximal images for pairs in
Weierstrass coordinates. We seek a bound smaller than the number
of choices of the \emph{first} invariant alone, even if the second
height range is larger.

\begin{theorem}[A rectangular count]\label{av:pairs}
Let $H,K\ge2$. Count ordered pairs of distinct rational invariants
$j_1,j_2$, both outside $\{0,1728\}$, with
$\mathcal H(j_1)\le H$, $\mathcal H(j_2)\le K$.
Require that some elliptic curves over $\Q$ with these invariants
have projectively isomorphic torsion at some prime $p\ge5$.
For every $\varepsilon>0$ the number of pairs is
\[
                    \ll_\varepsilon (HK)^{2/3+\varepsilon}.
\]
The estimate includes isogenous pairs and counts the union over
the primes.
\end{theorem}

\begin{lemma}\label{av:norm}
Let $R\ge2$ and $A,B,C$ be nonzero integers of absolute values at
most $R^c$, with $c>0$ fixed. There are
$O_{c,\varepsilon}(R^\varepsilon)$ integer solutions of
\[
           A u^2-B v^2=C,\qquad |u|,|v|\le R^c .
\]
\end{lemma}
\begin{proof}
If $AB=s^2$ then $(Au-sv)(Au+sv)=AC$ gives the assertion
by the divisor bound. Otherwise put $L=\Q(\sqrt{AB})$.
The algebraic integer $\gamma=Au+v\sqrt{AB}$ has norm $AC$.
Its principal ideal divides $(AC)$ in the maximal order.
The number of ideal divisors is at most $\tau(|AC|)^2$, by
factoring each rational prime in the quadratic field, including
$2e+1\le(e+1)^2$ for ramification of a prime with exponent $e$.
Here $\tau$ counts positive divisors. For one ideal
the generators differ by units. In the imaginary case there are
at most six. In the real case both conjugates of a possible generator
are bounded above in modulus by $2R^{2c}$ and below by
$(2R^{2c})^{-1}$ by the norm. The modulus of a real
quadratic unit of modulus greater than one is at least
$(1+\sqrt5)/2$, by its integral trace and norm $\pm1$.
Hence there are $O_c(\log(2R))$ choices up to sign by spacing
their logarithms. Each generator determines $u,v$. The divisor
bound $\tau(n)\ll_\varepsilon n^\varepsilon$ with a sufficiently
small exponent proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{av:pairs}]
Write $j_i=X_i/D_i$, $Y_i=X_i-1728D_i$ as before. Let
$S_0$ consist of the primes at most $17$. For $q\notin S_0$
the following are necessary.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $|v_q(X_1)-v_q(X_2)|$ is one or two, then $q$ divides
both $X_i$.
\item The same implication holds for $D_1,D_2$.
\item $v_q(Y_1)\equiv v_q(Y_2)\pmod2$.
\end{enumerate}
For $p>17$ use Theorems~\ref{sharp:main} and~\ref{sharp:shapeclasses}.
For $5\le p\le17$ a quadratic twist makes the congruence linear,
and $q\ne p$. At a denominator prime of only one curve twist
locally to make that curve split multiplicative. The other is
potentially good. Its finite inertia image has order dividing $24$,
prime to $p$. The common residual inertia is unipotent, so
trivial. Thus the other curve has good reduction, and the
multiplicative valuation is divisible by $p$ by the Tate sequence.
At a denominator prime of just one curve, the numerator
coordinates on that side are units. On the other side the good
twist gives valuations divisible by three for $X$ and by two
for $Y$, so (i) and (iii) hold there as well. At a common
denominator prime both numerators of each curve are units. If neither denominator is divisible by $q$, the two inertia
orders agree by reduction modulo $p$. The orders are
$12/\gcd(12,d_i)$ for the local minimal discriminant valuations
$d_i$, by scaling to good reduction as in Lemma~\ref{sharp:inertia}.
In fact the action on the reduced differential is multiplication
by a tame character of this order, and is faithful on the finite
inertia image in characteristic greater than three.
Hence the parities of $d_i$ agree and $3\mid d_1$ if and only if
$3\mid d_2$. Equation~\eqref{sharp:dc} proves the assertions.

\smallskip\noindent
\emph{Counting two ratios.}
For a nonzero rational $r$ write $r=r_2/r_1$ in coprime integers
with $r_1>0$. Define
\[
 c(r)=\prod_{\substack{q\notin S_0\\1\le |v_q(r)|\le2}}q,\qquad
 W(r)=c(r)\sqrt{|r_1r_2|}.
\]
If $r=X_2/X_1$, write $X_i=a r_i$ for a signed nonzero integer
$a$. By (i), $c(r)\mid a$. Thus for $Z=\sqrt{HK}$ there are at
most $2Z/W(r)$ choices for $a$. This bounds the \emph{number}
of choices, since $|a|\le Z/\sqrt{|r_1r_2|}$ and the common
factor $c(r)$ is compulsory. For $s=D_2/D_1$ write $D_i=b s_i$.
Then $b>0$ has at most $Z/W(s)$ choices by (ii). In particular
$W(r),W(s)\le Z$.

For $T\ge1$ we claim
\begin{equation}\label{av:ratio}
        \#\{r\in\Q^\times:W(r)\le T\}
                         \ll_\varepsilon T^{2/3+\varepsilon}.
\end{equation}
Outside $S_0$ every positive exponent in $W(r)^2$ is at least
three. A positive integer with all exponents at least three
can be written $u^3v^4w^5$ by considering exponents modulo three.
The number up to $L$ is bounded by
\[
L^{1/3}\sum_{v,w\ge1}v^{-4/3}w^{-5/3}\ll L^{1/3}.
\]
An arbitrary part supported on $S_0$ costs at most the constant
$\prod_{q\in S_0}(1-q^{-1/3})^{-1}$ in this bound.
For any fixed integer $m=W(r)^2$, the product $|r_1r_2|$ divides
$m$. There are at most $2\tau(m)^2$ choices of the two integers
including sign. This proves \eqref{av:ratio}.

\smallskip\noindent
\emph{The third linear form.}
Fix $r,s$ and put
$\Delta=r_1s_2-r_2s_1$. Distinct invariants give $\Delta\ne0$
and the original height bounds give $|\Delta|\le2HK$.
Moreover $\gcd(a,b)=1$ by primitivity of either fraction. The
positive integer $g=\gcd(Y_1,Y_2)$ divides $1728|\Delta|$, since
\[
 s_2Y_1-s_1Y_2=a\Delta,\qquad
 r_2Y_1-r_1Y_2=1728b\Delta .
\]
There are $O_\varepsilon((HK)^\varepsilon)$ possibilities for
$g$. To see precisely why the parity condition survives division
by $g$, fix $q\notin S_0$ and put $n_i=v_q(Y_i)$. The valuations
of $Y_1/g,Y_2/g$ are $0,|n_1-n_2|$ in some order. Both are even
by (iii). Factoring out the squares then gives
$Y_i=g e_i z_i^2$ for signed squarefree
$S_0$-supported $e_i$ and positive integers $z_i$.
The possibilities for the $e_i$ are bounded absolutely.

If $W(r)\ge W(s)$, fix $a$ and use the first equation to obtain
\[
       g s_2 e_1 z_1^2-g s_1 e_2 z_2^2=a\Delta .
\]
All coefficients and variables are bounded by fixed powers of
$HK$, and the two diagonal coefficients and the right hand
side are nonzero. Lemma~\ref{av:norm} applies. Each solution
determines $b$ from $Y_1=a r_1-1728b s_1$. If $W(s)>W(r)$, fix
$b$ and use the second equation instead to recover $a$. Thus for
fixed $r,s$ the number of pairs is at most a constant times
\[
     (HK)^\varepsilon\frac{Z}{\max(W(r),W(s))}.
\]
Here and below the freely chosen divisor-bound exponents may be
reduced before combining estimates.

Group the ratios by $T\le\max(W(r),W(s))<2T$ for dyadic
$1\le T\le Z$. By \eqref{av:ratio} there are
$O_\varepsilon(T^{4/3+\varepsilon})$ choices in this group.
Summing the resulting geometric progression gives
$\ll_\varepsilon (HK)^\varepsilon Z^{4/3}$, as claimed.
\end{proof}

\begin{cor}[Uniformity for the first invariant]\label{av:most}
For $H,K\ge2$, outside a set of
\[
  O_\varepsilon\bigl((HK)^{2/3+\varepsilon}+H^{6/5}\bigr)
\]
rational invariants of height at most $H$, the following holds.
For \emph{every} rational elliptic curve $E$ of such an invariant,
every rational elliptic curve $F$ with $\mathcal H(j(F))\le K$
and every prime $p\ge5$, a projective congruence forces
$j(E)=j(F)$, and a linear congruence forces $E\simeq_\Q F$.

In particular for $K=H$ the exceptional set has size
$O_\varepsilon(H^{4/3+\varepsilon})$. For $K=H^{2-\delta}$
with fixed $0<\delta\le1$ its size is
$O_{\delta,\varepsilon}(H^{2-2\delta/3+\varepsilon})$.
The proportion of exceptions tends to zero in both cases.
\end{cor}
\begin{proof}
Project the pairs of Theorem~\ref{av:pairs} onto the first
coordinate. Discard also the two possible special first
invariants and every first denominator $D$ for which
\begin{equation}\label{av:discard}
        q\mid D,\quad q>17\quad\Longrightarrow\quad v_q(D)\ge5 .
\end{equation}
There are $O(H^{1/5})$ such denominators. Indeed outside $S_0$
they are products of powers with exponents $5,6,7,8,9$.
Sum first over the fifth power and then use convergence of the
four series with exponents $6/5,7/5,8/5,9/5$ and the finite
Euler product for $S_0$ at $1/5$. Allowing all numerators costs
$O(H^{6/5})$ in total. If the second invariant is special, it is
integral. The first denominator must then satisfy \eqref{av:discard}
by \eqref{sharp:gcd} for $p>17$ and the good versus multiplicative
argument in the preceding proof for $5\le p\le17$.
This accounts for all distinct partners.

For a remaining first invariant choose $q>17$ with
$1\le v_q(D)\le4$. For every $p\ge5$ the image on $E[p]$
contains a nonidentity transvection. Indeed, locally pass to the
splitting field of the Tate twist and adjoin $\mu_p$. The
ramification index is prime to $p$, including when $q=p$,
since the extension degree divides $2(p-1)$. The Tate parameter
still has valuation prime to $p$ in the normalized value group.
Adjoining its $p$-th root gives a nontrivial Kummer extension,
proving the assertion.

Equal nonspecial invariants give $F\simeq_\Q E^\chi$ for some
quadratic character $\chi$. If the congruence is linear and
$\chi$ is nontrivial, an invertible intertwiner $P$ satisfies
$\rho(g)^{-1}P\rho(g)=\chi(g)P$ for $\rho$ on $E[p]$.
It has trace zero. For a preimage of a transvection $U$ one
must have sign $+1$, since $U$ and $-U$ have distinct traces.
Thus $P$ commutes with $U$, so has the form $aI+b(U-I)$.
Its trace is $2a$, forcing $a=0$ and contradicting invertibility.
Hence $\chi$ is trivial. Finally there are $\asymp H^2$ reduced
fractions of height at most $H$ by the elementary coprime-pair
count. This proves the proportion statements and
Theorem~\ref{front:D}.
\end{proof}

The exceptional set is allowed to depend on $H,K$. In particular
this projection argument cannot be applied with $K$ tending to
infinity for one fixed first curve. It gives no assertion that a
specific curve eventually has no partners at all heights.

\section{Almost all first invariants with a larger height range}
\label{sh4:sec}

For $j=X/D\in\Q$ written in lowest terms with $D>0$, let
$\mathcal H(j)=\max(|X|,D)$ and $Y=X-1728D$. We use only
necessary local conditions on the three ratios of coordinates.
An integer measuring their differences will provide a second
modulus in the square congruence.

\begin{theorem}\label{sh4:main}
Fix an integer $P\ge5$ and a real number
\[
 0<\beta<\frac{2P}{P+1}.
\]
There exists $\sigma=\sigma(P,\beta)>0$ with the following property.
Apart from $O_{P,\beta}(H^{2-\sigma})$ rational invariants
$j$ of height at most $H$, the following holds simultaneously for
every rational elliptic curve $E$ of invariant $j$, every rational
elliptic curve $F$ with $\mathcal H(j(F))\le H^{1+\beta}$, and
every prime $p\ge P$. A projective isomorphism of the mod $p$
representations implies $j(F)=j$. A linear isomorphism implies
$F\simeq_{\Q}E$.
\end{theorem}

In particular the second height can be $H^{8/3-\delta}$ for
all $p\ge5$, or $H^{29/10-\delta}$ for all $p>17$, with any
fixed sufficiently small $\delta>0$. The result counts first
invariants, with no restriction on the number of their possible
twists. It does not assert a uniform upper height bound for
the partners of one preassigned elliptic curve.

\subsection{Local inputs and exceptional first coordinates}
Set $S_0=\{2,3,5,7,11,13,17\}$. Write $X',D',Y'$ for the
corresponding coordinates of the second invariant. In a
projective congruence the scalar is a quadratic character by the
determinant, so a quadratic twist makes the congruence linear.
When both invariants are nonspecial, we use the following
implications for $q\notin S_0$:
\begin{align}
 3\mid v_q(X)&\ \Longleftrightarrow\ 3\mid v_q(X'),\label{sh4:cubic}\\
 v_q(Y)&\equiv v_q(Y')\pmod 2,\label{sh4:square}\\
 q\mid D,\ q\nmid D'&\ \Longrightarrow\ p\mid v_q(D),
     \quad\text{and conversely with the roles exchanged}.\label{sh4:den}
\end{align}
The last implication holds for special invariants as well.
For $p>17$ these are the local numerator and denominator
comparisons of Theorems~\ref{sharp:main} and~\ref{sharp:shapeclasses}.
For smaller $p\ge5$ we have $q\ne p$. A prime of just one denominator
can be twisted to split multiplicative versus good reduction.
Indeed the potentially good side has finite inertia of order
dividing $24$, while the Tate side has unipotent residual inertia.
The latter must be trivial, so the potentially good side has
good reduction after this twist. Kummer theory over $\Q_q^{\rm nr}$
gives \eqref{sh4:den}. When neither denominator is divisible by
$q$, the two tame inertia orders $12/\gcd(12,d)$ agree since
reduction modulo $p$ preserves their orders. Here $d$ is the
minimal discriminant valuation. The formulas
$j=c_4^3/\Delta$ and $j-1728=c_6^2/\Delta$ then give
\eqref{sh4:cubic} and \eqref{sh4:square}. At one denominator prime
the other curve can be made good, and at a common denominator
prime the numerators are units. This gives the same two conclusions.

For a nonzero integer $A$ define
\[
 B(A)=\prod_{\substack{q\mid A\\q\in S_0\ {\rm or}\ v_q(A)\ge2}}
                    q^{v_q(A)} .
\]
For fixed $0<\lambda<1/4$ restrict the first invariants to
\begin{equation}\label{sh4:typ}
 \min(|X|,D,|Y|)\ge H^{1-\lambda},\qquad
 Q=B(X)B(D)B(Y)\le H^\lambda .
\end{equation}
Only $O(H^{2-\lambda/6})$ first invariants are lost. The lower
bounds on the coordinates remove $O(H^{2-\lambda})$ choices by
counting integer points in strips, including the special values.
Every value of $B(A)$ is a product of an $S_0$-supported integer
and a squarefull integer. There are $O(T^{1/2})$ such products
at most $T$, since squarefull integers have the form $r^2s^3$
and the sum of inverse square roots of the $S_0$-supported parts
converges. Thus the sum of their reciprocals above $T$ is
$O(T^{-1/2})$ by dyadic summation. If $Q>H^\lambda$, one of the
three values exceeds $H^{\lambda/3}$. Count nonzero multiples
of each such value up to $1729H$ in absolute value and use
$O(H)$ possibilities for the other coordinate. This proves
the estimate.

A first invariant satisfying \eqref{sh4:typ} has a prime $q>17$
with $v_q(D)=1$, since otherwise $D=B(D)\le Q$. Consequently
\eqref{sh4:den} excludes every integral second invariant,
including both special values. It also follows that the image
of $E[p]$ contains a nontrivial transvection for every $p\ge5$.
Pass locally to the compositum of the quadratic splitting field
of the Tate twist with the field generated by $\mu_p$. The
ramification index divides $2(p-1)$, so the normalized valuation
of the Tate parameter stays prime to $p$, also if $q=p$.
Adjoining its $p$-th root gives the desired transvection.
If $j(F)=j(E)$ the two curves are quadratic twists. A linear
isomorphism for a nontrivial twist yields an invertible intertwiner
of trace zero, since an element with twisting sign $-1$ conjugates
it to its negative. A lift of a transvection must have sign $+1$
by its nonzero trace. Every trace-zero matrix commuting with a
nontrivial transvection in odd characteristic is nilpotent, a
contradiction. Hence only distinct invariants remain to count.

\subsection{Normalization and divisibility}

Let $L=H^\beta$, $V=1729^2 L H^{2\lambda}$ and $M=1728Q$.
For distinct invariants define
\[
 u=M X'/X,\qquad v=M D'/D,\qquad w=M Y'/Y .
\]
These are nonzero integers divisible by $1728$, and
$|u|,v,|w|\le V$. We verify both assertions to keep track of
the dependence on the exceptional factors. For $A=X,D,Y$ write $A'$
for its primed analogue. If $q\mid A$ and $q\nmid Q$, then
$q\notin S_0$ and $v_q(A)=1$. For $A=X$ the cubic condition forces
$3\nmid v_q(X')$, hence $q\mid X'$. For $A=Y$ the new valuation
is odd, and for $A=D$ a missing prime would force $p\mid1$.
The other prime powers in $A$ all divide $Q$ with their full
multiplicities. Thus $A\mid QA'$ in every case. Moreover
\[
 \left|\frac{MA'}{A}\right|
 \le 1728H^\lambda\frac{1729H^{1+\beta}}{H^{1-\lambda}}\le V.
\]
We have $uX-1728vD=wY$. Subtracting $uY$ and $vY$ from this
identity in turn gives $(w-u)Y=1728D(u-v)$ and
$(w-v)Y=X(u-v)$. Hence
\begin{equation}\label{sh4:k}
 k=\frac{u-v}{Y}=\frac{w-u}{1728D}=\frac{w-v}{X}
 \ \in\Z\setminus\{0\},\qquad
 |k|\le 2V H^{-1+\lambda}.
\end{equation}
Integrality follows since $Y$ and $D$ are coprime and
$(w-u)/1728$ is an integer. Equality $u=v$ would make
the invariants identical. A common divisor of $k$ and $v$
divides $u=v+kY$, hence divides $uX=MX'$ and $vD=MD'$.
Primitivity of the second fraction gives
$\gcd(k,u)=\gcd(k,v)\mid M$.

We will count possible data for pairs with distinct invariants.
There is no hidden multiplicity from the level or the twists.
For fixed $M$ the tuple $(u,v,w,k)$ recovers
\[
 X=\frac{w-v}{k},\qquad D=\frac{w-u}{1728k},
 \qquad X'=\frac{uX}{M},\qquad D'=\frac{vD}{M}.
\]
Thus a tuple contributes at most one ordered pair of invariants.
Allowing data for which a quotient is nonintegral, the fractions are
not reduced or a local comparison fails gives an upper bound.
After the preliminary exclusions we bound the number of exceptional
first coordinates by the number of these possible pairs.

Let $\Sigma$ be the primes dividing $M$ together with $S_0$.
Equations \eqref{sh4:cubic}--\eqref{sh4:den} give factorizations
\begin{equation}\label{sh4:fact}
 u=e s t^3,\qquad w=h z^2,\qquad v=m l^p .
\end{equation}
Here $t,z,l$ are positive integers, $e,h$ are signed
$\Sigma$-supported integers, $m>0$ is supported on $\Sigma$
and the prime divisors of $D$, and $s$ is a positive squarefree
divisor of $X$ away from $\Sigma$. To see the assertion for $u$,
outside $\Sigma$ a prime not dividing $X$ occurs in $X'$ with
exponent divisible by three. At $q\mid X$ outside $\Sigma$ the
exponent in $X'$ is one or two modulo three, so the exponent
in $u$ is zero or one modulo three. Put the latter residue in
$s$. Moreover $\gcd(s,v)=1$ since such a prime divides $X'$
and cannot divide $D'$.

For fixed $M$ there are $O_\varepsilon(H^\varepsilon)$ choices
of $e,h$. For fixed $M,D$ there are
$O_\varepsilon(H^\varepsilon V^{1/P})$ choices of $v$, already
summed over the possible primes. Indeed positive integers
bounded by $H^c$ and supported on the prime divisors of a
nonzero integer $N$ of size at most $H^c$ number
$O_{c,\varepsilon}(H^\varepsilon)$. For any $\alpha>0$ the count
is at most
\[
 H^{c\alpha}\prod_{q\mid N}(1-q^{-\alpha})^{-1}
 \ll_{\alpha} H^{c\alpha}|N|^\alpha ,
\]
since each factor for sufficiently large $q$ is at most $q^\alpha$.
Take $\alpha$ small and include the fixed primes of $S_0$ in $N$.
For $l>1$ one has $p\le\log_2 V$, and for $l=1$ the value of
$v$ is independent of $p$. These bounds use $\beta<2$, so all
sizes are bounded by fixed powers of $H$. Below any fixed finite
number of divisor bounds, smooth counts and logarithms is absorbed
in $O_\varepsilon(H^\varepsilon)$ by choosing smaller exponents.

\subsection{Two counts and a special relation}
Work first with fixed $M$. Put $U=V^{1/4}$. For $s\le U$ there
are at most
\[
 O_\varepsilon\left(H^\varepsilon
  \sum_{s\le U}(V/s)^{1/3}\right)
 =O_\varepsilon(H^\varepsilon V^{1/3}U^{2/3})
\]
choices of $u$ and $O_\varepsilon(H^\varepsilon V^{1/2})$ of $w$.
The nonzero difference $w-u$ determines $k$ up to a signed
divisor and then determines $D$ by \eqref{sh4:k}. Choose $v$ as
above. Now $X=(w-v)/k$, and the primed coordinates follow.
This gives $O_\varepsilon(H^\varepsilon V^{1+1/P})$ pairs.

Suppose next that $s>U$ and $v\ne1728Dk$. Fix $D,k,v$ in that
order. From \eqref{sh4:k} and $s\mid X,u$ we obtain
\begin{equation}\label{sh4:cong}
 s\mid v-1728Dk,\qquad h z^2\equiv v\pmod{|k|s}.
\end{equation}
There are $O_\varepsilon(H^\varepsilon)$ choices for $s,h$.
The full modulus in the second congruence matters. Set $J=|k|s$.
Since $\gcd(v,s)=1$, one has $\gcd(v,J)\mid M$. The number of
roots modulo $J$ is $O_\varepsilon(M H^\varepsilon)$. In fact
$\delta=\gcd(h,J)$ must divide $v$. Divide through by $\delta$
and invert $h/\delta$ modulo $J/\delta$. For a congruence
$z^2\equiv c\bmod r$ there are at most
$4^{\omega(r)}\sqrt{\gcd(c,r)}$ roots, where $\omega$ counts
distinct prime divisors. This follows prime by prime by extracting
half the valuation when it is even and below the modulus exponent,
using at most four unit roots, and by counting multiples of the
appropriate prime power when $c$ vanishes. An odd valuation below
the modulus exponent gives no roots. Lifting back costs $\delta$,
so the count is bounded by
$4^{\omega(J)}\delta\sqrt{\gcd(v,J)/\delta}$ as claimed.

Since $z\le\sqrt V$, this gives
$O_\varepsilon(MH^\varepsilon(1+\sqrt V/(|k|U)))$ choices of $z$.
Each choice fixes $w$, then $X,u$ and both fractions.
Using $D\le H$, summing over $k$ by \eqref{sh4:k} and inserting
the estimate for $v$ gives at most
\[
 O_\varepsilon\left(MH^\varepsilon V^{1/P}
         (VH^\lambda+H V^{1/4})\right)
\]
pairs. This remains true if the range for $k$ is empty.

Finally, if $v=1728Dk$, then $u=kX$ and $w=k(X+1728D)$.
In particular $k>0$ and $k\mid M$ by $\gcd(k,v)\mid M$.
This relation describes the special possibility $j'=j^2/1728$.
Choose $k,D,h$. Then $h z^2=k(X+1728D)$ and
$z\le\sqrt{1729 MH}$. Each choice determines $X$ and $j'$,
giving $O_\varepsilon(H^{3/2+\varepsilon}\sqrt M)$ pairs.

\begin{proof}[Conclusion of the proof of Theorem~\ref{sh4:main}]
There are $O(H^\lambda)$ choices of $M$, each $O(H^\lambda)$.
The number of exceptional first invariants is therefore at most
a constant depending on $\varepsilon$ times
\[
 H^{2-\lambda/6}+
 H^{6\lambda+\varepsilon}
 \left(L^{1+1/P}+H L^{1/4+1/P}+H^{3/2}\right).
\]
Indeed the first term accounts for those excluded before counting
pairs, and the other terms follow by substituting $V$ into the
preceding bounds. By assumption $\beta(1+1/P)<2$. Also
$\beta(1/4+1/P)<1$ since $P\ge5$ and $\beta<2$. Choose $\lambda$
and then $\varepsilon$ sufficiently small in terms of these strict
inequalities. Each exponent is then strictly below two.
\end{proof}

\section{Counting by the old radical of the second denominator}
\label{rad:sec}

The term $V^{1+1/P}$ in Section~\ref{sh4:sec} can be reduced.
The primes of the first denominator that occur in the normalized
second denominator play two roles. Their product bounds the
number of these denominators, and also gives a modulus for a
cube congruence. This argument counts the first invariant and all
possible partners at once after the initial removal of exceptional
first coordinates.

\begin{theorem}\label{rad:main}
The conclusion of Theorem~\ref{sh4:main} holds in the larger range
\[
                  0<\beta<\frac{2(P+1)}{P+2}.
\]
Thus the second height may be $H^{19/7-\delta}$ simultaneously for
all $p\ge5$, or $H^{61/21-\delta}$ simultaneously for all primes
$p>17$, for any fixed sufficiently small $\delta>0$.
\end{theorem}

\begin{proof}
Retain the definitions through \eqref{sh4:fact}. In particular,
$V=1729^2 H^{\beta+2\lambda}$, $M=1728 Q$, and $\Sigma$ consists
of the primes dividing $M$ together with the primes at most $17$.
The normalization, factorization, and exceptional first-coordinate
bounds used there require only $\beta<2$.
Fix $M$. In the positive integer $v$ put
\[
 b=\prod_{\substack{q\mid v,\ q\mid D\\q\notin\Sigma}}q .
\]
Thus $b\le H$ and $b\le V$. For given $b$, $v$ is a product of
an integer supported on $\Sigma\cup\{q:q\mid b\}$ and a $p$-th
power. The first factor is at least $b$, since it contains the
entire $b$-part. By the supported-integer estimate in
Section~\ref{sh4:sec}, the number of possible $v$ for this $b$
is at most
\begin{equation}\label{rad:vb}
              O_\varepsilon\bigl(H^\varepsilon(V/b)^{1/P}\bigr).
\end{equation}
This counts across all $p\ge P$ and over every $D$ yielding the
same $b$. Indeed an outside power with base greater than one has
$p\le\log_2 V$, and base one is counted just once. Information
lost by dropping the other conditions on $D$ can only enlarge
this upper bound.

The signed square representation $w=h z^2$ gives
$O_\varepsilon(H^\varepsilon\sqrt V)$ choices for $w$.
Now $w-v=kX\ne0$, so its signed divisors give
$O_\varepsilon(H^\varepsilon)$ possibilities for $k,X$.
For each there are $O_\varepsilon(H^\varepsilon)$ choices for
$e,s$, since $s\mid X$. Crucially, $b\mid D$ implies
\begin{equation}\label{rad:cube}
                   e s t^3\equiv w\pmod b .
\end{equation}
We have $(b,e)=1$ by construction and $(b,s)=1$ by
$\gcd(X,D)=1$. For each prime dividing the squarefree $b$ there
are at most three roots, including when the right hand side
vanishes. The Chinese remainder theorem gives at most
$3^{\omega(b)}\ll_\varepsilon H^\varepsilon$ classes, also for
$b=1$. Since $t\le V^{1/3}$ the number of choices for $t$ is
\[
          O_\varepsilon\bigl(H^\varepsilon(1+V^{1/3}/b)\bigr).
\]
Each $t$ determines $u$, then $D=(w-u)/(1728k)$, and finally
both fractions. We have not assumed the auxiliary relation
$v\ne1728Dk$.

Multiplying these bounds and summing over $b$ gives, for fixed $M$,
\begin{align*}
 &\ll_{P,\varepsilon} H^\varepsilon V^{1/2+1/P}
       \sum_{b\le H} b^{-1/P}(1+V^{1/3}/b)\\
 &\ll_{P,\varepsilon} H^\varepsilon
       \left(H^{1-1/P} V^{1/2+1/P}+ V^{5/6+1/P}\right).
\end{align*}
The second series converges for every fixed finite $P$.
Including $O(H^\lambda)$ choices of $M$ and the initial exceptions,
the number of first invariants to exclude is at most a constant
times
\begin{equation}\label{rad:exception}
 H^{2-\lambda/6}+
 H^{4\lambda+\varepsilon}\left(
 H^{1-1/P+\beta(1/2+1/P)}
       + H^{\beta(5/6+1/P)}\right).
\end{equation}
The first exponent inside parentheses is below two precisely in
the asserted range. At its upper endpoint the second exponent is
also below two because $(P+1)(5P+6)<6P(P+2)$ for $P\ge5$.
Choosing $\lambda,\varepsilon>0$ sufficiently small proves the claim.
\end{proof}

For example write $\beta=2(P+1)/(P+2)-\delta$ with
$0<\delta\le1$. The two exponents inside the parentheses in
\eqref{rad:exception} are at most $2-\delta/2$.
Taking $\lambda=\delta/10$ and $\varepsilon=\delta/30$ gives
a valid saving $\sigma=\delta/60$ in the exponent of $H$.
At equal heights the direct rectangular bound in
Corollary~\ref{av:most} is stronger. The estimate here is designed
for the long side of an asymmetric box.

\begin{remark}
Fix any $P\ge5$. The strict upper endpoint for the total second
height exponent in this proof is $3-2/(P+2)$. Reaching that
endpoint requires a saving in the first sum in
\eqref{rad:exception}. It comes from counting a possible single
small root of \eqref{rad:cube} even when $b$ exceeds the length
of the interval for $t$. Simply removing the one in that count
would be unjustified.
\end{remark}

\section{A longer range by separating repeated factors}
\label{bal:sec}

A complementary count works exactly where the first term of
\eqref{rad:exception} is expensive. We retain the factor of $v$
left after removing one copy of each old prime. Its size measures
how many new $p$-th powers can still occur.

\begin{theorem}[The long height window]\label{bal:main}
Let $P\ge5$ be a fixed integer and $0<\delta\le1$.
Put
\[
 \alpha_P=3-\frac{2}{2P+7}.
\]
There exists $\sigma>0$ such that, with at most
$O_{P,\delta}(H^{2-\sigma})$ exceptional rational first invariants
of multiplicative height at most $H$, the following holds.
For all rational elliptic curves $E$ with a remaining invariant, every
rational elliptic curve $F$ with
$\mathcal H(j(F))\le H^{\alpha_P-\delta}$ and every prime
$p\ge P$, projective congruence implies equality of invariants
and linear congruence implies $\Q$-isomorphism.
One can take $\sigma=\delta/240$.
\end{theorem}

\begin{proof}
Use the normalization of Section~\ref{sh4:sec} with
\[
 \beta=\frac{4(P+3)}{2P+7}-\delta,\qquad L=H^\beta,
 \qquad \theta=\frac{P+6}{4(P+3)}.
\]
In particular $0<\beta<2$ and $0<\theta<1$.
Work with a fixed $M$ until the last step. All counts permit
an arbitrarily small factor $H^\varepsilon$. The constants
may depend on $P$ and $\varepsilon$.

\smallskip\noindent
\emph{Small $s$.}
For $s\le V^\theta$, fix $u=e s t^3$ and $w=h z^2$.
As before the divisors of $w-u$ determine the possibilities for
$k,D$. Write $v=m l^p$ as in \eqref{sh4:fact}. Once $D$ is known
there are $O_\varepsilon(H^\varepsilon)$ possible $m$. Now
\[
                     m l^p\equiv w\pmod s
\]
since $w-v=kX$ and $s\mid X$. Both sides are units modulo $s$
by $\gcd(s,v)=1$. In particular $m$ is invertible modulo $s$.
For $s=1$ the congruence imposes no condition.
The number of possible $l^p$ is
$O_\varepsilon(H^\varepsilon(1+V^{1/P}/s))$.
Indeed, for each bounded prime $p$ there are at most
$p^{\omega(s)}$ residue classes of $l$ since $s$ is squarefree.
For any prescribed loss $\varepsilon'>0$, choose a fixed cutoff
so large that above it $V^{1/p}\le H^{\varepsilon'}$ for all
sufficiently large $H$. Count bases trivially there, recalling
that $p\le\log_2 V$ for $l>1$. This avoids claiming a uniform
divisor bound for $p^{\omega(s)}$ at growing $p$.
The estimate includes $l=1$. To sum, for each $s$ count
$t\le(V/s)^{1/3}$ and $z\le V^{1/2}$. Once $u,w,k,D,m,l^p$
are chosen, $v$ is fixed, so the reconstruction above applies.
Apart from the allowed $H^\varepsilon$ factor the total is bounded by
\[
 V^{5/6}\sum_{s\le V^\theta}
           \left(s^{-1/3}+V^{1/P}s^{-4/3}\right).
\]
The first series up to $V^\theta$ costs $O(V^{2\theta/3})$ by
integral comparison. This gives
\begin{equation}\label{bal:small}
 \ll_\varepsilon H^\varepsilon
 V^{5/6}\left(V^{2\theta/3}+V^{1/P}\right),
\end{equation}
using $\sum_{s\ge1}s^{-4/3}<\infty$.

\smallskip\noindent
\emph{Large $s$ and a second factor of $v$.}
The case $v=1728Dk$ is already bounded in
Section~\ref{sh4:sec} by $O_\varepsilon(H^{3/2+\varepsilon}\sqrt M)$.
Otherwise let $b$ be the squarefree product in Section~\ref{rad:sec}.
Write
\[
 D=bd,\qquad v=b r l^p,
\]
where $br$ is the entire part of $v$ supported on $\Sigma$ and
the prime divisors of $D$. In particular every prime of $r$
divides $b$ or lies in $\Sigma$. Work in a dyadic block
$B\le b<2B$, $R\le r<2R$. Here $B\le H$ and $BR\le V$.
There are $O_\varepsilon(H^\varepsilon(V/(BR))^{1/P})$
possible values of $l^p$, uniformly across the primes.

First run the proof of Theorem~\ref{rad:main} within the block.
Given $b$, the supported-integer count gives
$O_\varepsilon(H^\varepsilon)$ possibilities for $r$. After fixing
$v,w$, use the cube congruence \eqref{rad:cube} as before.
The block contributes at most
\begin{equation}\label{bal:first}
 \ll_\varepsilon H^\varepsilon(V/(BR))^{1/P}
                   V^{1/2}(B+V^{1/3}).
\end{equation}

For a second count fix $d,r,l^p,k$, leaving $b$ unknown.
There are at most $H/B$ choices for $d$, and we allow all $r$
in the indicated interval. Since $s\mid v-1728Dk$
and $(s,b)=1$, we have
\[
               s\mid r l^p-1728d k\ne0 .
\]
This leaves $O_\varepsilon(H^\varepsilon)$ choices for $s$.
With $e,h$ chosen, there are at most $V^{(1-\theta)/3}$
choices for $t$ because $s>V^\theta$. Now use
\[
                   h z^2\equiv u\pmod {|k|},\qquad
                   \gcd(k,u)=\gcd(k,v)\mid M .
\]
The root estimate of \eqref{sh4:cong} gives
$O_\varepsilon(MH^\varepsilon(1+\sqrt V/|k|))$ choices for $z$.
Each such choice gives $w$, hence $b=(w-u)/(1728dk)$, $v$
and $X$. Summing first over $k$ costs at most
$O_\varepsilon(MH^\varepsilon(\sqrt V+V H^{-1+\lambda}))$.
Since $\beta<2$, this is
$O_\varepsilon(MH^{2\lambda+\varepsilon}\sqrt V)$.
Thus the second bound for the same block is
\begin{equation}\label{bal:second}
 \ll_\varepsilon MH^{2\lambda+\varepsilon}
 (V/(BR))^{1/P}\frac{HR}{B}
                   V^{1/2+(1-\theta)/3}.
\end{equation}

\smallskip\noindent
\emph{Balancing.}
The $V^{1/3}$ term from \eqref{bal:first} contributes at most
$O_\varepsilon(H^\varepsilon V^{5/6+1/P})$. For the other term
use the minimum with \eqref{bal:second}, justified by
$\min(x+y,z)\le y+\min(x,z)$ for $x,y,z\ge0$. Bound this last
minimum by the weighted geometric mean with weight $1/P$ on
\eqref{bal:second}. To make this choice transparent, factor out
$(V/(BR))^{1/P}V^{1/2}$ from both estimates. Apart from the
divisor losses the two remaining quantities are
\[
 B,\qquad MH^{2\lambda}\frac{HR}{B}V^{(1-\theta)/3}.
\]
Giving the second one weight $\xi$ gives the exponent $\xi-1/P$
of $R$ and the exponent $1-2\xi-1/P$ of $B$ after restoring the
common factor. Thus $\xi=1/P$ cancels $R$ exactly. The power
of $B$ is $1-3/P>0$, so $B\le H$ gives
\begin{equation}\label{bal:block}
 \ll_\varepsilon (MH^{2\lambda})^{1/P}H^\varepsilon
         H^{1-2/P}V^{1/2+(4-\theta)/(3P)} .
\end{equation}
The number of blocks is logarithmic in each variable.
Inserting $V=1729^2 L H^{2\lambda}$, summing over $M$, and
including the original exceptions, we obtain a bound by a constant
times
\begin{align}
 H^{2-\lambda/6}
 +H^{8\lambda+\varepsilon}\big(& H^{3/2}
      +L^{5/6+2\theta/3}+L^{5/6+1/P}\notag\\
      &+H^{1-2/P}L^{1/2+(4-\theta)/(3P)}\big).
 \label{bal:end}
\end{align}
At $\beta_* = 4(P+3)/(2P+7)$, direct substitution gives
\[
 \beta_*(5/6+2\theta/3)=2,\qquad
 1-2/P+\beta_*(1/2+(4-\theta)/(3P))=2.
\]
Also $\beta_*(5/6+1/P)<2$ since $2P^2-36>0$ for $P\ge5$.
Thus all four terms in parentheses in \eqref{bal:end}
are at most $H^{2-\delta/2}$ for $\beta=\beta_*-\delta$.
Take $\lambda=\delta/40$ and $\varepsilon=\delta/20$.
The loss from the preliminary exclusions is then at most
$O(H^{2-\delta/240})$. This proves the theorem.
\end{proof}

\begin{cor}[Joint exclusion and a smaller exceptional set]\label{bal:stronger}
With the quantifiers and height range of Theorem~\ref{bal:main},
the number of exceptional first invariants is
\[
                 O_{P,\delta,\varepsilon}(H^{2-\delta/7+\varepsilon})
                       \qquad(\varepsilon>0).
\]
\end{cor}
\begin{proof}
We refine two parts of the proof. The lower bound on the three
coordinates and the upper bound on their repeated factors can use
different parameters. Also the normalization factor $M$ ranges
over a sparse set of integers.

\smallskip\noindent
\emph{Step 1. Count the repeated factors jointly.}
Use the definitions of $X,D,Y$, $B(A)$ and $Q$ from
Section~\ref{sh4:sec}. Put
\[
             \mu=\delta/7,\qquad \lambda=2\delta/7.
\]
Replace the two tests of \eqref{sh4:typ} by
\[
        \min(|X|,D,|Y|)\ge H^{1-\mu},
               \qquad Q=B(X)B(D)B(Y)\le H^\lambda .
\]
We verify the losses with these parameters directly. In particular
we will not invoke an estimate proved only for $\lambda<1/4$.

Let $\mathcal B$ consist of positive integers whose prime exponents
outside $S_0$ are either zero or at least two. This set is closed
under multiplication. The squarefull count in
Section~\ref{sh4:sec} gives
$\#(\mathcal B\cap[1,U])\ll U^{1/2}$. Consequently
$\sum_{r\in\mathcal B}r^{-1/2-\eta}<\infty$ for each $\eta>0$.

The three strips of small coordinates cost $O(H^{2-\mu})$.
For any remaining coordinate $A$, the number of first fractions
with $B(A)>H^{1/3}$ is at most
\[
 \ll H^2\sum_{\substack{r\in\mathcal B\\ r>H^{1/3}}}r^{-1}
 \ll H^{2-1/6}.
\]
Indeed $0<|A|\le1729H$, so that counting nonzero multiples of
$r$ costs $O(H/r)$, and one other coordinate costs $O(H)$.
This loss is acceptable since $\mu\le1/7$.

For the remaining triples put $r_A=B(A)$, so each $r_A\le H^{1/3}$.
We have $(r_D,r_Y)=1$ because $(D,Y)=(D,X)=1$. Write $X=r_Xx$,
$D=r_Dd$. There are $O(H/r_X)$ choices of the nonzero integer $x$.
For each, the divisibility $r_Y\mid Y$ requires
\[
                         1728r_Dd\equiv r_Xx\pmod{r_Y}.
\]
There are at most $\gcd(1728,r_Y)\le1728$ classes of $d$.
Since $r_Dr_Y\le H^{2/3}$ this leaves $O(H/(r_Dr_Y))$ choices of
positive $d\le H/r_D$. We have used no assumption of independence.
For $0<\eta<1/2$ the resulting sum is bounded using
\[
 H^2 \sum_{\substack{r_X,r_D,r_Y\in\mathcal B\\
           r_X r_D r_Y>H^\lambda}}\frac{1}{r_Xr_Dr_Y}
 \le H^{2-\lambda(1/2-\eta)}
          \left(\sum_{r\in\mathcal B}r^{-1/2-\eta}\right)^3 .
\]
Take $\lambda\eta<\varepsilon$. The preliminary exclusions thus
cost $O_\varepsilon(H^{2-\delta/7+\varepsilon})$.

\smallskip\noindent
\emph{Step 2. Keep the two parameters separate.}
Since $1-\mu>\lambda$, a retained $D$ still has a prime to
exponent one outside $S_0$. All transvection and distinct-invariant
reductions apply unchanged. Put
\[
 \beta_*=\frac{4(P+3)}{2P+7},\quad
 V=1729^2H^{\beta_*-\delta+\lambda+\mu}
   =1729^2 H^{\beta_*-4\delta/7}.
\]
The normalized integers $u,v,w$ are bounded in absolute value by
$V$ and $|k|\le 2V H^{-1+\mu}$. These are the two places where
a lower bound on the coordinates is used. We still have
$M=1728Q\le1728H^\lambda$. Since $Q\in\mathcal B$, the number of
possible values of $M$ is $O(H^{\lambda/2})$. We sum over values
of $M$, not over their decompositions into three factors. Indeed
the recovery of both fractions from $M,u,v,w,k$ uses $M$ alone.

\smallskip\noindent
\emph{Step 3. Recalculate the cost in one block.}
Let $\theta$ be as in Theorem~\ref{bal:main} and define
\[
 a_1=\tfrac56+\tfrac{2\theta}3,\qquad
 a_2=\tfrac56+\tfrac1P,\qquad
 a_3=\tfrac12+\tfrac{4-\theta}{3P}.
\]
The small-$s$ count \eqref{bal:small} and the first block count
\eqref{bal:first} use $V$ alone for the normalized coordinates.
In the second count the sum over $k$ now costs at most
\[
 \ll_\varepsilon M H^\varepsilon
       (\sqrt V+VH^{-1+\mu})\ll_\varepsilon M H^\varepsilon\sqrt V,
\]
since $\sqrt V H^{-1+\mu}=1729H^{\beta_*/2-1-\delta/7}\ll1$.
Thus the prefactor $MH^{2\lambda}$ in \eqref{bal:second} is
replaced by $M$. The interpolation weight $1/P$ remains the same.
The case $v=1728Dk$ uses only $k\mid M$ and the upper bound on
$|X|,D$ after fixing $M$. Therefore the bound per value of $M$,
up to $O_{P,\varepsilon}(H^\varepsilon)$, is
\[
       V^{a_1}+V^{a_2}
       +M^{1/P}H^{1-2/P}V^{a_3}+H^{3/2}\sqrt M.
\]
All quantities used in divisor and supported-integer estimates
are still bounded by fixed powers of $H$. Start those estimates
with smaller exponents to absorb the logarithmic number of blocks.

\smallskip\noindent
\emph{Step 4. Sum and check the exponents.}
For $i=1,2$ use $\beta_*a_i\le2$. After summation the exponent
of $H$ is at most $2-(4a_i-1)\delta/7\le2-\delta/7$.
For the third term the identity $1-2/P+\beta_*a_3=2$ gives
\[
 2-\frac{\delta}{7}\left(4a_3-1-\frac2P\right)
 =2-\frac{\delta}{7}\left(1+\frac{10-4\theta}{3P}\right)
 \le 2-\frac{\delta}{7}.
\]
The last term has exponent at most $3/2+2\delta/7\le2-\delta/7$.
Together with Step 1 these inequalities prove the corollary,
and hence Theorem~\ref{front:long}.
\end{proof}

The two useful specializations are
\[
 P=5:\quad K=H^{49/17-\delta},\qquad
 P=19:\quad K=H^{133/45-\delta}.
\]
The window increases with the lower cutoff on the primes.
The proof never estimates the total number of curves in a twist
class. Its exceptional set is a set of rational numbers, and
membership of a first invariant outside that set certifies all
its twists simultaneously.

\section{Comparison with specialization and the range of the height count}
\label{pd:sec}

\subsection{Density of pairs and density after projection}

The distinction between the two counts is important even in a square
box. There are $\asymp H^4$ ordered pairs of rational invariants of
heights at most $H$, but only $\asymp H^2$ first coordinates. A set
of $o(H^4)$ pairs can project onto every first coordinate. We explain
how the former estimate follows from existing specialization results,
and where the stronger estimate in Theorem~\ref{av:pairs} enters.

Jones \cite[Theorem~1.2]{avJ} bounds the number of non-Serre pairs by
$O(T^9(\log T)^\beta)$ among $\asymp T^{10}$ pairs of elliptic curves
in his ordering. Each curve has a minimal short integral model in
the sense of simultaneous fourth- and sixth-power scaling, with
coefficients bounded by $T^2,T^3$. Maximal joint image excludes
projective coincidences at primes $p\ge5$. This count weights twists
separately and changing to reduced $j$-height changes the sample.

For a direct comparison in $j$-height take the open set in
$\mathbf P^3$ with coordinates $[a:b:c:d]$ where $j=a/b$ and
$j'=c/d$ are finite and different from $0,1728$. The product of
two elliptic families with these invariants is an abelian scheme.
For example, for either invariant take
\[
 y^2=x^3-3w x-2w,\qquad w=j/(j-1728).
\]
Each ordered pair of reduced fractions with positive denominators
determines a distinct point of this open set of height
$\max(\mathcal H(j),\mathcal H(j'))$. The restriction to these
representatives loses no power in the square-box count.

For $p\ge5$ the geometric projective monodromy of the pair is
$G_p^2$, with $G_p=\mathrm{PSL}_2(\F_p)$. Indeed the projective
torsion cover in one variable over $\overline{\Q}$ is the full
modular cover $X(p)\to X(1)$, since fixing the pairing leaves
symplectic bases modulo the central signs \cite{cmDS}. The two
variables are independent, and adjoining the additional
transcendental $b/d$ preserves the product group. This argument
also explains why the choice of models is immaterial.

By Zywina \cite[Theorem~1.1]{avZ}, outside $o(H^4)$ points the
specialized adelic image has bounded index in the generic image.
A projective coincidence puts the two residual projective matrices
in the graph of a conjugation. Its intersection with $G_p^2$ has
order at most $|G_p|$, forcing index at least $|G_p|$. Thus only
finitely many primes remain. At any fixed one of them, the finite
image version of Hilbert irreducibility
\cite[Corollary~6.2]{avZ} gives $O_p(H^{7/2}\log H)$ exceptions.
This proves qualitative pair density zero simultaneously over the
primes without the local count of Section~\ref{av:sec}.

There is a stronger fixed-prime comparison. The finite \'etale
cover of projective linear identifications has geometric fibre
$\mathrm{PGL}_2(\F_p)$. Its two orbits under $G_p^2$ are the
determinant square classes, each of size $|G_p|$. Both are defined
over $\Q$ since the two determinants are cyclotomic. Each orbit
therefore gives an integral cover of degree at least $60$. The
projective thin-set theorem of Buggenhout, Cluckers, Salberger,
Santens and Vermeulen \cite[Theorem~1.1]{pdThin} bounds the number
of images of rational points by $O_p(H^3)$ in this parametrization.
The implied constant depends on the cover. The
$O_\varepsilon(H^{4/3+\varepsilon})$ estimate of
Theorem~\ref{av:pairs} removes the diagonal and handles the union
over all primes. It is small enough for the projection in
Corollary~\ref{av:most}.

Other related counts and moduli constructions have different inputs.
Bruin and Najman \cite[Theorem~1.1]{pdBN} count curves with fixed
level structure by a weighted height under hypotheses on the modular
stack. Chan, Loughran and Rome \cite[Theorem~1.1]{pdCLR} bound a
fixed thin subset in a weighted projective stack. Fisher
\cite{pdSurf} gives explicit birational models for congruence
surfaces in the elliptic-surface cases. Among recent preprints,
Li \cite{Li} treats a moving family at $j=0$, outside our two
nonspecial coordinates, while Zhang and Yang \cite[Theorem~1.1]{ZY}
give a conditional upper cutoff on congruence primes. None of these
comparisons supplies a rectangular count with both invariants
varying and the prime existentially quantified.

\subsection{A degree-seven obstruction at the lower end of the prime range}

There is a concrete reason to retain a restriction on the second
height when the prime range starts at five. The following is a
specialization of Fisher's family, with a height consequence.

\begin{prop}\label{pd:seven}
For all but finitely many rational $j$, every elliptic curve over
$\Q$ of invariant $j$ has a curve over $\Q$ with isomorphic
$5$-torsion and distinct nonspecial invariant
\[
 R(j)=-\frac{j(j^2-1456j-3670016)^3}{(7j-4096)^5}.
\]
For any fixed $c>0$, if $K\ge cH^7$, then $\gg_c H^2$ first
invariants of height at most $H$ have a distinct partner of height
at most $K$ in Theorem~\ref{av:pairs}.
\end{prop}

\begin{proof}
Write the given curve as $y^2=x^3-27u x-54v$, and set
$A=u^3$, $B=v^2$, $J=A/(A-B)=j/1728$. Use the parameter
$(\lambda:\mu)=(1:0)$ in Fisher \cite[Lemma~5.6, the formulas
following it, and Theorem~5.8]{pdFisher}. In his notation the
first three coefficients of the binary form $\mathcal D$, in
ascending powers of $\mu$, are
\[
 -(125A+64B),\qquad -1620u^2v,\qquad -66u(25A+56B).
\]
The normalized negative Hessian determinant gives
\[
 \mathcal C_4(1,0)=u(-3125A^2+9625AB-3584B^2).
\]
The identity $\mathcal C_4^3-\mathcal C_6^2=(A-B)^2\mathcal D^5$
and Fisher's equation for the second curve give
\[
 \frac{j'}{1728}=
 -\frac{J(2916J^2-2457J-3584)^3}{(189J-64)^5}.
\]
This simplifies to $j'=R(j)$. Fisher's congruence has nonsquare
Weil multiplier, which is allowed here. Remove the poles, the
special values on either side and the fixed points, a finite set.
The displayed rational function has degree seven, so
$\mathcal H(R(j))\le C\mathcal H(j)^7$ with an absolute $C$,
by homogenizing numerator and denominator. Count the reduced
fractions of height at most $\min(1,(c/C)^{1/7})H$ to conclude.
\end{proof}

\begin{prop}\label{pd:minimal}
Let $p\ge5$ be fixed. Suppose a nonconstant rational function
$f\in\Q(j)$ gives projectively isomorphic $p$-torsion at $j,f(j)$
on a non-thin set of rational $j$. If $f$ is not the identity,
then $p=5$ and $\deg f\ge7$. In particular the preceding degree is
minimal for this type of rational parametrization.
\end{prop}

\begin{proof}
Off finitely many points the scheme of projective identifications
is finite \'etale over the $j$-line. Without a degree-one component
its rational image is thin by definition. Thus there is an
identification over $\Q(j)$. After extending constants to
$\overline{\Q}$, the projective splitting fields coincide. The
pullback of $X(p)\to X(1)$ by $f$ is consequently connected and,
after normalization, is the same cover over the source $j$-line.
Projection to the original cover gives a self-map of $X(p)$ of
degree $\deg f$.

The branch orders above $0,1728,\infty$ are $3,2,p$ respectively
\cite{cmDS}. Pullback at a point of local degree $m$ changes a
branch order $e$ to $e/\gcd(e,m)$. The three orders are distinct
primes, so $f$ fixes the three branch values. All other points
above each of them have local degrees divisible by the corresponding
order. Summing the local degrees in each fibre shows that $\deg f$
is prime to $6p$. If $p\ge7$, Riemann--Hurwitz gives genus greater
than one for $X(p)$, so its self-map has degree one. A degree-one
map fixing the three values is the identity. For $p=5$ the least
integer greater than one prime to $30$ is seven.
\end{proof}

\begin{cor}[Allowing the prime to vary on a rational graph]
\label{pd:varying}
Fix a nonconstant rational function $f\in\Q(j)$ different from the
identity. Outside a set of rational $j$ of height density zero,
the pair $j,f(j)$ has no projective congruence at any prime $p\ge7$.
If $\deg f<7$, this holds simultaneously for every prime $p\ge5$.
\end{cor}

\begin{proof}
Use the same two elliptic families on the open subset of the
$j$-line where $j,f(j)$ are finite and nonspecial. Put $d=\deg f$.
The joint geometric projective image at $p$ projects onto $G_p$
in the first factor and onto a subgroup of index at most $d$ in
the second. Indeed the second cover is obtained by base change
along an extension of function fields of degree $d$. For $p$
large enough that $|G_p|>d!$, simplicity of $G_p$ rules out a
proper subgroup of index at most $d$ by the coset action.
Goursat's lemma now gives either $G_p^2$ or a graph of an
automorphism. A graph would imply equality of geometric splitting
fields and hence the same self-map of $X(p)$ as in
Proposition~\ref{pd:minimal}. This is impossible for $p\ge7$.

Apply \cite[Theorem~1.1]{avZ} to the product family over this open
subset of $\mathbf P^1$. Outside a set of density zero the adelic
index is bounded, so the graph index argument excludes every
sufficiently large prime simultaneously. For each remaining prime
in the stated range Proposition~\ref{pd:minimal} puts the exceptional
invariants in a thin set, of height density zero by Hilbert
irreducibility in its quantitative form \cite[Section~6]{avZ}.
\end{proof}

This statement concerns each fixed rational function separately.
It leaves open the location of the transition for arbitrary partners
as the second height grows. The example at $K\asymp H^7$ uses
$p=5$ and imposes no corresponding obstruction at primes above $17$.

\section{A sharp cutoff from good reduction and two rational invariants}
\label{tab:sec}

Write $S_r$ for the first $r$ rational primes. Let $\mathcal J_8$
be the set of rational numbers in the file of Matschke
\cite{tabBM} identified in Section~\ref{rep:sec}. It contains
$418816$ distinct values. Its completeness as an enumeration for
$S_8$ is unnecessary. In fact the repository reports a possible
defect in earlier computations of $S$-unit groups. We separate a
theorem on the actual entries from two exhaustive statements
supported by independent counts.

\begin{theorem}[An explicit set of rational invariants]\label{tab:main}
For any two elliptic curves $E,F$ over $\Q$ with
$j(E),j(F)\in\mathcal J_8$ and any prime $p>17$, a linear
isomorphism of $G_{\Q}$-modules $E[p]\simeq F[p]$ implies
$E\sim_{\Q} F$. There are no restrictions on their twists or
conductors. If an isomorphism intertwines the actions up to a
character $\chi$, then $E\sim_{\Q}F^\chi$.
Moreover $\mathcal G(S_5)$ holds.
\end{theorem}

\begin{cor}[Two classes with optimal cutoff]\label{tab:sharp}
For rational elliptic curves $E,F$, each of the following hypotheses
suffices for the implication $E[p]\simeq F[p]\Rightarrow E\sim_\Q F$
at every prime $p>17$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A quadratic twist of $E$ has good reduction outside $S_5$,
and every prime $q>11$ occurs in $D_F$ with exponent less than $19$.
\item $M_E\le500000$ and $v_q(D_F)<19$ at all $q\nmid D_E$.
\end{enumerate}
The cutoff cannot be lowered in either class or in
Theorem~\ref{tab:main} for the set $\mathcal J_8$.
\end{cor}
\begin{proof}
The positive implications follow from Corollaries~\ref{sharp:support}
and~\ref{sharp:one}. For optimality, take the pair found by Cremona
and recorded in \cite[pp.~1--2]{tabFisher}. The curves
\[
 \begin{split}
 E:\quad y^2+xy&=x^3-8x+27,\\
 F:\quad y^2+xy&=x^3+8124402x-11887136703
 \end{split}
\]
are $17$-congruent with different conductors $3675$ and $47775$.
They cannot be isogenous since conductor is invariant under isogeny.
Direct substitution gives
\[
 j(E)=-46585/243,\quad
 j(F)=48412981936758748562855/(3^2\,13^{17}).
\]
Both belong to $\mathcal J_8$, and $3675=3\cdot5^2\cdot7^2$.
This checks both sets of hypotheses without changing them as the
prime changes. The nontrivial congruence at $17$ is a literature
input. Our code verifies the invariants and membership.
\end{proof}

\begin{cor}[A test on the difference]\label{tab:det}
Put $R=X_ED_F-X_FD_E$ and suppose $R\ne0$.
If $R$ is $S_5$-supported and $v_q(D_ED_F)<19$ for every $q>11$,
then the implication holds for every prime $p>17$. In particular
it holds for two distinct integral invariants whose difference has
no prime factor above $11$, with no height bound.
For integral invariants satisfying $\max(|j(E)|,|j(F)|)\le 10^{21}$,
one can replace $11$ in the difference criterion by $19$.
\end{cor}
\begin{proof}
At any prime outside the respective support, $q$ cannot divide both
denominators, both $X$-numerators or both $Y$-numerators, since
$R=Y_ED_F-Y_FD_E$ as well. A congruence thus eliminates all
denominator primes outside the support by \eqref{sharp:gcd}.
For nonspecial invariants, the argument of
Corollary~\ref{sharp:support} gives a common twist with good reduction
outside the support. When one invariant is $0$ or $1728$ and the
other is nonspecial, the same argument applies to the nonspecial
curve. For the comparison with a zero numerator the other numerator
is a unit by the determinant condition. For the nonzero numerator
use the corresponding part of Theorem~\ref{sharp:shapeclasses}.
The conductor identity then gives the same reduction conclusion for
both curves. Two CM curves are covered by Lemma~\ref{tab:cm} below.

For $S_5$ apply $\mathcal G(S_5)$. In the bounded integral case,
the independent enumeration in Lemma~\ref{tab:integer} places both
invariants in $\mathcal J_8$. Apply Theorem~\ref{tab:main}.
\end{proof}

\subsection{CM and quadratic twists}

\begin{lemma}\label{tab:cm}
For a pair of rational CM elliptic curves, linear congruence
at one prime $p>17$ implies rational isogeny.
\end{lemma}
\begin{proof}
Use tangent maps to identify the CM fields $F_i$ and fix
compatible CM types. Over $F_i$ the endomorphisms are defined.
The order conductors of rational CM invariants are supported
on $2,3$ by \cite[Table~1]{cmZ}. Thus the Tate lattices are free
of rank one over $\OO_{F_i}\otimes\Z_p$, by complex uniformization.
Put $w_i=|\mu(F_i)|\le6$. For a unit $u$ of this local order,
apply CM reciprocity to the idele supported over $p$ with component
$u$ and component one elsewhere. Its inverse Artin symbol raised
to $w_i$ acts by $u^{w_i}$. Indeed the rational Tate module
formula of \cite[Theorem~5.1]{tabLomb} has the unit idele to
the inverse power multiplied by a global element of $F_i^\times$.
That element is a unit at every finite place, since both the
idele and the Tate multipliers are units. It therefore disappears
on raising to $w_i$. One may also apply the formula to an isogenous
curve with maximal CM order over $F_i$, obtained by enlarging the
period lattice to its $\OO_{F_i}$-span. The kernel is stable
under the scalar Galois action.

The units modulo scalar units of $\OO_{F_i}/p$ form a cyclic group
of order $p-1,p+1$ or $p$, by the split, inert and dual-number
descriptions. Take $u$ lifting a generator. If $F_1\ne F_2$, squaring
the above Galois element for the first curve puts it in
$G_{F_1F_2}$, and $u^{2w_1}$ is still nonscalar modulo $p$.
An element of $G_{F_2}$ inducing conjugation on $F_1$ does not
commute with this multiplier, since conjugation fixes only scalars
in the quadratic algebra for odd $p$, also in the ramified case.
This contradicts commutativity of the image of $G_{F_2}$ on
the second curve.

For a common field $F_1=F_2=F$, the same Artin element acts by
the same nonscalar multiplier on both modules. The multiplier
generates $\OO_F/p$ as an algebra. The intertwiner is therefore
linear over this algebra. Such maps are exactly the reductions of
geometric homomorphisms. Indeed the period lattices may be scaled
into $F$ and the lattice of multipliers taking the first into the
second localizes to the full module of local multipliers. This
follows by imposing the integral matrix-entry conditions in two
lattice bases, then tensoring with $\Z_p$. Its reduction gives all
the maps between the two rank-one free modules. On geometric Hom
the image over $F$ is a finite group of multipliers in $F^\times$,
as a basis is defined over a finite extension. Its order divides
$|\mu(F)|$. Over $\Q$ the order divides $2|\mu(F)|$, prime to $p$.
Summing the conjugates of a lift over this finite image and
multiplying by the inverse of its order modulo $p$ gives a rational
lift, necessarily an isogeny.
\end{proof}

\subsection{Making representatives and counting the smaller support}

For $j=a/b$ in lowest terms, $b>0$, $a(a-1728b)\ne0$, let $S$
contain $2,3$. The conditions for a representative with good
reduction outside $S$ are
\begin{equation}\label{tab:support}
 b\ \text{is $S$-supported},\qquad
 3\mid v_q(a),\quad 2\mid v_q(a-1728b)\quad(q\notin S).
\end{equation}
Necessity follows from the invariants of a model with good
reduction. To prove sufficiency, take an integer $d$ supported
on $S$ with the sign of $a-1728b$. For each $q\in S$ take the
unique valuation in $\{0,\ldots,5\}$ giving
\[
  v_q(d)\equiv-v_q(a)\pmod3,\qquad
  v_q(d)\equiv-v_q(a-1728b)\pmod2 .
\]
There are integers $u,v$ with $u^3=ad$, $v^2=(a-1728b)d$.
The equation
\[
              y^2=x^3-27u x-54v
\]
has invariant $j$ and discriminant supported on $S$, since
$u^3-v^2=1728bd$. All curves with this invariant are quadratic
twists of one another. For $j=0$ use $y^2=x^3+t$ and for $1728$
use $y^2=x^3+tx$. Up to quadratic twist among the models good
outside $S$, take $t=\prod_{q\in S}q^{e_q}$ with $0\le e_q<3$
in the first case. In the second case one must in principle
keep the sign of $t$ when reducing exponents modulo two.
The two signs are related up to isogeny and quadratic twist:
the quotient by $(0,0)$ has coefficient $-4t$. Thus it suffices
for our isogeny argument to use the positive representatives with
$0\le e_q<2$, allowing a rational two-isogeny before the twist.
At a prime outside $S$ the valuations of special coefficients in
good models are multiples of six or four respectively, by the
discriminant formula and minimality. This proves the asserted
representation of all good models. The two-isogeny is invertible
on the torsion considered here.

The computation \texttt{support.py} finds $8980$ distinct invariants
in the list for $S_5$ by \eqref{tab:support}, including $0,1728$.
Each nonspecial one gives exactly $2^6$ rational isomorphism
classes with good reduction outside $S_5$, since a twist must be
unramified elsewhere and there are six independent square classes
including the sign. For $j=0$ the count is $2\cdot6^5$, and for
$1728$ it is $2\cdot4^5$, this time counting both signs.
Consequently the list accounts for
\[
              8978\cdot64+2\cdot6^5+2\cdot4^5=592192
\]
distinct classes. This is the complete number independently
computed in \cite{tabBGR,tabvKM}. Equality proves coverage at
$S_5$, regardless of the completeness of the source of the list.

\subsection{A complete integral slice and the finite comparison}

\begin{lemma}\label{tab:integer}
If $j\in\Z$, $|j|\le10^{21}$ and either $j\in\{0,1728\}$ or
\eqref{tab:support} holds for $S=S_8$, then $j\in\mathcal J_8$.
\end{lemma}
\begin{proof}
Both special values occur. Every other candidate is uniquely
\[
 j=\pm a k^3,\qquad a=\prod_{q\in S_8}q^{e_q},\quad
 e_q\in\{0,1,2\},\qquad 1\le k,\quad ak^3\le10^{21}.
\]
For each candidate except $1728$ divide $|j-1728|$ repeatedly by
all primes in $S_8$. The remaining positive integer must be a square.
Rejecting residues other than one modulo eight is legitimate since
the remaining integer is odd. The test then corrects an approximate
square root in both directions by integer comparisons and checks
the square exactly. All products in these loops fit into signed
128-bit integers, including the first excluded cube on each pass.
The program \texttt{integral.cpp} visits $2\,257\,993\,290$ signed
candidates and returns $2209$ nonspecial values. The exact set
comparison in \texttt{check\_integral.py} gives equality with the
nonspecial integral entries of the file in this interval.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tab:main}]
It suffices to consider a linear isomorphism, since a scalar
character has square one by comparison of determinants and twisting
does not change $j$. The case of two CM curves is Lemma~\ref{tab:cm}.
Otherwise choose a non-CM member as $E$. Its invariant is nonspecial.
The checks of \eqref{tab:support} on every nonspecial entry and
the model above show that $E$ has a quadratic twist good outside
$S_8$. Both denominators are $S_8$-supported. Thus
Theorem~\ref{sharp:main} gives one common twist making both
curves good outside $S_8$. We use those twists in the rest of the
proof, keeping the notation $E,F$.

\smallskip\noindent
\emph{Comparison up to local signs.}
The number of test models is
$418814+3^8+2^8=425631$, allowing the rational two-isogeny at
$1728$. For each model $U:y^2=x^3+Ax+B$ compute the row
\[
 t(U)=(|a_q(U)|)_{q\in T},\quad
 a_q(U)=-\sum_{x\in\F_q}\left(\frac{x^3+Ax+B}{q}\right),
 \quad T=\{q\text{ prime}:23\le q\le311\}.
\]
These $56$ entries do not change under a quadratic twist good
outside $S_8$ or a rational isogeny. At $q\in T$ different from $p$,
a congruence implies equality of the signed traces modulo $p$
on the original pair. Consequently the rows of their representatives
agree after omitting $q=p$ and replacing each entry $x$ by
$\min(x\bmod p,(-x)\bmod p)$, with nonnegative residues.

The script \texttt{sieve.py} sorts the complete rows, with exact
byte comparisons. There are $371994$ classes, of which $45556$
have size at least two. The largest has size eight, and the number
of unordered pairs in the same class is $67104$. For every
$p\in\{19\}\cup T$ the reduced rows, with the omitted column set
to zero, give exactly this partition. To verify this it suffices to
compare the original class labels of adjacent equal rows in the
new ordering. The other inclusion is automatic. For $p>311$ one
has $|a_q|\le35$, so the same conclusion is immediate.
The thirteen rational CM invariants in \cite[Table~1]{cmZ} are
marked explicitly. No class contains both a CM and a non-CM
invariant. Hence both curves are non-CM.

\smallskip\noindent
\emph{Geometric isogeny.}
In each non-CM class connect two vertices if their invariants
annihilate a classical modular polynomial $\Phi_\ell$. Such an
edge gives a geometric cyclic isogeny of degree $\ell$
\cite{tabSuth}. The script \texttt{graph.py} builds spanning trees.
It screens pairs modulo $1009$, accepting an edge only if the
following integer is zero for $j_i=a_i/b_i$, $d=\ell+1$:
\[
 \sum_{r,s=0}^{d}[X^rY^s]\Phi_\ell\,
        a_1^r b_1^{d-r}a_2^s b_2^{d-s}.
\]
The resulting edge counts, with no disconnected class, are
\[
\begin{array}{c|rrrrrrrr|r}
 \ell&2&3&5&7&11&13&17&37&\text{total}\\ \hline
 \text{edges}&40946&12358&196&110&1&20&1&1&53633 .
\end{array}
\]
This calculation uses no claim that the degrees listed exhaust
all possible isogenies.

For completeness, \texttt{modular.py} constructs these polynomials.
Write $z$ in the upper half plane and $w=\exp(2\pi iz)$.
The classical polynomial is symmetric and monic of degree $d$
in each variable. Subtract $X^d+Y^d$. In the remaining symmetric
basis indexed by $0\le i\le j\le\ell$, the leading pole orders
under $X=j(z)$, $Y=j(\ell z)$ are $i+\ell j$, all distinct.
Indeed a tie with adjacent $j$ would require the smaller $j$ to
have $i=\ell$, which is impossible. Each basis element has leading
coefficient one. Cancel successively in decreasing order through
the constant term, using the existence of the classical polynomial
to guarantee that the expansion cancels. The needed truncation
of $wj(z)$ through degree $\ell(\ell+1)$ comes from
$E_4^3\prod_{r\ge1}(1-w^r)^{-24}$. For the product coefficients
$c_s$ the logarithmic derivative gives $c_0=1$ and
$s c_s=24\sum_{r=1}^s\sigma_1(r)c_{s-r}$. An independent comparison
with \texttt{polmodular} in PARI/GP gave the same integer matrices.

\smallskip\noindent
\emph{Descent of the isogeny.}
Thus $E,F$ are geometrically isogenous. The group
$\Hom_{\overline\Q}(E,F)$ is free of rank one. Galois acts on a
generator by a quadratic character $\delta$ (possibly trivial),
so $E\sim_\Q F^\delta$. At every $q\notin S_8$ the character
is unramified, by the good reduction of both curves and the
injection of geometric homomorphisms into homomorphisms of
auxiliary Tate modules. Thus it corresponds to a signed squarefree
product of primes in $S_8$.

For each of the $365173$ distinct non-CM rows and each of the
$511$ nontrivial characters, the following set has at least two
elements:
\[
   \{q\in T:\ \delta(q)=-1,\quad 0<|a_q|<19\}.
\]
The check intersects two $56$-bit masks, one per row and one per
character. The test for at least two set bits in a nonnegative
integer $B$ is that the bitwise intersection of $B$ and $B-1$ is
nonzero. The fallback calculation in the script is never needed.
If $\delta$ were nontrivial, choose such a $q\ne p$. Isogeny
gives $a_q(E)=-a_q(F)$ as integers, while congruence gives equality
modulo $p$. This forces $p\mid a_q(E)$, a contradiction.
The argument works even if $p$ divides the geometric isogeny degree.
Undo the common twist. This proves the assertion for $\mathcal J_8$.
The verified count for $S_5$ above proves $\mathcal G(S_5)$.
\end{proof}

\subsection{A single gcd for all primes in the question}

\begin{proof}[Proof of Theorem~\ref{front:A}]
In (i) suppose $E[p]\simeq F[p]$ with $p>17$. Since $D_E$ is
$S$-supported, \eqref{sharp:gcd} implies that every prime $q\notin S$
in $D_F$ occurs with exponent divisible by $p$. A nonempty list
of such primes contradicts $17$-smoothness of $e_S(D_F)$.
The common minimizing twist is now good outside $S$ by
\eqref{sharp:cond}. Use $\mathcal G(S)$ and undo the twist.
Part (ii) is Corollary~\ref{tab:det}. For (iii), the argument
for $\mathcal J_8$ is Theorem~\ref{tab:main}. Its extension to the
full union is Theorem~\ref{nine:main} below, whose proof uses only
the earlier finite comparison and the additional table checks.
The pair in Corollary~\ref{tab:sharp} has $e_S(D_F)=17$ and
belongs to $\mathcal J_8\subseteq\mathcal J_9^*$. It proves both
optimality assertions.
\end{proof}

\begin{cor}[A finite list of candidate primes]\label{tab:filter}
Suppose either that a twist of $E$ is good outside $S=S_5$, or
that $M_E\le500000$. In the first case let $T'$ be the primes of
$D_F$ outside $S$. In the second let $T'$ be the primes of $D_F$
not dividing $D_E$. Use either choice when both apply. If a
counterexample to \eqref{front:goal} occurs, then $T'$ is nonempty
and $p$ divides
\[
 \gcd_{q\in T'}\gcd\bigl(v_q(D_F),\,(q+1)^2-a_q(C)^2\bigr),
\]
where $C$ is a minimizing twist of $E$. It has good reduction
at all $q\in T'$ in a counterexample.
\end{cor}
\begin{proof}
For an empty list use the previous proof or
Corollary~\ref{sharp:one}. Otherwise apply \eqref{sharp:local}
at every listed prime and multiply the two possible signed
expressions. The squared trace is independent of the minimizing
twist, since two good twists differ locally by an unramified
character.
\end{proof}

\begin{example}[Arbitrary exponents on the first six primes]
Suppose a quadratic twist $C$ of $E$ is good outside $S_5$ and
$D_F$ is supported on $S_6$. Then \eqref{front:goal} holds unless
\[
 p=19,\quad |a_{13}(C)|=5,\quad
                19\mid v_{13}(D_F),\quad v_{13}(D_F)>0 .
\]
Indeed if $13$ is present, the Hasse interval gives
$7\le14\pm a_{13}(C)\le21$. The only prime above $17$ dividing
one of these counts is $19$, requiring the specified trace.
If $13$ is absent apply Theorem~\ref{front:A}.
For the first curve in Corollary~\ref{tab:sharp}, counting solutions
modulo $13$ gives $a_{13}=-3$, so the two counts are $11,17$.
Thus this fixed curve satisfies \eqref{front:goal} against every
curve whose denominator is supported on $S_6$, even for $13^{-19}$
as the second invariant. In fact whenever $13\mid D_F$, even with
arbitrary other primes in $D_F$, the same first curve rules out
a congruence above $17$ directly by \eqref{sharp:local}. The cutoff for this fixed curve and
that family is again optimal.
\end{example}

\section{Scope of the local tests and smaller levels}\label{pl:sec}

\subsection{What the comparison uses}
At a place $q\ne p$, the mixed case of a local twist to good and
split multiplicative reduction, with $p$ dividing the multiplicative
discriminant valuation, is already explicit for $p\ge5$ in
\cite[Proposition~2.5]{plFKS}. For potentially good reduction,
compare Studnia \cite[Proposition~2.1.4]{plStud} on the Artin
conductor and inertia, and Freitas and Mocanu
\cite[Lemma~6.12]{plFM} on equality of the inertial fields for
semistability defect at least three. At the residue characteristic
itself, \cite[Lemma~8.10]{plFM} treats preservation of potentially
good supersingular reduction for $p\ge11$. Li \cite[\S6, before
Lemma~6.2]{Li} compares conductors after a common twist for an
integral partner of the specified moving CM family. The comparison
in Theorem~\ref{sharp:main} allows arbitrary residual images. It
combines a global minimizing twist, the full valuations truncated at
each prime power of the level, and the signed point count at a prime
in just one denominator.

The two finite inputs have different scopes. Theorem~1.3 of
\cite{sharpCF} bounds both conductors. Corollary~\ref{sharp:one}
applies it after controlling the second minimizing conductor by
its denominator. For $S_5$, \cite[\S6.4]{tabBGR} independently
confirms the count of \cite{tabvKM}. Already for $S_6$, Best and
Matschke \cite[Table~1 and \S2.4]{plBest} distinguish their computed
list from a proof of completeness. The stated software caveat in
\cite{tabBM} gives a further reason to separate the comparison on
$\mathcal J_8$ from an assertion for all curves good outside $S_8$.
The finite test of Lemma~\ref{tab:integer} provides a second way
of using that list.

\begin{cor}[An integral partner of a listed invariant]\label{pl:partner}
Suppose $j(E)\in\mathcal J_8$ and $E$ has a quadratic twist good
outside $S_8$. The latter condition is automatic for
$j(E)\notin\{0,1728\}$ under this membership hypothesis.
If $j(F)$ is integral with $|j(F)|\le10^{21}$, then a linear
congruence at any prime $p>17$ forces $E\sim_\Q F$. There is no
condition on the prime divisors of $j(E)-j(F)$.
\end{cor}
\begin{proof}
The model for \eqref{tab:support} gives the automatic assertion.
The simultaneous minimum and \eqref{sharp:cond} give a twist of
$F$ good outside $S_8$, since $D_F=1$. The necessary conditions
in \eqref{tab:support} and Lemma~\ref{tab:integer} put $j(F)$ in
$\mathcal J_8$, including the two special values. Apply
Theorem~\ref{tab:main}.
\end{proof}

\subsection{The local identities below the isogeny threshold}

\begin{prop}\label{pl:small}
Let $n>1$ be prime to $6$, excluding powers of $5$ and the single
level $7$. If $E[n]\simeq F[n]$ over $G_\Q$, simultaneous
minimization and \eqref{sharp:cond}--\eqref{sharp:gcd} hold.
The divisibility in \eqref{sharp:local} holds with the lower bound
\[
                      q\ge\max\{7,(\sqrt{n\eta_E}-1)^2\}.
\]
The conclusion for $q\mid n$ in Theorem~\ref{sharp:main} is
unchanged. The two numerator restrictions in
Theorem~\ref{sharp:shapeclasses} hold for a projective congruence
whenever the level has a prime factor at least $17$ or has two
distinct prime factors at least $5$.
\end{prop}

\begin{proof}
If $n$ has two distinct prime factors, at every $q$ choose a prime
$p\mid n$ different from $q$. In the proof of simultaneous
minimization at such a place the only numerical requirement is
$p\nmid24$. In particular the twist gives semistability whenever
either denominator is divisible by $q$.

For a power of $p\ge11$, it remains to check the comparison at $p$.
In Lemma~\ref{sharp:inertia} a positive $d$ satisfies $2\le d\le10$.
Indeed the two terms of the short discriminant have valuations
$3v_p(u)$ and $2v_p(v)$, precluding $d=1$. In the line case
$0<w\le1/(p-1)<1/6$, so
$-1+1/(p-1)<w-d/12<0$ as required. In the plane case put
$c=(p^2-1)/12$. The label $1/(p^2-1)-d/12$ can be neither $0$
nor $1/(p-1)$ modulo $\Z$, since $c$ divides neither $1$ nor
$p$. Equality with $p/(p^2-1)$ modulo $\Z$ would require
$d\equiv-12/(p+1)\pmod {12}$. Even at $p=11$ this would require
$d=11$. The remaining label of good supersingular reduction
requires $d=0$. This proves precisely the semistability comparison
needed at $p$, also after any common twist.

Consider now $n=7^a$ with $a\ge2$. The same plane argument works
since $c=4$ and $12/(p+1)$ is not integral. In the line argument
the only additional possibility is $d=2$ and $w=1/6$, giving
the trivial character on the line. After scaling, the good model
then reduces to $y^2=x^3+v_0$ with $v_0\ne0$ and is ordinary
over $\F_7$, since the coefficient of $x^6$ in $(x^3+v_0)^3$
is $3v_0$. The connected line of its ordinary Tate module is
inertia-stable, being the kernel of reduction at each level.
The quotient character on inertia has finite order dividing six,
as good reduction is attained over $\Q_7(7^{1/6})$. Its reduction
is the mod $7$ cyclotomic character by the determinant and the
trivial action on the reduced connected line. Hence it is the
Teichm\"uller lift $\omega$ of this character. Write $\chi_7$
for the $7$-adic cyclotomic character. The difference from the
semistable ordinary or multiplicative trace on inertia is
\[
  \omega+\chi_7\omega^{-1}-1-\chi_7
               =(\omega-1)(1-\chi_7\omega^{-1}).
\]
It is nonzero modulo $49$ on an element with
$\chi_7\equiv-8\bmod49$, which exists by total ramification of
the cyclotomic extension. Thus this possibility is excluded by
the second digit. At level seven alone the inertia comparison
really can fail. The curves $y^2=x^3+1$ and $y^2=x^3+7$ over
$\Q_7$ have good and additive reduction respectively. Their
mod $7$ inertia characters agree as unordered pairs by this
calculation. Both representations split, since the automorphism
$(x,y)\mapsto(\zeta_3 x,y)$ is defined over $\Q_7$ and has
distinct eigenvalues modulo seven.

Once semistability has been obtained, the Kummer valuation
argument of Lemma~\ref{sharp:kummer} works for each $p\mid n$,
including $5,7$. A good member paired with a multiplicative
one is ordinary, since good supersingular inertia is irreducible
by the $d=0$ calculation. Nontriviality of the mod $p$ cyclotomic
character on inertia distinguishes the Tate line. The valuation
comparison and the mixed point-count divisibility therefore follow
before applying Hasse's bound. Since $n\ge11$, that bound gives
$q\ge7$. This suffices both for reduction of rational two-torsion
and for $q+1+2\sqrt q<2q$, proving the assertions on the point
count and on $q\mid n$.

Finally, if two primes at least five are available, compare at
each $q$ using one of them different from $q$. After removing its
quadratic character the proof of Theorem~\ref{sharp:shapeclasses}
away from the residue characteristic applies unchanged. The
character can depend on the chosen prime since the numerators
are invariant under quadratic twist. For a single factor $p\ge17$
the proof at $q=p$ uses $1/(p-1)<1/12$ and
$(p^2-1)/12>p$, both valid at $17$.
\end{proof}

\section{A larger finite comparison with exact input membership}
\label{nine:sec}
Let $\mathcal J_9^*$ be the union of $\mathcal J_8$ and the
rational invariants in the file for the first nine primes marked
\texttt{incomplete} in \cite{tabBM}. This second file has
$1\,338\,028$ distinct entries and omits $15$ elements of
$\mathcal J_8$. We use their union, with the fifteen additional
elements appended in lexicographic order of the canonical input
strings. There is no claim of completeness for $S_9$.

\begin{theorem}\label{nine:main}
If $E,F$ are rational elliptic curves with both invariants in
$\mathcal J_9^*$, of cardinality $1\,338\,043$, then every
$G_\Q$-linear congruence at a prime $p>17$ implies $\Q$-isogeny.
All twists are allowed. The cutoff is optimal on this set.
\end{theorem}
\begin{proof}
Apply the proof of Theorem~\ref{tab:main} with $S_9$.
The script \texttt{traces.py} verifies coprimality, the support
conditions and the integral model identity on each nonspecial
fraction. The two special invariants contribute $3^9$ and $2^9$
test models under the conventions above. There are
$1\,338\,041+19\,683+512=1\,358\,236$ models in total.
Use the $64$ primes from $29$ through $367$ and compare each
reduced partition at $19,23$ and these $64$ primes separately,
deleting the residual column whenever it occurs.
The absolute rows have $1\,213\,275$ classes, $125\,920$
nonsingletons, maximum size eight, and $175\,817$ unordered
pairs. In each comparison the partition is identical. Larger
primes require no additional test since the absolute entries
are at most $38$ by Hasse. No class mixes CM and non-CM.

For the $1\,193\,076$ non-CM classes the integer modular-polynomial
test gives a spanning tree in every class. Here are the numbers
of accepted edges.
\[
\begin{array}{c|rrrrrrrr}
 \ell&2&3&5&7&11&13&17&37\\ \hline
 \#&114180&30358&261&134&1&21&1&1
\end{array}
\]
Each of the $1023$ nontrivial quadratic characters supported
on the sign and the nine primes has at least two witnesses
with $0<|a_q|<19$ on every non-CM row. This removes the descent
sign even after omitting one prime. The CM argument is unchanged.
Optimality follows from the inclusion of the Cremona pair.
\end{proof}

The two implementations of the point counts gave $86\,927\,104$
signed traces with the same SHA-256 value. The direct CUDA
computation used $16\,116\,828\,376$ character terms on an NVIDIA
GeForce RTX 3050 6GB Laptop GPU. The CPU used the histogram
implementation. The second input digest and the signed trace
digest, respectively, are
\begin{center}\footnotesize\ttfamily
12c20cca03c12e5a298a241e2c44a7d78ee1481fe08f8f5b39c5abf768507ad6\\
a8df02c6f766c893fa388867d3cfb2e69d549d1f19ba9ca354635100ab8b5dfa
\end{center}
The integer size checks in Section~\ref{rep:sec} apply with
$367$ in place of $311$. The scripts for this section are in
the main code directory of the archive, while the earlier
$S_8$ calculation is in the baseline directory.

\section{Mixed CM congruences at inert levels}\label{cm:sec}

Let $E/\Q$ have geometric CM field $F$ of fundamental discriminant
$D_F$, and let $A/\Q$ be any elliptic curve. Write $N(C)$ for the
conductor of a rational elliptic curve $C$, $M_C$ for the least
conductor of a quadratic twist (allowing the identity), $D_C$ for
the positive denominator of $j(C)$ in lowest terms and
$b_C=\operatorname{rad}(D_C)$. In this section put
\[
   M=M_E,\qquad b=b_A,\qquad
   \Psi(t)=t\prod_{q\mid t}(1+1/q),\qquad
   g(t)=g(X_0(t)).
\]
Write $\omega(t)$ for the number of distinct prime factors of $t$.

Let $m>1$ be supported on primes $p\ge13$ inert in $F$.
Assume projective congruence at level $m$, meaning that one
$\Z/m\Z$-linear isomorphism intertwines the actions up to scalar units.
The scalar is a character, and its square is one by the Weil pairing.
Thus each $p^a\Vert m$ gives a character $\chi_p$ with values in
$\{1,-1\}$ such that $A^{\chi_p}[p^a]\simeq E[p^a]$.
These characters need not be specified compatibly.

\begin{theorem}[A genus obstruction]\label{cm:main}
In this setting
\begin{equation}\label{cm:cond}
 M_A=Mb,\qquad (M,b)=1,\qquad b^m\mid D_A.
\end{equation}
Each $q\mid b$ satisfies $q\nmid mD_F$ and
$q\equiv(D_F/q)\pmod m$. If $q$ splits in $F$ then
$4q\ge |D_F|m^2$.

Suppose, in addition, that at least one of the following holds:
\begin{enumerate}
\item $j(E)\ne1728$, or $E$ has a quadratic twist good outside $2$,
\item $m$ is a prime power,
\item $A^\chi[m]\simeq E[m]$ for a single quadratic character $\chi$.
\end{enumerate}
Then a single such character always exists. If $A$ is non-CM, one has
\begin{align}
 2g(Mb)-2&\ge 2^{\omega(M)}\left\lfloor m^2/16\right\rfloor,
                       \label{cm:g}\\
 \Psi(M)\prod_{q\mid b}(q+1)&>\tfrac38\,2^{\omega(M)}m^2.
                       \label{cm:psi}
\end{align}
\end{theorem}

The proof does not use a catalogue of elliptic curves or a conjecture
on rational points. The factor $2^{\omega(M)}$ comes from the common
Atkin--Lehner signs. A correction of the CM form at the denominator
primes avoids increasing the level beyond $Mb$.

\subsection{Local comparison}
We recall the local details to treat prime powers and the variation
of the quadratic characters. We use the formal group, good reduction
and Tate uniformization as in \cite[Chs.~IV,V,VII]{sharpSil}
and \cite[Chs.~IV,V]{sharpAdv}. The rational CM list
\cite[Table~1]{cmZ} shows that all CM order conductors here divide
a power of six, and $F$ has class number one. At $p\mid m$ the
torsion $E[p^a]$ is free of rank one over $\OO_F/p^a\OO_F$ by
complex uniformization. Over $F$ the action is by multiplication,
and an element inducing conjugation on $F$ acts semilinearly.
This follows by identifying the geometric endomorphism algebra via
its action on the tangent space.

Fix $p^a\Vert m$ and put $C=A^{\chi_p}$. Inertia at $p$ fixes $F$
and acts on $E[p]$ through $\F_{p^2}^\times$. Its determinant is
surjective, so it cannot act by scalars. This gives irreducibility
over $\F_p$ and excludes potentially multiplicative reduction for $C$
at $p$ by the Tate filtration. Thus $p\nmid b$.

For $q\mid b$, twist both curves locally so that $C$ is a split
Tate curve. Its inertia is upper unitriangular on $p$-power torsion.
Modulo $p$ this action is trivial, since the CM image has order
dividing $2(p^2-1)$. The inertia on the twisted $E$ is finite and
reduction modulo $p$ is injective on finite subgroups of
$\operatorname{GL}_2(\Z_p)$ for $p$ odd. Hence this twist has good
reduction. Inertia fixes $F$ by faithfulness of the endomorphism
action on the Tate module, giving $q\nmid D_F$.
The full $p^a$-torsion of the Tate curve is consequently unramified.
A $p^a$-th root of the Tate parameter belongs to the maximal
unramified extension, so $p^a\mid v_q(D_A)$.

Arithmetic Frobenius has trace $q+1$ modulo $p^a$ and a primitive
eigenvector of eigenvalue $q$ from the roots of unity.
If $q$ is inert, semilinearity gives trace zero. If $q$ splits,
the primitive eigenvector is a unit of the local quadratic ring
modulo $p^a$, forcing the multiplier to be $q$, whence $q\equiv1$.
This proves the asserted congruences at the full level $m$.
For split $q$, use the same local Tate twist for all $p$, allowing
an extra unramified quadratic sign on the good CM model. Indeed
at a fixed $q$ any two quadratic twists with good reduction differ
by an unramified character. Thus Frobenius on any one good local
twist of $E$ acts by a scalar at every $p^a\Vert m$.
Its reduction endomorphism commutes with the specialized field $F$,
whose centralizer is $F$ in either the quadratic or quaternion
endomorphism algebra. Frobenius therefore equals some
$\alpha=s+t\theta\in\OO_F$ of norm $q$, for an integral basis
$1,\theta$. The scalar conditions imply $m\mid t$. Since $t\ne0$,
\[
 4q=\Tr_{F/\Q}(\alpha)^2+|D_F|t^2\ge |D_F|m^2.
\]

\begin{lemma}\label{cm:inertia}
For the linear pair $E,C$ at $p^a$, the minimal discriminant
valuations at $p$ coincide. Both reductions become supersingular
over an extension giving good reduction.
\end{lemma}
\begin{proof}
For either curve take a minimal short equation $y^2=x^3+ux+v$
and set $d=v_p(\Delta)$, with $v_p(p)=1$. Integrality of $j$
and $j-1728$ gives $3v_p(u),2v_p(v)\ge d$, hence $0\le d<12$
by minimality. For $r^{12}=p^d$ the coordinates
$(x/r^2,y/r^3)$ give good reduction. Inertia preserves the kernel
of reduction, since it changes $r$ only by a unit. In the ordinary
case this kernel on $p$-torsion would have order $p$, contrary to
irreducibility. Thus every nonzero $p$-torsion point has formal
parameter $T=-rx/y$ of positive valuation.
The valuations are equal since otherwise zero and the points of
largest valuation form a proper nonzero inertia-stable subgroup.
Writing $h=p^2-1$, the series $[p](T)/T$ reduces to order $h$
and has constant coefficient $p$. Weierstrass preparation gives
valuation $1/h$ for every nonzero torsion parameter.

Take $\pi^h=p$, $k=1-hd/12$. Reducing $(-x/y)\pi^{-k}$ on
nonzero torsion and sending zero to zero gives an additive injection
into $\overline{\F}_p$, since the higher terms of the formal group
law vanish after scaling and reduction. The character on that
image is $\psi^k$, where
$\psi(\sigma)=\overline{\sigma(\pi)/\pi}$ has order $h$ on inertia.
The two characters over $\overline{\F}_p$ are $\psi^k,\psi^{pk}$.
Comparing the representations gives $k_C\equiv k_E$ or
$pk_E$ modulo $h$. The second possibility implies $h/12\mid p-1$,
which fails for $p\ge13$. The first gives $d_C=d_E$.
\end{proof}

At $q\nmid pb$ both curves have potentially good reduction. Their
finite inertia images inject under reduction modulo $p$ and have
order prime to $p$ by the Cartan normalizer bound. Averaging over
each ramification subgroup shows that the dimensions of invariants
are unchanged by reduction. The Artin conductors agree, including
the wild terms. At $p$ the lemma gives equality of conductor
exponents since the possibilities are zero and two. These arguments
apply after every simultaneous quadratic twist.
For $q\mid b$, the congruences already proved imply $q\ge 2m-1$.
Locally the pair has exponents zero and one after making $E$ good
and $C$ multiplicative. A ramified quadratic twist gives two
additive exponents equal to two. The change between these cases
is achieved globally at this prime alone by the character of
$\Q(\sqrt{(-1)^{(q-1)/2}q})$, unramified at all other finite
primes. Therefore a twist minimizing either conductor minimizes
both, giving \eqref{cm:cond}.

\subsection{Reconciling the quadratic characters}
\begin{lemma}\label{cm:align}
If $j(E)\ne1728$, there exists a quadratic character $\chi$ with
$A^\chi[m]\simeq E[m]$. The same conclusion holds when $j(E)=1728$
and $E$ has a quadratic twist with good reduction outside $2$.
\end{lemma}
\begin{proof}
Fix distinct $p,r\mid m$ and put $\eta=\chi_p\chi_r$.
Suppose first $F\ne\Q(i)$. At $q\ne p,r$ the inertia traces on
the auxiliary Tate modules of $A$ and of $E$ are integers of
absolute value at most two, independent of the auxiliary prime.
For potentially multiplicative reduction these are signed traces
of unipotents. For potentially good reduction they are traces of
automorphisms of the good special fibre: after a finite Galois
extension giving good reduction, inertia acts on the reduction
through the descent isomorphisms and is trivial on the residue
field. For $E$ on $I_q\cap G_F$ these automorphisms centralize
$F$, so are roots of unity in $F$. Their traces are nonzero since
$i\notin F$. The two residual congruences thus give equalities of
integer traces after twisting, forcing $\eta=1$ on $I_q\cap G_F$.

At $q=p$, compare $A^{\chi_r}$ and $E$ on $r$-torsion.
They have the same inertia order. For potentially good reduction
at $p\ge5$ this order is $12/\gcd(12,d)$ for minimal discriminant
valuation $d$. Indeed the scaling by $p^{d/12}$ gives a tame
inertia action of that order on the reduced differential, and
the action is faithful since automorphisms of an elliptic curve
in characteristic greater than three act faithfully on its
tangent space. Thus $d_{A^{\chi_r}}\equiv\pm d_E\pmod{12}$,
because in a short equation at least one of $3v_p(c_4)$
and $2v_p(c_6)$ equals $d$ for potentially good reduction
(use $c_4^3-c_6^2=1728\Delta$). Thus $d$ is even or divisible
by three and the order lies in $\{1,2,3,4,6\}$, in each case
with all units modulo the order represented by signs. Lemma~\ref{cm:inertia} gives $d_{A^{\chi_p}}=d_E$.
A ramified $\eta$ would change the valuation by six modulo twelve,
forcing $d_E=3$ or $9$. This would give inertia of order four
inside $\mu(F)$ since $p$ is inert and inertia fixes $F$,
a contradiction. The same argument works at $r$.
The restriction of $\eta$ to $G_F$ is now unramified at every
finite prime. By class field theory and $h(F)=1$ it is trivial.

For $F=\Q(i)$ under the hypotheses of the lemma one may twist $E$
to have good reduction outside $2$. Indeed for $j(E)\ne1728$ the
only other invariant is $66^3$, represented by $y^2=x^3-11x-14$
of discriminant $512$. Such a twist changes all $\chi_p$ by the
same factor. The preceding comparisons then show that $\eta$ is
unramified outside two, since $d_E=0$ at $p,r$ and inertia at
other odd primes has trace two on $E$. At $5$ both linear twists
of $A$ have good reduction, since $5\nmid b$, and their traces
equal $a_5(E)$ by Hasse since $4\sqrt5<13$. This trace is nonzero:
Frobenius at the split prime $5$ has norm five in $\Z[i]$ and
cannot be purely imaginary. Hence $\eta(5)=1$. Of the characters corresponding to
$1,-1,2,-2$ only the first two remain.

Thus in all cases $\eta$ is trivial or the character of $F$.
Twisting $E$ by the latter leaves every $E[p^a]$ in question
isomorphic to itself: the endomorphism $\sqrt{D_F}$ multiplied
by the conductor of the CM order intertwines the actions and
has degree prime to $m$. Fixing any one of the $\chi_p$ and
combining the resulting isomorphisms by the Chinese remainder
theorem proves the lemma. The resulting isomorphism need not
be the originally prescribed projective marking.
\end{proof}

\subsection{Matching the expansion at several cusps}
Assume the linear congruence has been arranged and take a simultaneous
minimizing pair, again denoted by $E,A$. Both conductors are now
$M,Mb$ respectively. By modularity let $f_E,f_A$ be the associated
normalized weight-two newforms. We use the classical newform and
modular curve theory of \cite{cmBCDT,cmAL,cmDS}.

\begin{lemma}\label{cm:signs}
The local Atkin--Lehner signs agree at every prime dividing $M$.
\end{lemma}
\begin{proof}
These signs are the local root numbers by local compatibility and
the newvector formula \cite{cmCar,cmSch}. At a prime $q\ge5$ of
additive potentially good reduction the root number depends only
on $q$ and the tame inertia order $e$: for $e=2,6$ it is
$(-1/q)$, for $e=4$ it is $(-2/q)$, and for $e=3$ it is $(-3/q)$
\cite[Proposition~2]{cmRoh}. The orders coincide by the inertia
comparison away from $m$ and Lemma~\ref{cm:inertia} at primes of $m$.

At $q=2,3$ take an auxiliary prime $p\mid m$ and an arithmetic
Frobenius lift $s$ at $q$. For either curve and $u\in I_q$, the
trace of $su$ is an integer of absolute value at most $2\sqrt q$.
Indeed after an extension giving good reduction, the action on
prime-to-$q$ torsion is induced on the special fibre by the relative
$q$-power Frobenius followed by the descent isomorphism from the
conjugate fibre. This is an endomorphism of degree $q$, giving the
claim by the degree quadratic form. Thus the traces of $u$ and
$su$ are equal for the two curves, by congruence and $4\sqrt q<p$.
Cayley--Hamilton for $s$, of determinant $q$, gives equality for
$s^j u$ for all integers $j$. Hence the semisimplified Weil
representations coincide, and the monodromy operators vanish by
potentially good reduction. This proves equality of the root numbers.
\end{proof}

\begin{proof}[Proof of the genus and index bounds]
Write $V_d f(z)=f(dz)$ and form the cusp form of level $Mb$
\[
        H=f_A-\prod_{q\mid b}(1+a_q(A)V_q)f_E.
\]
It is nonzero when $A$ is non-CM. Indeed $H=0$ would give equal
good traces outside a finite set, forcing isogeny by Faltings' theorem.
Put $L=\lfloor m^2/16\rfloor$. We check vanishing of the first $L$
Fourier coefficients. At a common good prime $\ell\le L$ outside
$m$, congruence and $4\sqrt\ell<m$ give equality of traces.
At common good primes dividing $m$ both traces are zero by
supersingularity. At primes dividing $M$ both local Euler factors
are one. For $q\mid b$ with $q\le L$, the split estimate excludes
splitting, so $a_q(E)=0$ by semilinearity. Also $q^2>L$.
Thus the correction by $V_q$ supplies exactly the required
multiplicative coefficient, without a second power entering the
range. Multiplicativity of the coefficients now proves the claim.

For each exact divisor $Q$ of $M$ the form $H$ is an eigenform
of $W_Q$ by Lemma~\ref{cm:signs}. Indeed an Atkin--Lehner matrix
at level $Mb$ has the form
$\left(\begin{smallmatrix}Qx&y\\ Mbz&Qw\end{smallmatrix}\right)$
of determinant $Q$. Conjugating by $\operatorname{diag}(d,1)$
for $d\mid b$ multiplies the top right entry by $d$ and divides
the bottom left by $d$, yielding a valid matrix for level $M$.
Thus every translate $V_d f_E$ has the required sign.
The $2^{\omega(M)}$ cusps $W_Q\infty$ are distinct: their reduced
denominators have gcd $Mb/Q$ with the level. The differential
$H(z)\,dz$ has order at least $L$ at each of them, as it does at
infinity. Its zero divisor has degree $2g(Mb)-2$, proving
\eqref{cm:g}. The valence formula for $H$ itself gives
$\Psi(Mb)/6\ge 2^{\omega(M)}(L+1)$, proving \eqref{cm:psi}.
\end{proof}

\begin{cor}\label{cm:height}
Under the hypotheses of the genus bound, an integral $j(A)$
forces CM if $2g(M)-2<2^{\omega(M)}\lfloor m^2/16\rfloor$.
For non-CM $A$ one has
\[
 h(j(A))\ge m\log\max\{1,c_Mm^2-1\},\qquad
 c_M=\frac{3\cdot 2^{\omega(M)}}{8\Psi(M)} .
\]
\end{cor}
\begin{proof}
For $b=1$ the index bound gives $c_Mm^2<1$. For prime $b$ it gives
$b+1>c_Mm^2$. With at least two prime factors one has
$b\ge(2m-1)^2$ and $c_M\le3/8$. Finish with $b^m\mid D_A$.
\end{proof}

\begin{cor}[Arbitrary quartic twists]\label{cm:quartic}
For every fixed CM curve $E/\Q$, including arbitrary curves of
invariant $1728$, there is an effective constant $c(E)>0$ such that
every projectively congruent non-CM $A$ at the above levels satisfies
\[
 b_A\ge c(E)m^2,\qquad
 h(j(A))\ge 2m\log m +m\log c(E).
\]
In particular the integral mixed case has an effective finite set
of possible levels for each fixed reference curve.
\end{cor}
\begin{proof}
It suffices to address $j(E)=1728$.
Let $S$ consist of $2$ and the bad primes of $E$.
For any $p,r\mid m$ the ratio $\eta=\chi_p\chi_r$ is unramified
outside $S$ by the argument in Lemma~\ref{cm:align}. At a prime
outside $S$ equal to $p$ or $r$ use $d_E=0$ there.
There are only finitely many such quadratic characters, obtained
from squarefree signed products of primes in $S$.
For each one other than $1$ and the character of $\Q(i)$, choose
a prime $\ell\notin S$ with $\ell\equiv1\pmod4$ and
$\eta(\ell)=-1$. Dirichlet's theorem gives these primes, which may
be found by enumeration. Let $T$ be the maximum of these primes
and $2$, and let $U=\lceil4\sqrt T\rceil$.

Discard from $m$ every full prime power $p^a\Vert m$ with
$p^a\le U$, leaving a divisor $m_0$. Thus
$m/m_0\le L=\operatorname{lcm}(1,\ldots,U)$.
For any two retained prime powers both linear twists have trace
$a_\ell(E)$ at every chosen prime. Indeed $\ell$ is split, so
$\ell\nmid m$, the split denominator bound rules out $\ell\mid b$,
and the Hasse comparison holds modulo either prime power.
The trace is nonzero as $\ell$ is not a square and Frobenius lies
in $\Z[i]$. Hence $\eta(\ell)=1$ at every witness, leaving
only the two permitted characters. As in Lemma~\ref{cm:align}
a single twist works at level $m_0$.
If $m_0>1$, the proof of Corollary~\ref{cm:height} gives
$b_A\ge\max(1,c_Mm_0^2-1)\ge c_Mm_0^2/2$.
The last inequality for $b_A$ also holds for $m_0=1$.
Take $c(E)=c_M/(2L^2)$ and use $b_A^m\mid D_A$ at the original
level. For curves already covered by Theorem~\ref{cm:main}
one can take $L=1$.
\end{proof}

\subsection{Scope over the rationals}
\begin{cor}\label{cm:all}
Let $E/\Q$ have CM and let $A/\Q$ be non-CM.
If they are projectively congruent at a level $m>1$ supported on
primes $p\ge13$, then all $p\mid m$ are inert in $F$ and $p\ne13$.
In particular Corollary~\ref{cm:quartic} applies without any initial
splitting hypothesis.
\end{cor}
\begin{proof}
At each $p$ take a linear congruence after a quadratic twist.
A split prime gives a split Cartan normalizer by
\cite[Propositions~1.14, 1.16]{cmZ}, impossible for a non-CM curve
by \cite[Theorem~1.2]{cmBDMTV}. A ramified prime in this range is
$19,43,67$ or $163$. Its residual representation preserves a line.
The rational prime-isogeny classification \cite{cmMazur,cmCL}
allows these degrees only on CM curves. At $13$ the nonsplit
Cartan normalizer case is excluded by \cite[Corollary~1.3]{cmBDMTV}.
\end{proof}

The following numerical thresholds illustrate the catalogue-free
integral test. The columns refer to the value of $M$, with no
assertion here about which twists realize it. Each entry $m_*$ is the
least odd integer at least thirteen with
$2g(M)-2<2^{\omega(M)}\lfloor m_*^2/16\rfloor$.
Thus under the hypotheses of the genus obstruction, $m\ge m_*$
and integral $j(A)$ force CM.
\[
\begin{array}{c|rrrrrrrrrr}
 M&27&32&36&49&121&256&361&1849&4489&26569\\ \hline
 g(M)&1&1&1&1&6&21&22&136&346&2146\\
 m_*&13&13&13&13&13&19&19&47&75&187
\end{array}
\]
For reproduction, $g=1+\Psi(M)/12-c/2-e_2/4-e_3/3$, where
$c=\sum_{d\mid M}\varphi(\gcd(d,M/d))$.
Here $e_2=0$ if $4\mid M$ and otherwise
$e_2=\prod_{q\mid M}(1+(-4/q))$. Likewise $e_3=0$ if $9\mid M$
and otherwise $e_3=\prod_{q\mid M}(1+(-3/q))$.

\begin{remark}[Additional inputs at individual levels]
The results above do not require a classification of rational
points on $X_{\rm ns}^{+}(p)$ at any $p>13$.
A non-CM example would have the full nonsplit Cartan normalizer as
residual image after the indicated twist, by
\cite[Theorem~1.11]{cmFurio}. If one accepts the rational-point
computations in \cite[Theorem~1.2]{Hash} at $23$, or the separate
Hexagon preprint \cite{cmZheng} at $41$, the corresponding prime
is excluded as well. Each input gives this implication because a
nonsplit normalizer yields a rational point on the corresponding
modular curve. The latter preprint reports localization at $43$,
which alone does not give the exclusion at $43$.
\end{remark}

\section{A conductor bound from Atkin--Lehner quotients}\label{pr:sec}

We give a test for isogeny over $\Q$ which applies in particular to
two non-CM curves. The input is an isomorphism at a possibly composite
level. The output bounds that \emph{whole level} if the curves are
not isogenous. For comparison, Kraus and Oesterl\'e
\cite[Proposition~4]{pr:KO} and Cremona and Freitas
\cite[Section~3]{sharpCF} use modular forms to certify congruences.
Here the congruence is given. We exploit equality of initial coefficients
in characteristic zero and count zeros above several cusps.

Keep the hypotheses and notation of Theorem~\ref{sharp:main}.
Write $C,D$ for the simultaneously minimized twists of $E,F$, so
$N(C)=A b_E$ and $N(D)=A b_F$. We may take $t=1$ throughout.
More generally let $t$ be a positive integer supported on primes
at most $11$ which divides the orders of the rational torsion
subgroups of representatives of \emph{both} $\Q$-isogeny classes
of $C,D$. The torsion is measured after minimization. A common
quadratic twist preserves the question of isogeny, as one sees
by twisting an isogeny back.

\begin{lemma}[Three local comparisons]\label{pr:local}
Let $q$ be a prime.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At common good reduction,
$nt\mid a_q(C)-a_q(D)$. In particular the traces agree if
$q\le (nt/4)^2$.
\item At good versus multiplicative reduction,
$nt\mid q+1-a_q(C)a_q(D)$ and $q>nt/4$.
\item If both reductions are multiplicative with opposite signs,
then
\[
 n\mid\gcd\bigl(q+1,v_q(D_E),v_q(D_F)\bigr),
 \qquad \frac{nt}{\gcd(t,2)}\mid q+1 .
\]
In particular $q\ge 2n-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
At common good reduction with $q\nmid n$, Frobenius gives the
congruence modulo $n$. If $q\mid n$, compare the $q$-torsion.
Ordinary reduction has a distinguished unramified quotient of
dimension one, and the supersingular case has no such quotient
by the inertia description used in Section~\ref{sharp:sec}.
In the ordinary case Frobenius acts on this quotient by
$a_q\bmod q$, by the Frobenius polynomial on the reduced
$q$-torsion. In the supersingular case both traces vanish modulo
$q$. Thus $q$ divides the difference, which is bounded by
$4\sqrt q<q$ for $q\ge19$. This gives equality and in particular
congruence modulo the entire $n$.

For $q\le11$ the same equality follows from $4\sqrt q<n$ whenever
both curves have good reduction. For $q>11$, rational torsion of
order prime to $q$ injects under good reduction and the point count
is invariant under isogeny. Hence both counts are multiples of $t$.
This proves (i), since $(n,t)=1$ and $4\sqrt q$ is never an integer.

At a prime in (ii), Theorem~\ref{sharp:main} gives $q\ge13$ and
divisibility by $n$. On the good side the trace is $q+1\bmod t$.
On the multiplicative side the split case requires nothing further.
In the nonsplit case $t\mid 2(q+1)$. Indeed, reduction on the
smooth part has a pro-$q$ kernel, the nonsplit torus has $q+1$
points, and the rational component group has order at most two,
since Frobenius acts by negation on the cyclic geometric component
group \cite[Chs.~IV--V]{sharpAdv}. These reduction types and
splitting signs agree throughout the isogeny class by invariance
of the conductor and local Euler factor. This proves the claimed
divisibility also in the nonsplit case. Hasse now gives
$nt\le(\sqrt q+1)^2<4q$.

For (iii), $q\mid n$ is impossible by the distinguished quotient
of the Tate sequence \eqref{sharp:tate}, whose Frobenius sign must
then agree on both curves. For each $p^a\parallel n$, a Frobenius
lift has trace $\pm(q+1)$ on the $p^a$-torsion, so $q=-1\bmod p^a$.
The two eigenvalues $\epsilon q,\epsilon$ of that lift, with
$\epsilon=a_q(C)$, have unit difference. Its eigenspaces are
therefore complementary free lines. The Tate submodule of $C$
occupies the first line and that of $D$ the second under the given
identification. Inertia fixes both lines pointwise, so is trivial.
By Tate uniformization this means $p^a$ divides both discriminant
valuations at these multiplicative primes. Indeed units have
$p^a$-th roots over the maximal unramified extension and the value
group there is $\Z$. The valuations are $v_q(D_E)$ and $v_q(D_F)$.
The nonsplit side again gives $t\mid 2(q+1)$, as $n\mid q+1$
already implies $q\ge2n-1$.
\end{proof}

\subsection{The level and the quotient}

For a real number $1\le x\le(nt/4)^2$, put
\begin{align*}
 B&=\gcd(b_E,b_F),&
 R_x&=\prod_{\substack{q\mid B,\ q\le x\\a_q(C)\ne a_q(D)}}q,\\
 L&=A\operatorname{lcm}(b_E,b_F)R_x,&
 J&=A B R_x .
\end{align*}
Empty products are one. The auxiliary factor $R_x$ is odd by
Lemma~\ref{pr:local}. Take a common quadratic twist $C',D'$ by
the fundamental discriminant $\pm R_x$ with sign chosen to give
$1\bmod4$, using the trivial twist for $R_x=1$. At each prime of
$R_x$ the multiplicative representation acquires a tamely ramified
quadratic character. Its inertia invariants vanish and its Swan
conductor is zero, giving conductor exponent two and Euler factor
one. Elsewhere the twist is unramified. Thus $L$ and $J$ are
respectively the least common multiple and the gcd of the new
conductors, and $\gcd(J,L/J)=1$.

Let $W$ be the subgroup of Atkin--Lehner involutions on $X_0(L)$
generated by $W_{q^{v_q(J)}}$ for $q\mid J$. The normalized newforms
of $C'$ and $D'$ have sign characters $\lambda_C,\lambda_D$ on
these common exact divisors \cite{cmBCDT,cmAL}. Set
\[
 H=\ker(\lambda_C\lambda_D),\qquad
 K=\ker(\lambda_C)\cap\ker(\lambda_D),\qquad
 Y=X_0(L)/K.
\]
Write $\omega(J)$ for the number of distinct prime divisors and
$\Psi(L)=L\prod_{q\mid L}(1+1/q)$ for the modular index.

\begin{lemma}[Which signs can differ]\label{pr:signs}
The characters $\lambda_C,\lambda_D$ differ at a generator
precisely when its prime $q$ divides $B$, is greater than $x$,
and has $a_q(C)=-a_q(D)$.
\end{lemma}

\begin{proof}
The Atkin--Lehner eigenvalues are the local root numbers
\cite{cmCar,cmSch}. At common multiplicative primes outside $R_x$
the signs are the negatives of the local Fourier coefficients
and both coefficients change by the same factor under the twist.
At $q\mid R_x$, both splitting characters are ramified and differ
by an unramified character. They agree on $-1$, giving equal root
numbers by \cite[Proposition~3(ii)]{cmRoh}.

At $q\mid A$ both curves have additive potentially good reduction.
For $q=2,3$ the short trace argument in the proof of
Lemma~\ref{cm:signs} applies verbatim. It uses only potential
good reduction and a congruence at some prime $p>4\sqrt q$,
$p\ne q$. For $q\ge5$ the root number depends only on $q$ and
the order $e$ of tame inertia \cite[Proposition~2(v)]{cmRoh}.
If some $p\mid n$ differs from $q$, then $e$ is read off from
$p$-torsion because the finite inertia image has order prime to $p$.

It remains to compare $e$ at $q=p$ when $n$ is a power of $p$.
The local calculation at $q=p$ in the proof of
Theorem~\ref{sharp:shapeclasses} gives $d_1\equiv\pm d_2\bmod12$
for the two minimal discriminant valuations. This calculation uses
only potential good reduction and isomorphism of the inertia modules,
so it includes $j=0,1728$. The two orders $12/\gcd(12,d_i)$
are equal, as required.
\end{proof}

\begin{theorem}[A simultaneous level bound]\label{pr:main}
If $E,F$ are not $\Q$-isogenous, then for every $x$ as above,
\begin{equation}\label{pr:genus}
 g(Y)\ge2,\qquad
 |H/K|\lfloor x\rfloor\le 2g(Y)-2,\qquad
 |H|(1+\lfloor x\rfloor)\le \frac{\Psi(L)}6 .
\end{equation}
In particular, at $x=(nt/4)^2$ one has
\begin{equation}\label{pr:bound}
 (nt)^2 < \frac{8\Psi(L)}{3|H|},
 \qquad |H|\ge\max\{1,2^{\omega(J)-1}\}.
\end{equation}
If all common signs agree, $|H|=2^{\omega(J)}$.
\end{theorem}

\begin{proof}
For $U=C',D'$ let $V$ be the other curve and $f_U$ the
normalized weight-two newform of $U$. Put $V_q f(z)=f(qz)$ and form
\[
 h_U=\prod_{q\mid L/N(U)}
  \bigl(1+(a_q(V)-a_q(U))V_q\bigr)f_U
       \ \in S_2(\Gamma_0(L)).
\]
Every prime occurring here has good reduction on $U$ and
multiplicative reduction on $V$. Each correction changes the
coefficient at $q$ to $a_q(V)$, and $q^2>(nt/4)^2$ by
Lemma~\ref{pr:local}(ii). Thus no higher power of such a prime
enters an index $j\le x$. These operations multiply the corresponding
local generating series by linear polynomials and preserve
multiplicativity. At common good primes the good Euler factors
agree through this range by (i), since the unramified twist
multiplies both traces by the same sign. At common bad primes
$q\le x$ either both factors are one or the multiplicative signs
agree, by construction. Consequently
\[
 a_j(h_{C'})=a_j(h_{D'})\qquad(1\le j\le x).
\]
The forms are linearly independent. Otherwise normalization would
make them equal, giving equality of traces at every prime outside
$L$ and hence an isogeny by the isogeny theorem \cite{Faltings}.

All degeneracy maps used above preserve the indicated eigenvalues
at common exact divisors. Explicitly, for $d\mid L/N(U)$ and
$Q\mid J$ an exact divisor, conjugating an Atkin--Lehner matrix
$\left(\begin{smallmatrix}Qa&b\\Lc&Qe\end{smallmatrix}\right)$
of determinant $Q$ by $\operatorname{diag}(d,1)$ replaces $b,Lc$
by $db,Lc/d$, giving a valid matrix at level $N(U)$.
Thus the two associated differentials are $K$-invariant and descend
to two independent holomorphic differentials on $Y$. Their
difference transforms by a sign under $H$. At infinity it vanishes
to order at least $\lfloor x\rfloor$, since $dz$ has a simple pole
in the Fourier parameter.

The $W$-orbit of infinity is free. For an exact divisor $Q$ as
above the reduced denominator of $W_Q\infty$ has gcd $L/Q$ with
$L$, by $Qae-(L/Q)bc=1$. These gcds distinguish the cusps. Hence
$|W|=2^{\omega(J)}$, the map to $Y$ is unramified on this orbit,
and there are $|H/K|$ distinct images of the $H$-translates.
Counting zeros of the descended difference proves the genus bound.
Upstairs the same argument gives $|H|\lfloor x\rfloor\le2g(X_0(L))-2$.
The modular genus formula \cite{cmDS} bounds the right hand side by
$\Psi(L)/6$ minus the number of cusps, of which there are at least
$|H|$. This proves \eqref{pr:genus}. Finally $H$ has index at most
two in $W$ and $x<1+\lfloor x\rfloor$, proving \eqref{pr:bound}.
\end{proof}

\begin{cor}[A test with no auxiliary level]\label{pr:semi}
Write $N=\operatorname{lcm}(M_E,M_F)$ and $G=\gcd(M_E,M_F)$.
Assume that no prime $q\mid \gcd(b_E,b_F)$ has
$n\mid\gcd(q+1,v_q(D_E),v_q(D_F))$. If $E,F$ are congruent at
$n$ as above and are not $\Q$-isogenous, then
\[
 (nt)^2 < \frac83\frac{\Psi(N)}{2^{\omega(G)}}.
\]
In particular, under the same local exclusion for every prime
$p>17$, the inequality
$\Psi(N)/2^{\omega(G)}\le 3(19t)^2/8$ suffices for isogeny
whenever the curves are congruent at any such $p$.
For semistable curves of common conductor $N$ the ratio on the
left is $\prod_{q\mid N}\bigl((q+1)/2\bigr)$.
\end{cor}

\begin{proof}
Lemma~\ref{pr:local}(iii) rules out opposite multiplicative
signs. Hence $R_x=1$, $J=G$, $L=N$ and $H=W$ by
Lemma~\ref{pr:signs}. Apply \eqref{pr:bound}.
\end{proof}

\begin{example}\label{pr:example}
At $N=510510=2\cdot3\cdot5\cdot7\cdot11\cdot13\cdot17$ the
local exclusion is automatic and $\Psi(N)/2^{\omega(N)}=13608$.
Two distinct rational isogeny classes of this conductor therefore
satisfy $nt<\sqrt{36288}<191$ whenever they are congruent at $n$.
In particular no square of a prime $p>17$, and no product of two
distinct such primes, can occur. For curves with full rational
two-torsion one can take $t=4$, giving $n\le47$. These are
restrictions on possible levels. They do not eliminate every
prime above $17$ at this conductor.
\end{example}

\subsection{Combining the bound with local symplectic tests}

Let $S$ be any set of common denominator primes for which
$r_q=v_q(D_E)v_q(D_F)$ has all its prime factors at most $17$.
In $\Q^\times/\Q^{\times2}$ put
\[
 \mathcal R=\langle r_qr_{q'}:q,q'\in S\rangle .
\]
Write $P$ for the first prime greater than $17$ at which every
class of $\mathcal R$ is a square, using the displayed generators
to reduce modulo the prime. Such primes exist by quadratic reciprocity
and Dirichlet's theorem, taking primes equal to one modulo $8$
times the product of the odd primes up to $17$.

\begin{cor}[A sharp test from valuation ratios]\label{pr:sieve}
Assume the local exclusion of Corollary~\ref{pr:semi} for every
prime greater than $17$. With $N,G$ as there, the condition
\[
 \frac{\Psi(N)}{2^{\omega(G)}}\le\frac{3(Pt)^2}{8}
\]
implies that any congruence at any prime $p>17$ forces
$\Q$-isogeny.
\end{cor}

\begin{proof}
The multiplier of an isomorphism $C[p]\simeq D[p]$ for the
Weil pairings is one element of $\F_p^\times$. At each $q\in S$
its square class equals that of $r_q$. For $q\ne p$ this is the
multiplicative symplectic criterion of Kraus and Oesterl\'e
\cite[Proposition~2]{pr:KO}. We give the calculation also covering
$q=p$. The signs agree by Lemma~\ref{pr:local}(iii). A common
unramified twist makes both curves split without changing the
multiplier. Use Tate bases from the same primitive $p$-th root of
unity and respective $p$-th roots of the Tate parameters, so the
Weil pairings of the ordered bases agree. To see independence of
the parameter, on the universal Tate curve of parameter $T^p$
the pairing of $\zeta_p,T$ belongs to
$\mu_p(\Z[\zeta_p][[T]][1/(pT)])$. Over this domain it is a fixed
power of $\zeta_p$, and specialization works also at $q=p$
\cite[Ch.~V]{sharpAdv}. The isomorphism preserves
the Tate line, by nontrivial unipotent inertia at $q\ne p$ and by
the distinguished quotient at $q=p$. Write $a,d$ for the diagonal
entries. Functoriality of the Kummer extensions in
\eqref{sharp:tate} yields
$a\,v_q(D_E)=d\,v_q(D_F)$ in $\F_p$. Thus the multiplier $ad$
has the claimed square class. Comparing any two primes in $S$
gives the required quadratic residues, hence $p\ge P$. The strict
bound of Corollary~\ref{pr:semi} now gives the conclusion.
\end{proof}

\begin{example}\label{pr:570570}
If $\mathcal R$ contains $3$ and $5$, then $P\ge59$. Indeed
the primes from $19$ to $53$ for which $3$ is a square are
$23,37,47$, and $5$ is a nonsquare at each. For $t=4$ this gives
the sufficient upper bound $20886$ on the modular ratio. At
common squarefree conductor $570570=2\cdot3\cdot5\cdot7\cdot11
\cdot13\cdot19$ that ratio is $15120$, and no $q+1$ for $q$
in this support has a prime factor above $17$.

For a concrete instance take $y^2=x(x-u)(x+v)$ with
$(u,v)=(6656,371469)$ and $(11264,741)$. Both curves have full
rational two-torsion. The change $x=4X$, $y=8Y+4X$ gives integral
equations with $c_4=u^2+uv+v^2$ and discriminant
$u^2v^2(u+v)^2/2^8$. The first invariant is a unit at every prime
of the discriminant since $u,v$ are coprime. The two rows of
denominator valuations, in the prime order above, are
\[
 (10,2,10,6,4,2,4),\qquad (12,2,2,8,2,2,2).
\]
These give the stated conductor and the classes $1,5,3$ at
$3,5,7$ respectively, so the criterion applies. The example
illustrates the family test. For this individual pair one can
also rule out congruence directly from the traces $2,-2$ at $17$.
\end{example}

\section{A ray class obstruction at nineteen and beyond}
\label{nin:sec}

Here $C/\Q$ is an elliptic curve and $\Delta_C$ is its discriminant,
considered modulo rational squares. Write $L_C=\Q(C[2])$. For a
quadratic field $K$ let $\Cl_2(K)$ be its ray class group of finite
modulus $2\OO_K$, with no infinite places. The subscript specifies
the modulus, not the primary part. We use the ordinary class number
$h(K)$. The following test imposes no bound on the height or conductor
of either curve.

\begin{theorem}[The cubic extension of the discriminant field]
\label{nin:ray}
Let $p\ge19$ be prime with $p\equiv1\pmod3$. Suppose $C/\Q$ is
non-CM and its image on $C[p]$ is contained in the normalizer of
a nonsplit Cartan. Then
\[
 \Gal(L_C/\Q)\simeq S_3,\qquad
 K=\Q(\sqrt{\Delta_C})=\Q(\sqrt{j(C)-1728})
\]
is the quadratic subfield of $L_C$. The extension $L_C/K$ is cyclic
of degree three and has conductor dividing $2\OO_K$. Ramification
can occur only if $2$ is inert in $K$. In particular
\begin{equation}\label{nin:class}
 3\mid |\Cl_2(K)|
 = h(K)\,\frac{|(\OO_K/2\OO_K)^\times|}
 {|\operatorname{im}(\OO_K^\times\to(\OO_K/2\OO_K)^\times)|}.
\end{equation}
\end{theorem}

\begin{proof}
Let $q$ be an odd prime different from $p$. Inertia at $q$ has
trivial determinant on $C[p]$. On the nonsplit Cartan the determinant
is the norm $\F_{p^2}^\times\to\F_p^\times$, which is onto. Hence
the intersection of its normalizer with $\operatorname{SL}_2(\F_p)$
has order $2(p+1)$, prime to three. If $C$ has potentially good
reduction, the finite inertia action on $T_p(C)$ injects on
reduction modulo $p$. Its kernel on inertia is the same as that
on $T_2(C)$: after acquiring good reduction these actions come from
the same automorphisms of the geometric special fibre, which act
faithfully on either Tate module. Thus the inertia image on $C[2]$
has order prime to three. In the potentially multiplicative case,
a quadratic twist gives a Tate curve, whose mod-two inertia is
upper unitriangular. The twist acts trivially on two-torsion,
giving the same conclusion.

At $p$ the local nonsplit normalizer criterion
\cite[Corollary~2.10 and Proposition~2.11]{cm2BFL} gives potentially
good supersingular reduction with semistability defect dividing
$p+1$. This defect is the order of the finite inertia image on
an auxiliary Tate module. In particular inertia at $p$ has order
prime to three on $C[2]$ as well. This step is essential because
the determinant argument at $q\ne p$ does not apply at $p$.

A non-CM curve in the theorem has no rational $2$-isogeny by
\cite[Theorem~7.14]{cmFurio}, which sharpens the rational-isogeny
argument of Lemos. The residual group at two therefore acts
transitively on the three nonzero points. It is either cyclic of
order three or $S_3$. A cyclic cubic field over $\Q$ would be
unramified at every odd prime by the preceding paragraph.
It cannot ramify at two either, since a totally ramified tame
cyclic cubic extension of $\Q_2$ would require $3\mid2-1$.
No nontrivial number field is everywhere unramified over $\Q$,
by Minkowski's discriminant bound. This proves the $S_3$ assertion.
The alternating character on the roots of the two-division cubic
cuts out $\Q(\sqrt{\Delta_C})$. The equality of square classes
follows from $j-1728=c_6^2/\Delta_C$ with $c_6\ne0$.

Inertia at an odd prime intersects $A_3$ trivially, so $L_C/K$
is unramified there. Any ramification over two is tame of degree
three, with conductor exponent one. The residue cardinality must
be $1$ modulo three, forcing residue degree two over $\F_2$.
The odd degree precludes ramification at real places. Global
reciprocity and the ray class exact sequence
\cite[Ch.~VI]{cmNeukirch} give \eqref{nin:class}.
\end{proof}

\begin{cor}[A height-free surjectivity criterion]\label{nin:surj}
For a non-CM $C/\Q$, suppose $j(C)-1728$ is a square, or that it
defines a quadratic field $K$ with $3\nmid|\Cl_2(K)|$.
Then $\rho_{C,19}$ is surjective. More generally the same holds
at every prime $p\ge19$ with $p\equiv1\pmod3$, except possibly
for $p=37$ and
\[
 j(C)\in\{-7\cdot11^3,-7\cdot137^3\cdot2083^3\}.
\]
No such $C$ can be projectively congruent modulo $19$ to a CM curve.
\end{cor}
\begin{proof}
The residual classification \cite[Proposition~1.13]{cmZ}
reduces nonsurjectivity in the indicated range to a nonsplit
Cartan normalizer or the two displayed rational isogeny cases.
Apply Theorem~\ref{nin:ray}. The last claim follows because the
projective image of a rational CM curve at $19$ lies in a Cartan
normalizer or a Borel by \cite[Propositions~1.14 and~1.16]{cmZ}.
\end{proof}

For example, at $19$ the criterion applies to all non-CM curves with
\begin{equation}\label{nin:families}
 j(C)=1728+c t^2,\qquad
 t\in\Q^\times,\qquad c\in\{\pm1,\pm2,\pm3,\pm5,\pm7\}.
\end{equation}
Indeed for the nine quadratic fields in this list the ordinary
class number is one, except for $\Q(\sqrt{-5})$ where it is two.
This follows at once from Minkowski's bound: in the latter field
the only additional class needed is the ramified prime above two,
which is nonprincipal since $x^2+5y^2=2$ has no integer solution.
In $\Q(\sqrt7)$ the only possible additional prime has norm two
and is principal by $3^2-7=2$. In all other cases the bound is
less than two. The only inert cases at two are
$\Q(\sqrt{-3})$ and $\Q(\sqrt5)$, where respectively a primitive
cube root of unity and $(1+\sqrt5)/2$ generate $\F_4^\times$
after reduction. Thus none of the ray class numbers is a multiple
of three. These families have unbounded heights and include
nonintegral invariants. Their overlap with an isogeny test does
not exhaust them: for example the irreducible cubic $x^3-3x+1$
has discriminant $81$, so $y^2=x^3-3x+1$ has cyclic cubic
two-division field and no rational two-isogeny.

\subsection{Mixed CM pairs with square denominator}
Let $D_A$ denote the positive denominator of $j(A)$ in lowest terms.
A square $D_A$ allows arbitrary prime support and unbounded exponents.
\begin{prop}\label{nin:mixed}
Let $E/\Q$ have CM and $A/\Q$ be non-CM. Suppose their mod-$19$
representations are projectively isomorphic and $D_A$ is a square.
Then the following hold.
\begin{enumerate}
\item The CM order discriminants $-7,-28,-16$ cannot occur.
The invariant $1728$ cannot occur if $E$ has a quadratic twist
with good reduction outside two.
\item For order discriminant $-d$ with $d\in\{11,43,163\}$,
the two-division fields coincide and the two-torsion modules
are isomorphic. Consequently there is a quadratic twist $A'$
with $A'[38]\simeq E[38]$ as Galois modules.
\end{enumerate}
\end{prop}
\begin{proof}
Projective congruence at the odd prime $19$ becomes linear on
twisting one curve by a quadratic character, by equality of
determinants. This changes neither two-torsion nor $j$.
A split CM prime would place the image in a split Cartan normalizer,
which is excluded by \cite[Theorem~1.2]{cmBDMTV}. A ramified prime
would give a rational $19$-isogeny, impossible for a non-CM curve
by \cite[Proposition~1.13]{cmZ}. Thus the prime is inert.
The rational CM list \cite[Table~1]{cmZ} leaves exactly the
orders in the statement, including discriminant $-4$.
For the nonspecial invariants the following models can be used
after quadratic twists. The five entries are the ordinary
Weierstrass coefficients.
\[
\begin{array}{r|r|r}
\text{order discriminant} & (a_1,a_2,a_3,a_4,a_6)&\Delta\\\hline
-7 &(1,-1,0,-2,-1)&-7^3\\
-28&(1,-1,0,-37,-78)&7^3\\
-16&(0,0,0,-11,-14)&2^9\\
-11&(0,-1,1,-7,10)&-11^3\\
-43&(0,0,1,-860,9707)&-43^3\\
-163&(0,0,1,-2174420,1234136692)&-163^3
\end{array}
\]
Direct substitution gives the displayed discriminants and the
corresponding singular moduli. We twist $A$ as needed to keep
the congruence linear.

At a prime $q$ of good reduction of this model of $E$ the
minimal discriminant valuation of the new $A$ is even.
Indeed at $q=19$ good supersingular reduction transfers by the
inertia comparison of Lemma~\ref{sharp:inertia}. At $q\ne19$
potentially good reduction of $A$ gives good reduction since
its finite inertia action is trivial modulo $19$.
In the potentially multiplicative case the splitting character
is unramified: its value on inertia is a repeated eigenvalue on
$A[19]$. Thus the reduction is multiplicative and the valuation
equals $v_q(D_A)$, which is even. In particular if $E$ is good
outside two, the discriminant of $A$ has square class among
$1,-1,2,-2$, impossible by \eqref{nin:families}.
The same argument covers the indicated twists of invariant $1728$.

When $E$ has discriminant $\pm d^3$ for an odd $d$ in the table,
inertia at $d$ acts on $E[19]$ with order four, since the
potentially good defect is $12/\gcd(12,3)=4$ and reduction of
the finite image is injective. The same holds for $A$:
a potentially multiplicative inertia image has order dividing
$2\cdot19$ on $19$-torsion. Hence its discriminant valuation at
$d$ is three or nine by the same defect formula
\cite[Ch.~IV]{sharpAdv}. Thus the square class is $d$ or $-d$,
settling $d=7$ by \eqref{nin:families}.

For $d=11,43,163$ both curves have good reduction at two. Indeed
multiplicative reduction there on $A$ would give trace $\pm3$
modulo $19$, outside the Hasse range for $E$.
The three models have $a_2(E)=0$ by counting, whence $a_2(A)=0$.
A good model with trace zero at two has even $a_1$ and odd $a_3$:
in characteristic two a nonzero $a_1$ would give a nontrivial
rational point of order two, and with $a_1=0$ nonsingularity
forces $a_3\ne0$. Thus $4\mid b_2$, $2\mid b_4$, and $b_6$
is odd. The discriminant formula gives $\Delta_A\equiv5\pmod8$
on a minimal model. Since $d\equiv3\pmod8$, the discriminant field
is $K=\Q(\sqrt{-d})$.

This field has class number one, $2$ is inert and the only units
are $\pm1$. Hence $|\Cl_2(K)|=3$ by \eqref{nin:class}.
The cubic extension $L_A/K$ must be the full ray class field.
The same is true of $L_E/K$. To see the degree, $E$ has good
supersingular reduction at two. Its formal group has height two,
so the series $[2](T)/T$ has order three after reduction and
constant coefficient two. The distinguished polynomial from
Weierstrass preparation is Eisenstein of degree three even over
the completed maximal unramified extension. Thus inertia acts
transitively on the three nonzero points of $E[2]$.
The discriminant is nonsquare, so the image is $S_3$.
The ramification argument in Theorem~\ref{nin:ray} applies to this
CM curve as well, since it requires only the nonsplit normalizer
containment once the $S_3$ image at two is known.
It follows that $L_A=L_E$. All automorphisms of
$S_3\simeq\operatorname{GL}_2(\F_2)$ are inner, so the modules
are isomorphic. The Chinese remainder theorem combines this with
the chosen linear isomorphism at $19$. Undoing simultaneous
twists gives the claimed statement for the original $E$.
\end{proof}

\begin{remark}[Scope at level nineteen]\label{nin:scope}
The introduction of \cite{Hash} reports an announcement for
$X_{\rm ns}^{+}(19)$. We do not assume the announced classification.
On the moduli surfaces $Z(19,r)$, for which Frengley records
models contributed by Fisher \cite{ninSurf}, the results here
concern the elliptic-curve locus with one CM coordinate.
They apply to both Weil-pairing classes. They do not decide the
general case of two non-CM coordinates. The level-$38$ conclusion
of Proposition~\ref{nin:mixed} is a necessary condition and does
not exclude those remaining partners.
\end{remark}

\section{Unbounded partners for a family with rational two-torsion}
\label{lv:sec}

Let $\mathcal C$ consist of elliptic curves over $\Q$ admitting a
rational $2$-isogeny for which \emph{both ends} have odd cube-free
absolute minimal discriminant. We count $\Q$-isomorphism classes.
Write $N(E)$ for the conductor and $\mathcal H(j)$ for the maximum
of the absolute numerator and the positive denominator in lowest terms.
An exceptional curve here means one admitting a \emph{nonisogenous}
partner in $\mathcal C$ of the same conductor. No bound is imposed
on the height of this partner.

\begin{theorem}[Counting first curves by height or conductor]
\label{lv:main}
For every $\varepsilon>0$ the following estimates hold.
\[
\begin{array}{c|cc}
 \text{Restriction on }E\in\mathcal C
   &\text{All curves}&\text{Exceptional curves}\\ \hline
 \mathcal H(j(E))\le X &\asymp X^{1/2}&
                O_\varepsilon(X^{1/3+\varepsilon})\\
 N(E)\le X &\asymp X^{3/4}&O_\varepsilon(X^{2/3+\varepsilon})
\end{array}
\]
For every nonexceptional $E$ the following conclusion holds
simultaneously for every prime $p\ge5$ and every $F\in\mathcal C$.
A projective congruence between $E[p]$ and $F[p]$ implies a
$\Q$-isogeny. In particular the conclusion includes $p=19$.
\end{theorem}

The counting problem for elliptic curves with rational two-torsion
ordered by conductor has been studied by Xiao \cite{lvXiao}.
Here the additional issue is to count first curves admitting a
second isogeny class at the same conductor. We first remove an
ambiguity at two and then count solutions of a pair of simultaneous
square conditions. We give separate pointwise tests below.

\subsection{Normalization at two}

\begin{lemma}\label{lv:model}
Every qualifying edge in $\mathcal C$ has an end of the form
\begin{equation}\label{lv:eq}
 E_{d,b}:\quad y^2+xy=x^3+\frac{d-1}{4}x^2+bx,\qquad
 d\equiv1\pmod4,\qquad c=d^2-64b ,
\end{equation}
where $b,c$ are coprime, nonzero, odd and squarefree, with either
sign allowed. Conversely all such curves belong to $\mathcal C$.
They are semistable and
\begin{equation}\label{lv:invariants}
 c_4=d^2-48b,\qquad c_6=-d^3+72db,\qquad
 \Delta=b^2c,\qquad N=|bc|.
\end{equation}
The other end is semistable with minimal discriminant $bc^2$
and the same conductor. For either curve its $j$-height is
comparable, with absolute constants, to $\max(d^2,|b|)^3$.
\end{lemma}
\begin{proof}
In a global minimal equation use the standard invariants $b_2,b_4,b_6$.
After completing the square the abscissa $r$ of the rational
two-torsion point is a root of
$4x^3+b_2x^2+2b_4x+b_6$. Translate that root to zero. The resulting
equation is
\[
 Y^2=x^3+(d_0/4)x^2+b_0x,\qquad
 d_0=b_2+12r,\quad b_0=3r^2+b_2 r/2+b_4/2.
\]
Put $c_0=d_0^2-64b_0$. The original discriminant is $b_0^2c_0$.
The quotient by the point $(0,0)$ has equation
\begin{equation}\label{lv:quotient}
 Y^2=x^3-(d_0/2)x^2+(c_0/16)x ,
\end{equation}
by the elementary $2$-isogeny formula, with discriminant $b_0c_0^2$.

If $r$ is integral then so is the ordinate in the original model
by its monic equation. Translate both coordinates integrally to put
the point at the origin. The new $a_3,a_6$ vanish, and $b_0$ is the
new integral coefficient $a_4$. Odd discriminant gives $d_0$ odd,
so $d_0\equiv1\pmod4$ since $b_2\equiv a_1^2\pmod4$.
Taking $d=d_0,b=b_0$ and replacing $Y$ by $y+x/2$ gives
\eqref{lv:eq}.

Otherwise the denominator of $r$ divides four and cannot equal two.
Indeed negative $2$-adic valuation of $x$ on an integral
Weierstrass model forces $2v_2(y)=3v_2(x)$ by comparing the terms
of least valuation. Write $r=u/4$ with $u$ odd. The root equation
gives $u^3+b_2u^2+8b_4u+16b_6=0$, whence $u\equiv-b_2\pmod8$.
In particular $b_2$ is odd. Now $16b_0=3u^2+2b_2u+8b_4$ is odd,
and $v_2(c_0)=8$ by the original discriminant. In
\eqref{lv:quotient} substitute $x=4X,Y=8Z$. This gives the desired
model on the other end with
\[
 d=-d_0/2\equiv b_2\equiv1\pmod4,\qquad
 b=c_0/256,\qquad c=16b_0,
\]
again completing the change by $Z=y+X/2$.

In both cases the normalized equation has odd discriminant and
the dual equation has discriminant $bc^2$. At each odd prime the
two equations before any exchange of ends have discriminant
valuations $2v(b)+v(c)$ and $v(b)+2v(c)$ in the normalized
coordinates. They are minimal there. Indeed in the original
minimal model the two nonnegative valuations $v(b_0),v(c_0)$
satisfy $2v(b_0)+v(c_0)\le2$, so the quotient discriminant
valuation is at most four, less than twelve. At two both ends
have good reduction. The two cube-free conditions therefore give
exactly the stated squarefreeness and coprimality requirements.
In the converse direction \eqref{lv:invariants} follows by direct
calculation. At each prime of $bc$ the invariant $c_4$ is a unit,
so the reduction is multiplicative. The quotient also has good
reduction at two by isogeny invariance of good reduction, and
at odd primes of $bc$ its $c_4'=d^2+192b$ is a unit. This proves
the discriminant and conductor assertions.

For either end, $\gcd(c_4,\Delta)=1$ in minimal coordinates, so
$\mathcal H(j)=\max(|c_4|^3,|\Delta|)$. The identity
$c_6^2=c_4^3-1728\Delta$ makes this comparable to
$\max(|c_4|^3,|c_6|^2)$. For the first end
$2c_6=d^3-3dc_4$, and for the other
$c_6'=3dc_4'-4d^3$. These equations bound $|d|$ by a constant
times $\mathcal H(j)^{1/6}$ at either end, by comparing terms
if $|d|$ is larger. The formulas for $c_4,c_4'$ give the bound
for $|b|$. The converse estimates are immediate.
\end{proof}

\subsection{An estimate for two square conditions}

\begin{lemma}\label{lv:paircount}
For $H\ge2$ the number of ordered pairs of \emph{distinct}
normalized models \eqref{lv:eq} with the same conductor and
$\max(d^2,|b|)\le H$ on the first model is
$O_\varepsilon(H^{1+\varepsilon})$.
\end{lemma}
\begin{proof}
Write $e,b',c'$ for the second parameters. Since both conductor
factorizations are squarefree, there are pairwise coprime positive
odd integers $U,V,W,Z$ and signs $\alpha,\beta,\gamma,\delta$
such that
\[
 b=\alpha UV,\qquad c=\beta WZ,\qquad
 b'=\gamma UW,\qquad c'=\delta VZ .
\]
For example $U=\gcd(|b|,|b'|)$, and the other three integers are
the analogous intersections of the two partitions of the support.
The square conditions are
\begin{equation}\label{lv:squares}
 d^2=64\alpha UV+\beta WZ,\qquad
 e^2=64\gamma UW+\delta VZ.
\end{equation}
We have $UV,WZ\ll H$, so at least one of $VW,UZ$ is $O(H)$.
Fix the pair with smaller product. The two equations are linear
in the other pair. Their absolute determinant $M$ is
\[
 \begin{cases}
 64|\alpha\delta V^2-\beta\gamma W^2|&\text{if fixing }V,W,\\
 |4096\alpha\gamma U^2-\beta\delta Z^2|&\text{if fixing }U,Z .
 \end{cases}
\]
The second cannot vanish by parity. Vanishing in the first requires
$V=W=1$ and proportional rows with ratio $1$ or $-1$. Positivity
of both squares forces ratio one, hence identical $b,c$ and
$d=e$ by the congruence modulo four. We may assume $M>0$.

Let $|d|\le D$, $|e|\le E_0$ be bounds in a box with the fixed
pair prescribed. We claim that the number of solutions is
\begin{equation}\label{lv:angular}
       \ll_\varepsilon H^\varepsilon(1+DE_0/M).
\end{equation}
Write $g=\gcd(d,e)$ and $d=ga,e=gf$. The adjugate of the linear
system shows that $g^2$ divides $M$ times each of the two unknown
integers. They are coprime, so $g^2\mid M$. For fixed $V,W$, eliminating $U$ gives
\[
        \gamma W a^2\equiv \alpha V f^2
                       \pmod{M/(64g^2)}.
\]
Here the modulus is integral because $g$ is odd.
For fixed $U,Z$, eliminating $V$ gives
\[
        \delta Z a^2\equiv64\alpha U f^2\pmod{M/g^2}.
\]
Thus in both cases the modulus used is at least $M/(64g^2)$
and the coefficients are units by coprimality and, in the second
case, oddness of $M$. Since $(a,f)=1$, both are units modulo
the chosen modulus. The possible slopes $f/a$ modulo that modulus
number $O_\varepsilon(H^\varepsilon)$ by the Chinese remainder
theorem, with at most four roots of a unit square modulo a power
of two. Modulus one imposes no constraint and counts as one slope.

For each such residue, two nonparallel primitive vectors have
absolute determinant at least $M/(64g^2)$. Scale the two axes
by $g/D,g/E_0$ so the vectors lie in $[-1,1]^2$. The sine of
the angle between distinct directions modulo $\pi$ is then at
least $M/(128DE_0)$. Ordering the directions around the half-circle
gives $O(1+DE_0/M)$ directions. There are at most two primitive
vectors per direction. The divisor bound counts the possible $g$,
and the remaining variables are determined by \eqref{lv:squares}.
Absorbing the divisor losses proves \eqref{lv:angular}.

Group the two fixed variables into dyadic intervals of respective
sizes $R\ge S$, in either order. We have $RS\ll H$.
From $UV,WZ\ll H$ the other two variables are bounded by
$O(H/R)$ and $O(H/S)$ in the corresponding order, so we may take
\[
            D\ll\sqrt H,\qquad E_0\ll\sqrt{HR/S}.
\]
Over each such box
\begin{equation}\label{lv:det}
             \sum_{M\ne0}\frac1M\ll (S/R)\log(2H).
\end{equation}
Indeed away from comparable sizes after the fixed scalings by
$1$ or $64$, $M\gg R^2$. For comparable sizes $R\asymp S$
and a difference of squares, one linear factor is $\gg R$.
With one variable fixed the reciprocals of the nonzero absolute
values of the other linear factor have sum $O(\log(2H))$.
A sum of squares only uses the first bound.
Summing \eqref{lv:angular} gives
\[
     \ll_\varepsilon H^\varepsilon
       \bigl(RS+H\sqrt{S/R}\log(2H)\bigr)
\]
per box. Absorb the logarithms and sum over the bounded set of
sign choices to obtain the claimed estimate.
\end{proof}

\subsection{The two orderings and the torsion assertion}

\begin{proof}[Proof of Theorem~\ref{lv:main}]
There are $\asymp H^{3/2}$ normalized models with
$\max(d^2,|b|)\le H$. Only the lower bound needs proof.
Take $1\le d\le\sqrt H$, $H/2<b\le H$ with the given parity
conditions. At each odd prime $q$ exclude
\[
          q^2\mid b,\qquad q^2\mid d^2-64b,\qquad q\mid(d,b).
\]
These exclude at most $3/q^2$ of the residue pairs. For primes
up to a fixed cutoff $T$ the Chinese remainder theorem therefore
leaves a proportion bounded below independently of $T$ by the
positive product $\prod_{q>2}(1-3/q^2)$. For $q>T$ only
$q\ll\sqrt H$ can occur. Each of the first two conditions costs
$O(\sqrt H(H/q^2+1))$ choices and the last costs
$O(H^{3/2}/q^2)$. Thus the tail costs
$O(H^{3/2}/T+H)$. This gives the lower bound by first fixing
$T$ large.

Each isomorphism class occurs in boundedly many models. Indeed
the minimal invariants $c_4,c_6$ are fixed and $d$ satisfies the
cubic in the proof of Lemma~\ref{lv:model}, with $b$ then determined.
Each normalized model contributes at most two ends. Apply
Lemma~\ref{lv:model} with $H\asymp X^{1/3}$ and
Lemma~\ref{lv:paircount} to get the first row, adjusting the
absolute constants for the lower and upper bounds. A nonisogenous
partner always gives a different normalized model.

For conductor at most $X$ a lower bound follows from the same boxes
at a sufficiently small constant times $H=X^{1/2}$. In a dyadic
range $R\le\max(|b|,|c|)<2R$ there are $O(\sqrt R)$ choices for
$d$ and $O(X/R)$ for the smaller absolute factor with its sign.
These determine the remaining parameter once its position is
specified. Summing for $R\ge\sqrt X$ and counting smaller models
by the height box gives $O(X^{3/4})$. For exceptions take
$R\ge X^{2/3}$ in this sum, giving $O(X^{2/3})$. For smaller
$R$ use Lemma~\ref{lv:paircount} with $H\ll X^{2/3}$. This proves
the second row.

Finally a projective isomorphism has a scalar character of square
one by the determinants. At $q\ne p$ the projective inertia is
trivial at good reduction and contains a nonidentity transvection
at multiplicative reduction, since every positive discriminant
valuation is one or two. At $p$ a multiplicative curve has a
reducible local module with inertia characters $1,\omega$,
where $\omega$ is the mod $p$ cyclotomic character. Good
supersingular reduction gives an irreducible local module, and
good ordinary reduction gives the same two inertia characters
as in the multiplicative case. A quadratic twist matching the
latter two pairs is unramified because $\omega$ on inertia has
order $p-1>2$. An unramified twist of a good curve still has good
reduction, hence finite flat $p$-torsion. Multiplicative reduction
of valuation one or two fails the finite flat criterion. These
local assertions follow from
\cite[Propositions~2.11 and 2.12]{uniDDT}. Thus the bad supports
coincide, and semistability gives equality of conductors.
\end{proof}

\subsection{A pointwise test at nineteen}

\begin{theorem}[At most three alternative parameters]\label{lv:point}
Suppose $E,F\in\mathcal C$ are projectively congruent at a prime
$p\ge19$ with $\left(\frac{2}{p}\right)=-1$. This includes $19$.
Choose normalized models \eqref{lv:eq} on their respective edges,
with parameters $d,b,c$ and $e,b',c'$. If the models are different,
one of the following holds.
\begin{align}
 b'=-b,\quad c'=c,&\qquad e^2=d^2-128b,\label{lv:flip}\\
 b'=s c,\quad c'=t b,&\qquad
 e^2=64s d^2+(t-4096s)b,\quad s,t\in\{1,-1\}.
 \label{lv:swap}
\end{align}
In \eqref{lv:swap} the sign $t$ must satisfy $tb\equiv1\pmod8$
and $(s,t)=(-1,-1)$ is impossible. In particular each of the
following conditions suffices for a $\Q$-isogeny.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Both normalized models have negative discriminant.
\item The first normalized model has $c<0$ and $b\equiv\pm3\pmod8$.
\item $E$ has good reduction at $11$ with $|a_{11}(E)|=6$.
\end{enumerate}
The last two tests only involve the first curve or its chosen
edge. There is no size restriction in these assertions.
\end{theorem}

\begin{proof}
The $2$-isogenies to the normalized models induce isomorphisms
on $p$-torsion. Fix a projective intertwiner there and denote its
Weil multiplier by $m\in\F_p^\times$. For every common bad
prime $q$ we have
\begin{equation}\label{lv:sign}
 \left(\frac{m}{p}\right)=
 \left(\frac{v_q(\Delta)v_q(\Delta')}{p}\right).
\end{equation}
This is the multiplicative symplectic criterion of Kraus and
Oesterl\'e \cite[Proposition~2]{pr:KO} away from $p$.
We explain the scalar and the place $q=p$ as well. The two Tate
sequences are nonsplit as local Galois modules because their
Kummer classes have nonzero valuation modulo $p$. Thus their
submodules are the unique stable lines. The scalar character
matches the two unramified splitting characters by comparing the
quotients. Use geometric isomorphisms to the split Tate curves,
which preserve the pairings and absorb these local characters.
In the bases given by the same primitive $p$-th root of unity
and the respective roots of the Tate parameters the map is upper
triangular, say with diagonal $a,d_1$. These ordered bases have
the same pairing. Indeed on the Tate curve of parameter $T^p$
the pairing of $\zeta_p,T$ is a $p$-th root of unity over the
domain $\Z[\zeta_p][[T]][1/(pT)]$, hence a fixed power of
$\zeta_p$. Specializing yields the assertion also at $q=p$,
using the Tate uniformization of \cite[Ch.~V]{sharpAdv}. Comparing the extension classes and taking
valuations gives $a v_q(\Delta)=d_1v_q(\Delta')$ modulo $p$.
Since $m=ad_1$ this proves \eqref{lv:sign} at every bad prime.

The support is common by the local argument above. A valuation
is either one or two, and two is a nonsquare modulo $p$. Hence
\eqref{lv:sign} says that either all valuations agree or all
are interchanged. In the first case $|b'|=|b|$ and $|c'|=|c|$.
Both $c,c'$ are one modulo eight, so $c'=c$. If $b'=b$ then
$e^2=d^2$, and $d,e\equiv1\pmod4$ forces equality. The only
other choice gives \eqref{lv:flip}. The second case gives
\eqref{lv:swap} by substituting $c=d^2-64b$. There are at most
two choices in this second case, since $t$ is determined if it
exists. If $s=t=-1$, then
\[
       4095b=64d^2+e^2,\qquad 4095b'=64e^2+d^2 .
\]
Modulo seven the first equality gives $7\mid d,e$ because
$-1$ is a nonsquare. Since $v_7(4095)=1$, both $b,b'$ are
divisible by seven, contrary to $(b,c)=1$.

When $c<0$, $b>0$ and $d^2<64b$, so \eqref{lv:flip} is impossible.
If $c'<0$ as well, the only possible swap has $s=t=-1$. This
proves (i). In (ii) the congruence $tb\equiv1\pmod8$ fails.

For (iii), the local character at $11$ is unramified by good
reduction. The absolute traces of both models must equal six,
since their traces agree up to sign modulo $p$, and
$4\sqrt{11}<19$. We give the small calculation. Completing the
square, the trace is
\[
       -\sum_{x\in\F_{11}}\left(\frac{4x^3+dx^2+4bx}{11}\right).
\]
For $d=0$ modulo $11$ the sum vanishes by $x\mapsto-x$. Otherwise
put $x=dz$. Up to the factor $\left(\frac d{11}\right)$
the answer is the trace for $d=1$ and $b$ replaced by $w=b/d^2$.
The finite sum gives
\[
\begin{array}{c|rrrrrrrrr}
 w &1&2&3&4&6&7&8&9&10\\ \hline
 a_{11}(E_{1,w})&4&0&0&4&2&-4&-6&-4&2
\end{array}
\]
where $w=0,5$ give bad reduction. Thus $w=8$ and
$c/b=w^{-1}-64=-2$ in $\F_{11}$, and likewise $c'/b'=-2$.
But \eqref{lv:flip} changes this ratio to two, and
\eqref{lv:swap} changes it to $\pm1/2$. None equals $-2$.
This proves (iii).
\end{proof}

\begin{example}[An infinite class at fixed level]\label{lv:example}
Take $d=1$ and $b>0$ with $b\equiv19\pmod{22}$ and both $b$
and $64b-1$ squarefree. Then $b\equiv8\pmod{11}$,
$b$ is odd and the two factors are automatically coprime.
Theorem~\ref{lv:point}(iii) rules out any nonisogenous partner
in $\mathcal C$ at $19$ or any of the indicated primes.
These parameters have positive lower density. Indeed at every odd prime $q\ne11$ at most two classes
modulo $q^2$ are excluded. The finite Chinese remainder count has
a positive limiting product, and the tail above $T$ among
$b\le B$ costs $O(B/T+\sqrt B)$ by direct summation. The heights
and conductors are unbounded. The same argument permits any
additional compatible conditions at finitely many primes.
\end{example}

\subsection{A fixed local test at nineteen}\label{crt:sec}

Here is a finite calculation using only the first normalized
parameters. It supplies a quick test prior to any global isogeny
search. We specify the measure so that the result can be interpreted
without extrapolating from a sample of small conductors.

\begin{prop}\label{crt:prop}
Consider normalized pairs $(d,b)$ satisfying Lemma~\ref{lv:model},
ordered by $\max(d^2,|b|)$. There is a test on their residues at the
odd primes up to $89$ which, when passed, rules out any nonisogenous
partner in $\mathcal C$ projectively congruent modulo $19$.
The limiting fraction for which this test is inconclusive is
\[
 \frac{709664992125118373079126097534544609780977}
 {12120341934302658765761831961136870719923159040000000000}
   <5.86\cdot10^{-14}.
\]
This fraction refers to the test on normalized parameters. It does
not count actual counterexamples.
\end{prop}
\begin{proof}
Any projective character for two semistable curves at $19$ is
trivial. Away from $19$ inertia has unipotent residual action,
so the trace excludes a ramified sign. At $19$ the two ordinary
or multiplicative inertia characters are $1,\overline\chi_{19}$,
which cannot be preserved by a ramified quadratic twist. In the
supersingular case a twist of order two would translate the labels
$1/(19^2-1),19/(19^2-1)$ by $1/2$, which also fails to preserve
the pair. The two types cannot be interchanged. A quadratic
character unramified at all finite places of $\Q$ is trivial.

For each odd $q\le89$ compute
\[
 a_q(d,b)=-\sum_{x\bmod q}
 \left(\frac{4x^3+dx^2+4bx}{q}\right).
\]
This is the trace at good reduction and the splitting sign at
multiplicative reduction, by counting the nodal cubic including its
singular point. In the four cases
\[
 (x_0,y_0)=(-b,c),(c,b),(c,-b),(-c,b)
\]
retain a case if some $e$ modulo $q$ satisfies
\[
 e^2=64x_0+y_0,\qquad a_q(e,x_0)\equiv a_q(d,b)\pmod{19}.
\]
These are necessary by Theorem~\ref{lv:point}, using the trace
comparison at common good places in Lemma~\ref{pr:local}, including
$q=19$. At bad places the invariant Tate line and its quotient
force equality of splitting signs, also at $19$. The sign of $e$
is allowed to vary locally, which only weakens the test. The
test is inconclusive when the intersection of the retained sets
is nonempty.

To compute the weights, discard $(d,b)=(0,0)$ modulo $q$. Each
other pair has $q^2$ lifts modulo $q^2$ if $q\nmid bc$, and
$q(q-1)$ otherwise after deleting the lifts with $q^2\mid bc$.
Indeed $b$ and $d^2-64b$ define distinct simple constraints on $b$
when either vanishes alone. Divide the weights by $q$, giving
total $q(q^2-1)-2(q-1)$. The Chinese remainder theorem multiplies
these distributions. The squarefree tail estimate in the proof
of Theorem~\ref{lv:main}, first with each fixed cutoff and then as
the cutoff grows, shows that the finite distribution is unchanged
in the limiting population of eligible parameters.

The script \texttt{local19.py} computes the distribution on the
sixteen subsets by intersection. For $d\ne0$ it rescales to
$d=1$ by dividing $e$ by $d$ and $b,c$ by $d^2$. Both traces
change by the same Legendre sign. The independent loop in
\texttt{checks.py} visits every residue pair without scaling, and
uses inclusion--exclusion over the four cases. The two calculations
give the fraction displayed above.
\end{proof}

\divisionhead{VII}{Computations and scope of the results}

\section{Code and reproducibility for the two fixed references}\label{sec:code}
For the initial range the archive contains both implementations, all terminal counts,
the intermediate table and a driver. Run \texttt{python3 replay.py}
in the directory \texttt{fixed/} with NumPy and a C++17 compiler.
No external database is downloaded. The replay checks the algebraic
invariants, the stated numerical inequalities and the disposition of
the local residue tests. It does not reprove the global congruence
at $17$ or the conductor theorem of \cite{sharpCF}.

\subsection{Two implementations}
The Python program \texttt{sieve.py} realizes the algorithm in
Lemma~\ref{lem:finite}. For each $A$ it forms the histogram $h_A(y)$
of $x^3+Ax$ and multiplies by the matrix of $\chi_q(y+B)$.
The resulting negative row sums are exactly $t(A,B)$. Signed
64-bit integers suffice. The polynomial arguments in the histogram
are bounded by $601^3+601^2$, and the sum of the absolute values
in any contraction is at most $q$. Larger discriminant products
and the exact numerical inequalities use Python integers.

The program \texttt{independent.cpp} fixes representatives of $B$
modulo sixth powers, visits every $A$, counts square roots directly,
and multiplies each admitted discriminant by every nonzero twelfth
power. It works with $96$-bit sets of parameters and visits every
$T$ coprime to $30030$ in the specified interval. It sorts the
local masks by mean size to terminate intersections early, using
floating point only to select their order. All membership decisions
are integral. It uses auxiliary primes through $997$ for the smaller
levels and through $157$ otherwise. The largest polynomial terms
in the discriminant and trace loops, bounded by
$16(4\cdot997^3+27\cdot997^2)$ and $997^3+997^2+997$, respectively,
are evaluated using signed $64$-bit intermediates. Products of
two reduced residues are below $10^6$.

\subsection{Checks and scope}
There are $5760$ units modulo $30030$. Counting the complete periods
and the final partial period, then removing $1$, gives $19\,180\,819$
integers per case. Both implementations return zero survivors.
The replay also compares the two masks on every residue and
parameter tuple at each tested prime through the stopping point of
the Python calculation, starting at five. It compares $5\,250\,528$
decisions over $453$ case--prime combinations. The output hashes
are pinned in the driver. Neither implementation assumes the output
of the other. Their common mathematical assumptions are those in
Proposition~\ref{prop:sieve}.

This is a finite verification with ordinary programs. It establishes
no claim about parameters outside the interval. The numerical
conditions in Theorem~\ref{B} and the hypotheses of the uniform
arguments are independent of this calculation.

\subsection{The larger interval and the second curve}
For $E_0$ the initial comparison of all masks only concerns the
initial $10^8$ interval. The extended computation is replayed with
\texttt{python3 fixed/check\_extended.py} at the archive root.
The two enumeration programs use separate ways to parametrize
models and generate the lifts. They use the same mathematical
criterion. Neither the agreement nor the certificates replace the
proof that a global congruence must pass each test.

For the final candidates, the search in \texttt{points.py} takes
$w=\lfloor2\sqrt q\rfloor$, $h=\lfloor\sqrt{2w}\rfloor+1$.
For a point $P$ it records $[j]P$ for $0\le j<h$ and tests the
points $[q+1+w-ih]P$ against these entries. Any match gives a
multiple of the order, and the interval certainly contains such
a multiple, namely the group order. Exact division by prime
factors reduces the multiple to the order. The subsequent checks
in Lemma~\ref{or:enumerate} make the result independent of how
the trial points or the multiples were found. All field arithmetic
in this step uses arbitrary-precision integers. The script compares
the two residual lists as multisets, verifies that every row is
accounted for in the final table, and checks the new thresholds.

For $C$ the separate directory \texttt{li864/} contains the two
implementations in Theorem~\ref{li:864}, including the computation
at $83563589$. The local point counts and the comparison at
the large prime are recomputed. The input from \cite{sharpCF}
enters only at $T=1$ for each of the two reference curves.

\subsection{Arithmetic constants}
Three short programs at the root check arithmetic steps. The file \texttt{abc\_verify.py} verifies
the integer comparisons for the radical inequalities, including
the table in Proposition~\ref{exabc:quality} and the rounding
in Proposition~\ref{exabc:witt}. The file \texttt{zy\_check.py}
checks the linear blocks, degrees and the positive margin for
each of the forty exponent choices in Section~\ref{sec:zy}.
The script \texttt{new\_checks.py} computes $D_4$ and $R_4$,
checks the exponents $304,342,723$ and verifies the interpolation
identities in Corollary~\ref{bal:stronger} symbolically for
$P=5+x$, $x\ge0$. It also tests the order formula in
\eqref{eq:kummerrestriction} for all $m,t\mid n\le150$.
These checks require neither a formal proof environment nor a
numerical expansion of any large tower. They establish no external
arithmetic input.

\section{Reproducing the finite tables and local tests}\label{rep:sec}
\subsection{The baseline comparison}
Paths in this subsection are relative to \texttt{baseline/} in
the archive. The next subsection describes the larger test.

The accompanying archive contains the standalone source, the
verification programs, the output summaries and the replay driver.
The input list is identified by the repository commit in
\cite{tabBM}, the filename
\begin{center}
\small\texttt{js\_K\_1.1.1.1\_S\_2\_3\_5\_7\_11\_13\_17\_19.txt}
\end{center}
and the exact URL in \texttt{code/traces.py}. The driver accepts
a local copy or downloads this one input on request. It verifies
the SHA-256 digest before use. This avoids redistributing the
underlying table. The finite checks use Python with NumPy, and
C++17 with OpenMP for the integral slice. The optional second
implementations use CUDA and PARI/GP. Run with Python assertions
enabled. Software output is evidence for the finite statements in
Section~\ref{tab:sec}. It is not a formal proof verification system.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Verified value\\ \midrule
Distinct rational invariants in the pinned file & $418\,816$\\
Models including the special cases & $425\,631$\\
Signed traces, $23\le q\le311$ & $23\,835\,336$\\
Character terms in the direct point counts & $3\,752\,362\,896$\\
Classes of absolute rows & $371\,994$\\
Non-CM classes tested against $511$ characters & $365\,173$\\
Edges retained in non-CM spanning trees & $53\,633$\\
Unconnected non-CM classes & $0$\\
\bottomrule
\end{tabular}
\end{center}

On the CPU, for each $A$ we count the occurrences of each value
of $x^3+Ax$ and contract the vector of counts with translated
quadratic characters for all $B$. Each signed partial sum has
absolute value at most $q$ and fits in 16 bits. On an NVIDIA
GeForce RTX 3050 6GB Laptop GPU we instead summed the characters
directly over $x$ for each model. The kernel uses 32-bit signed
integers before reducing, with $(x^2+A)x+B<311^3+311^2+311$.
The runs share the model construction. Both signed trace arrays,
in prime-major order using one byte per entry, gave the same digest.
The input, trace and modular polynomial SHA-256 values, in that
order, are
\begin{center}
\footnotesize\ttfamily
8b02f1f2879118236d823d66b8de9101ae94f985f0d11862f7d3bac7a0903f9f\\
5e3f0f59edf538ba3fcf8ea2f2e01f8658a59ac863407a22c0bd8f967acd19cc\\
f25bc0ec1bc6e8d3ec887792b05f0432623cd36c24c13205be62ed882b3311b5
\end{center}
The modular polynomials are also compared coefficient by
coefficient with PARI/GP 2.17.2 in the independent check.
Digests identify data, while all equalities used in the proof
come from exact comparisons. As a further arithmetic check,
\texttt{ratios.py} verifies both elimination identities and the
square and divisibility conditions of Section~\ref{av:sec} on the
$67101$ distinct nonspecial pairs in the trace comparison.
The asymptotic count does not use this test.
The lattice checks for
$p=3,5,7,11,13,17,19$ verify the displayed examples through
their traces and Jordan blocks. The all-primes lattice proof is
independent of those checks.

\subsection{The union and the local calculation}
For the two reference tables run the root script
\texttt{replay.py} with \texttt{--download} and \texttt{--gp}
with NumPy and PARI/GP, adding \texttt{--gpu} to repeat the CUDA
test on supported hardware. The source URLs are pinned to a
commit. The two input files can also be supplied in a cache.
The driver runs the CPU trace computation, residual partitions,
quadratic character tests, two implementations of the local
calculation at $19$, modular polynomial construction and spanning
tree verification. The optional GP comparison checks the modular
polynomials coefficient by coefficient via a common serialization.
See Section~\ref{nine:sec} for the counts and the archive for the
logs. No computation is used to extrapolate to other invariants.

\section{Reproducing the lattice and CM computations}\label{new:repl}
The accompanying archive contains a standalone source for this
paper. In \texttt{data}, run \texttt{python verify.py} for the CPU
tests or \texttt{python verify.py --gpu} for the CUDA version. The
driver uses a temporary directory and compares the resulting CSV files
with the archived copies. All mathematical arguments
apart from the explicitly bounded arithmetic checks can be followed
without a computing environment. Those checks are reproducible by
integer arithmetic. No estimate of a uniformity constant is inferred
from sampling.
\begin{enumerate}[leftmargin=2em]
\item \texttt{cm\_check.py} enumerates unit ratios in
$\OO_F/n\OO_F$ for sixteen fundamental discriminants and
$2\le n\le120$. All $1904$ counts agree with
Lemma~\ref{lem:CMcontent} for $z=1$, including the content correction
at two. The degree column of \texttt{torus.csv} records predictions
of the theorem, not an independent search over number fields.
For the explicit pair at seven the script tests the traces at
all $666$ primes from $5$ to $5000$ other than seven. The first
unequal traces are $2,-5$ at $13$.
\item \texttt{inert.py} reproduces the table of
Corollary~\ref{cor:five}. Two gcd witnesses per cell use $155$ rows
in \texttt{inert.csv}. Point counts by Legendre symbols are checked
by direct enumeration for every prime used.
\item \texttt{check\_filtration.py} computes the order of scalar block
matrices preserving a graph lattice by a Hermite normal form, then
its trace determinant. Of $1780$ inputs, $1738$ have full order modulo
scalars. All give the predicted $tb$ and $t^4b^2$ in
Proposition~\ref{prop:filself}. The higher-dimensional samples have
a fixed seed. These tests concern lattices, without asserting their
realization over a specified number field.
\item \texttt{norms.py} evaluates the four-square count of
Lemma~\ref{rot:count}. For a modulus $m$ the GPU computes the exact
histogram $H(r)$ of $i^2+j^2\bmod m$, $0\le i,j<m$.
The CPU computes $\sum_rH(r)H(1-r)$ and compares it to the formula.
On an NVIDIA GeForce RTX 3050 Laptop GPU the run covered $2060$
moduli and $6\,292\,258\,348$ ordered pairs. The largest modulus
was $29791$. All inputs satisfy $2m^2<2^{31}$, and the final
convolution uses arbitrary-precision integers. The CPU formula and
the GPU run produced the same SHA-256 digest for \texttt{norms.csv}.
The CPU-only option also enumerates all pairs for $m\le128$.
\item \texttt{graphs.py --gpu} enumerates the $p^{10}$ symmetric
four-by-four matrices for $p=3,5,7$ and computes their ranks by
division-free elimination. It also records the scalar, diagonal
and two-by-two block diagonal subfamilies. For a graph of $x$,
stability under $\operatorname{diag}(c,c)$ is equivalent to
$xc=cx$. These subfamilies correspond respectively to testing all
matrix units, the diagonal projectors and the first block projector.
The CPU recurrence borders a rank-$r$ symmetric matrix of size $k$
by a column, its transpose and one corner. For columns outside the
image there are $p(p^k-p^r)$ choices raising rank by two. Inside
the image, eliminating the column gives $p^r$ choices preserving
rank and $(p-1)p^r$ raising it by one. The GPU counted
$292\,299\,923$ matrices. All twenty histogram entries for each
prime agree with the recurrence and elementary subfamily counts.
\item \texttt{twists.py --gpu} tests the example in dimension two.
For odd $m$, the positive shift is conjugate to
$D=\operatorname{diag}(1,-1)$ via an integral matrix of determinant
$\pm2$ modulo $m$. Write $S$ for the negative shift. We scan every
matrix $U$ modulo $m$, retaining the invertible ones for which
$U^{-1}SU$ is diagonal. It has trace zero, so equals $cD$ with
$c^2=-1$. For each root $c$ the columns are multiples of
$(1,-c)$ and $(1,c)$, with both coefficients units. Thus the count is
$\varphi(m)^2\#\{c:c^2=-1\bmod m\}$.
For the $44$ odd integers from $3$ through $89$ and six further
moduli $97,101,121,125,145,169$, the GPU scanned
$2\,499\,117\,554$ matrices. All counts agree with the formula.
Each launch uses signed 32-bit indices within a single modulus,
with $169^4<2^{31}$. For both new experiments the device was an
NVIDIA GeForce RTX 3050 6GB Laptop GPU, and the GPU and CPU files
agree by SHA-256. These are earlier checks of finite linear models only.
\item \texttt{cm\_conductor.py} is a separate exact CPU computation.
It checks the digests of fifty external tables, processes $3\,064\,705$
rows and tests the $1\,872\,758$ candidate class pairs in
Corollary~\ref{cor:twcond}. Three pairs required the final witness
prime $47$ in the chosen order. The archive provides the program,
source revision, file hashes and log. Its catalogue hypothesis
is independent of \textup{(BLB)}.
\end{enumerate}

\section{Conclusions and remaining questions}\label{new:last}
Theorem~\ref{main:b} identifies the exact loss of level with the order
of an extension class. The relative trace discriminant bounds this
order and need not determine it. Theorem~\ref{main:global} uses a
point count in one Siegel genus to obtain a common multiplier.
Theorems~\ref{intro:proj} and~\ref{main:spectrum} also account for
the scalar character of a projective marking. Even if an isogeny
exists over an extension of bounded degree, lifting a prescribed
projective marking can require extensions of unbounded degree.

For elliptic curves, Corollary~\ref{cor:fmapplication} distinguishes
a restriction on the levels of one nonisogenous pair from a bound
independent of both curves. Weak Bombieri--Lang yields the latter
and hence the classical Frey--Mazur conjecture. The sharper cutoff
at seventeen requires further information.

The joint exclusion in Corollary~\ref{bal:stronger} improves
the power saving in Theorem~\ref{front:long} while preserving the
same second height range. The estimate concerns first invariants.
At the limiting exponent both main estimates in \eqref{bal:end}
reach $H^2$. An improvement must address this
loss or impose new restrictions. The case of a fixed first
curve and arbitrary partners cannot be inferred by increasing
$H$, since the exceptional set varies with $H$.

In the two-isogeny family the unrestricted partner assertion
retains a membership hypothesis on both curves. The local test
at nineteen is inconclusive on a set of positive measure for
the fixed list of primes used. No implication from that measure
to the number of true global exceptions is needed. Neither the
CM arguments nor the finite tables exclude arbitrary non-CM
pairs at nineteen. A proof at nineteen alone would also leave
the other primes above seventeen. In higher dimensions the
examples give lower bounds for any proposed uniform cutoff.
They yield no general upper bound.

The passages from formal statements to geometry, the integral
comparisons in the graph and determinant arguments, and the
projective specialization arguments remain subject to independent
mathematical review.
No optimality is claimed for the general point-count bounds.
The examples in the lifting and projective sections establish
sharpness only for the particular degrees and thresholds stated there.

\subsection{What remains for a prescribed first curve}
Tables~\ref{tab:unconditional} and \ref{tab:conditional} distinguish
the independent hypotheses. In particular the total count on
$\mathcal A_4(49)$ has the obstruction in Remark~\ref{rem:wblsharp},
whereas the fixed-curve sieve has the local obstruction in
Proposition~\ref{audit:barrier}. The first obstructs a specific
numerical implication, the second a finite collection of local
tests. Neither asserts the existence of any global counterexample.

For a prescribed first curve, finding a single prime of unequal
traces is effective once a nonisogenous second curve is given.
The difficulty is to control that second curve before it is given.
The unconditional results either constrain its invariant, restrict
its allowed local data, or compare it to a specified family. The
finite decision results supply a missing upper bound, subject to
their arithmetic inputs. None of the enumerations here ranges over
the entire interval supplied by those bounds.

\subsection*{Provenance and scope of verification}
This article consolidates earlier work on the local conductor,
height counts, CM congruences and integral lifting. The separate
preprint \cite{extCM31} is cited where its conclusions are used.
The proof of its CM classification is not repeated here. AI assistance
was used in literature searches, mathematical development, drafting,
computational implementation, testing and typesetting. The CPU
replays for this edition include the two fixed curves, the table
union, the earlier eight-prime comparison, the finite conductor test
and the elementary checks for the lifting formulas. CUDA and PARI/GP
checks identified above are earlier recorded runs. The present
edition did not rerun those backends or the cited external Lean
projects. The mathematical arguments and the interpretation of the
external results remain subject to independent review.

\end{document}